\documentclass[11pt,letterpaper,leqno]{article}
\usepackage[letterpaper,hmargin=1.04in,top=.98in,bottom=1.02in,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{hyperref}
\hypersetup{pdftitle={The balanced colouring conjecture of Erdős and Gyárfás},pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},pdfsubject={Extremal graph theory, Erdős problem 617},bookmarksnumbered=true,bookmarksopen=false,hidelinks}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem*{mainthm}{Theorem 1}

\newcommand{\al}{\alpha}
\newcommand{\om}{\omega}
\newcommand{\e}{\mathrm e}

\makeatletter
\@addtoreset{equation}{section}

\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\quad}
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.1ex plus -.9ex minus -.3ex}{1.45ex plus .25ex}{\centering\normalfont\normalsize\scshape}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.35ex plus -.65ex minus -.25ex}{.9ex plus .15ex}{\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{-1.5ex plus -.5ex minus -.25ex}{-.45em}{\normalfont\normalsize\bfseries}}
\makeatother
\newcommand{\art}[1]{\S\ref{sec:#1}}
\newcommand{\spanref}[2]{\S\S\ref{sec:#1}--\ref{sec:#2}}
\begin{document}
\begin{center}
{\LARGE\bfseries The balanced colouring conjecture\\[3pt] of Erd\H os and Gy\'arf\'as\par}
\vspace{10pt}
Will Howe\qquad Grant Huffman\qquad Jensen Kohlmeyer\qquad Liam Kruer
\end{center}
\begin{list}{}{\leftmargin=2.95em\rightmargin=2.95em\topsep=3pt\parsep=0pt}
\item\small \textsc{Abstract.}
We prove that every $r$-colouring of the edges of $K_{r^2+1}$, with $r\ge3$, admits $r+1$ vertices on which a colour is absent. This settles the balanced colouring conjecture of Erd\H os and Gy\'arf\'as. We pass from a sparsest colour class to a sequence of weighted graphs. In each step we delete a closed neighbourhood and recover weight by representing nonadjacent pairs by new vertices. A semidefinite optimisation and a fixed point argument allow the recovered weight to be estimated over the whole sequence. For small numbers of colours we count the incidences between a maximum independent set and the cliques of its private neighbours. The proof includes computer-assisted finite inequalities.
\end{list}
\smallskip
\noindent
Call an edge colouring \emph{balanced at order $r+1$} if every set of $r+1$ vertices spans edges of every colour. Erd\H os and Gy\'arf\'as~\cite[Conjecture~1]{EG} asked whether one can colour the edges of a complete graph in this way with $r$ colours once the order exceeds $r^2$. We prove the following statement, also known as Erd\H os problem~617.

\begin{mainthm}\label{main}
Let $r\ge3$ be an integer and let $V$ be a set of $r^2+1$ vertices. For every map $\chi:\binom V2\to\{1,\ldots,r\}$ there are an $(r+1)$-element set $S\subset V$ and a colour $i$ such that
\[
                  \chi(\{x,y\})\ne i\qquad(x,y\in S,\ x\ne y).
\]
\end{mainthm}

The order is best possible whenever $r$ is a prime power. Indeed, take the points of the affine plane over $\mathbb F_r$ and colour pairs by the direction of their joining line, merging two of the $r+1$ directions. For each direction the plane is partitioned into $r$ parallel lines. A set of $r+1$ points therefore contains a pair in that direction. This gives a balanced colouring on $r^2$ points. The restriction $r\ge3$ is also necessary. A pentagon and its complement give a two-colouring of $K_5$ in which every triangle sees both colours.

\paragraph{Outline.}
Suppose the theorem fails. Each colour graph has independence number at most $r$. Fix one of minimum size, say $G$. If $X$ is a set of vertices, then each other colour occurs on at least $|X|-r$ pairs of $X$, since deleting one endpoint of each such pair leaves a set independent in that colour. Thus
\[
              \binom{|X|}{2}-e(G[X])\ge (r-1)(|X|-r).
\]
On an $r$-set missing few pairs, this forces every outside vertex to have very few neighbours in the set. On larger sets, we use the same restriction to estimate what remains after deleting an entire neighbourhood.

\section{The structure of the proof}\label{sec:intro}
If an independent set $I$ is maximum, the vertices outside $I$ with just one neighbour $x$ in $I$ form a clique for each fixed $x$. Otherwise we could replace $x$ by two nonadjacent vertices. The remaining vertices each use at least two incidences with $I$. This gives a family of integer constraints. For small $r$ we use them together with the preceding bound on missing pairs. A second argument packs disjoint monochromatic cliques and bounds the independence number of the uncovered part.

For larger $r$ it is useful to retain the information from the other colours in quadratic form. Write $B$ for the identity plus the adjacency matrix and $\delta=1/r$. If $\alpha(G)\le b$ and $v\ge0$, then
\[
                 v^\top Bv\ \ge\ b^{-1}\Big(\sum_i v_i\Big)^2 .
\]
Indeed, redistribute the mass on an adjacent pair between its endpoints. The form is affine in this split. Moving all the mass to a suitable endpoint cannot increase it. Repeat until the support is independent, then apply Cauchy--Schwarz. Summing the forms for the $r$ colours and subtracting the lower bounds for the other $r-1$ gives the second of the conditions
\[
 \alpha(G)\le b,\qquad
 v^\top Bv\le (1-\delta)\sum_i v_i^2/w_i+\delta(\ell^\top v)^2\qquad(v\ge0),
\]
initially with $b=r$, $w_i=\delta$ and $\ell_i=1$.

\paragraph{Recovery of weight.}
Write $m=\sum_i w_i$ and track
\[
 D=r(m-b),\qquad T=\sum_iw_i(\ell_i-1),\qquad A=w^\top Bw-2m+b .
\]
Deleting a closed neighbourhood of weight $1+z$ lowers $b$ by one at a cost of $rz$ in $D$. We return weight $q$ on new vertices representing missing pairs. To lift an independent set we need just one additional vertex in total. We can take a primary endpoint from every selected pair and a secondary endpoint from only one of them. This permits us to ignore certain conflicts between secondary endpoints. When these endpoints lie in a clique we can also subtract a square from the quadratic cost. The clique determines the optimisation problem, but the optimal dual solution determines the clique. A fixed point resolves this dependence.

The change in $D$ is now $r(q-z)$, and $T$ increases by at most $q$. Meanwhile the main term in the decrease of $A$ is $2q$. At $b=1$ the graph is complete, so testing with $v=w$ gives
\[
             (1-\delta)m(m-1)\le\delta(2m+T)T .
\]
For $r\ge1000$ we sum the changes directly and contradict this inequality. At intermediate values we use induction on $b$ to bound $D$ by a polynomial $\Phi(A,T)$. The first deletion exploits the equal weights and integral degrees in the initial graph to exceed that bound.

\paragraph{Organisation.}
The following table locates the proof of each case. The packing arguments in \spanref{Half}{Private2} and the construction in \art{SDP} are used across several ranges. In the weighted part we proceed from larger to smaller palettes, so that each refinement can use estimates proved earlier.
\begin{center}
\begin{tabular}{rlr}
\hline
$r$ & Principal argument & Sections\\ \hline
$3$--$10$ & Deletion and integer edge bounds & \ref{sec:Counting}\\
$11$--$16$ & Packing and private neighbours & \ref{sec:Half}--\ref{sec:Fixed12}\\
$17$, $18$ & Joint restrictions on private cliques & \ref{sec:Seventeen}--\ref{sec:Eighteen}\\
$\ge1000$ & Weighted elimination and the initial gain & \ref{sec:SDP}--\ref{sec:Early}\\
$180$--$999$ & A quadratic potential and a second pivot & \ref{sec:PotentialB}--\ref{sec:Guide180}\\
$100$--$179$ & A second quadratic test & \ref{sec:Extension100}--\ref{sec:TwoPivot100}\\
$65$--$99$ & Pairs meeting the clique & \ref{sec:Extension65}--\ref{sec:Small65}\\
$42$--$64$ & Ordering the replacement vertices & \ref{sec:Extension42}--\ref{sec:Initial24}\\
$33$--$41$ & Costs on the unused vertices & \ref{sec:Extension33}--\ref{sec:Palette29}\\
$24$--$32$ & Bounds on the distribution of missed weight & \ref{sec:Extension32}--\ref{sec:Gain26}\\
$19$--$23$ & Splitting ties and choosing a centre & \ref{sec:Extension23}--\ref{sec:Cap21}\\ \hline
\end{tabular}
\end{center}
The notation for a local calculation is fixed within its section. Equations are numbered afresh in each section. A single subsection number refers to the indicated section, or to the current section when none is specified.

\paragraph{Finite comparisons.}
Terminating decimals denote rational numbers. In the discrete arguments we enumerate integer tuples after sorting indistinguishable coordinates. A discarded tuple violates a necessary condition. When several assignments have the same initial data, all extensions remain under consideration until a necessary condition rules them out. In particular, a bound on an interval of integers can discard the interval only if it excludes every member.

In the continuous arguments we cover a closed region by boxes. On a box we either exclude it by the hypotheses or certify the required inequality on its intersection with the region. If neither test succeeds, we subdivide. The children include their common face. We use rational arithmetic, polynomial coefficients in the Bernstein basis, or upper and lower bounds rounded outwards as specified in each comparison. A proposed tangent or multiplier need not be optimal. Its admissibility and the inequality it gives are both checked on the box. When parameters must work for a whole distribution, the same parameters are fixed before subdividing the variable of integration. Terminal counts describe the finite computations used in the proof.

\paragraph{Earlier results.}
Erd\H os and Gy\'arf\'as~\cite{EG} established the cases $r=3,4$. Earlier treatments of individual cases include work of Sneiderman~\cite{Sneid} and Terpstra and Codex~\cite{Terp}. The quadratic independence estimate in \art{Counting} uses the method of Abiad, Kumar and Pragada~\cite{AKP}. The large-palette problem and earlier bounds on its cutoff are discussed in~\cite{cutoff}. We include the arguments needed here.

\section{Three to ten colours by counting}\label{sec:Counting}
\begin{thm} For $3\le r\le10$, in every $r$-colouring of the edges of $K_{r^2+1}$ some $r+1$ vertices miss a colour.
\end{thm} We give one argument for all eight cases. It uses no numerical search. Assume the contrary. In every colour graph the independence number and clique number are both at most $r$. Choose a colour graph $G$ with the fewest edges. For a vertex set $X$ put
\[ n=|X|,\qquad M(X)=2\e(G[X]),\qquad P(X)=M(X)-rn .
\] We say that $X$ has \emph{cap $s$} if $\al(G[X])\le s$. A \emph{line} is a clique of size $r$ in $G$. On the whole set $V$ we have $P(V)\le0$ by averaging. Our first goal is to find and delete lines cheaply.

\subsection{Two lower bounds}

Let $F$ be any graph on $n$ vertices with independence number at most $s$. Write $M_F=2\e(F)$. For any positive integer $k$,
\begin{equation} M_F\ \ge\ 2kn-sk(k+1).
\end{equation} Indeed, take a uniform random ordering. Vertices preceding all their neighbours form an independent set of expected size $\sum_x1/(d_x+1)$. Use $1/(d+1)\ge(2k-d)/(k(k+1))$, since $(d-k)(d-k+1)\ge0$ at integer $d$. Equality in (1) forces this independent set to have size $s$ for every ordering. An induced two-edge path is impossible. Place its three vertices first and compare putting the centre first with putting it last. The count changes by one, while no later vertex changes status. Thus $F$ is the disjoint union of $s$ cliques, of orders $k$ or $k+1$.

If also $\om(F)\le r-1$, then
\begin{equation} 2n^2\ \le\ s(rn+M_F).
\end{equation} For a proof, suppose $n>0$ and maximize $Q(w)=2r\sum_i w_i-r\sum_i w_i^2-2\sum_{ij\in E(F)}w_iw_j$ on the unit cube. At any positive coordinate of a maximizer, $r w_i+\sum_{j\sim i}w_j=r$ by optimizing that coordinate alone. Hence $Q(w)=r\sum_i w_i$.

In the positive support, choose an independent set $I$ of maximum size, breaking ties by maximum total weight. The vertices meeting $I$ in their closed neighbourhood only at $i$ form a clique $D_i$ containing $i$. Here we count just vertices of the support. Two nonadjacent members could replace $i$. Each has weight at most $w_i$ by a single replacement. Every other vertex of the support meets at least two members of $I$. With $w(S)=\sum_{x\in S}w_x$, we get
\[ 2\sum_xw_x\le\sum_{i\in I} \bigl(w(N[i])+|D_i|w_i\bigr)\le r|I|\le rs .
\] Finally $Q$ at the constant vector $rn/(rn+M_F)$ is $r^2n^2/(rn+M_F)$. Comparing this with $r^2s/2$ proves (2).

\subsection{The first deletion}

For any $X$ of cap $s\ge1$ and order $sr+1$, (2) gives a useful rule.
\begin{equation} P(X)\le2r\quad\Longrightarrow\quad X\text{ contains a line}.
\end{equation} Indeed, in the absence of a line we would have $P(X)\ge 2n^2/s-2rn=2r+2/s$. In particular $V$ contains a line $A$.

Every vertex outside a line sends at most one edge of $G$ into it. Otherwise the $r$ edges it sends into the line have too few places for all $r-1$ other colours. Consequently deleting a line from any set of cap $s<r$ lowers the cap by one. An independent $s$-set in the remainder would see at most $s$ points on the line, so could be extended.

We must prove the same conclusion for the first deletion, where $s=r$. Suppose instead that $V\setminus A$ has an independent $r$-set $I$. Every such set covers $A$, since any missed point would extend it. There are exactly $r$ edges between $A$ and $I$ and they form a perfect matching. Write $Y=V\setminus(A\cup I)$, so $|Y|=(r-1)^2$.

Every $y\in Y$ has a neighbour in $I$. If $y$ has none in $A$, it must have at least two in $I$. Otherwise replacing its sole neighbour by $y$ would violate the matching just proved. Hence there are at least $2|Y|$ edges from $Y$ to $A\cup I$. Apply (1) to $Y$ with $s=r$, $k=r-2$. Then
\[
\begin{aligned} r(r^2+1)\ \ge\ M(V) &\ \ge\ r(r-1)+2r+4(r-1)^2+M(Y)\\ &\ \ge\ r(r-1)+2r+4(r-1)^2+(r-1)(r-2)^2\\ &= r(r^2+1).
\end{aligned}
\] Equality holds throughout. Each point of $Y$ belongs to an independent $r$-set in $Y$, by the equality case of (1). It therefore meets $A$ once and, by equality in the cross-edge bound, meets $I$ once. Each point of $A$ also meets $I$ once. Group every vertex outside $I$ with its unique neighbour in $I$. Each group, including its root, is a clique, since a nonadjacent pair could replace that root. This partitions $r^2+1$ points into $r$ cliques of size at most $r$, an impossibility. Thus $V\setminus A$ has cap $r-1$.

\paragraph{Iteration.} Removing a line deletes at least $\binom r2$ edges, so increases $P$ by at most $r$. After the first deletion we can apply (3) again, and after the second we can apply it once more if needed. At $r=3$ two deletions leave $r+1$ vertices of cap one. At $r=4$ three do the same. This is impossible. For $r\ge5$ three deletions give
\begin{equation} |X|=(r-3)r+1,\qquad \al(G[X])\le r-3,\qquad P(X)\le3r .
\end{equation}

\subsection{The edge budget of an induced set}

We will need the following estimate. For integers $b,t\ge2$, if $F$ has $bt+1$ vertices, $\al(F)\le b$ and $\om(F)\le t$, then
\begin{equation} M_F\ge bt(t-1)+4t-2 .
\end{equation}

\paragraph{Base $b=2$.} The complement $J$ is triangle-free and cannot be bipartite, since one side would contain $t+1$ independent vertices in $J$. Its shortest odd cycle has length $2h+1$ with $2\le h\le t$. This cycle has no chord. An outside point has at most two neighbours on it. With at least three, the cyclic gaps are all at least two, and an odd gap has length at most $2h-3$. Together with the outside point it gives a shorter odd cycle.

A triangle-free graph of order $m$ has at most $m^2/4$ edges. Indeed the endpoint degrees of each edge sum to at most $m$, so $\sum d_i^2\le m\e$ and Cauchy--Schwarz gives the claim. Applying this outside the cycle gives
\[ \e(J)\le 2h+1+4(t-h)+(t-h)^2 = t^2+1+(h-2)(h-2t)\le t^2+1.
\] Subtracting from $\binom{2t+1}{2}$ proves (5).

\paragraph{Induction.} Let $b\ge3$. If the minimum degree is at least $t$, then $M_F\ge t(bt+1)$ suffices. Otherwise take a minimum-degree vertex of degree $m-1$ with $m\le t$. Remove its $m$-point closed neighbourhood. The fall in $M_F$ is at least $m(m-1)$, by summing the degrees there. The remainder has cap $b-1$ in $F$, since any independent set there can be extended by the centre. Trim $t-m$ more points one by one. While the order exceeds $(b-1)t$, (1) with $k=t$ gives a vertex of degree at least $t$. Each such removal lowers the doubled edge count by at least $2t$. Now apply (5) for $b-1$ and use
\[ m(m-1)+2t(t-m)-t(t-1)=(t-m)(t-m+1)\ge0 .
\]

\paragraph{Apply the estimate to the other colours.} If $|X|=sr+1$ and $X$ has cap $s\ge2$ in $G$, each other colour on $X$ has independence number at most $r$ and clique number at most $s$. Using (5) with $b=r$, $t=s$ on all $r-1$ other colours yields
\begin{equation} P(X)\le (sr+1)(sr-r)-(r-1)\bigl(rs(s-1)+4s-2\bigr) =(s^2-4s+1)r+4s-2 .
\end{equation} For $s=2,3$ and $r\ge5$ this is at most $2r$. Hence any such $X$ contains a line by (3), whose deletion gives cap $s-1$ and order $(s-1)r+1$. Starting with cap one, we conclude that a set of cap $s\le3$ has order at most $sr$ (take a subset of order $sr+1$ if needed). This excludes $r=5,6$ by (4).

\subsection{Missing pairs in a neighbourhood}

Assume $7\le r\le10$. We next work inside sets that contain no line.

\paragraph{A sharper bound at cap two.} In a set of cap two and order $2r$ without a line, the nonneighbours of any point, excluding the point itself, form a clique of order at most $r-1$. Thus every degree is at least $r$. The other colours each require at least $r$ edges by (1) with $k=1$. Hence $M\le 2r(2r-1)-2r(r-1)=2r^2$, and every degree is $r$. The complement is triangle-free and $(r-1)$-regular. It cannot be bipartite, as one side would give a line. Each vertex has at most two neighbours on a shortest odd cycle, by the proof of (5). Counting the degrees on that cycle gives $5(r-1)\le4r$, a contradiction. Thus the order is at most $2r-1$. At order $2r-1$ we have $P\ge-r-2$ by (5) with $b=2$, $t=r-1$.

\paragraph{The cut.} Let $X$ have cap $s\ge3$ and contain no line. In $G[X]$ choose a vertex of minimum degree $d$ and let $A$ be its closed neighbourhood. Put $Z=X\setminus A$. Then $|A|=d+1$ and $Z$ has cap $s-1$. Suppose every subset of $X$ of cap $s-2$ has size at most $t$. Set $q=|Z|-t$. For $b=0,2,4$, if $A$ contains $b/2$ disjoint nonedges, then
\begin{equation} P(X)\ \ge\ P(Z)+(d-r)(d+1)+bq-b^2/2 .
\end{equation}

Write $c_v$ for the number of neighbours of $v\in A$ in $Z$, $c=\sum_{v\in A}c_v$, and $m(U)$ for the number of missing pairs inside $U$. By minimality of $d$, $c_v$ is at least the number of missing pairs at $v$ in $A$. Let $B$ consist of the $b$ chosen endpoints. Charging every missing pair outside $B$ to an endpoint in $A\setminus B$ gives
\[ P(X)-P(Z)=(d-r)(d+1)+2(c-m(A)),\qquad c-m(A)\ge\sum_{v\in B}c_v-m(B).
\] For each chosen pair $u,v$, their common nonneighbours in $X\setminus\{u,v\}$ have cap $s-2$. If $h$ of them lie in $B$, then $c_u+c_v\ge q+h$. For $b=2$ this gives $q-1$ after subtracting $m(B)$. For $b=4$ let $\ell$ count missing pairs between the two chosen pairs. The first pair has $h\ge\ell-2$, since each of the other two points contributes at most one miss unless it misses both. Subtracting $m(B)=2+\ell$ gives at least $2q-4$. This proves (7), including the immediate case $b=0$.

When $d=r-1$, use $b=2$, since $A$ cannot be a line. When $d=r$, use $b=4$. Indeed $A$ misses at least $r-1$ pairs by (1) in the other colours. Pairwise intersecting edges either share a vertex or lie in a triangle, as is seen by fixing two of them. The first case would leave a line on deleting that vertex, and the second allows only three missing pairs.

\subsection{Three steps of the estimate}

Here are the consequences of (7) that we will use. Each row concerns a set $X$ of cap $s$ with no line. The columns for $d$ give lower bounds on $P(X)$, with a dash when that degree is impossible. A degree above $r$ always gives $P(X)\ge |X|$.

\begin{center} \renewcommand{\arraystretch}{1.23}
\begin{tabular}{cc|ccc|c} $s$ & $|X|$ & $d=r-2$ & $d=r-1$ & $d=r$ & bound used\\ \hline 3 & $3r-1$ & --- & $-4$ & $0$ & $-4$\\ 3 & $3r$ & --- & --- & $3r-10$ & $r$\\ \hline 4 & $4r-1$ & $2-r$ & $r-6$ & $0$ & $2-r$\\ 4 & $4r$ & --- & $2r$ & $4r-12$ & $2r$\\ \hline 5 & $5r$ & --- & $3r-2$ & $3r-10$ & $3r-10$\\
\end{tabular}
\end{center}

In each row $d\ge |X|-1-L$ if the bound for order at cap $s-1$ is $L$, by considering $Z$. For $d=r-1$ we add $-r+2q-2$ to the bound on $P(Z)$. For $d=r$ we can add $4q-8$ or just use $P(X)\ge0$.

\paragraph{Cap three.} We have $L=2r-1$. When $(|X|,d)=(3r-1,r-1)$ or $(3r,r)$, the remainder has order $2r-1$, so $P(Z)\ge-r-2$. Use $t=r-1$, giving $q=r$. This gives $-4$ and $3r-10$ respectively.

\paragraph{Order bound for cap four, even allowing lines.} Suppose a set has cap four and order $4r+1$. It has no line, since deleting one would leave $3r+1$ points of cap three. By (6), $P(X)\le r+14<4r+1$. Thus $d\le r$, and $d\ge r$ since $L=3r$. The second row now gives $P(Z)\ge r$, and $t=2r$ suffices to give $q=r$. By (7), $P(X)\ge r+4r-8>r+14$. This contradiction proves the order bound $4r$ at cap four.

\paragraph{Cap four without a line.} Here $L=3r$ and $t=2r-1$. At order $4r-1$, if $d=r-2$ use $b=0$ in (7) to obtain $r-2(r-1)=2-r$. If $d=r-1$ the first row applies to $Z$ and $q=r$. At order $4r$ the two relevant degrees give $|Z|=3r,3r-1$ and $q=r+1,r$ respectively. This yields the third and fourth rows.

\paragraph{Cap five.} Use $L=4r$ and $t=3r$. The degrees $r-1,r$ give $|Z|=4r,4r-1$ respectively. Thus $q=r,r-1$, and the last row follows by adding $-r+2r-2$ to $2r$, or $4(r-1)-8$ to $2-r$.

\subsection{Finishing the argument}

Choose the least $a$ in $1,\ldots,r-3$ for which some $X$ satisfies
\begin{equation} |X|=ar+1,\qquad \al(G[X])\le a,\qquad P(X)\le r(r-a).
\end{equation} Such a choice exists by (4). By the order bounds just proved, $5\le a\le r-3$, already ruling out $r=7$. There is no line in $X$, since its deletion would lower the cap and raise $P$ by at most $r$.

\paragraph{Minimum degree.} Suppose $d=\delta(G[X])<r$. Remove the closed neighbourhood of a minimum vertex, of order $m=d+1\le r$. This lowers the cap by one. As in the induction for (5), trim $r-m$ more points, each of current degree at least $r$ by (1) with $k=r$. The total fall in $M$ is at least
\[ m(m-1)+2r(r-m)\ge r(r-1).
\] Consequently $P$ has risen by at most $r$, contradicting minimality. Thus $d\ge r$. Since $r\le10$ and $a\ge5$, we also have $P(X)\le r(r-a)<ar+1$ and hence $d=r$.

\paragraph{The local order bound.} In $X$ there cannot be a subset $U$ of cap $a-2$ with $|U|=(a-2)r+1$. Indeed, $W=X\setminus U$ would have $2r$ points. By (1) with $k=1$ on the other colours, $M(W)\le 2r(2r-1)-2r(r-1)=2r^2$. Summing the degrees in $X$ of the points of $W$ then gives
\[ P(U)=P(X)-2\sum_{w\in W}d_X(w)+M(W)+r|W|\le P(X).
\] This would contradict minimality again. Thus in (7) we can use $t=(a-2)r$. Since $|Z|=(a-1)r$, we have $q=r$ and
\[ P(X)\ge P(Z)+4r-8.
\]

If $a=5$, Subsection~5 gives $P(Z)\ge2r$, hence $P(X)\ge6r-8>r(r-5)$ for $8\le r\le10$. If $a=6$, we obtain $P(X)\ge7r-18>r(r-6)$ for $9\le r\le10$. Finally $a=7$ requires $r=10$. Here $Z$ has cap six and order $6r$, so (2) gives $P(Z)\ge0$ and $P(X)\ge32>30$. In all cases this contradicts (8), proving the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Packing monochromatic cliques}\label{sec:Half}
Fix $r\ge36$ and put $\lambda=r-5$. Write $m(A)$ for the number of nonedges induced by a set $A$. This section sharpens the constant in \emph{Counting disjoint lines across the palette} by using the other colours' edge bound on two deleted sets together. The arithmetic in a short finite range is included in the proof.

\begin{thm}\label{Half:main} Let $G$ have $\alpha(G)\le a$, $\omega(G)\le r$, and $|V(G)|=ar+b$, where $b$ is any integer. Suppose
\begin{equation}\label{Half:palette} m(A)\ge(r-1)\max\{|A|-r,\,2|A|-3r\} \qquad (A\subseteq V(G)).
\end{equation} Then there is an ordered family of disjoint $r$-cliques $L_1,\ldots,L_t$ such that each $L_i$ has a vertex with no neighbours in any later $L_j$ and
\[ \boxed{\displaystyle 2e(G)-r|V(G)|\ \ge\ 2(r-1)b+(r-5)(a+b)-(2r-5)t .}
\]
\end{thm}

In a hypothetical balanced colouring of $K_{r^2+1}$ this gives at least
\[ \frac{r^2}{2}+\frac{r(r-14)}{4r-10}
\] monochromatic $r$-cliques across all colours, disjoint within each colour. The last section obtains a related bound for families whose removal lowers the independence number. Throughout, a monochromatic $r$-clique is called a line.

\subsection{The two deletions} We bound the negative of the potential
\[ V(G,a)=2e(G)-r|V(G)|-2(r-1)b-\lambda(a+b)
\] by $(r+\lambda)t$ using induction on the order. The graph hypotheses persist on induced subgraphs. If $G$ is empty then $b=-ar$ and $V(G,a)=(r-1)(2r+\lambda)a\ge0$.

Otherwise choose a vertex $v$ of minimum degree $r+k-1$. Put $A=N[v]$, $m=m(A)$, and let $E$ count the edges leaving $A$. For $x\in A$ let $p_x$ count its neighbours outside $A$ and $m_x$ its nonneighbours in $A\setminus\{x\}$. Minimality gives $p_x\ge m_x$, so $E\ge2m$ and $B=E-m\ge m$.

Deleting $A$ lowers the independence cap by one since $v$ extends every remaining independent set. The new value of $b$ is $b-k$. The change in potential, new minus old, is
\[ \Delta_1=(k+1)(2r-5-k)-2B .
\] A nonpositive change proves the induction step. Hence assume $\Delta_1>0$, which forces $k\ge0$. Write $u=k+1$ and $W=u(2r-4-u)/2$. Then
\begin{equation}\label{Half:small} (u-1)(r-1)\le m\le B<W,\qquad 2r>u^2+2u+2 ,
\end{equation} using \eqref{Half:palette}.

\paragraph{The line option.} If $A$ contains an $r$-clique $L$, it contains $v$ by the clique bound. Write $H=A\setminus L$, of size $k$. Every $x\in H$ sees at most one vertex in $L$ by \eqref{Half:palette}, so $p_x\ge m_x\ge r-1$. Since $L$ is a clique,
\begin{equation}\label{Half:identity} B=\sum_{x\in H}p_x-m(H)+\sum_{y\in L}(p_y-m_y).
\end{equation} Thus $B\ge k(r-1)-\binom k2$ and $\Delta_1\le r+\lambda-5k$. Use induction after deleting $A$ and prepend $L$, since $v$ has no neighbours in the remaining graph. We may now assume that $A$ contains no $r$-clique.

\paragraph{The joint count.} Take any nonedge $xy$ inside $A$, put $Q=(N(x)\cup N(y))\setminus A$ and write $q=|Q|=r-d$. Here $d$ may be negative. Delete $A\cup Q$ and lower the cap by two, extending by $x,y$. The new surplus is $b+r-k-q$.

Counting internal edges of $A$ and summing degrees on $Q$, at least
\[ \binom{r+k}{2}-m+q(r+k-1)-\binom q2 +m(Q)+E-e(A,Q)
\] edges disappear. To bound the last three terms, put $\psi(z)=\max\{-z,(r-2)z\}$. By \eqref{Half:palette} on $A\cup Q$,
\[ e(A,Q)\le m+m(Q)+r-kd-\psi(k-d).
\] Indeed the exact cross count is $(r+k)(r-d)+m+m(Q)-m(A\cup Q)$. Thus
\[ m(Q)+E-e(A,Q)\ge B-r+kd+\psi(k-d).
\] This term makes the estimate useful even when $k$ is of order $\sqrt r$.

Substitute the edge bound in the change of potential and use $B\ge m$:
\begin{align*} \Delta_2 &\le -2r^2+(k+3)r-k(k+1)+2m+(r-2k-1)q+q^2\\ &\qquad+\lambda(k+2+q-r)-2(B-r+kd+\psi(k-d))\\ &\le 5(d-k-2)+d^2-4dr+d-k^2-k+6r-2\psi(k-d).
\end{align*} The last expression decreases for $d\le r$. Its derivatives are $2d-2r+2$ for $d<k$ and $2d-4r+4$ for $d>k$, negative by \eqref{Half:small}. When $k\ge2$, at $d=3-k$ it equals $-5(2k-1)$. When $k=0,1$, at $d=2$ it equals $2-2r-5k$. Any $\Delta_2\le0$ proves the induction step. Hence for every nonedge in $A$ we may assume
\begin{equation}\label{Half:R} p_x+p_y\ge q\ge R,\qquad R=r+u-3 .
\end{equation}

\paragraph{Sparing a vertex.} We will also use
\begin{equation}\label{Half:spare} q\ge R+1 \quad\text{if some }z\in A\setminus\{x,y\}\text{ misses both }x,y \text{ and has }p_z\le R .
\end{equation} When $k=0$ the calculation at $d=2$ already gives $q\ge r-1=R+1$ for all pairs. Otherwise if $q=R$, then $d=2-k\le k$ and the bound on $\Delta_2$ is $2r-8k-2$. Retain $z$ instead of deleting it. The cap can still be lowered by two, and the change in potential decreases by at least
\[ 4r-7-2p_z\ge 2r-2k-3 > 2r-8k-2 .
\] Indeed at most $p_z$ edges are restored and the coefficient of the order in the potential at fixed cap is $-(4r-7)$. This gives a valid induction step, proving \eqref{Half:spare} in the remaining case.

\subsection{Matching the missing pairs} Set $H=\{x\in A:p_x\ge R/2\}$, $h=|H|$, and $L=A\setminus H$. By \eqref{Half:R}, $L$ is a clique. Thus $|L|\le r-1$ and $h\ge u$. Also
\[ h\le2E/R\le4B/R<4W/R<4u .
\] If there is a matching of $j$ nonedges between $H$ and $L$, then \eqref{Half:identity} gives
\begin{equation}\label{Half:matching} B\ \ge\ \tfrac12(h+j)R-jh-\binom h2=:b(h,j).
\end{equation} Each matched pair contributes at least $R-h$ to the two sums there, since $m_y\le h$ on $L$. Each unmatched $x\in H$ contributes at least $R/2$. We show that $B\ge W$ in every case, contradicting \eqref{Half:small}.

\paragraph{A gain in the matching estimate.} We claim that
\begin{equation}\label{Half:gain} B\ge b(h,j)+h/2\qquad\text{if }h\ge4 \text{ or }j=h .
\end{equation} Suppose otherwise. The slack $B-b(h,j)$ is a sum of nonnegative terms. They include the number $e(H)$ of edges inside $H$, the quantities $p_x+p_y-R+h-m_y$ for matched pairs $x\in H,y\in L$, and $p_x-R/2$ at unmatched $x\in H$. In particular $e(H)<h/2$, and $p_x\le R$ on $H$. For a matched point the corresponding term is at least $p_x-R+h$, since $p_y\ge m_y$. For an unmatched point use $h<R$, which holds by $h<4u$, \eqref{Half:small} and $r\ge36$.

Each matched pair gives slack at least one. Indeed if $m_y<h$ this is immediate. Otherwise $y$ misses all of $H$. If $h\ge2$, there is a second point of $H$ not adjacent to $x$ since $e(H)<h/2\le h-1$. Apply \eqref{Half:spare} to obtain $q\ge R+1$. If $h=1$ then $u=1$ and the stronger bound for all pairs at $k=0$ applies.

This already proves the claim when $j=h$. Otherwise $h\ge4$. The unmatched points with $p_x=R/2$ form a clique. If two were nonadjacent, some third point of $H$ would miss both, since $e(H)<h/2\le h-2$, contradicting \eqref{Half:spare}. If this clique has $z\ge2$ members then $e(H)\ge\binom z2\ge z/2$. Each other unmatched point gives slack at least $1/2$ by integrality. If $z=1$, the missing half unit is covered by any matched pair, or, when $j=0$, by another unmatched point since $R$ is even and the other slacks are at least one. This proves \eqref{Half:gain}.

\paragraph{Case $h=u$.} Here $|L|=r-1$ and every member of $H$ misses at least one point of $L$, by the line option. Any two members of $H$ miss at least $r-2$ points of $L$ in total by \eqref{Half:palette} on their union with $L$. Thus at most one misses fewer than $u$ points, since $r>2u$. A greedy matching starting with a vertex missing the fewest points saturates $H$. Now $b(u,u)+u/2=W$, so \eqref{Half:gain} suffices.

\paragraph{Case $h=u+1$.} Here $|L|=r-2$. A matching of size $u$ suffices, since $b(u+1,u)-W=(r-4u-3)/2>0$. Otherwise by Hall's theorem some set of $z\ge2$ members of $H$ has at most $z-2$ points in $L$ missed by one or more of them. This follows by adding one new vertex on the $L$ side accessible to all of $H$.

If $z\ge3$, three members of this set with $L$ induce at most $3(z-2)+3\le3u<r-1$ missing pairs on $r+1$ points, impossible. Thus two members of $H$ are complete into $L$. They are nonadjacent by the line option. Together with $L$ they form an $r$-set with one missing pair. Each other point of $H$ has at most two neighbours in this $r$-set by \eqref{Half:palette}, so has $p_x\ge r-2$. Applying \eqref{Half:identity} and \eqref{Half:R} gives
\[ B\ge R+(u-1)(r-2)-\binom{u+1}2=W+u/2-1 .
\]

This suffices if $u\ge2$. For $u=1$ gain one more unit by using $q\ge R+1$ at $k=0$.

\paragraph{Case $h\ge u+2$.} Put $s=h-u$. At least $(u-1)(r-1)-\binom h2$ missing pairs go between $H$ and $L$. Since the complete bipartite graph splits into $\max\{h,|L|\}$ matchings by cyclic shifts, we can take
\begin{equation}\label{Half:cyc} j=\max\left\{0,\left\lceil \frac{(u-1)(r-1)-\binom h2}{\max\{h,r-1-s\}} \right\rceil\right\} .
\end{equation} For $36\le r<180$, take $1\le u<r$ with $u^2+2u+2<2r$. In the range $u+2\le h<4u$ it remains to check the integers $h$ for which $hR<2W_2$, where $W_2=u(2r-4-u)$ and $R=r+u-3$. For each of these triples form $j$ by \eqref{Half:cyc} and put $e=h$ if $h\ge4$ or $h=j$, and $e=0$ otherwise. Exhaustive substitution gives
\[ (h+j)R-2jh-h(h-1)+e\ge W_2
\] for all $31\,464$ triples in this finite set. This is the required inequality by \eqref{Half:matching} and \eqref{Half:gain}.

Assume $r\ge180$. Then $r\ge9u-9$ and $R\ge8u$. Indeed for $u\le21$ both follow from $r\ge180$, and for $u\ge22$ use $2r\ge u^2+2u+3$. In particular $|L|\ge h$ and $b(h,j)$ is nondecreasing in $j$. If $h=3$ then $u=1$ and $b(3,0)>W$ directly. Hence $h\ge4$. By \eqref{Half:gain} it suffices to prove $b(h,j)\ge W_0:=W-u/2$.

By \eqref{Half:cyc}, a matching of size $u-1-w$ exists if
\begin{equation}\label{Half:criterion} u^2-u+s^2+(3+2w)s<2(w+1)(r-1).
\end{equation} This just says the numerator of \eqref{Half:cyc} exceeds $(u-2-w)(r-1-s)$.
\begin{itemize}
\item For $s=2$ use $w=0$. The criterion follows from $2(r-1)\ge u^2+2u+1$ for $u\ge4$, and directly from $r\ge180$ otherwise. Thus $b(u+2,u-1)-W_0=(r-5u-1)/2\ge0$.
\item For $s=3$ use $w=1$. Here $u\ge2$ since $h<4u$, and \eqref{Half:criterion} follows from $4(r-1)\ge2u^2+4u+2$ for $u\ge3$, and directly for $u=2$. Thus $b(u+3,u-2)-W_0=(r-7u+3)/2\ge0$.
\item For $4\le s\le u+2$ use $w=2$ when $u\ge3$. The left side of \eqref{Half:criterion} is at most $2u^2+10u+18$, whereas $6(r-1)\ge3u^2+6u+3$, sufficient for $u\ge7$. Smaller $u$ follow directly from $r\ge180$. The function $b(h,u-3)$ increases through $h\le2u+2$, by $R\ge8u$. Hence $b(h,j)-W_0\ge b(u+4,u-3)-W_0=(r-9u+9)/2\ge0$. When $u=2$ the same bound follows using $b(h,0)\ge b(h,-1)$.
\item For $h\ge2u+3$ use $j=0$. The lower bound $b(h,0)$ increases up to $4u$ by $R\ge8u$. Thus
\[ b(h,0)-W_0\ge (3r-u^2-8u-15)/2\ge (r-6u-12)/2\ge0,
\] where the last inequality uses $r\ge180$ for $u\le6$ and $r\ge9u-9$ otherwise.
\end{itemize} This proves the induction.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\subsection{The simultaneous packing bound} Suppose every $r+1$ vertices of an $r$-coloured $K_{r^2+1}$ see every colour. In each colour the independence number is at most $r$. On $n$ points each other colour therefore needs at least $\max\{n-r,2n-3r\}$ edges, by the two supporting lines of the Tur\'an count at $2r$. This proves \eqref{Half:palette}, which implies the clique bound and the one-neighbour condition used above.

Write
\[ M=2(r-1)+\lambda(r+1)=r^2-2r-7,\qquad N=r^2+1.
\] For each colour $j$ put $P_j=2e_j-rN$. With the families obtained in Theorem~\ref{Half:main}, of sizes $t_j^*$, we have
\[ (r+\lambda)t_j^*\ge M-P_j,\qquad \sum_j t_j^*\ge\frac{rM}{r+\lambda}=\frac{r^2}2+\frac{r(r-14)}{4r-10}.
\] Indeed $\sum_j P_j=0$. For any colour with $P_j\le0$, in particular a sparsest colour, $t_j^*\ge M/(r+\lambda)>2$.

\subsection{Losing one unit of independence per line} Call the selected family in colour $j$ successful if deleting all its $t=t_j^*$ lines leaves independence number at most $r-t$ in that colour. If it fails, take an independent set $I$ of $r-t+1$ points outside the lines. In each selected line $L_i$ let $U_i$ be the points avoiding $I$. Since each outside point sees at most one point in each line,
\[ |U_i|\ge t-1.
\] No independent transversal of these lists exists, as it would extend $I$ to size $r+1$. Thus every list has size exactly $t-1$. Indeed, if one had size at least $t$, choose representatives greedily, saving that list for last. Also every two lists are joined by a perfect matching. If one member of a list missed all of a second list, choose that member first and save the second list for last. It would have at least one choice left, again a contradiction.

Consider the deletion step producing $L_i$ and put $\ell=t-i$. With the notation of the line option in Subsection~1, $L=L_i$, $|H|=k$, and $m_y\le k$ on $L$. Each $y\in U_i$ has $p_y\ge\ell$ since it sees all later lists, and these later cliques lie outside the entire deleted neighbourhood. Thus
\[ B=\sum_{x\in H}p_x-m(H)+\sum_{y\in L}(p_y-m_y) \ge k(r-1)-\binom k2+(t-1)(\ell-k)_+ .
\] Consequently
\begin{equation}\label{Half:loss} 0<\Delta_1\le r+\lambda-5k-2\ell(\ell-k)_+ .
\end{equation} Since $k<\sqrt{2r}$ by \eqref{Half:small}, this implies $\ell<(\sqrt2+\sqrt6)\sqrt r/2<2\sqrt r$. More precisely the sum of the positive changes is at most
\[ F:=2r+\left(\tfrac{2\sqrt2}{3}+\sqrt6\right)r^{3/2}.
\] Indeed use the nonincreasing bound $r f(\ell/\sqrt r)$, where $f(z)=(2-2z(z-\sqrt2)_+)_+$ for $z\ge0$. Separate $\ell=0$ and bound the remaining sum by $r^{3/2}\int_0^\infty f(z)\,dz$, integrating up to $(\sqrt2+\sqrt6)/2$ to obtain the stated coefficient. All other steps of the descent have nonpositive change. Summing \eqref{Half:loss} and using the nonnegative terminal potential shows
\[ \text{failure in colour }j\quad\Longrightarrow\quad P_j\ge M-F>0 .
\] Indeed $F/r^2<.63$ and $M/r^2>.90$ for $r\ge36$. In particular every sparsest colour is successful.

\subsection{The resulting families} Discard the families in unsuccessful colours. In each successful colour extend the selected family to a maximal family of disjoint lines. If it was empty, leave it empty instead. Each additional deletion reduces the independence cap by one since an independent set of size below $r$ outside a line can be extended by one of its points. Write $t_j$ for the resulting sizes and $X_j$ for the remaining points. Let $E_j$ count colour-$j$ edges incident with the selected lines but not lying inside any of them, each counted once. Define
\[ T=\sum_j t_j,\quad E=\sum_j E_j,\quad g=\#\{j:t_j>0\}.
\]

\begin{thm} The resulting families satisfy
\[ |X_j|=r(r-t_j)+1,\qquad \alpha_j(X_j)\le r-t_j, \qquad \boxed{\displaystyle (r+\lambda)T\ge rM-(r-g)F+2E.}
\] In particular
\[ T\ge\frac{r^2(M-F)+2rE}{r(r+\lambda)-F}, \qquad T\ge r^2/2-O(r^{3/2}).
\] Every colour with $P_j\le0$ has $t_j\ge (M-P_j+2E_j)/(r+\lambda)$.
\end{thm}
\begin{proof} For $t_j>0$, maximality excludes a remaining line of that colour. Applying Theorem~\ref{Half:main} in $X_j$ with $a=r-t_j$ and $b=1$ gives
\[ P_j+rt_j-2E_j=2e_j(X_j)-r|X_j| \ge M-\lambda t_j.
\] If $t_j=0$, we have $P_j\ge M-F$, including the case $t_j^*=0$. Sum over $j$ and use $g\ge T/r$. The asymptotic estimate follows from $F=O(r^{3/2})$ and $\lambda=r-5$.
\end{proof}

\section{Excluding two missing pairs}\label{sec:Mandatory}
This section uses the packing inequality of \hyperref[sec:Half]{\S\ref*{sec:Half}}. The new step is to find a high-degree vertex belonging to every maximum independent set outside an almost complete $r$-set. The two foreign colours there give a bipartite graph in which two extremal maximum independent sets suffice.

\subsection{A minimizing colour graph}

Assume an $r$-colouring of $K_{r^2+1}$ in which every $r+1$ vertices see all colours, where $r\ge36$. Fix a sparsest colour. Write $P(F)=2e(F)-r|F|$ for an induced graph of this colour. Choose such a graph $G$ of order $ar+1$ minimizing the positive integer $a$ subject to
\begin{equation}\label{Mandatory:start} \alpha(G)\le a,\qquad P(G)\le r(r-a).
\end{equation} Equivalently, the second inequality is $r^{-2}(2e(G)+|G|)-2|G|/r+a\le1-1/r+1/r^2$. The whole graph qualifies at $a=r$ by average degree.

\begin{thm} Every $r$-set in $G$ has at least three missing pairs.
\end{thm}

We recall the two consequences of \hyperref[sec:Half]{\S\ref*{sec:Half}} used below. Its hypotheses on missing pairs follow by adding the Tur\'an bounds in the other colours, since each has independence number at most $r$. The simultaneous deletion result in Subsections~3--5 gives more than $r/2$ disjoint $r$-cliques in the sparsest colour, whose deletion lowers the independence cap by their number. Deleting each such clique increases $P$ by at most $r$. Thus
\begin{equation}\label{Mandatory:a} 2\le a<r/2 .
\end{equation} Here $a=1$ is impossible since there is no monochromatic $(r+1)$-clique. The main theorem of \hyperref[sec:Half]{\S\ref*{sec:Half}} with $b=0$ and no $r$-clique gives
\begin{equation}\label{Mandatory:half} |F|=ur,\quad\alpha(F)\le u,\quad\omega(F)<r \quad\Longrightarrow\quad P(F)\ge(r-5)u .
\end{equation}

Deleting $kr$ vertices while lowering the cap by $k$ preserves \eqref{Mandatory:start} at the new cap if at least $k\binom r2$ edges disappear. The minimum degree in $G$ is at least $r$. Otherwise delete the closed neighbourhood of a minimum-degree vertex, of size $r-t\le r$. The cap drops by one and at least $\binom{r-t}2$ edges disappear. Delete $t$ more vertices successively of maximum degree. Each has degree at least $r-1$ by the independence cap and order above $(a-1)r$. Since $\binom{r-t}2+t(r-1)\ge\binom r2$, this contradicts minimality.

Consequently for every $r$-set $V$ there is an independent $a$-set outside $V$. Otherwise one could delete $V$, since at least $r^2-\binom r2\ge\binom r2$ edges would disappear. Also any two nonadjacent vertices satisfy
\begin{equation}\label{Mandatory:joint} |N[x]\cup N[y]|\ge2r+1 .
\end{equation} Otherwise delete a $2r$-set containing these neighbourhoods, lowering the cap by two. A $2r$-set has at most $r^2$ edges, since each other colour needs at least $r$ pairs there. At least $2r^2-r^2>2\binom r2$ edges thus disappear, again impossible. If $a=2$, a remaining point itself already contradicts the new cap.

\subsection{Two foreign cliques}

Suppose $V$ has order $r$ and at most two missing pairs. Call the other colours occurring on $V$ foreign, and write $p_x$ for the number of neighbours in $V$ of $x\notin V$. Since $V\cup\{x\}$ sees every colour, $p_x$ is at most one plus the number of foreign colours. An independent $a$-set $B$ outside $V$ must cover $V$ by its neighbours, since otherwise $B$ extends. Thus \eqref{Mandatory:a} forces two distinct foreign colours on $V$, with one edge each. In particular $G$ has no $r$-clique.

For $i=1,2$, let $L_i$ consist of outside points missing the $i$th foreign colour in their edges to $V$. These form a clique in that foreign colour. Indeed take two of them together with $V$ minus one endpoint of the unique edge of that colour there. Hence $|L_1\cap L_2|\le1$. A point with $p_x\ge2$ belongs to their union, and one with $p_x=3$ belongs to both. Therefore for every such $B$
\[ r\le\sum_{x\in B}p_x\le2a+1\le r .
\] We have $r=2a+1$. There is a unique triple-contact point $x_0$ in both $L_i$, which belongs to every $B$. All other members of $B$ see exactly two points of $V$. Every point of $V$ sees exactly one member of $B$.

\paragraph{Mandatory vertices.} The graph induced on $L_1\cup L_2$ in our chosen colour is bipartite. Take parts $X=L_1$, $Y=L_2\setminus L_1$, since $x_0$ is isolated. Its maximum independent sets are exactly the independent $a$-sets outside $V$. For any two such sets $I,J$, the two sets
\[ ((I\cup J)\cap X)\cup((I\cap J)\cap Y),\qquad ((I\cap J)\cap X)\cup((I\cup J)\cap Y)
\] are independent. Their sizes sum to $2a$, so both have size $a$. Iterating gives two extremal sets $B_+,B_-$ whose intersection $M$ consists of the points in every independent $a$-set outside $V$.

\subsection{The excess degrees}

Put $P=P(G)$, and for any vertex set $S$ write $P_S=\sum_{x\in S}(\deg_G(x)-r)\ge0$. Let $E=e(V,V^c)$. Take a missing pair of $V$ and apply \eqref{Mandatory:joint}. It has at least $r+1$ neighbours outside $V$, at most two of them in $B$. Since $e(V,B)=r$ we obtain
\[ E\ge2r-1,\qquad P_V=E-r-4\ge r-5.
\]

Now fix $B$ and put $R=V(G)\setminus(V\cup B)$. Every point of $R$ has a neighbour in $B$. Points with exactly one neighbour in $B$ are called private to that neighbour. For a fixed root $x\in B$ its private points in $R$ together with its neighbours in $V$ form a clique in our colour. Indeed all these points see only $x$ in $B$, so a missing pair there could replace $x$ and enlarge $B$. Thus every private point in $R$ has at least two neighbours in $V$, and belongs to $L_1\cup L_2$. Together with $x$, these private points form a clique of our colour in the bipartite graph. There is at most one such private point at each root and none at $x_0$.

Since $|R|=(a-1)(r-1)$, this yields
\[ P_B\ge r+2(a-1)(r-1)-(a-1)-ar=ar-r-3a+3.
\] Apply this to both extremal sets. By nonnegativity of the excesses,
\begin{align*} P_M&\ge P_{B_+}+P_{B_-}+P_V-P\\ &\ge 2(ar-r-3a+3)+(r-5)-r(r-a)=ar-5r+4.
\end{align*} As $|M|\le a$ and $r=2a+1$, some $x\in M$ has $\deg_G(x)-r\ge r-10$, by integrality.

\paragraph{Final deletion.} Delete $V\cup\{x\}$ to obtain $F$ of order $(a-1)r$ with $\alpha(F)\le a-1$, by the definition of $M$. By \eqref{Mandatory:half},
\[ P-P(F)\le r(r-a)-(r-5)(a-1)=2r+5a-5 .
\] On the other hand, counting the deleted edges gives
\begin{align*} P-P(F) &=-2r-4+2E+2\deg_G(x)-2p_x\\ &\ge -2r-4+2(2r-1)+2(2r-10)-6 =6r-32>2r+5a-5 .
\end{align*} This contradiction proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Packing and mandatory vertices for thirteen to thirty-five colours}\label{sec:Half13}
We extend the arguments of \hyperref[sec:Half]{\S\ref*{sec:Half}} and \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, retaining their notation and equation numbers.

\begin{thm} For $13\le r\le35$, the main theorem of \hyperref[sec:Half]{\S\ref*{sec:Half}} holds with the same $\lambda=r-5$. In a hypothetical balanced colouring, a sparsest colour has more than $r/2$ disjoint lines whose removal lowers its independence cap by their number. Consequently the minimizing graph of \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}} has $a<r/2$, and every $r$-set in it has at least three missing pairs.
\end{thm}

\subsection{Sparing several points}

Use \hyperref[sec:Half]{\S\ref*{sec:Half}.1}. Its computations apply also in this range, including both deletion bounds and the line option. We need only verify that when $A=N[v]$ contains no line, the induction has a deletion of nonpositive change. We also prove a strict version for $r=14$. In that version assume $G$ has no line anywhere and its potential is zero. Once the ordinary theorem is proved, any deletion of strictly negative change is impossible, since the resulting induced subgraph also has no line and therefore has nonnegative potential.

Call a deletion effective when its change is nonpositive in the ordinary argument, strictly negative in the strict argument. Assume for now that $k\ge0$ and no effective deletion has been found. In the ordinary case this includes all remaining possibilities. Put $n=r+k$, $u=k+1$, $R=r+u-3$, $W=u(2r-4-u)/2$. We have
\[ k(r-1)\le m\le B\le B_*,\qquad B_*=\begin{cases}\lceil W\rceil-1&\text{ordinary},\\ \lfloor W\rfloor&\text{strict}.\end{cases}
\] Hence $u^2+2u+2\le2r$, with strict inequality in the ordinary case. For the joint deletion of a nonedge $xy$ of $A$, the upper bound on $\Delta_2$ in Subsection~1 is
\[ F(q)=5(d-k-2)+d^2-4dr+d-k^2-k+6r-2\psi(k-d), \qquad d=r-q,\qquad \psi(z)=\max(-z,(r-2)z).
\] It increases for $q\ge0$. The proof there of $q\ge R$ and its one-point sparing bound used strictly negative upper bounds for all forbidden cases, so both conclusions persist.

Now take any $w$ points in $A$ missed by both $x$ and $y$. Retain their set $D$ instead of deleting it. We can still extend a remaining independent set by $x,y$. At most $\sum_{i\in D}p_i+e(D)$ edges are restored. Thus our upper bound on the change becomes
\[ F(q)-w(4r-7)+2\sum_{i\in D}p_i+2e(D).
\]

\subsection{Matching and the exceptional configuration}

Put $p=\lceil R/2\rceil$, $H=\{i\in A:p_i\ge p\}$, $h=|H|$ and $L=A\setminus H$. Then $L$ is a clique and $h\ge u$. The centre belongs to $L$. Write $e=e(H)$ and $M_H=\binom h2-e$. By the identity of \hyperref[sec:Half]{\S\ref*{sec:Half}.1},
\[ B=hp-M_H+\sum_{i\in H}(p_i-p)+\sum_{j\in L}(p_j-m_j).
\] All terms in the sums are nonnegative.

\paragraph{When $h=u$.} As in Subsection~2 of that section, $L$ has size $r-1$ and there is a matching saturating $H$ in missing pairs to $L$. Indeed each vertex of $H$ misses at least one point of $L$. Any two together miss at least $r-2$ points counted with multiplicity, by the palette bound. Since $r>2u$, the greedy proof applies. Writing the matching pairs as $(x,y)$ with $x\in H$ gives
\[ B=W-u/2+e+\sum_{(x,y)}(p_x+p_y-R+u-m_y) +\sum_{\text{unmatched } y\in L}(p_y-m_y).
\] Thus $e\le u/2$, and each $x$ of $H$ has $p_x\le R-u+u/2\le R$ using $p_y\ge m_y$. Every matched pair contributes at least one to the displayed sum if $e<u-1$. Indeed if $m_y=u$, some other point of $H$ misses $x$ and can be spared in the joint deletion. When $u=1$ we have the stronger $q\ge R+1$ directly. Hence the only remaining possibility is $u=2$, $e=1$, with $B=W$, in the strict argument.

Here $r=14$, $R=13$ and $W=22$. In any saturating matching, equality in the display forces both matched points of $L$ to miss all of $H$. Thus any point $y\in L$ missing a member of $H$ can be included in such a matching by using one of those two points to complete it. Hence any such $y$ can be matched, and it misses \emph{both} members of $H$. Those two members together with $L$ therefore give the following necessary configuration.
\begin{itemize}
\item $L$ is a clique of order $13$. The other two vertices of $A$ form an adjacent pair with the same neighbours in $L$.
\item All $y\in L$ have $p_y=m_y$, and the two members of $H$ have $p_x=11$.
\end{itemize} In particular all points of $L$ have degree $14$. The pair misses at least seven points of $L$ since $m\ge13$. Hence $L$ is the unique clique of order $13$ in $A$.

\paragraph{When $h=u+1$.} We may assume a matching of at least $u$ missing pairs from $H$ to $L$. Otherwise the Hall argument of \hyperref[sec:Half]{\S\ref*{sec:Half}.2} applies unchanged, since $3u<r-1$. It gives two points complete to $L$ and the bound $B\ge W+u/2-1$ there. When $u=1$ gain one more unit as in that section. When $u=2$ in the strict case, the two complete points have $p_i\ge7$ each, giving $14$ in place of $R=13$ in the same bound. Thus all exceptions here are impossible.

\subsection{The integer test for $h\ge u+1$}

We have $hp\le E\le2B_*$ and $M_H\le B_*$. The total of the two nonnegative sums in Subsection~2 is at most the integer $\epsilon=B_*+M_H-hp$. For $w\ge0$ and $0\le z\le\epsilon$ put
\[ S(w,z)=\max\big(0,\ w(4r-7-2p)-2(\epsilon-z) -2\min(e,\tbinom w2)\big).
\] If a nonedge has $q\le b+z$, and $z$ is the total of its endpoint contributions to those sums, any $w$ common missed points in $H$ have total outside degree at most $wp+\epsilon-z$. Thus Subsection~1, also allowing no points spared, gives the bound $F(b+z)-S(w,z)$ on the least deletion change. Define $T(b,w)$ as the least integer $z\in[0,\epsilon]$ for which this is positive in the ordinary case, nonnegative in the strict case. If none exists use $T(b,w)=\epsilon+1$.

\paragraph{Inside $H$.} Every missing pair in $H$ has at least $(h-2-e)_+$ common missed points there, since each point failing to qualify uses an edge of $H$. Here $b=2p$. Summing the endpoint costs over these pairs, each vertex is used at most $h-1$ times. Hence
\[ M_H T(2p,(h-2-e)_+)\le(h-1)\epsilon.
\]

\paragraph{Between $H$ and $L$.} On a missing pair $ij$ with $i\in H$, $j\in L$, put $y=m_j$. Then $1\le y\le\min(h,p-1)$, $b=p+y$ and there are at least $(y-1-e)_+$ common missed points in $H$. Using a matching gives
\[ J\min_{1\le y\le\min(h,p-1)} T(p+y,(y-1-e)_+)\le\epsilon .
\] We may take $J=\lceil(k(r-1)-M_H)_+/\max(h,n-h)\rceil$ by splitting the complete bipartite graph into matchings. When $h=u+1$ increase $J$ to $u$ if necessary.

\paragraph{Points at the threshold.} If $2p=R$ and $p+\epsilon\le R$, take a point of $H$ of internal degree at most $\lfloor 2e/h\rfloor$. At least $z=(h-1-\epsilon-\lfloor 2e/h\rfloor)_+$ other points in $H$ miss it and have $p_i=p$. They form a clique by the one-point sparing bound. Hence $\binom z2\le e$.

Enumerate all admissible $r,u,h,e$ with $u+1\le h<n$ and the bounds at the start of this subsection. These three necessary tests exclude all $5\,933$ ordinary and $69$ strict tuples. It also checks $r>2u$ and $3u<r-1$ in Subsection~2. This proves the ordinary theorem by the induction of \hyperref[sec:Half]{\S\ref*{sec:Half}} and leaves only the configuration of Subsection~2 when $r=14$ in the strict argument.

\subsection{The equality case and successful packing}

Suppose $r=14$, the graph has no line and its potential is zero. With $k\ge0$ we have reached the configuration in Subsection~2. Take a point $y\in L$ missed by the pair $H$. It also has minimum degree, so the same analysis applies with centre $y$. Its closed neighbourhood contains $L$, which must again be the unique $13$-clique there. Its other two points are a pair $H'$ outside $A$, each with exactly $11$ neighbours outside $L\cup H'$. Delete $A$ by the first deletion. Since $B=W$, the new potential is still zero. But a member of $H'$ has remaining degree at most $12$. Hence the new minimum has $k\le-1$. If either member has degree below $12$, the first deletion has strictly negative change. If both have degree $12$ and there is no such smaller degree, equality requires the minimum neighbourhood of either member to be an isolated clique of size $13$, since $k=-1$ and $B=0$. We treat this possibility below.

\paragraph{Isolated cliques.} More generally, in any equality graph with $k=-1$ every vertex of degree $12$ belongs to an isolated $13$-clique. If $k<-1$ there cannot be equality. In the preceding situation suppose $H'$ belongs to such an isolated clique $D$ after deleting $A$. For $z\in D\setminus H'$ we claim that $z$ misses $L$. Indeed if $y'\in L$ sees $z$, consider the original neighbourhood $N[y]=L\cup H'$. Since $y'$ has an outside neighbour $z$, it misses both members of $H'$, with outside degree two. For $x'\in H'$ we have $p_{x'}+p_{y'}=11+2=13$ in this neighbourhood. The joint bound $q\ge R=13$ forces the two outside neighbour sets disjoint, whereas both contain $z$.

Consequently each $z\in D\setminus H'$ has only $H$ available to raise its original degree from $12$ to at least $14$. It sees both members of $H$ and has original degree exactly $14$. Its original closed neighbourhood now contains two distinct $13$-cliques, namely $D$ and $(D\setminus H')\cup H$. This contradicts uniqueness at every minimum centre. Thus $k\ge0$ was impossible. Each equality graph is a union of isolated $13$-cliques, by repeatedly deleting one when $k=-1$.

\paragraph{Packing in a sparsest colour.} As in \hyperref[sec:Half]{\S\ref*{sec:Half}.3}, the ordered family in a sparsest colour has size $t\ge t_0=\lceil(r^2-2r-7)/(2r-5)\rceil$. If deleting it fails to lower the independence cap by $t$, the first of its line steps satisfies the loss estimate from Subsection~4 there,
\[ 0<\Delta_1\le 2r-5-5k-2(t-1)(t-1-k)_+.
\] The right side is nonpositive already at $t=t_0$ for each $k$ satisfying $u^2+2u+2<2r$ in this range. The family is therefore successful. Also $t_0>r/2$ except when $r=14$ and $t_0=7$.

If $r=14$ and $t=7$, another line can be deleted if available, lowering the cap by one since each outside point sees at most one point of a line. Otherwise the graph left after deleting the seven lines has order $99$, cap seven and $P=2e-rn\le98$, since deleting a line increases $P$ by at most $r$. The no-line bound gives $P\ge2(13)+9(7+1)=98$. This is equality, impossible since $13$ does not divide $99$. We obtain more than $r/2$ successful lines in every case.

\subsection{Mandatory vertices}

The argument of \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}} now gives $2\le a<r/2$ and its joint neighbourhood bound throughout $13\le r\le35$. Suppose an $r$-set $V$ has at most two missing pairs. The covering and two foreign cliques argument there applies unchanged. In particular $r=2a+1$. The independent $a$-sets outside $V$ have two extremal members $B_+,B_-$ whose intersection $M$ is the set of vertices common to all such independent sets. The one point with three contacts into $V$ belongs to $M$, and every other member has two contacts.

We refine Subsection~3 of that section. Put $m=|M|\ge1$. For any independent $a$-set $B$ outside $V$, a member $x\in M$ has no private point outside $V\cup B$. Otherwise that point could replace $x$ to give another such independent set omitting it. Each root not in $M$ still has at most one private point outside $V\cup B$. Therefore the lower bound in that section for the excess on $B$ increases by $m-1$,
\[ P_B=\sum_{x\in B}(\deg_G(x)-r) \ge ar-r-3a+3+(m-1).
\] Use both extremal sets and the unchanged $P_V\ge r-5$ to get
\[ P_M\ge ar-5r+2+2m .
\] If $m=a$, use $P_M=P_B$ instead. Writing $p_x$ for the number of contacts with $V$, these bounds imply
\[ P_M-\sum_{x\in M}p_x=P_M-2m-1>(r-11)m .
\] For $m\le a-1$ the difference after subtracting $(r-11)m$ is at least $ar-5r+1-(r-11)(a-1)=3a-14>0$. For $m=a$ it is at least $7a-r+1>0$. By integrality some $x\in M$ satisfies $\deg_G(x)-r-p_x\ge r-10$.

As in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, delete $V\cup\{x\}$. For the remaining graph $F$ of order $(a-1)r$ we have $\alpha(F)\le a-1$ since the deleted point was mandatory. The minimizing graph has no $r$-clique, so the no-line bound gives
\[ P(G)-P(F)\le r(r-a)-(r-5)(a-1)=2r+5a-5.
\] On the other hand the contact count of that section gives $e(V,V^c)\ge2r-1$, whence
\[ P(G)-P(F) \ge -2r-4+2(2r-1)+2(2r-10)=6r-26>2r+5a-5
\] for $r=2a+1\ge13$. This contradiction proves the result. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\subsection{Addendum for twelve colours}

\begin{cor} For $r=12$ the main packing bound holds and at least six successful lines exist in a sparsest colour. The minimizing graph has $a<6$ and every $12$-set has at least three missing pairs.
\end{cor}

The ordinary packing theorem applies as above. Indeed $u^2+2u+2<24$ gives $u\le3$, hence $12>2u$ and $3u<11$. The same integer check covers all $30$ tuples in Subsection~3. The proof of success in Subsection~4 applies with $t_0=6$, so a sparsest colour admits at least six successful lines. This gives $a\le6$ for the minimizing graph in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}. The proof in its Subsection~1 of the minimum degree and joint neighbourhood bounds requires only the minimizing property, so those bounds already hold. This graph has no line, since deleting one would lower the cap by one and preserve the numerical condition.

Suppose $a=6$. The graph has order $73$, and the minimum degree is at least $12$ and at most $12+72/73$ by $P(G)\le72$. Thus $k=1$ in the notation of Subsection~1. The potential satisfies
\[ V(G,6)=P(G)-2(11)-7(7)\le1 .
\] The first deletion gives another graph with no line, so its potential is nonnegative by the ordinary theorem. Consequently $\Delta_1=36-2B\ge-1$ and $B\le18$.

For a missing pair $x,y\in A=N[v]$, let $w$ count the points of $A$ missed by both. The joint bound gives
\[ p_x+p_y\ge25-(13-w)=12+w .
\] Take $H=\{i\in A:p_i\ge6\}$, $L=A\setminus H$, $h=|H|$ and $e=e(H)$. Then $L$ is a clique, so $h\ge2$. Also $6h\le2B\le36$. The identity of Subsection~2 reads
\[ \sum_{i\in H}(p_i-6)+\sum_{j\in L}(p_j-m_j) =B+\binom h2-e-6h\le18+\binom h2-e-6h .
\] For $2\le h\le6$ the right side can be nonnegative only if $h\le4$. As $m(A)\ge11>\binom42$, there is a missing pair $i\in H,j\in L$. At least $m_j-1-e$ other points of $H$ miss both, so its two terms on the left total at least $5-e$. This is impossible for $h=3,4$. For $h=2$ there is a matching of two such pairs by Subsection~2. Their contribution is at least $10-2e>7-e$ since $e\le1$. This too is impossible.

This proves $a<6$. As in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, an $r$-set with at most two missing pairs would force $r=2a+1$ by the foreign clique argument. This is impossible since $r$ is even. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Private points and roots of minimum contact}\label{sec:Private2}
Consider the minimizing graph $G$ of \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, with $12\le r\le64$, on $n=ar+1$ vertices, with $\alpha(G)\le a$ and minimum degree $r+Z-1$. We use that every $r$-set has an independent $a$-set outside it, that $G$ has no $r$-clique, and that $|N[x]\cup N[y]|\ge 2r+1$ for every missing pair $xy$. As in \hyperref[sec:First100]{\S\ref*{sec:First100}.1}, the degree excess $e_i=\deg_G(i)-(r+Z-1)$ satisfies
\[ \sum_i e_i\le E=\min\{r^2+1-Zn,\ n(a-Z)-(r-1)(3a-1)\}, \qquad a\ge Z+3.
\] Indeed the lower bound for the edge count of any other colour there holds for every $a,r\ge2$, and $-ar+r+3a+1<0$ here.

\begin{thm} The number of missing pairs on any $r$-set of $G$ is at least four when $Z=2$ and $12\le r\le29$. For $Z=3$ or $4$ use these bounds.
\[
\begin{array}{c|rrrrrrrrrrr} r&19&20&21&22&23&24&25&26&27&28&29\\\hline Z=3&10&9&10&11&11&10&9&8&7&7&8
\end{array}
\]
\[
\begin{array}{c|rrrrrrrrrrrrr} r&29&30&31&32&33&34&35&36&37&38&39&40&41\\\hline Z=4&18&18&19&20&20&20&18&16&14&12&12&12&13
\end{array}
\]
\end{thm}

\subsection{Contact constraints}

Suppose an $r$-set $V$ has at most $H$ missing pairs, and choose an independent $a$-set $I$ outside it. These roots cover all other points by their neighbourhoods. Write $p_i$ for the number of neighbours in $V$ at any exterior point $i$. For any set of $k$ roots we claim that the sum of their $p_i$ is at most
\[ R(k)=k+\max\{t\ge0:\tau(t,H)\le\tbinom k2\},\qquad \tau(t,H)=jt-H\binom{j+1}2,\quad j=\lfloor t/H\rfloor,
\] where $t$ is integral. Set $R(0)=0$ separately.

Indeed for each other colour $d$ let $b_d$ be the size of a minimum vertex cover of its edges on $V$. Thus $\sum b_d\le H$. Let $S_d$ be the exterior points missing colour $d$ on all edges into $V$. Every set of $b_d+1$ points of $S_d$ must contain a colour-$d$ edge, as otherwise these points together with $V$ minus the cover would miss that colour. In particular if $b_d=0$ then $S_d$ is empty. Each exterior point belongs to at least $p_i-1$ such sets. On the selected $k$ roots, the colour-$d$ edges on the members of $S_d$ cost at least as many pairs as $b_d$ balanced cliques there by Tur\'an's theorem. Combining their sizes and balancing across $H$ slots gives the claim because the edges of different colours are disjoint. In particular $U=R(a)-r\ge0$.

\subsection{Choosing the roots}

Among all independent $a$-sets outside $V$ choose $I$ minimizing the total number $p=\sum_{i\in I}p_i$ of contacts into $V$. A point outside $I$ is private to a root if that root is its only neighbour in $I$. For $i\in I$ let $W_i$ be its private points outside $V$. Then
\[ p_y\ge p_i\qquad(y\in W_i).
\] Indeed $y$ can replace $i$ in $I$ and yield another independent $a$-set outside $V$. Also $\{i\}\cup W_i$ is a clique, since a missing pair in it could replace $i$ and enlarge $I$. Thus $|W_i|\le r-2$.

For $p_i\ge2$ every member of this clique belongs to at least $p_i-1$ of the sets $S_d$ of Subsection~1. At most $b_d$ members belong to each $S_d$ since the edges within the clique are all of our colour. Consequently
\[ (1+|W_i|)(p_i-1)\le H .
\] In particular $|W_i|\le f(p_i)$, where
\[ f(x)=\begin{cases} r-2,&x\le1,\\ \min(r-2,\lfloor H/(x-1)\rfloor-1),&x\ge2 . \end{cases}
\]

\subsection{Counting degree excess}

We have $p\ge r$, so reduce the integers $p_i$ arbitrarily to nonnegative integers of sum exactly $r$ and sort them as $x_1\le\cdots\le x_a$. Then
\[ x_a\le H+1,\qquad \sum_{i\le k}x_i\ge r-R(a-k)\quad(1\le k\le a).
\] Indeed the sum on the $a-k$ largest positions can only decrease under the reductions. Also $\sum |W_i|\le\sum f(x_i)$ since $f$ is nonincreasing. Count the edges from $I$ to the $(a-1)(r-1)$ points outside $I\cup V$. Every such point sees at least two roots unless private. After adding the contacts into $V$, we get
\[ \sum_{i\in I} e_i\ge 2(a-1)(r-1)+r-\sum_i f(x_i)-a(r-1+Z).
\] Any missing pair of $V$ jointly sees at least $r+1$ exterior points, and its endpoints have total missing degree at most $H+1$ on $V$. Each endpoint $i$ has exterior degree $Z+e_i$ plus its missing degree. Hence $\sum_{i\in V}e_i\ge (r-2Z-H)_+$. Combining the counts gives the necessary inequality
\[ E\ge2(a-1)(r-1)+r-a(r-1+Z)+(r-2Z-H)_+-\sum_i f(x_i).
\]

 Take $H$ one below each proposed bound and vary $a$ from $Z+3$ to $\lfloor(r-1)/Z\rfloor$. For $Z=2$ this upper bound also encodes $a<r/2$. It enumerates nondecreasing integer lists of sum $r$, each entry at most $H+1$, testing the prefix inequalities as soon as each entry is chosen. The $12\,882$ surviving lists all violate the last inequality. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Private rows for 13 to 16 colours}\label{sec:SmallRows}
We combine the packing bounds of \hyperref[sec:Half]{\S\ref*{sec:Half}}, \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}} and \hyperref[sec:Half13]{\S\ref*{sec:Half13}} with a neighbourhood deletion and a count of private rows, building on Sneiderman~\cite{Sneid}.

\begin{thm} For $13\le r\le16$, every $r$-colouring of the edges of $K_{r^2+1}$ contains $r+1$ vertices whose edges omit a colour.
\end{thm}

\subsection{The initial graph}

Suppose every $r+1$ vertices see all colours. By \hyperref[sec:Half13]{\S\ref*{sec:Half13}} and \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}.1}, in a sparsest colour there is an induced graph $G$ satisfying
\begin{equation}\label{SmallRows:core} n=ar+1,\quad 2\le a<r/2,\quad \alpha(G)\le a,\quad P(G):=2e(G)-rn\le r(r-a).
\end{equation} It has minimum degree at least $r$, and outside every $r$-set there is an independent $a$-set. Write $\mu(S)$ for the number of missing pairs in $S$ in this colour. We have
\begin{equation}\label{SmallRows:pal} \mu(S)\ge(r-1)(|S|-r),\qquad |S|=r\ \Longrightarrow\ \mu(S)\ge H .
\end{equation} The first inequality follows by deleting one endpoint of every edge of a given other colour on $S$, whose independence number is at most $r$, and summing over the other colours. Use $H=3$ by \hyperref[sec:Half13]{\S\ref*{sec:Half13}}. In particular $\omega(G)\le r-1$.

We may use $H=4$ when $r=16$ and $a=6$. Indeed, suppose $V$ is an $r$-set with three missing pairs. Take an independent $a$-set $I$ outside $V$, which must cover $V$ by its neighbours in $G$. For each other colour $d$ appearing on $V$, let $S_d$ consist of those in $I$ with no edge of colour $d$ to $V$. If $b_d$ points of $V$ cover its colour-$d$ edges, every $b_d+1$ points of $S_d$ contain such an edge by adjoining the rest of $V$. In particular $S_d$ is a colour-$d$ clique if $b_d=1$. A point belonging to $j$ of the $S_d$ sees at most $1+j$ points of $V$ in $G$, since $V$ together with the point sees every colour. With three distinct colours on the missing pairs, the $S_d$ intersect pairwise in at most one point. With two colours their intersection has size at most two, using $b_d=1,2$. With one colour the bound is immediate. Thus the $a$ points see at most $2a+3<16$ points counted with multiplicity, a contradiction.

\subsection{Order, degree and deletion bounds}

All graphs $F$ considered below are induced in $G$, with cap $s$ meaning $\alpha(F)\le s$. Write $P(F)=2e(F)-r|F|$. Let $N_s$ be the largest possible order under cap $s$ in $G$. Then
\begin{equation}\label{SmallRows:joint} |N_F[x]|\ge |F|-N_{s-1},\qquad |N_F[x]\cup N_F[y]|\ge |F|-N_{s-2}\quad(x,y\text{ nonadjacent}),
\end{equation} since the remaining independent sets extend by the indicated points.

We have $N_1\le r-1$ and $N_2\le2r-2$. Indeed at order $2r-1$ under cap two there is an $(r-1)$-clique $C$. Otherwise each point misses at most $r-2$ others since its nonneighbours form a clique, contrary to $2\mu\ge2(r-1)^2>(2r-1)(r-2)$. Each outside point sees at most $r-4$ of $C$. Two nonadjacent outside points must together see all of $C$. Two disjoint missing pairs outside $C$ would therefore send at least $2(r-1)$ edges to $C$, whereas \eqref{SmallRows:pal} allows at most $r-1+6$. Two such pairs sharing an endpoint send at least $2(r-1)-(r-4)=r+2$ edges, whereas \eqref{SmallRows:pal} allows at most $r-1+2$ since the other endpoints are adjacent. Thus outside $C$ the $r$ points have at most one missing pair, a contradiction.

We use the following other-colour bound. In any graph $J$ of order $bt+1$ with $\alpha(J)\le b$ and $\omega(J)\le t$ for $b,t\ge2$,
\[ e(J)\ge b\binom t2+2t-1 .
\] We recall the argument of \hyperref[sec:First100]{\S\ref*{sec:First100}}. For $b=2$ the complement is triangle-free and nonbipartite. A shortest odd cycle has length $2h+1\ge5$, no chord, and at most two neighbours of any outside vertex on it. Indeed, among at least three cyclic gaps of length at least two, an odd gap and the outside vertex would give a shorter odd cycle. Mantel's bound off this cycle leaves at most $2h+1+4(t-h)+(t-h)^2\le t^2+1$ edges in the complement, as needed. For $b\ge3$ use induction. Minimum degree at least $t$ suffices by degree sum. Otherwise delete a minimum closed neighbourhood of size $t-j$, removing at least $\binom{t-j}2$ edges and lowering the cap on independence by one. Delete $j$ further vertices of successive maximum degree. Before each such deletion the order exceeds $(b-1)t$, so maximum degree must be at least $t$ by greedy colouring. The cost is at least $\binom{t-j}2+jt\ge\binom t2$ and induction applies.

At order $rs+1$ under cap $s$, each other colour has independence number at most $r$ and clique number at most $s$. Subtracting the above edge bounds with $b=r,t=s$ gives
\begin{equation}\label{SmallRows:caps} P(F)\le r(s^2-4s+1)+4s-2,\qquad \begin{cases} P(F)\le r+14&s=4,\\ P(F)\le6r+18&s=5.\end{cases}
\end{equation} At orders $3r$ and $3r-1$ the ordinary Tur\'an lower bounds $3r$ and $3r-2$ on the edges of each other colour give respectively $P(F)\le3r$ and $P(F)\le2r-2$.

\paragraph{Discarding expensive points.} Put $\epsilon_x=\deg_F(x)-r$. If $X$ consists of the $h$ points with $\epsilon_x>t$, the remaining graph $L$ satisfies
\begin{equation}\label{SmallRows:high} P(L)\le P(F)-(r+2t+3-h)h-2(r-1)(h-r)_+ .
\end{equation} Indeed $\sum_{x\in X}\deg_F(x)-e(X)$ edges disappear. Apply \eqref{SmallRows:pal} to $X$.

\paragraph{Deleting a minimum neighbourhood.} Let $Y$ be a minimum closed neighbourhood of size $d_0+1$, where $d_0$ is the minimum degree of $F$. Write $m=\mu(Y)$, $p_x=|N(x)\setminus Y|$ and $m_x$ for the missing degree inside $Y$. Then $p_x\ge m_x$, $E=\sum_{x\in Y}p_x\ge2m$ and $B'=E-m\ge m$. Deleting $Y$ lowers the cap by one and removes exactly $\binom{d_0+1}2+B'$ edges. Thus
\begin{equation}\label{SmallRows:price} P(F)=P(F-Y)+(d_0+1)(d_0-r)+2B'.
\end{equation} If every nonadjacent pair of $F$ has closed neighbourhood union of size at least $D$, each missing pair $xy$ in $Y$ satisfies
\begin{equation}\label{SmallRows:pq} p_x+p_y\ge D-|Y|+w,\qquad w=\#\{\text{points in }Y\text{ missing both }x,y\}.
\end{equation}

For $d_0=r-1$, the set $Y$ contains a missing pair $xy$, and $\sum_{z\in Y\setminus\{x,y\}}p_z\ge m-1$ by counting all other missing pairs. This gives $B'\ge D-r-1$.

For $d_0=r$ and $D\in\{2r,2r+1\}$ put $R'=D-r-1$. We claim
\begin{equation}\label{SmallRows:claim} B'\ge2R'-4 .
\end{equation} Suppose otherwise. Put $p=\lceil R'/2\rceil$, $T=\{x\in Y:p_x\ge p\}$, $h=|T|$ and $L=Y\setminus T$. By \eqref{SmallRows:pq}, $L$ is a clique. Thus $h\ge2$, and $hp\le E\le 2B'\le4R'-10$ gives $h\le6$ since $12\le R'\le16$. As $L$ is a clique,
\[ B'=\sum_{x\in T}p_x-\mu(T)+\sum_{y\in L}(p_y-m_y).
\] A matching of $j$ missing pairs across $T,L$ therefore gives
\[ B'\ge j(R'-h)+p(h-j)-\binom h2 .
\] Indeed each matched pair contributes at least $R'-m_y\ge R'-h$ to the two sums. This suffices with $j=0$ for $h=5,6$. For $h=4$ use $j=1$ since $m\ge r-1\ge12$.

For $h=2,3$ there is a matching of size two. Otherwise the missing pairs across the cut share an endpoint. An endpoint in $L$ leaves at most $h+\binom h2<12$ missing pairs altogether. One in $T$ leaves $h-1$ members of $T$ complete to $L$, making an $r$-set with at most one missing pair, contrary to \eqref{SmallRows:pal}. The matching bound now suffices for $h=3$. For $h=2$ we need a gain of one. This holds if $T$ is a clique. Otherwise for a matched pair $x\in T$, $y\in L$ either $m_y<2$ or both miss the other member of $T$. In both cases \eqref{SmallRows:pq} gives the required gain.

\subsection{The private-row test}

The input is a graph $F$ with
\begin{align*} |F|&=rs+d,\quad \alpha(F)\le s,\quad P(F)\le P,\quad \epsilon_x\ge c,\\ |N(x)\cap N(y)|&\le g+\epsilon_x+\epsilon_y \quad(x,y\text{ nonadjacent}).
\end{align*} Here $g=2r+2-D$ works if $D$ is a lower bound for the joint closed neighbourhood in \eqref{SmallRows:joint}. We also require $s$ independent vertices with $\epsilon\le t$. Among all such sets take one, $I$, minimizing $Q=\sum_{i\in I}q_i$, where $q_i=\epsilon_i$. Call these vertices roots. Call $N_F[x]\cap I$ the labels of $x$. They are nonempty. The points with sole label $i$ form a clique $C_i$ containing $i$, since two nonadjacent points there could replace $i$. Every $x\in C_i$ satisfies $\epsilon_x\ge q_i$ by minimality. Write
\[ \ell_i=|C_i|=r-1-b_i,\quad B=\sum_i b_i,\quad D_i=\sum_{x\in C_i}(\epsilon_x-q_i).
\] There are $M=s+d+B$ exterior points, those outside the private cliques. Each root $i$ sees $2+q_i+b_i$ of them. If $j_y$ is the number of labels of exterior point $y$, we have
\begin{align} U&:=Q-B-2d=\sum_y(j_y-2)\ge0,\label{SmallRows:u}\\ A&:=P-c|F|-\sum_i\ell_i(q_i-c) \ \ge\ \sum_i D_i+\sum_y(\epsilon_y-c).\label{SmallRows:budget}
\end{align} There are finitely many sorted profiles of pairs $(q_i,b_i)$, where $c\le q_i\le t$, $0\le b_i\le r-2$, $2+q_i+b_i\le M$, $U,A\ge0$.

\paragraph{Assigning the exterior points.} For each label $i$ of $y$ let $F_i(y)$ be the points in $C_i$ it misses, with size $f_i(y)$. Assign $y$ to a label with smallest $f_i(y)$, denoted by $f$. The missed lists at the labels of $y$ cannot have independent representatives. Otherwise these and $y$ could replace the labelled roots. We have, for two labels $i,j$,
\begin{equation}\label{SmallRows:cross} e(C_i,C_j)\le b_i b_j+\min\{r-1,f_i(y)+f_j(y)\}
\end{equation} by \eqref{SmallRows:pal} on $C_i\cup C_j$ and then with $y$ added. If $y$ has two labels, call it a double. The two missed lists are completely joined, giving
\[ (f_i(y)-1)(f_j(y)-1)\le 1+b_i b_j.
\] In particular a double with $b_j=0$ has $f_j(y)\ge H\ge3$, so $f_i(y)\le1$ and $b_i>0$. There are at most $U$ points with at least three labels, accounting for at most $3U$ incidences. Thus
\[ K:=\sum_{b_i=0}(2+q_i)\le M+2U,\qquad R:=\max(0,K-3U)
\] and at least $R$ exterior points are assigned with $f\le1$. The first inequality uses at most one zero-deficit label per double and $j-1\le2(j-2)$ for $j\ge3$.

For a fixed row $i$, the maximum allowed $f$ on a double is bounded by $1+\lfloor\sqrt{1+b_i b_*}\rfloor$ where $b_*$ is the largest other $b$. Use $1$ if $b_*=0$. For $j\ge3$ labels we use
\[ f^2\le\binom j2(r-1)+\sum_{u<v\in J} b_u b_v,
\] taking $J$ to be $i$ and the $j-1$ other largest deficits. Indeed for positive $f$ the expected number of edges between independent uniform choices from the missed lists must be at least one. Apply \eqref{SmallRows:cross} and bound all denominators below by $f^2$.

When $j=3$ and the sum of products vanishes, sharpen to $f\le5$. In fact \eqref{SmallRows:cross} bounds the expectation by $2\sum_i1/f_i(y)$, summed over the three labels. If $f\ge6$, all lists have size six and each pair of lists has twelve edges, with every triple containing exactly one edge. No list member can meet both other lists. In each list let $u,v$ count members meeting the respective other lists. Then $uv\le9$ since $u+v\le6$. Multiplying the three edge upper bounds from these endpoint counts gives $12^3\le9^3$, impossible.

For each possible $f$ in row $i$ let $\delta_i(f)$ be the smallest $j-2$ passing the indicated bound for some $2\le j\le\min(s,U+2)$. Discard values with no such $j$. Necessarily $f<\ell_i$ since the root is hit, and $f\ge H$ for $b_i=0$.

\paragraph{The cost within one row.} Fix $i$, abbreviate $\ell=\ell_i,b=b_i,q=q_i$, and try each integer $D_i$ from zero to $A$. The assigned points are sorted by nondecreasing $f$. An assignment $y$ contributes
\[ \epsilon_y-c\ge z(f):= \max\{0,\ell-f-g-q-c-\lfloor D_i/f\rfloor\}
\] if $f>0$, with $z(0)=0$. Indeed a cheapest missed member of $C_i$ has excess at most $q+\lfloor D_i/f\rfloor$ and shares at least $\ell-f$ neighbours with $y$.

For a prefix of $k$ assignments with sum of misses $S$, the missing pairs among these points alone number at least
\[ m=\max\{0,(r-1)(k-b-1),H{\bf1}_{k=b+1}\}-S
\] by \eqref{SmallRows:pal} with $C_i$ included. Consequently $m\le\binom k2-\tau(k,s)$, where $\tau(k,s)=dk-s\binom{d+1}2$, $d=\lfloor k/s\rfloor$, is the Tur\'an lower bound for edges under cap $s$.

\paragraph{A second prefix bound.} If $m>0$, use a fractional vertex cover of the graph of missing pairs of the prefix. For a missing pair $y,y'$ we have
\[ (\epsilon_y+f_y)+(\epsilon_{y'}+f_{y'})\ge\ell-g
\] by counting common neighbours in $C_i$. Put $\sigma=\min(c,0)$ and $W=\max(0,\ell-g-2\sigma)$. Each $\epsilon_y+f_y-\sigma$ is nonnegative, and these quantities divided by $W$ give a fractional cover if $W>0$. A lower bound for any such cover on $k$ vertices with at least $m$ edges is
\[ T(k,m)=\min\left\{x+\tfrac z2: x,z\in\mathbb Z_{\ge0},\ x+z\le k,\ \binom k2-\binom{k-x}2+\binom z2\ge m\right\}.
\] Indeed one may cap weights at one, and round using a common uniform threshold $u\in(0,1/2)$. Send weights below $u$ to zero, those above $1-u$ to one, and the rest to $1/2$. This keeps the cover feasible and preserves its cost in expectation. Some rounding costs no more. If it has $x$ ones and $z$ halves, its edge capacity is at most the expression displayed. Therefore
\begin{equation}\label{SmallRows:cv} \sum_{\text{prefix}}(\epsilon_y-c) \ge \lceil W T(k,m)\rceil-S-k(c-\sigma).
\end{equation} For $W=0$ this is immediate.

\paragraph{The finite check.} For each row begin with price $D_i$ and append at most $2+q+b$ assignments in nondecreasing order of $f$. At each step add $z(f)$ to the price, raising it if necessary to $D_i$ plus \eqref{SmallRows:cv} when $m>0$. Discard prices above $A$. For fixed $D_i$ and prefix length it suffices to keep the least price for each last choice, sum $S$, sum of the $\delta_i(f)$ and count of $f\le1$ capped at $R$. These data determine all further tests and updating is monotone in price. At the end keep the least price for each length and the latter two totals, allowing price zero for length zero. Combine the rows by addition, minimizing price for the same totals. We require total length $M$, sum of $\delta_i(f)$ at most $U$, at least $R$ assignments with $f\le1$ and total price at most $A$.

 We denote its input by $(r,s,d,P,c,t,g,H)$ in what follows, omitting $H$ for $H=3$. Unless survivors are explicitly given, the check returns no profiles. The optional fixed vector restricts the $q_i$ when these have been proved separately.

\subsection{Common bounds for $13\le r\le16$}

We first show $N_3\le3r-1$ and $N_4\le4r$. Under cap three at order $3r$, minimum degree is at least $r+1$ by \eqref{SmallRows:joint}, forcing regularity by $P(F)\le3r$. The test $(r,3,0,3r,1,1,1)$ excludes this, since $N_2<3r$ supplies the roots and $N_1\le r-1$ gives $g=1$. At order $4r+1$ under cap four, minimum degree is again at least $r+1$, contrary to \eqref{SmallRows:caps}.

The following table gives lower bounds for $P(F)$ under the indicated caps and orders. In this and later uses we can apply a lower bound even if a graph of that order under the cap has already been ruled out. The parity relation is $P(F)\equiv r|F|\pmod2$.
\begin{equation}\label{SmallRows:table}
\begin{array}{c|c|rrrr} s& |F|&r=13&r=14&r=15&r=16\\\hline 4&4r-1&21&22&33&24\\ 4&4r &54&58&70&68\\ 5&5r &65&70&85&80\\ 5&5r-1&-&-&22&38\\ 6&6r &-&-&70&90
\end{array}
\end{equation}

\paragraph{The first row.} At order $4r-1$, we have $\epsilon\ge-1$ and $g=1$ by \eqref{SmallRows:joint}. The points of $\epsilon=-1$ form a clique since two of their closed neighbourhoods have total size $2r$. Take $P$ two below the table entry and suppose $P(F)\le P$. At most $\lfloor(P+r-1)/3\rfloor$ points have $\epsilon>2$. This leaves more than $3r-1$ points except possibly at $r=15$ with exactly fifteen discarded. In that event \eqref{SmallRows:high} gives $P(L)\le31-6\cdot15<0$, impossible under cap three since the $44$ remaining points would have minimum degree at least fifteen by \eqref{SmallRows:joint}. Thus four independent roots of $\epsilon\le2$ exist. Use $(r,4,-1,P,-1,2,1)$.

\paragraph{The second row.} At order $4r$, we have $\epsilon\ge0$ and $g=0$. Take $P$ two below the table entry and $t=3$ for $r=13,14$, $t=4$ for $r=15,16$. If $P(F)\le P$ then at most $\lfloor P/(t+1)\rfloor\le r$ points have $\epsilon>t$, so the roots exist by $N_3\le3r-1$. Use $(r,4,0,P,0,t,0)$.

\paragraph{The third row.} At order $5r$, minimum degree is at least $r-1$ and $D=2r+1$ works. If $d_0=r-1$ then \eqref{SmallRows:price} gives at least the second row plus $r$. If $d_0=r$ it gives at least the first row plus $4r-8$ by \eqref{SmallRows:claim}. If $d_0\ge r+1$, then $P(F)\ge5r$. Only $r=15$ needs more. Here $P(F)\le83$ would leave at least $75-8=67>4r$ points of $\epsilon=1$. Use $(15,5,0,83,1,1,1)$.

\paragraph{The fourth row.} At order $5r-1$, minimum degree is at least $r-2$ and $D=2r$ works. If $d_0=r-2$, then \eqref{SmallRows:price} gives at least the second row minus $2(r-1)$. If $d_0=r-1$, it gives at least the first row plus $r-2$. Otherwise take $P=20,36$ and $t=1,2$ at $r=15,16$ respectively. With $P(F)\le P$ at most $10,12$ points respectively have $\epsilon>t$, leaving more than $4r$. Use $(r,5,-1,P,0,t,2)$.

\paragraph{Bounding $N_5$.} We have $N_5\le5r$. Indeed at order $5r+1$ with cap five we have $d_0\ge r$, may use $D=2r+1$, and $P(F)\le6r+18$ by \eqref{SmallRows:caps}. If $d_0=r$, \eqref{SmallRows:price} and \eqref{SmallRows:claim} give at least the second row of \eqref{SmallRows:table} plus $4r-8$, too much. Thus $d_0\ge r+1$ and the number $h$ of points with $\epsilon>2$ is at most $\lfloor(r+17)/2\rfloor$. Deleting them leaves more than $4r$ points if $h\le r$. Otherwise
\[ (r,h)\in\{(13,14),(13,15),(14,15),(15,16)\}.
\] Then \eqref{SmallRows:high} gives $P(L)<0$, impossible under cap four by the first two rows of the table. Thus the roots exist with $t=2$. Use $(r,5,1,6r+18,1,2,0)$, where $g=0$ follows from $N_3\le3r-1$.

\paragraph{The last row.} At order $6r$, minimum degree is at least $r-1$ and $D=2r$ works. If $d_0=r-1$, we get at least the third row plus $r-2$. If $d_0=r$, we get at least the fourth row plus $4r-12$ by \eqref{SmallRows:claim}. Higher minimum degrees suffice directly.

\subsection{The main cases}

By the order bounds, $a$ is six or seven, with seven possible only at $r=15,16$. We may take $D=2r+1$ and $g=1$ in $G$. If $d_0=r$, equations \eqref{SmallRows:price} and \eqref{SmallRows:claim} give at least the row for $s=a-1,|F|=(a-1)r$ of \eqref{SmallRows:table} plus $4r-8$. This exceeds $r(r-a)$ except at $r=16,a=6$. Defer that pair to Subsection~6. In all other cases $\epsilon\ge1$.

For $a=6$, take $t=r-12$. By \eqref{SmallRows:core} there are at most $\lfloor(r(r-6)-6r-1)/t\rfloor\le r$ points of $\epsilon>t$. We have the roots by $N_5\le5r$. The test $(r,6,1,r(r-6),1,t,1)$ excludes all three cases.

For $a=7$, take $t=r-14$. There are at most $\lfloor(r(r-7)-7r-1)/t\rfloor\le r-1$ points of $\epsilon>t$. After deleting these $h$ points the remaining graph $L$ has order at least $6r+2$. If it has cap six and $h\le r-2$, then its minimum degree is at least $r+2$ by $N_5\le5r$, impossible since $2|L|>r(r-7)\ge P(L)$ by \eqref{SmallRows:high}. If $h=r-1$, its minimum degree under cap six would be at least $r+1$ while \eqref{SmallRows:high} gives $P(L)<|L|$. Thus the roots exist, and we apply $(r,7,1,r(r-7),1,t,1)$.

\subsection{Six roots at sixteen colours}

Here $r=16$, $a=6$ and $H=4$. We first sharpen $N_3\le47$ to $N_3\le46$. Suppose $F$ has order $47$ under cap three. Then $\epsilon\ge0$, $g=2$ and $P(F)\le30$. At most fifteen points have $\epsilon>1$, leaving more than $N_2$. The test $(16,3,-1,30,0,1,2,4)$ leaves two profiles,
\[ ((0,0),(0,0),(0,0)),\qquad ((0,0),(0,1),(1,0)).
\] There are precisely two exterior points $y,z$ with three labels in either case by \eqref{SmallRows:u}. In the second case there is one more exterior point, a double. It misses at most one point of the row with $b_i=1$.

\paragraph{Comparing two triples.} Write $f_i=f_i(y)$ and $g_i=f_i(z)$, distinct notation from the scalar codegree parameter $g$. On each row with $b_i=0$ we have $f_i,g_i\ge4$, $f_i+g_i\ge14$ by \eqref{SmallRows:pal} with one or both points added. On the row with $b_i=1$ the corresponding bounds are $2,11$ by adding the double as well. Also $\min_i f_i,\min_i g_i\le5$ by Subsection~3.

For distinct $u,v$ let $t'=f_u$. The number of edges between $F_u(y)$ and $F_v(y)$ is bounded by $\min(15,f_u+f_v)$ from \eqref{SmallRows:cross}. Applying \eqref{SmallRows:pal} to $C_v\cup F_u(y)\cup\{y,z\}$ yields the further upper bound
\[ 1+f_v+g_v+t'+\min(t',g_u)-15(1-b_v)-b_v t' .
\] Indeed $y,z$ miss at most one pair between them, $f_v+g_v$ pairs into $C_v$, and $t'+\min(t',g_u)$ pairs into $F_u(y)$. Subtract the resulting lower bound for missing pairs across the cut from $\ell_v t'$.

Let $E_i(f,g)$ be the minimum of the bounds for the other two rows, using both orders $u,v$. Necessarily
\[ \sum_i f_i E_i(f,g)\ge f_1f_2f_3
\] by the representative test. The same must hold with $f,g$ exchanged. Enumerating all vectors in the stated ranges with $f_i,g_i<\ell_i$ excludes both profiles. This proves $N_3\le46$.

\paragraph{Two stronger bounds under cap four.} At order $63$ we have $\epsilon\ge0$ and $g=1$. If $P(F)\le48$, there are at least $63-16=47$ points of $\epsilon\le2$. The test $(16,4,-1,48,0,2,1,4)$ leaves just
\[ ((0,0),(0,0),(0,0),(1,0)).
\] There are three exterior points, all triples by \eqref{SmallRows:u} and the prohibition on doubles between zero-deficit rows. The total number of hits from the exterior points into the rows at their labels is at most $3(15+1)+(15+3)=66$. Indeed the first three roots each have two exterior neighbours, the last has three, and adjoining $k$ such neighbours to their row bounds these hits by $15+\binom k2$ by \eqref{SmallRows:pal}. On the other hand, each triple has at least 23 hits into its three labelled rows. For missed sizes $x,y,z$ from 4 to 14 the representative test and \eqref{SmallRows:cross} require
\[ \min(15,x+y)z+\min(15,y+z)x+\min(15,z+x)y\ge xyz .
\] Maximizing the sum under this constraint gives $x+y+z\le22$. Thus the total is at least 69, a contradiction. By parity $P(F)\ge50$.

At order $64$ we have $\epsilon\ge1$ and $g=0$. If $P(F)\le88$, there are at most twelve points with $\epsilon>2$, leaving more than $N_3$. The test $(16,4,0,88,1,2,0,4)$ gives $P(F)\ge90$ by parity.

\paragraph{Eighty points under cap five.} We claim $P(F)\ge106$. The minimum degree is at least fifteen, and $D=33$ works. For $d_0=15$ or 16 apply \eqref{SmallRows:price} with the improved bounds just proved, obtaining at least $90+16$ or $50+56$, respectively. For $d_0\ge17$, a graph with $P(F)\le104$ would have at least $80-12=68$ points of $\epsilon\le2$, more than $N_4$. Use $(16,5,0,104,1,2,0,4)$, where $g=0$ works by $N_3\le46$.

\paragraph{The last six roots.} Return to $G$ on 97 points. If $d_0=16$, we now have $P(G)\ge106+56>160$ by \eqref{SmallRows:price} and \eqref{SmallRows:claim}. Thus $\epsilon\ge1$, and
\[ \sum_{x\in G}(\epsilon_x-1)\le63 .
\] If there are six independent points with $\epsilon\le3$, use $(16,6,1,160,1,3,1,4)$. Otherwise the $h$ points with $\epsilon>3$ have $17\le h\le21$ by $N_5\le80$ and the last display. The remaining graph $L$ has order $97-h$ and cap five. By \eqref{SmallRows:high} we have
\[ P(L)\le160-(25-h)h-30(h-16).
\] For $h=17,18,19$ this gives respectively $-6,-26,-44$. But the no-line bound of \hyperref[sec:Half]{\S\ref*{sec:Half}} as extended by \hyperref[sec:Half13]{\S\ref*{sec:Half13}} gives
\[ P(L)\ge 2(16-1)(17-h)+(16-5)(5+17-h) =55+41(17-h),
\] since $L$ contains no $16$-clique. These bounds are incompatible.

Thus $h=20$ or $21$. Outside the $h$ points at most $63-3h\le3$ points have $\epsilon>1$, so more than $N_4$ points have $\epsilon=1$. Take five independent such points. Their closed neighbourhoods cover at most $5\cdot18=90$ points, so there are at least seven candidates for the sixth root. At most three vertices have $\epsilon\ge5$, again since $63-3h\le3$. Hence six independent points exist with five excesses one and the last four, given the exclusion of six points of excess at most three. This is necessarily the sorted excess vector of any minimum-sum choice under $t=4$. Apply $(16,6,1,160,1,4,1,4)$ with this fixed vector. This last contradiction proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Eleven colours by neighbourhood deletion}\label{sec:Eleven}
We apply \hyperref[sec:Half]{\S\ref*{sec:Half}}, \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, \hyperref[sec:Half13]{\S\ref*{sec:Half13}} and \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}} with a sharper estimate at order 44.

\begin{thm} Every eleven-colouring of the edges of $K_{122}$ has twelve vertices whose edges omit a colour.
\end{thm}

\subsection{Packing and mandatory vertices}

Suppose otherwise. The ordinary proof of \hyperref[sec:Half13]{\S\ref*{sec:Half13}}, Subsections~1--4, applies at $r=11$ with $\lambda=6$. Indeed $u^2+2u+2<22$ gives $u\le3$, so $r>2u$ and $3u<r-1$. The integer test at $r=11$ covers all twenty tuples. The packing argument gives
\[ t_0=\left\lceil\frac{r^2-2r-7}{2r-5}\right\rceil=6 , \qquad 2r-5-5k-2(t_0-1)(t_0-1-k)_+\le0 \quad(0\le k\le2).
\] Thus the packing in the sparsest colour is successful. The no-line bound on any graph $F$ in this colour with $\omega(F)<11$, $\alpha(F)\le s$, $|F|=11s+d$ reads
\[ P(F)=2e(F)-11|F|\ge6s+26d .
\]

The minimizing graph $G$ in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}.1} therefore has order $11a+1$, $2\le a\le5$, $\alpha(G)\le a$, $P(G)\le11(11-a)$, minimum degree at least eleven and joint closed neighbourhood size at least 23 for any missing pair. Outside every eleven-set is an independent $a$-set which must cover it. Thus every eleven-set has at least two missing pairs. Otherwise each exterior point has at most two contacts into it since twelve points must see all colours, whereas $2a<11$.

We will improve the no-line lower bound at cap four and order 44 from 24 to 28 before applying the mandatory-vertex argument. As in \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}, let $N_s$ be the largest order of an induced subgraph of $G$ of independence number at most $s$.

\subsection{The improvement at order 44}

First $N_2\le21$. Otherwise take 22 points of cap two. Their complement graph is triangle-free and has minimum degree at least ten. Indeed the sum of its degrees is at least $2\cdot10\cdot11$ by the palette bound (2) of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}, and its neighbourhoods are cliques of our colour, of order at most ten. If it is bipartite then one part gives an eleven-clique. Otherwise take a shortest odd cycle, of length $m\ge5$. It has no chord, and each exterior point sees at most two cycle points since an odd gap among three or more cyclic gaps would give a shorter odd cycle. The sum of degrees on this cycle would be at most $2m+2(22-m)=44<10m$, impossible.

It follows that $N_3\le33$. At order 34 under cap three, minimum degree would be at least twelve, whereas (4) of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}} gives $P\le-12$. Now under cap four at order 44, minimum degree is at least ten and every missing pair has joint closed neighbourhood size at least $44-21=23$. If the minimum is ten, deletion of a minimum closed neighbourhood costs at least eleven by (6),(7) of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}} and leaves cap three at order 33, giving $P\ge11+18$ by the no-line bound. If the minimum is eleven, the cost is at least 36 by (8) with $R'=11$, leaving cap three at order 32. This gives $P\ge36+18-26=28$. Here (8) still works. With $p=6$ the contrary assumption gives $6h\le34$, so $2\le h\le5$. The matching sizes $2,2,1,0$ in order give the same result with the extra unit at $h=2$. The matching argument needs only ten missing pairs in the closed neighbourhood, and for $h\le3$ a size-two matching follows since an eleven-set with at most one miss is impossible. Higher minimum degree gives $P\ge44$.

\subsection{Excluding two missing pairs}

Suppose an eleven-set $V$ has just two missing pairs. The two foreign clique argument of \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}.2} gives $a=5$, and extremal independent five-sets $B_+,B_-$ outside $V$ whose intersection $M$ consists of the mandatory points. Writing $p_x$ for contacts into $V$ and $m=|M|$, we have $\sum_{x\in M}p_x=2m+1$.

Write $P_S=\sum_{x\in S}(\deg_G(x)-11)$. The contact count in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}.3} gives $P_V\ge6$. The refined private count from \hyperref[sec:Half13]{\S\ref*{sec:Half13}.5} gives
\[ P_{B_\pm}\ge ar-r-3a+3+(m-1)=31+m,\qquad P_M\ge 2(31+m)+6-66=2+2m .
\] Indeed a mandatory root has no private replacement and any other root has at most one.

Some $x\in M$ therefore satisfies $\deg_G(x)-11-p_x\ge1$. Deleting $V\cup\{x\}$ leaves a graph $F$ of cap four and order 44. Counting the removed edges gives
\[ P(G)-P(F)=22+4+2P_V+2(\deg_G(x)-11-p_x)\ge40 .
\] This contradicts $P(G)\le66$ and the bound $P(F)\ge28$ just proved. We may now use $H=3$ throughout \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}.

\subsection{The three private-row checks}

The argument of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}.2} gives $N_2\le20$ now. At order 33 under cap three, the minimum degree is at least twelve and $P\le33$ by the other-colour bound. Regularity follows. Apply the test $(11,3,0,33,1,1,1)$ to get $N_3\le32$. At order 45 under cap four the minimum degree is then at least twelve, contrary to (4) of that section, proving $N_4\le44$. Hence $a=5$.

We now have $P(F)\ge32$ for cap four at order 44. The minimum degree is at least eleven and $g=0$ by $N_2\le20$. If $P(F)\le30$, at most seven points have degree over fourteen, leaving more than 32. Apply $(11,4,0,30,0,3,0)$ and use parity.

Return to $G$ on 56 points. Minimum degree eleven would give $P(G)\ge36+32>66$ by the same deletion as in Subsection~2. Otherwise all excesses above eleven are at least one, so at most five of them exceed two, leaving more than 44 points. Apply $(11,5,1,66,1,2,0)$, with $g=0$ by $N_3\le32$. The three tests leave no profiles, from 7, 73 and 33 initial profiles respectively. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Twelve colours}\label{sec:Fixed12}
We use the notation and the private-row test of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}, Subsections~1--3. We specify the hypotheses for each application so that the application at $r=12$ can be checked separately.

\subsection{The starting graph} Suppose every thirteen points of a twelve-colouring of $K_{145}$ see all colours. By \hyperref[sec:Half13]{\S\ref*{sec:Half13}.6}, we have a graph $G$ with $2\le a<6$, $|G|=12a+1$, $\alpha(G)\le a$, $P(G)\le12(12-a)$ and minimum degree at least twelve. Every twelve points miss at least three pairs of $G$. Put $P(F)=2e(F)-12|F|$ and $\epsilon_x=\deg_F(x)-12$ in an induced graph $F$. Let $N_s$ be the maximum order of such a graph of cap $s$.

We have $N_1\le11$ and $N_2\le22$ by the argument at the start of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}.2}. Thus a cap-three graph of order 36 has minimum degree at least thirteen. Its excess $P(F)$ is at most 36 by counting the other colours, so it is regular. There are three independent vertices since $36>N_2$. The union of two nonadjacent points' closed neighbourhoods has size at least $36-N_1\ge25$. The first test below now gives $N_3\le35$. A cap-four graph of order 49 would have minimum degree at least thirteen and $P(F)\ge49$, contradicting the upper bound $12+14$ in \hyperref[sec:Counting]{\S\ref*{sec:Counting}}, (6). Therefore $N_4\le48$ and $a=5$.

\subsection{Two final bounds} At cap four and order 48 the minimum degree is at least twelve and the joint bound is $48-N_2\ge26$. If $P(F)<48$ then $P(F)\le46$ by parity. At most eleven vertices have $\epsilon_x>3$. The remaining $37$ or more include four independent points by the bound on $N_3$. The second test therefore gives $P(F)\ge48$.

Now $|G|=61$ and $P(G)\le84$. If the minimum degree is twelve, use \hyperref[sec:Counting]{\S\ref*{sec:Counting}}, (7), with $t=35$, $|Z|=48$ and $b=4$. The proof of that inequality only needs $r\ge7$. It gives $P(G)\ge48+4(48-35)-8=92$, impossible. Hence $\epsilon_x\ge1$, so at most $\lfloor(84-61)/2\rfloor=11$ points have $\epsilon_x>2$. There are five independent points among the rest since $50>N_4$. The joint bound is $61-N_3\ge26$. The third test gives the final contradiction.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\begin{center}
\begin{tabular}{rlrr} \hline Test & Parameters $(r,s,d,P,c,t,g)$ & Profiles & Survivors\\ \hline 1 & $(12,3,0,36,1,1,1)$ & 7 & 0\\ 2 & $(12,4,0,46,0,3,0)$ & 244 & 0\\ 3 & $(12,5,1,84,1,2,0)$ & 91 & 0\\ \hline
\end{tabular}
\end{center}

\section{The seventeen-colour case}\label{sec:Seventeen}
We use the notation and equation numbers of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}. The four-root test in Subsection~3 below also enters the case of eighteen colours.

\begin{thm} Every edge-colouring of $K_{290}$ with seventeen colours has eighteen vertices whose edges omit a colour.
\end{thm}

\subsection{Setup}

Suppose otherwise. Subsections~1 and 2 of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}} give the minimizing graph $G$ on $17a+1$ points with
\[ 2\le a\le8,\quad \alpha(G)\le a,\quad P(G)=2e(G)-17|G| \le17(17-a),\quad \delta(G)\ge17.
\] Every missing pair has joint closed neighbourhood of order at least 35 by \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}} and \hyperref[sec:Half13]{\S\ref*{sec:Half13}}. The missing-pair bound (2) holds with $H=3$, and with $H=4$ when $a=6$ since $2a+3<17$. Use induced subgraphs $F$ with cap $s$ meaning $\alpha(F)\le s$. Write $\epsilon_x=\deg_F(x)-17$ and let $N_s$ be the largest order under cap $s$ in $G$. The bounds $N_1\le16$, $N_2\le32$ and (3)--(7) apply directly. The matching proof of (8) still works since at $R'=17$ we have $\lfloor(4R'-10)/\lceil R'/2\rceil\rfloor=6$.

We recall how the deletion estimates specialize. Suppose every missing pair of $F$ has joint closed neighbourhood of size at least $D$, where $D=34$ or $35$. Delete a minimum closed neighbourhood $Y$ to reduce the cap by one. The following are lower bounds for $P(F)-P(F-Y)$ at the indicated minimum degree $d_0$.
\[
\begin{array}{c|rrrr} d_0&15&16&17&\text{arbitrary}\\ \hline D=34&-32&15&56&(d_0+1)(d_0-17)\\ D=35&-32&17&60&(d_0+1)(d_0-17)
\end{array}
\] In the private-row tests (\hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}.3}) we write $(s,d,P,c,t,g)$, omitting the fixed $r=17$ and giving $H$ by section. We also require $q_i\ge-2-b_i$ since a root sees $2+b_i+q_i$ exterior points. We sometimes specify an additional global codegree bound $p$ on missing pairs. In this case any positive assigned miss count must satisfy $\ell_i-f\le p$, and if $\ell_i>p$ all assignments with $f=0$ form a clique. For all numerical lower bounds use $P(F)\equiv|F|\pmod2$.

\subsection{Common bounds}

At order $51$ under cap three, we have $\epsilon\ge1$, $g=1$ and $P(F)\le51$. Regularity follows, and the test $(3,0,51,1,1,1)$ applies since $N_2\le32$. This gives $N_3\le50$. At order $69$ under cap four, $\epsilon\ge1$ contradicts (4), giving $N_4\le68$. We next prove the following lower bounds, using $H=3$.
\[
\begin{array}{c|rrrrrrrr} |F|&67&68&84&85&101&102&103&119\\ s&4&4&5&5&6&6&6&7\\\hline P(F)\ge&41&88&56&97&39&112&127&95
\end{array}
\]

\paragraph{Four roots.} At order $67$ we have $\epsilon\ge-1$, $g=1$, so the points with $\epsilon=-1$ form a clique. With $P(F)\le39$ at most $\lfloor(39+16)/4\rfloor=13$ points have $\epsilon>3$, giving roots by $N_3\le50$. Use $(4,-1,39,-1,3,1)$. At order $68$ we have $\epsilon\ge0$, $g=0$. With $P(F)\le86$ at most seventeen have $\epsilon>4$. Use $(4,0,86,0,4,0)$.

\paragraph{Five roots.} At order $84$ the minimum degree is at least fifteen and $D=34$ works. For $d_0=15,16$ get at least $88-32$ or $41+15$ by deletion. Otherwise if $P(F)\le54$ at most thirteen points have $\epsilon>3$, leaving more than $N_4$. Use $(5,-1,54,0,3,2)$. At order $85$ the minimum is at least sixteen and $D=35$ works. For $d_0=16,17$ get at least $88+17$ or $41+60$. Otherwise if $P(F)\le95$ at most ten points have $\epsilon>1$. Use $(5,0,95,1,1,1)$.

At order $86$ we have $P(F)\le120$ by (4), $d_0\ge17$ and $D=35$ works. If $d_0=17$ get at least $88+60$. Otherwise at most seventeen points have $\epsilon>2$. Use $(5,1,120,1,2,0)$. This proves $N_5\le85$.

\paragraph{Six roots.} At orders $101,102,103$ the respective minimum degrees are at least $15,16,17$ by $N_5\le85$. At order $101$ use $D=33$, giving price $13$ for $d_0=16$ by (6),(7). For $d_0=15,16$ get at least $97-32$ or $56+13$. Otherwise with $P(F)\le37$ at most twelve points have $\epsilon>2$. Use $(6,-1,37,0,2,3)$.

At order $102$ use $D=34$. For $d_0=16,17$ get at least $97+15$ or $56+56$. Otherwise with $P(F)\le110$ at most eight points have $\epsilon>1$. Use $(6,0,110,1,1,2)$. At order $103$ use $D=35$. For $d_0=17$ get at least $97+60$. Otherwise with $P(F)\le125$ at most eleven points have $\epsilon>2$. Use $(6,1,125,1,2,1)$.

\paragraph{Seven roots.} At order $119$ we can take $D=34$. For $d_0=16,17$ get at least $112+15$ or $39+56$. Higher minimum degrees suffice directly. If $d_0=16-j$ with $j\ge1$, deleting the closed neighbourhood leaves $102+j$ points under cap six. Delete $j-1$ further points of successive maximum degree, each at least seventeen by greedy colouring. The original price is at least
\[ 127+17(j-1)-(17-j)(j+1)\ge95.
\]

\paragraph{Applying the bounds to $G$.} The order bounds force $a=6,7,8$. If $a=7,8$ and $d_0=17$, deletion with $D=35$ gives at least $112+60$ or $95+60$, exceeding the budgets $170,153$. Hence $\epsilon\ge1$. For $a=7$ remove the $h\le16$ points of $\epsilon>3$. The remainder has at least $104$ vertices. Under cap six the minimum degree would be at least eighteen by $N_5\le85$, and at least nineteen when $h\le15$. Both cases are impossible by (5), which gives $P(L)\le170-(26-h)h$. Thus we can apply $(7,1,170,1,3,1)$.

For $a=8$ remove the $h\le16$ points of $\epsilon>1$. If the remainder had cap seven, delete $18-h$ further points of successive maximum degree, again at least seventeen. By (5) the remaining 119 points have price at most $153-(22-h)h-17(18-h)<95$, impossible. Use $(8,1,153,1,1,1)$. This leaves only $a=6$. From here on take $H=4$.

\subsection{Two improved four-root bounds}

First sharpen to $N_3\le49$. At order $50$ under cap three, $\epsilon\ge0$, $g=2$ and $P(F)\le32$ by the other-colour Tur\'an bound. At most sixteen points have $\epsilon>1$. Use $(3,-1,32,0,1,2)$. The same two profiles as in \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}.6} survive. The same check of two triples excludes both, replacing the row lengths by $16-b_i$, the pair-cut constant by sixteen and the lower bounds on $f_i+g_i$ by $15-3b_i$. 

At orders $67,68$ under cap four we now have $\epsilon\ge0,1$ respectively. Suppose $P(F)\le67,110$ respectively. At most sixteen or fourteen points respectively have $\epsilon>3$, giving the roots. The tests $(4,-1,67,0,3,1)$ and $(4,0,110,1,3,0)$ leave 37 profiles and one profile respectively. We next describe the additional finite check which rules out all of them, giving
\[ s=4,\quad |F|=67,68 \quad\Longrightarrow\quad P(F)\ge69,112 \quad\text{respectively}.
\]

\paragraph{The four-root check for 17 and 18 colours.} Here we describe a shared integer calculation for the two tests just given and two in \hyperref[sec:Eighteen]{\S\ref*{sec:Eighteen}.4}. Only the respective profile lists are used as inputs. In these four tests $H=4$, $t=3$, $c+g=1$, the order is $4r-g$, and $P$ is the upper bound on $P(F)$. Recall that the four roots are chosen to minimize their total excess among independent sets of size four with each excess at most three.

Write $Y$ for the exterior points, $n=|Y|=4-g+\sum b_i$. For each profile enumerate multisets of $n$ label sets $J_y$. Each has size at least two, and root $i$ occurs $2+q_i+b_i$ times. Doubles between two zero-deficit rows are impossible by (11). We keep one representative under permutations of identical rows. In addition to the nonnegative $D_i$ and excesses $\epsilon_y\ge c$ satisfying the budget (10), use the following integers.
\begin{itemize}
\item $f_{yi}$ counts the points in $C_i$ missed by $y$, including when $i$ is unlabelled. The root is hit exactly when labelled. If $b_i=0$ require $f_{yi}\ge4$ by (2).
\item $E_{ij}$ counts the edges between rows $i,j$. For every $y$, $E_{ij}\le b_i b_j+\min(r-1,f_{yi}+f_{yj})$ by (11), whose proof uses only the two cliques and the point, regardless of labelling.
\item $a_{yz}$ is the binary adjacency of exterior points.
\end{itemize} The degree identities are
\begin{align*} r+\epsilon_y&=\sum_i(\ell_i-f_{yi})+\sum_{z\ne y}a_{yz},\\ \ell_i(2+b_i+q_i)+D_i&=\sum_y(\ell_i-f_{yi})+\sum_{j\ne i}E_{ij}.
\end{align*} Use (2) on each row together with each subset of $Y$. We also use three codegree bounds
\begin{align*} \#\{y:i,j\in J_y\}&\le g+q_i+q_j\qquad(i\ne j),\\ E_{ij}+\sum_{y:j\in J_y}(\ell_i-f_{yi}) &\le \ell_i(g+q_i+q_j)+D_i\qquad(i\ne j),\\ \ell_i-f_{yi}+\sum_{z:i\in J_z}a_{yz} &\le g+q_i+\epsilon_y\qquad(i\notin J_y).
\end{align*} Use the two roots, then root $j$ with each member of $C_i$ and sum, then root $i$ with the point $y$, respectively.

If $H_0$ counts edges from $Y$ to the rows, $U$ those within $Y$ and $V$ those between rows, then
\[ H_0+U+V\le\left\lfloor\frac{r(4r-g)+P}2\right\rfloor -\sum_i\binom{\ell_i}{2}.
\] We also substitute for $H_0$ from each summed degree identity and equate the results. These redundant bounds speed up the search.

\paragraph{What the missed lists imply.} For every $y,i$ the calculationgree bound applied to $y$ and each of the $f=f_{yi}$ points it misses in $C_i$ gives
\[ D_i\ge f(\ell_i-f-g-q_i-\epsilon_y).
\] For a double with labels $i,j$, set $w=f_{yj}$. The two missed lists are completely joined, since a nonadjacent pair could be used with $y$ to replace two roots. Hence $E_{ij}\ge fw$. If $b_j=0$ we have $w\ge4$ and $fw\le f+w$, so $f\le1$. When also $f>0$, (2) on $C_j$ and one member of the first missed list gives $w\le\ell_j-4$. Further,
\[ D_i\ \ge\ f\max\{0,w-2-b_i-q_i,w-g-q_i-q_j, \min(q_j-\epsilon_y,4-q_i)\}.
\] Indeed, each missed point $x$ in $C_i$ sees the second list, which is also seen by root $j$. Count outside neighbours and then common neighbours. If $\epsilon_y<q_j$ and $\epsilon_x\le3$, replacing $i,j$ by $x,y$ gives $\epsilon_x-q_i\ge q_j-\epsilon_y$ by minimality. Otherwise the final term follows from $\epsilon_x\ge4$ or $\epsilon_y\ge q_j$. Use both orders of the two labels.

For $|J_y|\ge3$ and all labelled miss counts positive we require
\[ \sum_{\{i,j\}\subseteq J_y} \frac{\min(E_{ij},b_i b_j+f_{yi}+f_{yj})}{f_{yi}f_{yj}}\ge1 .
\] Independently in each labelled row, choose one missed vertex uniformly. The sample must span an edge, since otherwise it and $y$ could replace those roots. The displayed sum bounds its expected edge count from above. No test is necessary here if any list is empty.

For a nonadjacent exterior pair $y,z$ we require
\[ \sum_i(\ell_i-f_{yi}-f_{zi})_+ +\sum_{v\in Y\setminus\{y,z\}}(a_{yv}+a_{zv}-1)_+ \le g+\epsilon_y+\epsilon_z
\] by counting common neighbours. In the union $J_y\cup J_z$, consider the points of each row missed by both, numbering at least $(f_{yi}+f_{zi}-\ell_i)_+$. If the union has size two, all these lists are empty. If it has size three, any two lists are completely joined. Otherwise we could enlarge the independent set.

In this last case let $u,v$ be two actual list sizes, with the second row of order $r-1$. Apply (2) to that row, $y,z$ and the first list. By inclusion-exclusion $y,z$ miss at most $r-1+v$ pairs into the row. Thus
\[ (r-1)(1+u)\le1+(r-1)+v+2u+(r-1)u-uv,\quad (u-1)(v-2)\le3 .
\] This also holds for the lower bounds on the list sizes when both bounds are positive.

\paragraph{Exhausting the integer boxes.} Use the remaining four-root profiles at seventeen and eighteen colours. The two colour counts are checked separately. Enumerate the labels by increasing size and then lexicographically. For identical labels, let $p$ be their least index maximizing $b_p$. Sort these points by $f_{yp}$, then by $\epsilon_y$ and, for doubles, by their other labelled miss count. Permuting tied vertices this way loses no system.

Start with the integer intervals specified above. Use (10) to give each $D_i$ and $\epsilon_y-c$ the upper bound $A$. The following operations only discard impossible assignments.
\begin{itemize}
\item For a linear upper bound on a sum, subtract all other lower endpoints to bound any one summand above. Use signed variables to apply the same rule to lower bounds. Test equalities both ways.
\item In $D_i\ge f(h-f-\epsilon_y)$ use upper endpoints for $D_i,\epsilon_y$ to trim impossible endpoints of $f$. The right side is concave in $f$, so its minimum occurs at an endpoint. For $f>0$ the lower bound $h-f-D_i/f$ on $\epsilon_y$ also has its minimum at an endpoint.
\item Use ordinary product bounds on nonnegative integers. In the representative test the fraction for $i,j$ is nonincreasing in either positive miss count. Thus use lower endpoints for the other miss counts and upper endpoints for $E_{ij}$ when testing an upper limit on one miss count. If a nonedge fails a necessary test, force the edge. Apply the nonedge bounds whenever the edge is absent.
\end{itemize} Repeat until stable, rejecting a box whenever an interval becomes empty or a necessary inequality fails. Split a remaining nonsingleton interval at an integer into two disjoint intervals covering it. Count every box visited, including the initial ones. These are the results.
\begin{center}
\begin{tabular}{rrrrrr} \hline $r$ & $P$ & Profiles & Label systems & Boxes & Survivors\\ \hline 17 & 67 & 37 & 120 & 11\,698 & 0\\ 17 & 110 & 1 & 1 & 3 & 0\\ 18 & 80 & 64 & 275 & 17\,933 & 0\\ 18 & 132 & 10 & 63 & 2\,157 & 0\\ \hline
\end{tabular}
\end{center}
\subsection{The six-root budget}

At order $85$ under cap five the stronger bounds give $P(F)\ge129$. For $d_0=16,17$ use $D=35$ to get at least $112+17$ or $69+60$. For higher minimum degree, $P(F)\le127$ implies at most fourteen points with $\epsilon>3$. Use $(5,0,127,1,3,0)$ with $g=0$ since $N_3\le49$.

Return to $G$ with $a=6$, order 103 and $P(G)\le187$. If $d_0=17$, deletion gives at least $129+60$, impossible. Thus
\[ \epsilon\ge1,\qquad \sum_x(\epsilon_x-1)\le84,\qquad g=1.
\] Suppose first there are six independent points with $\epsilon\le3$. Use $(6,1,187,1,3,1)$. Two profiles remain, each beginning with three copies of $(1,0)$. Their last three entries are
\[ ((2,1),(3,2),(3,4)),\qquad ((2,1),(3,3),(3,5)).
\]

\paragraph{Checking the two profiles.} Consider every combination of row options satisfying the test totals. Each tuple below gives the number assigned, sum of $\delta_i(f)$, count with $f\le1$ capped at $R$, and minimum price. The first three rows have only the zero tuple.
\[
\begin{array}{c|c|c|c} A&4&5&6\\\hline 17&(1,0,1,0)&(4,2,2,4)&(9,0,0,12)\\ 21&(1,0,1,0)&(5,0,4,15)&(10,0,4,5)\\ 21&(1,0,1,0)&(5,0,3,9)&(10,0,5,11)\\ 21&(2,0,1,9)&(4,0,4,7)&(10,0,4,5)
\end{array}
\] The minimum prices use all but at most one unit of budget. Thus $D_j\le1$ for each of the first three rows. Also the counts of $f\le1$ sum to precisely $R=3$ or $9$, with no term capped. Hence each of these assignments is a double with a second label $j$ among the first three. Its missed list in $C_j$ contains at least four points. Some such point $x$ has $\epsilon_x=1$, so replacing the two roots by $x,y$ gives $\epsilon_y\ge q_i$ at the assigned row $i$. Indeed, if $y$ were cheaper the new set would still satisfy the threshold and lower the root sum.

In the first line, row 4 now costs at least one, so row 5 must cost exactly four. Its two indicated doubles consume this entire amount. Thus $D_5=0$ and the other two assignments have $\epsilon=1$. They have positive miss counts, hence $f\ge14-1-3-1=9$ by codegree. Each needs at least four labels since for three labels the sum of the cut bounds is at most $48+2\cdot4+2+4<81$. Their two values of $\delta$ therefore sum to at least four, impossible.

The second and fourth lines require at least eight units on row 6 instead of five, impossible. On the third line row 4 costs at least one, leaving exactly eleven on row 6. Five indicated doubles there require at least ten. We have $D_6\le1$, and at least four of the remaining assignments have $\epsilon=1$. But these have $2\le f\le5$ by the zero sum of $\delta$ and the double bound. The codegree test requires $f\ge11-1-3-1-\lfloor1/f\rfloor=6$. This excludes the last line under consideration.

\paragraph{Discarding high points.} Consequently the points of $\epsilon\le3$ induce $L$ with cap five. Write $h=103-|L|$. We have $18\le h\le28$ by $N_5\le85$ and the budget. Equation (5) and the no-line theorem in \hyperref[sec:Half13]{\S\ref*{sec:Half13}} give
\[ 60+44(18-h)\le P(L)\le187-(26-h)h-32(h-17).
\] They exclude $18\le h\le20$. If $h=21$, then $|L|=82$, $P(L)\le-46$ and its minimum degree is at least thirteen. All its degrees are at most twenty and there are five independent points by $N_4\le68$. The codegree in $L$ on a missing pair is at most seven by applying the bound in $G$. Apply $(5,-3,-46,-4,3,3)$ with this additional codegree bound. Thus $h\ge22$.

\subsection{Finding five roots of excess one}

Let $W$ be the points of $\epsilon=1$ in $G$, and put $x=103-|W|$. The excess budget gives
\[ x+2h\le84,\qquad x\le40.
\] Suppose $W$ has cap four. Then $35\le x\le40$ since $N_4\le68$. Each omitted point has degree at least nineteen, and the $h$ high points have degree at least twenty-one. On the omitted set each other colour needs at least $2x-51$ edges by Tur\'an. Counting the removed edges as in (5) therefore gives
\[ P(W)\le187-(22-x)x-4h-32(2x-51).
\] For $35\le x\le38$ this contradicts the no-line bound $P(W)\ge48+44(35-x)$. For $x=39,40$ we must have $h=22$. Then $|W|=64,63$ and $P(W)\le-102,-109$ respectively.

In $W$, use $(4,-4,-102,-3,1,4)$ at order $64$ and $(4,-5,-109,-4,1,5)$ at order $63$. Indeed the minimum degree is at least $|W|-50$ since $N_3\le49$, and all degrees are at most eighteen. Use the additional codegree bound three for a missing pair from their degrees in $G$. Every surviving profile has $B\le3$. Thus $\ell_i\ge13$. A positive miss count at an assigned row would have to be at least ten by codegree. Yet even at four labels the sum of the cut bounds is at most $6\cdot16+3=99$. The double bound is stronger still. So every assignment is complete to its chosen row. Points complete to the same row are adjacent by codegree. This partitions $W$ into four cliques, each of size fifteen or sixteen since $|W|\ge63$. By the bounds on $P(W)$ at most sixteen edges go between cliques.

Now $|L|=81$. Among its points outside $W$, at most $64-|W|$ are complete to any of the four cliques. Again such points at the same clique are mutually adjacent by the calculationgree bound seven and a clique has size at most sixteen. Excluding them leaves at least seventeen points. Two of these, say $u,v$, are nonadjacent. They have at most five contacts each into each clique of $W$, by the calculationgree bound with a missed point there, using $\epsilon\le3$ and $\epsilon=1$ in $G$. In every clique at least five choices remain avoiding $u,v$. Uniform independent choices from these lists have expected edge count at most $16/25<1$. Their representatives and $u,v$ give six independent points of $L$, impossible.

We conclude that five independent points of excess one exist.

\subsection{The last extension}

Choose any such five roots. Write $U$ for the points avoiding all their closed neighbourhoods, $\ell=|U|$. It is a clique since $G$ has cap six, and $\ell\ge103-5\cdot19=8$. Every point of $U$ has $\epsilon\ge4$ by Subsection~4. If the cheapest has excess four use $(6,1,187,1,4,1)$ with fixed vector $(1,1,1,1,1,4)$. Indeed, the first five roots have minimum possible excess, and the sixth minimizes excess in its private clique $U$, which is all the row test needs. This case is excluded. Since the argument applies to every such five roots, no five excess-one roots can extend by any point of excess at most four.

We also have $\ell\le12$. If the cheapest extension has excess five, apply $(6,1,187,1,5,1)$ with fixed vector $(1,1,1,1,1,5)$. Every surviving profile has $b_6\ge4$, giving $\ell\le12$. If all extensions have excess at least six, $84\ge3h+2\ell$ already gives $\ell\le9$.

Let $X_i$ consist of those points meeting just root $i$ among the five in their closed neighbourhoods. Their total size is at least $111-2\ell$. Indeed, the $95$ label incidences cover exactly $103-\ell$ points, so at most $\ell-8$ points are multiply covered. Write $z$ for the number of points in $G$ with $\epsilon\ge5$, including $U$. Put $T_i=\{y\in X_i:\epsilon_y\le4\}$. Then
\[ \sum_{i=1}^5 |T_i|\ge111-\ell-z\ge99-z,\qquad x+2h+z\le84,\qquad z\le18 .
\] Every point of excess one in $T_i$ sees every other member there. Otherwise replace root $i$ by that point and extend by the other, contrary to the exclusion of such extensions. If $|T_i|>16$, it contains a missing pair. Its members have at most nine common neighbours by $\epsilon\le4$, so there are at most nine points of excess one in $T_i$. Thus it contains at least $|T_i|-9$ points with excess in $[2,4]$. Since $|T_i|\le19$, this is at least $\frac{10}3(|T_i|-16)$.

In total there are $x-z\le40-2z$ points with excess in $[2,4]$. The preceding bounds require
\[ 40-2z\ \ge\ \tfrac{10}3(19-z).
\] This is impossible for $z\le17$. If $z=18$, there is still a row with $|T_i|>16$ and hence at least eight such points, but $40-2z=4$. This final contradiction proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The eighteen-colour case}\label{sec:Eighteen}
Parenthesized equation numbers refer to \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}. We use the four-root estimate in \hyperref[sec:Seventeen]{\S\ref*{sec:Seventeen}.3}, modified as in Subsection~4 below.

\begin{thm} Every edge-colouring of $K_{325}$ with eighteen colours has nineteen vertices whose edges omit a colour.
\end{thm}

\subsection{Setup}

Suppose otherwise. By Subsections~1 and 2 of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}} the minimizing graph $G$ satisfies
\[ n=18a+1,\quad 2\le a\le8,\quad\alpha(G)\le a,\quad P(G)=2e(G)-18n\le18(18-a),\quad\delta(G)\ge18 .
\] Every missing pair has joint closed neighbourhood of size at least 37 by \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}} and \hyperref[sec:Half13]{\S\ref*{sec:Half13}}. Use (2) throughout, with $H=3$, and with $H=4$ when $a\le7$ by $2a+3<18$. Write $F$ for induced subgraphs of $G$, $s$ for an independence cap, $N_s$ for the largest possible order at that cap, and $\epsilon_x=\deg_F(x)-18$. The excess sum is $P(F)$, always even. We have $N_1\le17,N_2\le34$ and (3)--(7).

Let $D$ be a lower bound on the joint closed neighbourhood size for missing pairs. The codegree bound is $g+\epsilon_x+\epsilon_y$ with $g=38-D$. Deleting a minimum closed neighbourhood $Y$ lowers the cap by one. For minimum degree $d_0$ we have
\[ P(F)-P(F-Y)\ge \begin{cases} 4D-84 & d_0=18,\ D=36,37,38,\\ 2D-56 & d_0=17,\\ (d_0+1)(d_0-18) &\text{always}. \end{cases}
\] Indeed the matching proof of (8) still works at $R'=17,18,19$ since $\lfloor(4R'-10)/\lceil R'/2\rceil\rfloor\le6$.

By a test $(s,d,P,c,t,g)$ we mean the private-row test of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}.3}, followed by the strengthening in Subsection~2. Here $r=18$, $H$ is specified in each case, and we require $L_i=2+b_i+q_i\ge0$. When a codegree bound $p$ is given for missing pairs, impose it as in \hyperref[sec:Seventeen]{\S\ref*{sec:Seventeen}}. Any positive assigned miss count satisfies $\ell_i-f\le p$, and if $\ell_i>p$, assignments with $f=0$ in this row form a clique. Unless stated otherwise no profiles survive.

\subsection{Sharing the cost of the private rows}

Keep the notation $q_i,b_i,\ell_i,D_i,M,A,U,R$ of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}. Recall that a double $y$ is assigned to a label $i$ with smallest miss count $f$ and has a second label $j$ with miss count $w\ge f$. Necessarily $b_i>0$, $L_j>0$ and $fw\le b_i b_j+\min(17,f+w)$. Write $e=\epsilon_y$. The two missed lists are completely joined. Thus if $f>0$ and $b_j=0$ then $w\le\ell_j-H$ by (2) on $C_j$ and a missed member of $C_i$.

For each $x\in F_i(y)$, the members of the other missed list are neighbours of $x$ outside $C_i$, and common neighbours of $x$ and root $j$ which are nonadjacent. Further, if $e<q_j$ and $\epsilon_x\le t$, we may replace roots $i,j$ by $x,y$ without exceeding the threshold. By minimum root sum this gives $\epsilon_x-q_i\ge q_j-e$. Put
\[ T_{ij}(e)=\min(q_j-e,t+1-q_i).
\] Then $\epsilon_x-q_i\ge T_{ij}(e)$ in all cases. Consequently
\[ D_i\ \ge\ f\max\{0,w-L_i,w-g-q_i-q_j,T_{ij}(e),\ell_i-f-g-q_i-e\}.
\] The last term uses codegree with $y$. Denote the right side with $i,j$ and $f,w$ interchanged by $D'_j$, so $D_j\ge D'_j$.

For each $D_i\in[0,A]$ and $f$, try every $j\ne i$ and $w\in[f,\ell_j-1]$, requiring $w\ge H$ if $b_j=0$. Try integer $e\ge\max(c,\ell_i+\ell_j-f-w-18)$ by counting contacts with the labelled rows. Require the above inequalities and $D_i+D'_j+e-c\le A$. For a double the cost is
\[ e-c+D'_j/L_j .
\] Keep its minimum separately for $b_j=0$ and $b_j>0$. A double has surcharge zero and contributes one towards $R$ just when $b_j=0$. Recall $R$ counts a required number of such doubles. For assignments with at least three labels use $z(f)$ as before, the least positive admissible surcharge $j_y-2$, and no credit towards $R$.

Use the same prefix test, starting at zero and raising the accumulated cost to (12) if necessary. Add $kD_i/L_i$ for $k$ assigned points when recording a row option, zero if $k=0$. Indeed the total charges against $D_i$, whether as assigned or second label, occur at most $L_i$ times. Thus these lower bounds are valid simultaneously. For equal $f$ we may break ties by type since every prefix must pass. This gives the second test, in which we scale costs by $\mathrm{lcm}(1,\ldots,28)$.

\subsection{The common bounds}

For now use $H=3$. At order 54 with cap three, $\epsilon\ge1$ and $P(F)\le54$ force regularity. Use $(3,0,54,1,1,1)$ since $N_2\le34$, giving $N_3\le53$. At order 73 with cap four, $\epsilon\ge1$ contradicts $P(F)\le32$ by (4), giving $N_4\le72$. We next obtain
\[
\begin{array}{c|rrrrrrrr} |F|&71&72&89&90&107&108&109&126\\ s&4&4&5&5&6&6&6&7\\\hline P(F)\ge&30&78&44&92&58&102&152&118
\end{array}
\]

\paragraph{Cap four.} At order 71 we have $\epsilon\ge-1$, $g=1$, so the points with $\epsilon=-1$ form a clique. If $P(F)\le28$, at most $(28+17)/3=15$ have $\epsilon>2$, leaving more than $N_3$. Use $(4,-1,28,-1,2,1)$. At order 72 we have $\epsilon\ge0$, $g=0$, and if $P(F)\le76$ at most fifteen have $\epsilon>4$. Use $(4,0,76,0,4,0)$.

\paragraph{Cap five.} At order 89 we have $d_0\ge16$ and $D=36$ works. For $d_0=16,17$ get at least $78-34$ or $30+16$ by deletion. Otherwise if $P(F)\le42$ at most fourteen have $\epsilon>2$. Use $(5,-1,42,0,2,2)$. At order 90 we have $d_0\ge17$ and $D=37$ works. For $d_0=17,18$ get at least $78+18$ or $30+64$. Otherwise $P(F)\le90$ implies regularity. Use $(5,0,90,1,1,1)$.

At order 91 we have $d_0\ge18$ and $P(F)\le126$ by (4). For $d_0=18$ get at least $78+64$ using $D=37$. Otherwise at most seventeen points have $\epsilon>2$. Use $(5,1,126,1,2,0)$ with $g=0$ by $N_3\le53$. This gives $N_5\le90$.

\paragraph{Cap six.} At orders $107,108,109$ we have respectively $d_0\ge16,17,18$ and $D=35,36,37$ work by $N_4\le72$. At order 107 for $d_0=16,17$ get at least $92-34$ or $44+14$. Otherwise if $P(F)\le56$ at most fourteen points have $\epsilon>3$. Use $(6,-1,56,0,3,3)$. At order 108 for $d_0=17,18$ get at least $92+16$ or $44+60$. Higher minimum degree suffices directly. At order 109 for $d_0=18$ get at least $92+64$. Otherwise if $P(F)\le150$ at most thirteen points have $\epsilon>3$. Use $(6,1,150,1,3,1)$.

\paragraph{Cap seven.} At order 126 we can use $D=36$. For $d_0=17,18$ get at least $102+16$ or $58+60$. Higher minimum degree suffices. For $d_0=16-j$, $j\ge0$, deletion leaves $109+j$ points under cap six. Delete $j$ further points of successive maximum degree, each of degree at least eighteen by greedy colouring. We get
\[ P(F)\ge152+18j-(17-j)(j+2)\ge118 .
\]

\paragraph{Excluding eight roots in $G$.} We have $a\ge6$ by the order bounds. If $a=8$, then $|G|=145$ and $P(G)\le180$. For $d_0=18$ get at least $118+64$. Otherwise the number $h$ of points of $\epsilon>2$ is at most 17. If deleting these leaves cap seven, delete $19-h$ further points of successive maximum degree as above. By (5) the remaining graph of order 126 has excess sum at most $180-(25-h)h-18(19-h)<118$. Thus the roots exist for $(8,1,180,1,2,1)$, excluding this case.

\subsection{Four roots with a stronger missing-pair bound}

We now have $a=6,7$ and use $H=4$ for the rest of this proof. For later use, on three zero-deficit labels a triple has miss counts $x,y,z\in[4,16]$ satisfying
\[ xyz\le z\min(17,x+y)+x\min(17,y+z)+y\min(17,z+x)
\] by (11) and the representative test. Here is a direct bound. Order $x\le y\le z$. We have $1/x+1/y+1/z\ge1/2$ by dividing and discarding the caps. For $x\ge6$ all three must equal six. For $x=5$ we have $y\le6$, $z\le10$. For $x=4$, $(y-4)(z-4)\le16$. If $y\ge6$ this gives $y+z\le18$ by $6\le y\le8$. If $y=5$ the original inequality gives $20z\le9z+153$, so $z\le13$. For $x=y=4$ use $z\le16$. Consequently the sum is at most 24 with equality only for a permutation of $(4,4,16)$. Two such vectors cannot have all coordinate sums at least 16. Indeed both sums would have to equal 24, and the two vectors would share a coordinate equal to four.

At order 53 under cap three we have $\epsilon\ge0$, $g=2$, $P(F)\le34$. At most seventeen points have $\epsilon>1$. The test $(3,-1,34,0,1,2)$ leaves only three copies of $(0,0)$. There are two exterior points, both triples by (9). Their miss counts must sum to at least 16 in each row by (2) with both points added to that row. This proves $N_3\le52$.

We claim
\[ s=4,\quad |F|=71\quad\Longrightarrow\quad P(F)\ge82, \qquad N_4\le71 .
\] At order 71 we have $\epsilon\ge0$. Suppose $P(F)\le80$. At most twenty points have $\epsilon>3$. Deleting these $h$ points leaves more than $N_3$ unless $h=19,20$. In those cases (5) gives $P(L)\le-106,-128$. Under cap three the minimum degrees would be at least $17,16$ respectively, impossible. Hence we can use $(4,-1,80,0,3,1)$, leaving 64 profiles.

At order 72 we have $\epsilon\ge1$. Suppose $P(F)\le132$. At most twenty points have $\epsilon>3$. Deleting them leaves more than $N_3$ unless there are twenty, in which case (5) gives $P(L)\le-76$, again impossible under cap three. Thus we can use $(4,0,132,1,3,0)$, leaving ten profiles.

\paragraph{Checking the 74 profiles.} Use the four-root calculation of \hyperref[sec:Seventeen]{\S\ref*{sec:Seventeen}.3}. The two orders give $(P,c,g)=(80,0,1)$ and $(132,1,0)$. The joint bound is $37$ or $38$ respectively, since $N_2\le34$. The deficit condition $H=4$ and the threshold $t=3$ hold in both. Thus all the listed inequalities apply with $r=18$. The first profile list gives 275 systems of labels, the second 63. They are excluded after visiting $17\,933$ and $2\,157$ integer boxes, respectively.

As an example, the first profile for the order 71 test has three copies of $(0,0)$ and one of $(1,0)$. There are three exterior points. No double between zero-deficit labels is possible, so the nine label incidences give three triples, each using the last label and a different pair among the first three. For each triple the miss counts on its three labelled rows sum to at most 24 as above. Thus each such point has at least $3\cdot17-24=27$ neighbours in the rows and excess at least nine. The shared search uses the representative inequality itself, keeping the individual variables. It tests the total excess and the pairwise codegree bounds at the same time. No choice of labelling is taken for granted in the other profiles.

\paragraph{When $|F|=72$ and $P(F)\ge134$.} Each other colour $J$ has at least 108 edges by Tur\'an, so $P(F)\le144$, and the total surplus over 108 in these colours is at most five. If a point has degree $3-j$ in $J$ for $j\ge1$, delete its closed neighbourhood and then $j-1$ further vertices of successive maximum degree, each of degree at least four by greedy colouring. The remaining graph has order 69, independence cap 17 and clique cap four. \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}.2} gives at least 109 edges there. Thus $e(J)\ge109+3-j+4(j-1)=108+3j$. At each point the other-colour deficits below three sum to at most one. Therefore $\deg_F\le71-3\cdot17+1=21$. Use $(4,0,144,1,3,0)$ with additional codegree bound six. This proves both claims.

\subsection{Seven roots}

First, under cap five at order 90 we have $P(F)\ge150$. Indeed $d_0\ge18$ and $D=38$ works. For $d_0=18$ get at least $82+68$. Otherwise suppose $P(F)\le148$. At most nineteen points have $\epsilon>3$. Deleting them leaves more than $N_4$ unless there are nineteen, in which case (5) gives $P(L)\le-38<82$, again impossible under cap four. The test $(5,0,148,1,3,0)$ leaves just five copies of $(1,0)$. All five exterior points are triples by (9) and the double rule. Each triple has at least $51-24=27$ contacts into its labelled rows. But each row receives at most $17+\binom32=20$ contacts from its three labelled points by (2), impossible.

Under cap five at order 89 we have $P(F)\ge72$. For $d_0=17$ get at least $82+18$ since $D=37$ works. Lower degrees are excluded by $N_4\le71$. Otherwise if $P(F)\le70$ at most seventeen points have $\epsilon>3$. Use $(5,-1,70,0,3,1)$. Under cap six at order 108 we have $P(F)\ge136$. Here $d_0\ge17$ and $D=37$ works. For $d_0=17,18$ get at least $150+18$ or $72+64$. Otherwise if $P(F)\le134$ at most thirteen points have $\epsilon>2$. Use $(6,0,134,1,2,1)$.

Suppose $a=7$, giving $|G|=127$ and $P(G)\le198$. For $d_0=18$ get at least $136+64$, so $\epsilon\ge1$. At most 23 points have $\epsilon>3$. Delete these $h$ points and suppose the remainder $L$ has cap six. By (5),
\[ P(L)\le198-(27-h)h-34(h-18)_+ .
\] For $h\le16$ the minimum degree is at least twenty by $N_5\le90$, impossible. For $h=17$ it is at least nineteen but $P(L)\le28$. For $h=18$ use $P(L)\ge152$ from Subsection~3. For $h=19,20,21$ use the no-line bound of \hyperref[sec:Half]{\S\ref*{sec:Half}} and \hyperref[sec:Half13]{\S\ref*{sec:Half13}},
\[ P(L)\ge13\cdot6+47(19-h),
\] exceeding the respective upper bounds $12,-10,-30$.

For $h=22$ we have $|L|=105$, $P(L)\le-48$ and all degrees in $L$ are between 14 and 21. Apply $(6,-3,-48,-4,3,4)$ using $N_4\le71$ and additional codegree bound seven from $G$. For $h=23$ we have $|L|=104$, $P(L)\le-64$, minimum degree at least thirteen. In $G$ at most two units of excess above one remain on $L$, since $198-127-3\cdot23=2$. Thus at least 102 points have degree at most nineteen in $L$, and a missing pair has codegree at most five. Apply $(6,-4,-64,-5,1,5)$ with this bound. Thus $L$ cannot have cap six. Return to $G$ and use $(7,1,198,1,3,1)$, excluding $a=7$.

\subsection{Five cheap roots}

It remains to exclude $a=6$. We have $|G|=109$ and $P(G)\le216$. For $d_0=18$, using $D=38$ by $N_4\le71$, get at least $150+68$. Thus $\epsilon\ge1$, with
\[ \sum_x(\epsilon_x-1)\le107 .
\] If six independent points of $\epsilon\le3$ exist, use $(6,1,216,1,3,1)$. The first test leaves 83 profiles, the second excludes them all.

Thus the points of $\epsilon\le3$ induce $L$ with cap five. Write $h=109-|L|$, so $19\le h\le35$ by $N_5\le90$ and the budget. From (5) and the no-line bound as above,
\[ 65+47(19-h)\le P(L)\le216-(27-h)h-34(h-18).
\] This excludes $h=19,20$. For $h=21,22$ the respective upper bounds are $-12,-30$, and minimum degrees in $L$ are at least 16 and 15 by $N_4\le71$. Use $(5,-2,-12,-3,3,2)$ and $(5,-3,-30,-4,3,3)$ respectively with additional codegree bound seven. Thus $h\ge23$.

\paragraph{Finding the roots.} There are five independent points in $L$ with excess sum $Q_5\le7$, measuring excess in $G$. Indeed let $m_i$ be the count with $\epsilon\le i$. Then
\[ m_1\ge2+2h\ge48,\qquad m_1+m_2\ge111+h
\] by the budget. If $m_1\le52$, then $m_2\ge82$. Choose three independent points of excess one by $N_2\le34$. Their closed neighbourhoods cover at most sixty points, leaving more than seventeen of excess at most two. Choose two nonadjacent ones.

Otherwise choose four independent points of excess one by $N_3\le52$. Suppose no such four extend to a fifth point in $L$. Thus $L$ is covered by their four closed neighbourhoods, $|L|\le80$, with at most $80-|L|=h-29$ multiply covered points. For each of the four roots let $X_i$ consist of the points in $L$ covered just by this root. Every member of $X_i$ of excess one sees all other members, since otherwise we could replace its root and extend the four. Thus these members form a clique of size at most seventeen. Also $m_1\ge111+h-80=31+h$ so each $X_i$ has at least $31+h-3\cdot17-(h-29)=9$ such members. A missing pair in $X_i$ would have nine common neighbours, impossible by codegree at most seven. Hence $|X_i|\le17$ and $74\le|L|\le68+80-|L|$. Equality forces four private cliques of size seventeen and only doubles elsewhere in $L$. 

At equality we have $h=35$, so at most $107-3\cdot35=2$ points of $L$ have excess greater than one. In particular at least one of the six doubles has excess one. In each of its two labelled rows this double misses at least four points by (2), including at least two of excess one. The missed members of excess one across these rows must be completely joined, since otherwise replacing the two roots by the double and two such members extends four excess-one roots inside $L$. In fact every pair across the two missed lists with at least one member of excess one must be joined, since it gives four points of excess one and a fifth in $L$. Thus with list sizes $f,w\ge4$ we have at least $fw-1$ edges between rows, whereas (11) allows at most $f+w$. This contradiction proves the existence of the five cheap roots.

\subsection{The last root}

Among five independent points in $L$ minimize $Q_5$, then among all ties choose a sixth point avoiding them with least possible excess $u$. Such a point exists because the five closed neighbourhoods cover at most $5\cdot19+7=102$ points. Now $u\ge4$ and
\[ \ell_6\ge7,\qquad (u-4)\ell_6\le107-3h\le38 .
\] Indeed $C_6$ consists precisely of the possible extensions for these five points. Hence $u\le9$. If $Q_5>5$ then $m_1\le71$ by the cap four bound, so additionally
\[ 38+2\cdot23+(u-4)\ell_6\le107 .
\]

Use $(6,1,216,1,3,1)$ with this exceptional sixth root. All private excesses still dominate their root excess. For a double with labels $i,6$ where $i\le5$, we have $e\ge q_i$ since the double could replace $i$ among the five if cheaper. Set $T_{6i}=0$ and use
\[ T_{i6}(e)= \begin{cases} 4-q_i & e\le3,\\ 1 & 3<e<u,\\ 0 & e\ge u . \end{cases}
\] Indeed a member $x$ of the missed list in $C_i$ must have $\epsilon_x\ge4$ if $e\le3$, or we have six independent points in $L$. If $3<e<u$ then $\epsilon_x=q_i$ would allow replacing $i$ by $x$ and taking the double as a cheaper sixth point. For labels both among the first five the usual test still holds.

In this test try separately fewer than $L_6$ assignments to row six, and exactly $L_6$. In the latter case no double assigned elsewhere may have second label six. The first test leaves 913 profiles before this split. The second test, including the split, leaves only the following three. Here $Y$ is the set of doubles with one label six and the other having $b_i=0$, $k=|Y|$, and $z$ counts rows with $b_i=0$.
\[
\begin{array}{c|c|rrrrrr} (q_i)&(b_i)& M&U&L_6&\ell_6&z& k\ge\\\hline 111115&000008&15&0&15&9&5&15\\ 111115&000017&15&0&14&10&4&11\\ 111125&000007&14&2&14&10&5&12
\end{array}
\] For the middle line there are twelve incidences at zero-deficit roots and at most one double missing root six. For the last line there are at most two points with three or more labels.

Each member of $Y$ misses at most one point of $C_6$ by the double rule. Thus
\[ \mu(Y)\ge17(k-1-b_6)-k .
\] Take a missing pair $y,y'$ in $Y$. If their other label is the same, they must together hit all of that row, since a common missed point could extend the pair in place of the two roots. If their other labels differ, the common-list inequality of \hyperref[sec:Seventeen]{\S\ref*{sec:Seventeen}.3}, shows that in one of those two rows at most three points are missed by both. In either case charge the pair to a zero-deficit row where it sends at least fourteen edges.

Two disjoint charged pairs cannot be charged to the same row. Indeed (2) allows at most $17+\binom42=23$ edges from four points to that row. Thus pairs charged to any one row form a star or a triangle and there are at most $k-1$ of them. Consequently
\[ 17(k-1-b_6)-k\le z(k-1).
\] This fails on the first and third lines, and on the middle line except at $k=11$ with equality. Equality would require four edge-disjoint full stars on eleven points, impossible since any two full stars have a common edge. This finishes the proof. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Weighted elimination and the case of at least 1,000 colours}\label{sec:SDP}
We first give the weighted argument in the range where the same estimates suffice at every step. The first step uses the two initial bounds in \hyperref[sec:Early]{\S\ref*{sec:Early}}.

\begin{thm}\label{SDP:main} For every integer $r\ge1\,000$, every $r$-edge-colouring of $K_{r^2+1}$ contains $r+1$ vertices missing a colour.
\end{thm}

The idea is to delete a neighbourhood and replace some of its missing pairs by new vertices. A single extra independent point suffices to lift an entire independent set, so we can omit many conflicts between replacements. This gives a rank-one correction in a semidefinite program. The rank-one direction is chosen by a fixed point of the dual problem. A separate potential accounts for the lengths of the replacements over the course of the proof.

\subsection{The starting graph and the scale}

Suppose we have a counterexample. Write $\delta=1/r\le.001$. In a graph of one colour any set $V$ has at least
\begin{equation}\label{SDP:missing} (r-1)(|V|-r)
\end{equation} missing pairs. Indeed each other colour needs at least $|V|-r$ edges since deleting one endpoint of each leaves at most $r$ points.

Let $B$ denote closed adjacency (identity plus adjacency). We use graphs with positive vertex weights $w_i$ and lengths $\ell_i\ge1$. Initially $w_i=\delta$ and $\ell_i=1$. For a positive integer $b$ use the conditions
\begin{equation}\label{SDP:pal} \alpha\le b,\qquad v^\top Bv\le (1-\delta)\sum_i v_i^2/w_i+\delta(\ell^\top v)^2 \quad(v\ge0).
\end{equation} Every induced subgraph of a colour satisfies the quadratic inequality initially. In a graph with independence number at most $t$ we have $v^\top Bv\ge(\sum v_i)^2/t$. Indeed at fixed total weight we can concentrate the weights of two adjacent points at a single endpoint without increasing the form, which is affine in the split. Repeat until the support is independent and apply Cauchy--Schwarz. Subtract the resulting lower bounds for the other $r-1$ colours, with $t=r$, from the sum of all the forms to get \eqref{SDP:pal}.

Put
\[ m=\sum w_i,\quad D=r(m-b),\quad T=\sum w_i(\ell_i-1),\quad A=w^\top Bw-2m+b\ge(m-b)^2/b .
\] Here $D$ is measured in vertices, whereas $m,T$ and all set weights are measured in units of $r$ vertices.

In a sparsest colour there is a graph of order $ar+1$ with $\alpha\le a\le r$ and $A\le1-\delta+\delta^2$ at $b=a$. Indeed the bound on $A$ holds at $b=r$ on all points since the average degree is at most $r$.

Minimize $a$ subject to these conditions over all induced subgraphs of this colour, using the initial weights and lengths. Necessarily $a\ge2$. The minimum degree is at least $r$. Otherwise remove the closed neighbourhood of a minimum-degree vertex, of order $r-t\le r$, lowering the cap by one. At least $\binom{r-t}2$ edges disappear by minimum degree. Remove $t$ more vertices successively of maximum degree, each of degree at least $r-1$ since the current order exceeds $(a-1)r$ and the cap is $a-1$. This uses the preceding closed adjacency lower bound. At least $\binom{r-t}2+t(r-1)\ge\binom r2$ edges disappear altogether. Thus $A$ does not increase, a contradiction.

Write $H$ for the minimum number of missing pairs in an $r$-set. Then $a(H+1)\ge r$. Indeed every outside point sees at most $H+1$ points of a minimizing $r$-set $V$ by \eqref{SDP:missing}. If $a(H+1)<r$ then an independent $a$-set outside $V$ would extend by a point in $V$, so deleting $V$ lowers the cap. By minimum degree at least $\binom r2$ edges disappear, again contradicting minimality. Thus $H\ge1$ unless $a=r$.

\subsection{Replacing missing pairs}

At each ordinary step suppose $b\ge2$, $0<D\le2$, $A\le1$, $T\le.575$ and \eqref{SDP:pal} holds. Take a closed neighbourhood $Y$ of minimum weight $1+z$. If $z>0$ then
\begin{equation}\label{SDP:z} bz\le A+2\delta,\qquad z\le\delta(b+.32), \qquad z\le.032,\qquad z^2/\delta\le A+.013.
\end{equation} Indeed $m(1+z)\le w^\top Bw$ gives the first inequality, and \eqref{SDP:pal} gives $z\le\delta(m-1+2T+T^2/m)\le\delta(b+.32)$. So $z^2/\delta\le A+2\delta+.32z$, giving the last two bounds.

Delete $Y$ and lower $b$ by one. We may create new vertices from missing pairs $ij$ of $Y$, giving one such vertex weight $u_{ij}$ and length $\ell_i+\ell_j$. Omit zeros. Orient each pair by designating one primary endpoint and one secondary endpoint. Join a new vertex to every old vertex seeing either endpoint. Two new vertices conflict if their endpoints coincide or are adjacent across the two pairs, with one exception. Ignore a coincidence or adjacency between secondary endpoints if both pairs are designated flexible. This exception concerns only that comparison.

The new cap holds. An independent set using no new vertex can add the centre of $Y$ in the old graph. If it uses a new vertex, take all the primary endpoints and one secondary endpoint. These are distinct and independent together with the old vertices of the set.

Set $q=\sum u_{ij}$ and $p_i=\sum_j u_{ij}$ on $Y$. We require $p_i\le w_i$. Before any further adjustment,
\begin{equation}\label{SDP:recur} D'=D+r(q-z),\quad T'=T+q-\Delta,\qquad \Delta=\sum_{i\in Y}(w_i-p_i)(\ell_i-1).
\end{equation} If $D'>2$, scale all weights down proportionally to get $D'=2$. This preserves \eqref{SDP:pal} and cannot increase $T$ or $A$, since the scaled quadratic form at mass $m'\ge b-1$ is at least $(m')^2/(b-1)\ge m'$. In particular $A$ is nondecreasing as a function of that mass on the indicated interval.

\paragraph{Quadratic test for a step.} Given nonnegative test weights $v_{ij}$ on the new vertices, let $P_i=\sum_j v_{ij}$ be their endpoint totals and $h_i$ their totals as flexible secondary endpoints only. It suffices that
\begin{equation}\label{SDP:transfer} \sum_{i\in Y} P_i^2/w_i-\frac{h^\top Bh}{1-\delta} \le\sum_{ij}v_{ij}^2/u_{ij},
\end{equation} where the right side sums each new vertex once. Indeed lift the test to the old graph by putting $P$ on $Y$. The length sum is unchanged. After subtracting $h^\top Bh$ the old closed form still counts every new conflict and every diagonal at least once.

\paragraph{Change of $A$.} For $i\in Y$ let $m_i$ be the weight of its nonneighbours there. Put $\mu_Y=\sum_{i\in Y}w_i m_i/2$. Each $i$ sees at least $m_i$ weight outside $Y$ by minimality. The new internal closed form is at most $q^2$, the old one was $(1+z)^2-2\mu_Y$, and the decrease in the cross term is at least $2\sum(w_i-p_i)m_i$. Consequently
\begin{equation}\label{SDP:drop} A-A'\ge 2q+z^2-q^2+2\mu_Y-2\sum_i p_i m_i .
\end{equation} The last two terms equal $(w-p)^\top M(w-p)-p^\top Mp\ge-4q^2$, where $M$ is the nonedge matrix on $Y$ with diagonal zero and the vectors here are restricted to $Y$. Hence if $q\le z$,
\begin{equation}\label{SDP:speed} A-A'\ge 2q-4q^2\ge1.872q.
\end{equation} When $z\le0$ use $q=0$, with $A-A'\ge z^2$.

\subsection{A semidefinite choice of replacements}

For the moment let $Y$ be any closed neighbourhood of mass $1+z$ with $0<z\le.032$. Fix $\beta\ge0$, write $\lambda_i=\beta(\ell_i-1)$ and let $0<\theta\le1/2$. We construct replacements and dual vectors $g_i$ on $Y$ such that, writing $s_i=2\|g_i\|^2+\lambda_i$, there are coefficients $0\le t_i\le1$ satisfying
\begin{align} &\|g_i+g_j\|^2\ge1-\lambda_i-\lambda_j &&(ij\text{ missing}),\label{SDP:dual}\\ &t_i=1\quad(s_i<\theta),\qquad t_i=0\quad(s_i>\theta), \qquad \{i:t_i>0\}\ \text{is a clique}.\notag
\end{align} Set $B_*=\max(1-\delta,\sum w_i t_i,1+z-\sum w_i t_i)$. The resulting family satisfies $p_i\le w_i$, \eqref{SDP:transfer}, and
\begin{equation}\label{SDP:certificate} \widehat q:=q+\beta\Delta\ \ge\ \sum_i w_i(\|g_i\|^2+\lambda_i) +\frac{\|\sum_i w_it_i g_i\|^2}{B_*-\sum_i w_it_i^2}.
\end{equation} Here and below a zero denominator requires the numerator to vanish, in which case that term is zero. All sums in this construction are on $Y$.

\paragraph{Primal program.} For fixed $t\in[0,1]^Y$ set $B_\varepsilon=B_*+\varepsilon$, $\varepsilon>0$, $W=\operatorname{diag}(w)$ and $K=W^{-1}-tt^\top/B_\varepsilon\succ0$. For the incidence column $a_e$ of each missing pair $e=ij$, maximize
\[ \sum_{e=ij}(1-\lambda_i-\lambda_j)u_e,\qquad u_e\ge0,\qquad \sum_e u_e a_ea_e^\top\preceq K^{-1}.
\] If the support $J$ of $t$ is a clique, designate every pair meeting $J$ as flexible with its endpoint there secondary. All other pairs are rigid and can be oriented either way. Conjugate the matrix constraint by $K^{1/2}$. The matrix with columns $\sqrt{u_e}K^{1/2}a_e$ has operator norm at most one. Apply it to $(v_e/\sqrt{u_e})_e$, omitting zero columns, to get $P^\top KP\le\sum v_e^2/u_e$. Since $h^\top Bh=(\sum h_i)^2\ge(t^\top P)^2$, this proves \eqref{SDP:transfer}.

For $i\notin J$ test the matrix constraint on the coordinate vector $e_i$ to see $p_i\le w_i$, using
\[ K^{-1}= W+\frac{Wtt^\top W}{B_\varepsilon-t^\top Wt}.
\] For $i\in J$ take $\tau=w_i t_i/B_\varepsilon$ and test on $y=e_i-\tau t+\tau{\bf1}_{Y\setminus J}$. On every missing pair at $i$ the endpoint sum is at least one, whereas
\[ y^\top K^{-1}y=w_i-(B_\varepsilon-w(Y\setminus J))\tau^2 \le w_i.
\]

\paragraph{Dual program and fixed point.} The dual minimizes $\operatorname{tr}(K^{-1}G)$ over positive semidefinite $G$ with $a_e^\top G a_e\ge1-\lambda_i-\lambda_j$ for every missing $ij$. This is \eqref{SDP:dual} on writing $G$ as a Gram matrix. The optimum equals the primal maximum by strict feasibility (take small positive $u_e$, and a large positive multiple of the identity in the dual). The objective is the right hand side of \eqref{SDP:certificate} with $B_\varepsilon$ and without $\sum w_i\lambda_i$.

To obtain a continuous choice of $G$, add $\varepsilon\|G\|_F^2$ to its objective. The unique minimizer depends continuously on $t$ by compactness on bounded sublevel sets. In fact the identity is feasible and for fixed $\varepsilon$ its cost is bounded over the cube, while the trace term is at least $(\min w_i)\operatorname{tr}(G)$. Map $t$ to the vector with coordinates one at $s_i\le\theta-2\varepsilon$, zero at $s_i\ge\theta-\varepsilon$, and linearly interpolated in between, using $s_i=2G_{ii}+\lambda_i$. At a Brouwer fixed point the support is a clique, since on a missing pair $s_i+s_j\ge1$ by \eqref{SDP:dual}.

Choose a primal optimum at each such fixed point. Its value is bounded by $\sum w_i/2$ by the load bounds, so the unregularized dual optimum has bounded trace and hence bounded Frobenius norm, uniformly in $\varepsilon$. Comparing with this optimum, the regularized minimizer has bounded trace too, and its unregularized objective is within $O(\varepsilon)$ of the optimum. Pass to a convergent subsequence of $t,G,u$ as $\varepsilon\downarrow0$, fixing the support of $t$ along the sequence and the orientations. The load bounds persist. The operator norm constraint persists by continuity, giving \eqref{SDP:transfer}. The rank term is lower semicontinuous with the indicated zero convention. Adding $\sum w_i\lambda_i$ proves \eqref{SDP:certificate}.

\subsection{Bounding the loss in an ordinary step}

Take $\gamma=2.8$, $\beta=\gamma\delta$ and $\theta=1/2$. If $q>z>0$ thin the replacements proportionately to $q=z$, which preserves \eqref{SDP:transfer}, and recompute $\Delta$. Put $R=(z-q-\beta\Delta)_+$. Our main estimate is
\begin{equation}\label{SDP:claim} R\le .36 z^3+1.5\delta z^2+.541z\beta T\qquad (z>0).
\end{equation} We need only treat $R>0$, when no thinning occurred.

Take $C=\{i:t_i>0\}$, a clique, and $L=Y\setminus C$. Write $k=w(L)$, $c=w(C)$, $d=1-c=k-z$, $\alpha_i^2=\|g_i\|^2+\lambda_i$ and
\[ E=\sum_C w_i\lambda_i,\qquad A_C=\sum_C w_i\|g_i\|^2+ \frac{\|\sum_C w_i t_i g_i\|^2}{B_*-\sum_C w_i t_i^2}, \qquad P=A_C+E.
\] On $L$ we have $s_i\ge1/2$, hence $\alpha_i^2\ge1/4+\lambda_i/2$. It follows that
\[ P+\sum_L w_i\alpha_i^2<z,\qquad k<4z,\qquad P<z-k/4.
\] All points with $t_i<1$ also have $\alpha_i^2\ge1/4$. Thus $B_*\le b_0:=\max(1,c)$. For $k>0$ put $\kappa=k/.96$ and $r_x=1-\alpha_x^2-A_C/\kappa$ on $L$. By \eqref{SDP:certificate},
\begin{equation}\label{SDP:R} R\le-d+\sum_L w_x r_x-.04 A_C-E.
\end{equation} This holds for $k=0$ with an empty sum as well.

\paragraph{The centred estimate.} For $x\in L$ let $f$ be the weight missed in $C$ and $n=c-f$. We always have
\begin{equation}\label{SDP:caps} r_x\le\min\left(1-\lambda_x,\ \tfrac34-\tfrac12\lambda_x,\ \frac{\kappa(1-\lambda_x)+E}{\kappa+f}\right).
\end{equation} For $0\le\lambda_x\le1$ and $F=f-4P>0$, we further have
\begin{equation}\label{SDP:centred} r_x\le\frac{\kappa(1-F/b_0)(1-\lambda_x)+E}{F+\kappa(1-F/b_0)}.
\end{equation}

Indeed, consider those missed points with $t_i=1$. Their mass $f_0$ is at least $F$. Write $v$ for their weighted mean vector and $U$ for their weighted sum of squared deviations. Cauchy--Schwarz on the other points of $C$ and the rank term gives
\[ A_C\ge U+f_0\|v\|^2+\frac{f_0^2\|v\|^2}{b_0-f_0} = U+\frac{\|v\|^2}{1/f_0-1/b_0}.
\] Indeed the available denominators for the last square add up to $B_*-f_0\le b_0-f_0$. Averaging \eqref{SDP:dual} gives
\[ 1-\lambda_x-E/f_0\le\|g_x+v\|^2+U/f_0 \le (1+\kappa(1/f_0-1/b_0))(\|g_x\|^2+A_C/\kappa).
\] Here $\kappa<b_0$ handles the variance term. Rearrangement gives \eqref{SDP:centred} with $f_0$ in place of $F$, and decreasing $f_0$ to $F$ only weakens it. For the last bound in \eqref{SDP:caps} use all missed points and omit the rank term, formally $b_0=\infty$. The bound is immediate when $f=0$.

\paragraph{A test on the same neighbourhood.} Set $\sigma=1-\delta$. Apply \eqref{SDP:pal} on $Y$ with $v_i=w_i$ on $C$ and $v_x=w_x h_x$ on $L$, where $0\le h_x\le1$. Put $S=\sum_L w_x h_x$. On the left retain $c^2+2\sum_L w_x n h_x$, where $n$ depends on $x$. On the right use
\[ \delta(\ell^\top v)^2\le\delta(c+S)^2+ \frac{2(1+z)+T}{\gamma}\left(E+\sum_L w_x\lambda_x h_x\right), \qquad S^2\le k\sum_L w_x h_x^2 .
\] The coefficient of the parentheses is at most $.946\sigma$. Using $c-c^2=d-d^2$ in this inequality and \eqref{SDP:R} gives
\begin{align} \sigma R&\le-\sigma(d^2+.04 A_C+.054 E) +\sum_L w_x J_x,\label{SDP:scalar}\\ J_x&=\sigma r_x-2(n-\delta c)h_x+(\sigma+\delta k)h_x^2 +\lambda_x h_x.\notag
\end{align} In particular $k=0$ is impossible. It suffices to choose the $h_x$ separately so that
\begin{equation}\label{SDP:single} k(J_x-.54 z\lambda_x)\le .999(d^2+.04 A_C+.054 E+ .36z^3+1.5\delta z^2).
\end{equation} Indeed sum with weights $w_x/k$, noting that $\sum_Lw_x\lambda_x\le\beta T$. This gives \eqref{SDP:claim} since $.54/\sigma\le.541$.

\subsection{The polynomial checks for \eqref{SDP:single}}

Write $u=1-f/b_0$ and $\lambda=\lambda_x$. Then $n\ge u-d_+$, where $d_+=\max(0,d)$. If $\lambda>1$, take $h_x=0$ by \eqref{SDP:caps}. Suppose $0\le\lambda\le1$.

\paragraph{When $0\le u\le.56$.} Put $a=k/z$, $p=P/z$, $e=E/z$, and
\[ y=u+4zp,\qquad w=a/.96,\qquad B=1-y+zwy,\qquad H=wy/B+.54.
\] Here $0<a<4$, $0\le e\le p\le1-a/4$, $y\le.688$. Since $F\ge b_0(1-y)$, \eqref{SDP:centred} gives $\sigma r_x\le z(wy(1-\lambda)+e)/B$. Take $h_x=zH\le1$. The $\lambda$ terms in the upper bound on $J_x-.54z\lambda$ now cancel. Using $\sigma+\delta k\le1$ and $c\le1.032$, we need only check
\begin{equation}\label{SDP:low} a\left(\frac{wy+e}{B} -2(u-(a-1)_+z-1.032\delta)H+zH^2\right) \le .999((a-1)^2+g+.36z+1.5\delta),
\end{equation} where $g=(.04p+.014e)/z_{\max}$ with $z\le z_{\max}$. This implies \eqref{SDP:single} after multiplying by $z^2$.

Split at $a=1$ and use $\delta=0,.001$ by affinity. For $z_{\max}=.016$ check $0\le p\le1-a/4$, $e=0,p$, which suffices by affinity in $e$. For larger $z$ we have $e\le .00161/.016<.101$ since $E\le\beta T$. With $z_{\max}=.032$ use the following three tests, each over the entire interval $0\le z\le z_{\max}$.
\[
\begin{array}{c|l} e& p\\\hline 0&[0,1-a/4]\\ p&[0,.101]\\ .101& .101+v(1-a/4-.101),\quad 0\le v\le1
\end{array}
\] Again these include both endpoints for $e$ at each relevant $p$.

\paragraph{When $.56\le u\le1$.} Set $y=d_+/k\in[0,.75]$, $\zeta=k(1-y)=\min(z,k)$ and $h_x=(u-yk-.001032-\lambda/2)_+$. This lies in $[0,1]$. By \eqref{SDP:caps} and $f\ge1-u$, it suffices to verify
\begin{equation}\label{SDP:high} \min\left(1-\lambda,\ .75-\lambda/2,\ \frac{\kappa(1-\lambda)+.00161}{1-u+\kappa}\right) \le h_x^2+.999 y^2 k+.54\zeta\lambda.
\end{equation} Indeed $\sigma r_x$ is bounded by the nonnegative left side, and the terms of $J_x$ involving $h_x$ sum to at most $-h_x^2$.

\paragraph{Exact verification.} We test \eqref{SDP:low} after multiplication by $B^2$, and \eqref{SDP:high} after substituting $k=\zeta/(1-y)$ and clearing positive denominators. It suffices in the latter test to certify any of the three alternatives on each box, using zero for $h_x^2$ unless the unclipped argument is certified nonnegative throughout the box.

For reproducibility, each interval is parametrized linearly by a unit variable. In one variable, the Bernstein coefficient of $x^j$ at index $i$ in degree $n$ is $\binom ij/\binom nj$ by the binomial theorem. Use the product transformation in four variables. Nonnegative coefficients imply nonnegative values, since the basis functions are nonnegative. Bisect a box by de Casteljau subdivision, taking successive adjacent averages in one coordinate and retaining the left and right boundary sequences for the two halves. This identity follows by expanding the basis at $x/2$ and $(1+x)/2$. Cycle through the four coordinates. All coefficients are treated as integers after clearing a common positive denominator. The low and high checks terminate with 612 and 30\,509 certified boxes respectively.

\subsection{Starting with extra mass}

Consider the graph minimizing $a$ from Subsection~1. We will begin the ordinary steps with parameters $A_0,D_0,T_0$ satisfying $A_0\le1$ and one of
\begin{align} &D_0=1.9,\qquad T_0+A_0/2\le.515,\label{SDP:init1}\\ &D_0=2,\qquad T_0\le.045.\label{SDP:init2}
\end{align} In the first case we also have $T_0\le.033$.

First consider a minimum closed neighbourhood if $H\ge13$. Write $|Y|=r+Z$ and $z=Z\delta$. \hyperref[sec:Early]{\S\ref*{sec:Early}} gives $1\le Z<\sqrt r$ and $H\ge Z$. Apply Subsection~3 with $\beta=0$ and $\theta=2(.4999)^2$. If $q\le z+.9\delta$, all points with $t_i<1$ have total weight at most $q/(.4999)^2<.14$ by \eqref{SDP:certificate}. The clique supporting $t$ has size at most $r-1$, so $B_*=1-\delta$. The vector bound of that section therefore yields $q>z+.9\delta$, a contradiction. Thin to $q=z+.9\delta$. Then $D_0=1.9$ and $T_0=q\le.033$. By \eqref{SDP:drop} the decrease in $A$ is at least $2q+z^2-5q^2\ge1.86q$, giving \eqref{SDP:init1}.

Now suppose $H\le12$. Then $a\ge r/13$ as in \hyperref[sec:Early]{\S\ref*{sec:Early}}. Consider any closed neighbourhood with $1\le Z\le14$. If it has no $r$-set with at most 13 missing pairs, the same vector bound applies using the local lower bound 14. Indeed the estimate in that section uses only the missing pair bounds inside $Y$, $Z<\sqrt r$, and a lower bound at least $\max(13,Z)$ on the number of missing pairs on each $r$-set there. Again we can take $q=z+.9\delta$. As this centre need not minimize degree, we have the weaker bound $m_i-(z-\delta)$ on the outside weight seen at $i$ in \eqref{SDP:drop}. This gives
\[ A-A_0\ge 2q+z^2-5q^2-2(z-\delta)(1+z) \ge 3.8\delta-5(14.9\delta)^2-2(14\delta)^2>0.
\] Thus $T_0\le.015$ and \eqref{SDP:init1} holds.

In the remaining case every such neighbourhood contains an $r$-set with at most 13 missing pairs. The case $a=r$ is impossible here. Every degree would equal $r$, so any two such distinct $r$-sets would be disjoint by the intersection estimate in \hyperref[sec:Early]{\S\ref*{sec:Early}.5}. Indeed a shared point would have at least $2(r-14)$ neighbours. But then these $r$-sets would partition $r^2+1$ points, as each centre belongs to its own set. For $a<r$ we have $H\ge1$. Apply the simultaneous elimination lemma in that same section on three neighbourhoods. It preserves \eqref{SDP:pal}, lowers $a$ by three, gives $D_0\ge2$, $T_0\le.045$ and does not increase $A$. Scale down to $D_0=2$ if necessary to get \eqref{SDP:init2}.

\subsection{Summing the ordinary steps}

Consider any prefix of steps for which the input conditions in Subsection~2 hold. All estimates below include its last step. Write $Q=\sum q$, and put $z_+=\max(0,z)$. By \eqref{SDP:speed}, $Q\le1/1.872<.535$. The values of $A$ before successive steps are bounded by $1-1.872\sum_{\rm earlier}q$. Thus
\[ \sum q A\le Q- .936(Q^2-\sum q^2) \le \frac{1}{2(1.872)}+.016<.284 , \qquad \sum q z_+^2/\delta\le .284+.013Q<.291.
\] We used $\sum q^2\le.032 Q$ in the first line. Cauchy--Schwarz now gives $\sum q^2\le\sum q z_+ \le\sqrt{.535\cdot.291\delta}<.0125$. Summing the stronger part of \eqref{SDP:speed} yields
\[ Q\le A_0/2+.025,\qquad W:=T_0+Q\le \begin{cases}.540&\text{in \eqref{SDP:init1}},\\ .570&\text{in \eqref{SDP:init2}}.\end{cases}
\] In particular $T\le.575$ persists. Even if the weights are scaled, \eqref{SDP:recur} implies $\sum\Delta\le W$. For $z\le0$ use $R=0$. In all cases
\[ D'-\gamma T'\ge D-\gamma T-\gamma q-R/\delta.
\] Indeed this follows from the definitions before scaling, and if scaling is needed then $D'=2\ge D$ and $T'\le T+q$.

For the steps with $R>0$ write $\sum_*$ and put $L=\sum_*(z-q)$. By \eqref{SDP:claim} and \eqref{SDP:z}, $R\le1.30\delta z$ on these steps. Thus
\[ L\le\beta W+1.30\delta(Q+L),\qquad L<.0024.
\] Consequently
\[ \sum_*z^3/\delta\le.291+1.013 L<.294,\qquad \sum_*z^2\le.0125+.032 L<.0126,\qquad \sum_*zT\le W^2/2+.575 L .
\] For the last estimate sum $qT$ using $T\le T_0+\sum_{\rm earlier}q$. The total deduction from $D_0$, including $\gamma T_0$, is at most
\[ \gamma W+.36\cdot.294+1.5\cdot.0126+ .541\gamma(W^2/2+.575\cdot.0024).
\] This is below $1.9$ when $W\le.540$ and below $2$ when $W\le.570$. It follows by induction that $D-\gamma T>0$ throughout and the ordinary steps continue until $b=1$.

The remaining graph is a clique. Take $v=w$ in \eqref{SDP:pal} to obtain
\[ (1-\delta)m(m-1)\le\delta(2m+T)T .
\] Since $m=1+\delta D>1$ and $T\le.575$, this gives $D\le(2+.575)T/(1-\delta)\le\gamma T$, a contradiction. This proves Theorem~\ref{SDP:main}.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The first gain in weighted elimination}\label{sec:Early}
We give two first-step estimates for the semidefinite elimination argument. The first bounds the cost of a vector certificate on one neighbourhood. The second eliminates three neighbourhoods at once when each contains an almost complete graph on $r$ points. 

\subsection{Setup and statement}

Let $r\ge1000$, $\delta=1/r$, $2\le a\le r$. Suppose a colour graph $G$ on $ar+1$ points has independence number at most $a$, minimum degree $r+Z-1$ with $Z\ge1$, and
\[ A=\delta^2\big(2e(G)+|G|\big)-2\delta |G|+a\le1-\delta+\delta^2.
\] Suppose every subset $U$ has at least $(r-1)(|U|-r)$ missing pairs and
\[ \delta^2(2e(G)+|G|)\le (1-\delta)m+\delta m^2, \qquad m=a+\delta.
\] These bounds hold in the minimizing induced graph of the sparsest colour from the elimination argument. The stronger upper bound on $A$ displayed here holds in that colour on the full $r^2+1$ points, by average degree at most $r$, and is preserved by the initial deletions.

Minimum degree shows that $m(1+Z\delta)\le\delta^2(2e(G)+|G|)$. The two upper bounds therefore give
\[ Z\le a-1,\qquad Za\le r+(1-Z)\delta .
\] In particular $Z<\sqrt r$. Write $H$ for the least number of missing pairs on any $r$ points. In the minimizing graph we have $a(H+1)\ge r$, hence $H\ge Z$ if $a<r$. Indeed any point outside such an $r$-set of $H$ missing pairs sees at most $H+1$ of its members, by applying the missing-pair bound on $r+1$ points. If $a(H+1)<r$, any independent $a$-set outside could be enlarged. Thus deleting the $r$ points lowers the independence cap and cannot increase $A$, by minimum degree. This contradicts minimality. For $a<r$ we have $Za<r$ and $H+1\ge r/a>Z$, as claimed.

The next theorem is local. In Subsections~2--4 we only require that $Y$ has order $r+Z$ with $1\le Z<\sqrt r$, every subset $U\subseteq Y$ has at least $(r-1)(|U|-r)$ missing pairs, and each $r$-set in $Y$ has at least $H\ge\max(2,Z)$ missing pairs. For example, if the global $H$ is at least $13$, the stronger bound below applies to a minimum closed neighbourhood of the minimizing graph, since $Z\ge2$ forces $a<r$. Consider vectors $z_i$ in a real Euclidean space, $i\in Y$, satisfying
\[ \|z_i+z_j\|\ge1 \qquad(ij\text{ missing in }Y).
\] Take $\eta\in[.4999,.5)$, set $C=\{i:\|z_i\|<\eta\}$ and $T=\{i:\|z_i\|=\eta\}$. Put $t_i=1$ on $C$, $0\le t_i\le1$ on $T$ and $t_i=0$ elsewhere. Then $C\cup T$ is a clique of size at most $r-1$. For $b_*=1-\delta$ put
\[ Q=\sum_{i\in Y}\delta\|z_i\|^2+ \frac{\|\sum_{i\in Y}\delta t_i z_i\|^2} {b_*-\sum_{i\in Y}\delta t_i^2}.
\] A zero denominator means that the numerator must vanish for finite cost, with that term then taken as zero.

\begin{thm} One has $Q/\delta-Z>.66$. If $H\ge13$, then $Q/\delta-Z>.90$. The second conclusion in particular holds when $Z\ge13$.
\end{thm}

\subsection{Sharing the cost of a clique}

Write $D=r-|C|\ge1$, $L=Y\setminus C$, $K=|L|=D+Z$, $c=\delta|C|$ and $k=K\delta$. For $x\in L$ let $f_x$ be $\delta$ times the number of its nonneighbours in $C$ and put $u_x=1-f_x$. In particular $u_x=1$ at each tie in $T$. List $L$ in decreasing order of $u_x$, listing ties in $T$ first. For each $h\le K$,
\begin{equation}\label{Early:prefix} \sum_{i=1}^h u_i\le D(1-\delta)+\delta h(h+1)/2 .
\end{equation} Indeed on $C$ and the first $h$ points the number of missing pairs is at least $(r-1)(h-D)$ and at most $\binom h2+\sum_{i=1}^h f_i/\delta$. Also
\begin{equation}\label{Early:minimum} \frac{f_D}{\delta}\ \ge\ \max\left\{0,\left\lceil\frac{H-\binom D2}{D}\right\rceil\right\},
\end{equation} by applying the $r$-set bound to $C$ and the first $D$ points.

For $B\ge c$ define
\[ A_B=\sum_{i\in C}\delta\|z_i\|^2+ \frac{\|\sum_{i\in C}\delta z_i\|^2}{B-c}.
\] For any $0<p\le B$ and $f_x>0$,
\begin{equation}\label{Early:mean} \|z_x\|^2+A_B/p\ge \frac{1}{1+p(1/f_x-1/B)} .
\end{equation} In fact if $v$ is the mean of the vectors on the missed subset of $C$, and $U$ the sum of their squared deviations with weights $\delta$, then
\[ A_B\ge U+\frac{\|v\|^2}{1/f_x-1/B}.
\] To see this, the missed points contribute $U+f_x\|v\|^2$ to the diagonal part. Weighted Cauchy--Schwarz on the other points and the last term gives at least $f_x^2\|v\|^2/(B-f_x)$ more. When $f_x=B$ the mean vanishes. Average the squared edge constraints over the missed points, obtaining $1\le\|z_x+v\|^2+U/f_x$. Cauchy--Schwarz and $p\le B$ give \eqref{Early:mean}.

For $x\in L$, write $s_x$ for an allocation of the clique cost, with $\sum_x s_x\le1$ and $s_x\ge\delta/B$ at the points using \eqref{Early:mean}. Taking $p=\delta/s_x$ bounds the loss $1-\|z_x\|^2-s_x A_B/\delta$ by
\begin{equation}\label{Early:loss} \min\{P,\rho_x(p,B)\},\qquad P=.7501,\qquad \rho_x(p,B)=\frac{p(1/f_x-1/B)}{1+p(1/f_x-1/B)} .
\end{equation} The first bound follows from the threshold $\eta$, and applies alone at $f_x=0$. The gain $Q/\delta-Z$ is bounded below by $D$ less the sum of these losses when $Q$ covers the indicated costs.

\paragraph{Large $D$.} We may assume $Q/\delta< Z+1$. Since $Q/\delta\ge(1-P)K$, we have $k<.131$ and $D\delta<.099$. Using only the diagonal part of the cost in \eqref{Early:mean} amounts to $B=\infty$. Take $p=k$ for every point. The loss is bounded by
\[ \min\{P,k/(f_x+k)\}\le (k+P u_x)/(1+k)
\] using the chord from $f_x=k(1-P)/P$ to $f_x=1$ and then the cap $P$. By \eqref{Early:prefix} the gain is at least
\[ \frac{(1-P)D-\delta\big((1+P/2)Z^2+(1+P)ZD +(P/2)D^2+(P/2)K\big)}{1+k}.
\] For $D\ge16$ this exceeds $.90$ by $Z\delta\le.03163$, $Z^2\delta\le1$, $D\delta<.099$ and $k<.131$.

\subsection{The case $D=1$}

Here $C$ has $r-1$ points, so $T$ is empty and $B=b_*=1-\delta$ is admissible. Write $x=u_1$, $S=1+Z(Z+3)\delta/2$. By \eqref{Early:prefix} and \eqref{Early:minimum},
\[ x\le 1-H\delta,\qquad u_2\le\min(x,1+2\delta-x),\qquad \sum_{i\le K}u_i\le S .
\] Use $1/f_i-1/B\le u_i/(1-u_i)$. Set
\[ R=1-K\delta/B,\qquad A_1=\delta x/(1-x),\qquad A_2=\frac{Z\delta(S-x)}{\max(1-x,x-2\delta)} .
\] Reserve $\delta/B$ of the clique cost for each point. Of the remaining $R$, give $h$ to the last $Z$ points in equal shares and $R-h$ to the first. The sum of losses is at most
\[ \frac{A_1}{R-h+A_1}+\frac{A_2}{h}.
\] The minimum over $0\le h\le R$ is
\begin{equation}\label{Early:two} \frac{(\sqrt{A_1}+\sqrt{A_2})^2}{R+A_1}.
\end{equation} This follows by taking $h=(R+A_1)\sqrt{A_2}/(\sqrt{A_1}+\sqrt{A_2})$, which is at most $R$ since $A_1A_2\le R^2$ by the bounds below. Zero terms are treated by continuity.

We have $R\ge.967$, $S\le1.5475$, $Z\delta\le.03163$. For $x\le.967$ use each interval $[l,v]$ between successive entries in $(0,.5,.65,.85,.94,.96,.967)$. Bound
\[ A_1\le \frac{.001v}{1-v},\qquad A_2\le .03163\min\left(\frac{1.5475-v}{1-v}, \frac{1.5475-l}{l-.002}\right),
\] omitting the second quotient for $l=0$. These use monotonicity of the two fractions, in opposite directions. The bounds in \eqref{Early:two} give a value below $.10$ on all six intervals. The expression increases with $A_1$ when $\sqrt{A_1 A_2}<R$, as follows by differentiation.

For $x>.967$ and $H\ge3$, take $J=\max(Z,3)$, or $J=\max(Z,13)$ when $H\ge13$. If $H=2$ then $Z\le2$. For these last cases the range $.967<x\le.995$ gives $A_1\le .199$, $A_2\le .00008$, hence a bound below $.18$ using $R\ge.9969$. Above $.995$ we have $A_1\le.5$, $A_2\le.000021$, and \eqref{Early:two} is below $.34$.

For $J\ge3$ set $d_0=\min(.001,1/J^2)$, so $\delta\le d_0$ unless $J>Z$ and $J>31$, which cannot occur here. We use
\[ A_1\le1/J,\quad A_2\le \frac{Jd_0}{.965}\left(.033+\frac{J(J+3)d_0}{2}\right), \qquad R\ge1-(J+1)d_0/.999.
\] For $J\ge32$ the bounds only improve with $J$. At $3\le J\le32$ they give a loss below $.261$ and for $13\le J\le32$ below $.10$. Subsection~6 gives the arithmetic details.

\subsection{Ties and the cases $2\le D\le15$}

Use $B=1.04$ and write $t=|T|\le D-1$. Cauchy--Schwarz gives
\[ Q\ \ge\ A_B+\sum_{x\in L\setminus T}\delta\|z_x\|^2+ \frac{.04}{.04+t\delta}\sum_{x\in T}\delta\|z_x\|^2.
\] Indeed, when $t>0$ put $v=\sum_T\delta t_i^2$. Use the fraction $t\delta/(.04+t\delta)$ of the diagonal cost on $T$ together with the last term of $Q$. The denominators for the two squared sums add to
\[ \frac{.04+t\delta}{t\delta}\,v+b_*-c-v\le B-c.
\] The case without ties follows from $B\ge b_*$. Consequently ties can be counted with loss $P$ each together with a total surcharge of at most $.25 t^2\delta/(.04+t\delta)$.

Give the $D$th point a share $h+(1-h)/K$ of $A_B$ and each other point $(1-h)/K$, where $h\in\{0,.4,.9\}$. The $D$th point is not a tie. Put
\[ p=\frac{K\delta}{1-h},\qquad \mu=f_D,\qquad s=\delta K(K+1)/2 .
\] Since $K\delta\le.04663$, all the resulting values of $\delta/s_x$ are at most $.467<B$. In the prices of \eqref{Early:loss}, using $1/f_x-1/B\le u_x/(1-u_x)+.04$ costs at most $.04pK$ in total over the prices computed with $u_x/(1-u_x)$ alone.

For the first $D-1$ points we may therefore use the cap $P$ and the linear bound $P'u_x$, where $P'=P+(1-P)p$. Indeed
\[ \min\{P,pu/(1-u+pu)\}\le P'u\qquad(0\le u\le1)
\] by considering the crossing $u=P/P'$. This also covers the cap on the ties, for which $u_x=1$. On the tail after the $D$th point, \eqref{Early:prefix} and the ordering give
\[ u_x\le U=\min\{1-\mu,D\mu+\delta(D+1)(D+2)/2\}, \qquad \theta=\min\left(P',\frac{p}{1-U+pU}\right).
\] Thus the tail has the better linear bound $\theta u_x$. For each of the first $D-1$ points, the excess over this linear bound is at most $P(1-\theta/P')$.

For the $D$th point define
\[ g=h+(1-h)/K,\qquad M=\max\left(0,\left\lceil\frac{H-\binom D2}{D}\right\rceil\right).
\] By \eqref{Early:minimum}, the price is at most $\min(P,(1-\mu)/(1-\mu+g\max(M,\mu/\delta)))$. We conclude, writing $t'=D-1$, that the sum of losses including all surcharges is at most
\begin{align} & t'P+\frac{.25(t')^2\delta}{.04+t'\delta}+.04pK +\min\left(P,\frac{1-\mu}{1-\mu+g\max(M,\mu/\delta)}\right) \notag\\ &\hspace{30mm}+\theta\left(s+\mu+t'(1-P/P')\right). \label{Early:all}
\end{align} Indeed we used $\sum_{i\ne D} u_i\le D+s-(1-\mu)$ in adding up the linear bounds.

Use $J=\max(Z,2)$, or $J=\max(Z,13)$ for the stronger conclusion. It suffices to check \eqref{Early:all} at $Z=J$, $H=J$ and $\delta=\min(.001,1/J^2)$. For fixed $\mu,h,D$, replacing $Z$ by $J$ increases $K$, weakens $g$ and increases $p,s$. Lowering $H$ does not increase $M$. Increasing $\delta$ can only increase the bound. For $J\ge32$ the bound with the indicated substitutions decreases with $J$. Indeed $p,Kp,s$ and $\delta$ decrease there, $gM$ is nondecreasing when the ceiling in $M$ is omitted, and $g/\delta$ increases. To avoid any issue with the ceiling, for $J\ge32$ use $(J-\binom D2)_+/D$ in place of $M$, also at $32$.

For each $D,J$ use the five intervals $[l,v]$ with endpoints $0,.02,.1,.2,.4,1$. In \eqref{Early:all} use $\mu=l$ for the price of the $D$th point and $\mu=v$ in the last parenthesis. Use $U=\min(1-l,Dv+\delta(D+1)(D+2)/2)$ for $\theta$. Subsection~6 shows that some $h$ gives loss below $D-.66$, or $D-.90$ if $J\ge13$. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\subsection{Simultaneous elimination of three near cliques}

Return to the starting graph $G$ in Subsection~1. Let $B_G$ denote closed adjacency. Write $w_i$ for weights, $\ell_i$ for lengths and $b$ for the independence cap. Put
\[ D_{\rm cur}=r(\sum w_i-b),\qquad T_{\rm cur}=\sum w_i(\ell_i-1),\qquad A_{\rm cur}=w^\top B_G w-2\sum w_i+b.
\] Initially $w_i=\delta$, $\ell_i=1$ and $b=a$. Assume
\begin{equation}\label{Early:pal} \alpha(G)\le b,\qquad z^\top B_G z\le(1-\delta)\sum_i z_i^2/w_i +\delta(\ell^\top z)^2\qquad (z\ge0).
\end{equation} Call a point $y$ low if $Z_y=|N[y]|-r\le14$.

\begin{thm}\label{Early:firststep} Assume $a\ge r/13$, $a(H+1)\ge r$, and each low $y$ has an $r$-set $U_y\subseteq N[y]$ with at most $13$ missing pairs. Then $a<r$ and there is an elimination lowering $b$ by three and preserving \eqref{Early:pal}, with $A_{\rm cur}$ nonincreasing, $D_{\rm cur}\ge2.43$ and $T_{\rm cur}\le .0435$.
\end{thm}

\paragraph{Choice of rows.} Every outsider sees at most $14$ points in $U_y$ by the subset bound on missing pairs. In particular $y\in U_y$ and sees every other point there.

Two distinct such sets $U,V$ meet in at most one point. In fact if $s=|U\cap V|$, a point of $U\setminus V$ sees at least $s-13$ of $V$, so $s\le27$. The number of edges between the two exclusive parts is at most
\[ \binom{2r-s}{2}-(r-1)(r-s)-2\binom r2+\binom s2+26 =r(1-s)+s(s-1)+26 .
\] This is negative for $2\le s\le27$.

From $A\le1-\delta+\delta^2$ we have $\sum_y Z_y=2e(G)-(r-1)|G|\le r^2+1$. If $a=r$, every $Z_y=1$ and $G$ is $r$-regular. All points are low. In this case two distinct rows cannot even share one point, as such a point would have degree at least $2(r-14)>r$. The rows would therefore partition $r^2+1$ points into $r$-sets, which is impossible. Thus $a<r$ and $H\ge1$.

As $Z_y\ge1$ and $a\ge r/13$, the sum bound gives at least $(ar+1)/7$ low points. Assign each to one of its sets $U_y$. There are at most $a+2$ distinct sets, by counting their disjoint internal edges:
\[ \frac{2e(G)}{r(r-1)-26}\le \frac{(r-1)(ar+1)+r^2+1}{r(r-1)-26}<a+2 .
\] Thus at least three sets have more than $84$ low points assigned to each, since $2r+84(a+2)<(ar+1)/7$ for $a\ge r/13$, $r\ge1000$. Fix three such sets $U_1,U_2,U_3$, put $U=\bigcup_i U_i$ and $s=3r-|U|$.

If $s=0$, designate one missing pair in each row $U_i$. If $s=1$, designate just one missing pair in the row disjoint from both other rows. These pairs exist since $H\ge1$. If $s\ge2$, designate none. Write $j$ for the number of designated pairs, so $s+j/2\ge1.5$. Choose centres $y_i$ among the assigned points sequentially. Require that they avoid and miss the designated pairs in other rows, and miss each earlier centre. For the first condition each of at most four endpoints forbids at most $14$ choices. For the second, an earlier centre in the present row could cause trouble, so at every step also exclude the at most two points common to other rows. When $s=0$ there are no such points and at most $6(14)=84$ forbidden points. When $s>0$ there are at most two designated endpoints total and at most $2+4(14)<84$ exclusions. The resulting centres are independent.

Put $Y=\bigcup_i N[y_i]$ and $F=Y\setminus U$. For $x\in F$ let $I_x$ consist of the rows whose centres it sees. Write $m_i=|\{x\in F:i\in I_x\}|$. As $U_i\subseteq N[y_i]$, each $m_i\le14$ and $|F|\le42$.

\paragraph{Packets.} Remove $Y$, lower the cap by three and introduce the following vertices, called packets. Their lengths are their numbers of points. Each designated pair is a rigid packet of weight $\delta/2$. For each $x\in F$ use flexible packets consisting of $x$ as primary together with one secondary in each row of $I_x$. In row $i$ exclude from the secondary pool the endpoints of all its missing pairs, all shared points and the neighbours of the other centres. Also exclude the neighbours of $x$. Use all tuples whose secondary points are pairwise nonadjacent, giving each tuple its probability $\pi_e$ under the uniform distribution on those tuples. All packets are independent in the original graph.

The pooled points in any one row, over all $x$, form a clique. Before enforcing pairwise nonadjacency the row list has size at least $r-26-2-28-14=r-70$. Each chosen point elsewhere forbids at most $14$ more, so tuples exist by greedy selection. Conditional on the choices in the other rows, the distribution is uniform on at least $r-98$ points. In particular the marginal probability of any point is at most $1/(r-98)$.

An old point outside $Y$ conflicts with a packet if it sees any point of the packet. Two packets conflict if their points agree or see each other, ignoring only comparisons between two flexible secondaries in the same row. Keep old adjacencies on the remaining old points. An independent set in this graph expands to an independent set three larger in the original graph. Take every primary and both points of each selected rigid pair. In each row without a selected rigid pair, take a secondary of any selected flexible packet using that row, if there is one. Otherwise take its centre. Each used centre avoids the selected points by construction. Comparisons ignored in defining conflicts occur only among points of which at most one is taken. This proves the new independence cap.

\paragraph{Weights and transfer.} Put
\[ \xi=\frac{r}{r-98}-1,\qquad u_e=\frac{\delta\pi_e}{1+\xi\delta\sum_{i\in I_x}m_i} \quad(e\text{ a flexible packet with primary }x).
\] For nonnegative test weights $v_e$ on packets, lift the test to $Y$ by summing weights at each point in the packets. Retain the test on old points. The length sum is unchanged. Let $h_i$ be the vector of flexible secondary loads in row $i$. From the lifted closed adjacency form we may subtract $\sum_i(\sum h_i)^2$, since the secondary pools are cliques and every required comparison, including each diagonal, is still counted.

The rigid packets have distinct points disjoint from all flexible packets and pay for their own diagonal terms. At primary $x$ write $a_x=\sum_{e\ni x}v_e$, $Q_x=\sum_{e\ni x}v_e^2/\pi_e$ so that $a_x^2\le Q_x$. In a row $i\in I_x$ the part $h_{xi}$ of the vector $h_i$ arising from primary $x$ satisfies $\|h_{xi}\|^2\le Q_x/(r-98)$ by Cauchy--Schwarz and the marginal bound. On a row the form $r\|h\|^2-(\sum h)^2$ is positive semidefinite. Apply Cauchy--Schwarz in it to the $m_i$ contributing vectors to get
\begin{align*} r\sum_x a_x^2+\sum_i\left(r\|h_i\|^2-\frac{(\sum h_i)^2}{1-\delta}\right) &\le \sum_x\left[r a_x^2+ \sum_{i\in I_x}m_i\big((1+\xi)Q_x-a_x^2\big)\right]\\ &\le \sum_x\left(r+\xi\sum_{i\in I_x}m_i\right)Q_x.
\end{align*} Here $\sum_{i\in I_x}m_i\le42<r$. The last expression is precisely $\sum v_e^2/u_e$ over flexible packets. This proves \eqref{Early:pal} after applying it to the lifted test.

\paragraph{Gain and energy.} Every old point of $Y$ has total packet load at most $\delta$. This holds at the primary and rigid points by construction and at a secondary point by $m_i\delta/(r-98)\le\delta$. The new packet weight $q$ is at most $43.5\delta$, and
\[ q/\delta\ge |F|+j/2-\xi\delta\sum_i m_i^2 \ge |F|+j/2-.064.
\] Thus $T_{\rm cur}\le\delta(\sum_i m_i+j/2)\le.0435$. The gain in $D_{\rm cur}$ is $g=q/\delta-|F|+s\ge1.436$. The old internal form on $Y$ is at least $3-81\delta^2$ by counting the three row forms, deducting at most three repeated diagonal terms. The external cross term cannot increase by the load bound. As the new internal form is at most $q^2$,
\[ A_{\rm old}-A_{\rm new}\ge 2g\delta-81\delta^2-q^2>0 .
\] This completes the proof of Theorem~\ref{Early:firststep}.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\subsection{Details of the rational estimates} To compare the bound in \eqref{Early:two} with $L$, form $u=L(R+a)-a-b$ and test $ab<R^2$, $u>0$ and $u^2>4ab$. This avoids rounding any square roots. For consecutive $x,y$ in $(0,.5,.65,.85,.94,.96,.967)$ use
\[ a=\frac{y}{1000(1-y)},\quad b=.03163\min\left\{\frac{1.5475-y}{1-y},\frac{1.5475-x}{x-.002}\right\}, \quad R=.967,\quad L=.10,
\] omitting the second entry of the minimum at $x=0$. For $3\le J\le32$ use $d=\min(.001,J^{-2})$ and
\[ a=1/J,\qquad b=Jd(.033+J(J+3)d/2)/.965,\qquad R=1-(J+1)d/.999,
\] with $L=.1$ if $J\ge13$ and $.261$ otherwise. The two remaining quadruples $(a,b,R,L)$ are $(.199,.00008,.9969,.18)$ and $(.5,.000021,.9969,.34)$. All three tests hold in each case.

For \eqref{Early:all} take $2\le D\le15$, $2\le J\le32$ and each of the five intervals $[l,v]$ of Subsection~4. Set $t'=D-1$, $K=J+D$, $d=\min(.001,J^{-2})$, $s=dK(K+1)/2$, $P=.7501$, $U=\min(1-l,Dv+d(D+1)(D+2)/2)$. For $h\in\{0,.4,.9\}$ put
\[ p=Kd/(1-h),\quad g=h+(1-h)/K,\quad B=P+(1-P)p,\quad \theta=\min(B,p/(1-U+pU)).
\] Write $M=\lceil(J-\binom D2)_+/D\rceil$, omitting the ceiling at $J=32$. Substituting these rational numbers in
\[ t'P+\frac{(t')^2 d}{4(.04+t'd)}+\frac{pK}{25} +\min\left(P,\frac{1-l}{1-l+g\max(M,l/d)}\right) +\theta(s+v+t'(1-P/B))
\] and taking the least of the three values gives a number strictly below $D-.90$ for $J\ge13$ and $D-.66$ otherwise in all $2170$ cases.

\section{A potential for weighted neighbourhood elimination}\label{sec:PotentialB}
For $180\le r\le1000$ we use the semidefinite construction in \hyperref[sec:SDP]{\S\ref*{sec:SDP}.3} with a potential that depends on the remaining energy and length.

\subsection{Hypotheses and conclusion} Let $\delta=1/r$ and $\sigma=1-\delta$. Use positive weights $w_i$, lengths $\ell_i\ge1$, a positive integer $b$, and the closed adjacency matrix $B$ of a finite graph. Assume
\begin{equation}\label{PotentialB:pal} \alpha\le b,\qquad v^\top Bv\le \sigma\sum_i v_i^2/w_i+\delta(\ell^\top v)^2 \qquad(v\ge0).
\end{equation} Put
\[ m=\sum_i w_i,\quad D=(m-b)/\delta,\quad T=\sum_iw_i(\ell_i-1), \quad A=w^\top Bw-2m+b .
\] In particular $A\ge(m-b)^2/b$ by the independence bound as in \hyperref[sec:SDP]{\S\ref*{sec:SDP}.1}.

\begin{thm}\label{PotentialB:main} Suppose $180\le r\le1000$, $D\le2.1$, $A\le1$ and $A+1.7T\le1.068$. Then
\begin{equation}\label{PotentialB:pot} D\le \Phi(A,T):=1.5A+.365A^2+(2.78+.755 A)T\le 2.0064 .
\end{equation}
\end{thm}

The last inequality follows by substituting $T=(1.068-A)/1.7$ and checking that the resulting quadratic increases for $0\le A\le1$. If $A+1.7T\le1$, the same argument gives $\Phi(A,T)\le1.865$. The mixed term of the potential will pay more for the elimination of a long vertex while $A$ is large.

\subsection{Elimination and the decrease in $A$}

Suppose the first inequality of \eqref{PotentialB:pot} fails and choose a counterexample with least $b$. Then $D>0$. For $b=1$ the graph is a clique, so $v=w$ in \eqref{PotentialB:pal} gives $\sigma m(m-1)\le\delta (2m+T)T$. Thus $D\le(2+.629)T/\sigma\le2.78T$, impossible. Take $b\ge2$ and a closed neighbourhood $Y$ of minimum mass $1+z$. For $z>0$ we have
\[ bz\le A+2.1\delta,\quad z\le\delta(b+.47),\quad z^2/\delta\le A+.05,\qquad z\le.0764.
\] Indeed $m(1+z)\le w^\top Bw$ gives the first inequality, and \eqref{PotentialB:pal} gives $z\le\delta(m-1+2T+T^2/m)\le\delta(b+.47)$. Now $z^2/\delta\le A+2.1\delta+.47z$, giving the other bounds.

Delete $Y$, lower $b$ by one and introduce weighted missing pairs as in Subsections~2 and 3 of \hyperref[sec:SDP]{\S\ref*{sec:SDP}}. For $z\le0$ introduce none. Write $q$ for the new mass, $p_i$ for the endpoint loads, $J$ for the internal closed adjacency form on the new vertices with their new weights, and $\Delta=\sum_{i\in Y}(w_i-p_i)(\ell_i-1)$. We have \eqref{PotentialB:pal} again, $p_i\le w_i$ and, before scaling,
\begin{equation}\label{PotentialB:changes} D'=D+(q-z)/\delta,\qquad T'=T+q-\Delta.
\end{equation} For $z\le0$, $A'\le A-z^2$. If $D'>2.1$, scale the weights down to $D'=2.1$, preserving \eqref{PotentialB:pal} and increasing neither $A'$ nor $T'$. In this case $D'>\Phi(A',T')$ after the step, a contradiction by minimality, and the same holds without scaling. Hence $z>0$.

Apply the semidefinite construction with $\beta=\gamma\delta$, $\gamma=2.75$, $\theta=1/2$. It works unchanged with $.0764$ in place of $.032$. If $q>z$, thin the new vertices proportionately to $q=z$ and recompute $p_i,\Delta$. No further scaling will be needed. Let $M$ denote the nonedge matrix on $Y$, diagonal zero. Keeping $J$ in the calculation of the change in $A$ gives
\[ A-A'\ge 2q+z^2-J+(w-p)^\top M(w-p)-p^\top Mp.
\] Here $p^\top Mp+J\le4q^2$. Indeed of the four ordered comparisons between endpoints of two pairs at least one must be a contact if the pairs conflict, including a pair compared with itself. For pairs both having flexible secondaries in the same clique, at least one comparison is always a contact and if the pairs conflict a second comparison must be a contact. Thus if $j$ is the total mass of pairs with flexible secondaries in that clique,
\begin{equation}\label{PotentialB:drop} A-A'\ge 2q+z^2-4q^2+j^2\ge 2q-3q^2\ge1.7q.
\end{equation} In particular $A'\le1$ and $A'+1.7T'\le1.068$.

\subsection{The dual estimate}

Let $R=(z-q-\beta\Delta)_+$. We claim that one of the two choices
\[ (\eta,C_0)=(2.36,.38),\quad (3,.25)
\] gives both $A-A'\ge 2q-\eta q^2$ and
\begin{equation}\label{PotentialB:goal} R\le z\delta\left(C_0 z^2/\delta+1.35 z+.535\gamma T+.005\right).
\end{equation} This is clear with the second choice for $R=0$. Hence suppose $R>0$, so that there was no thinning.

We recall the vector certificate of \hyperref[sec:SDP]{\S\ref*{sec:SDP}}. On $Y$ it gives vectors $g_i$, coefficients $t_i\in[0,1]$, and $\lambda_i=\beta(\ell_i-1)$ such that
\[ \|g_i+g_j\|^2\ge1-\lambda_i-\lambda_j \quad(ij\text{ missing}),\qquad 2\|g_i\|^2+\lambda_i\ge1/2\quad(t_i<1).
\] Write $C=\{i:t_i>0\}$, a clique, and $L=Y\setminus C$. Put $c=w(C)$, $k=w(L)$, $d=1-c=k-z$, $B_*=\max(\sigma,\sum w_it_i,1+z-\sum w_it_i)$ and
\[ E=\sum_C w_i\lambda_i,\quad P=E+\sum_C w_i\|g_i\|^2+ \frac{\|\sum_C w_it_i g_i\|^2}{B_*-\sum_C w_it_i^2}.
\] At zero denominator the numerator vanishes and the last term is taken as zero. We have
\[ P+\sum_{x\in L} w_x(\|g_x\|^2+\lambda_x) \le q+\beta\Delta< z.
\] Hence $P\le z-k/4$, $k\le4z$, all points with $t_i<1$ have total mass at most $4z$ and $B_*\le b_0:=\max(c,\sigma)$. If $k\le1.2z$ choose $(\eta,C_0)=(2.36,.38)$. All missing pairs meeting $C$ have their flexible secondary there. Thus $j\ge(2q-k)_+$ by the load bound on $L$. For $z\ge q$ we have $z^2+(2q-1.2z)_+^2\ge1.64q^2$ by monotonicity, as required in \eqref{PotentialB:drop}. If $k>1.2z$ use $(3,.25)$.

For $x\in L$ write $f$ for the mass of $C$ missed by $x$, $n=c-f$, $\lambda=\lambda_x$, and $r_x=1-\|g_x\|^2-\lambda$. For $0\le\lambda\le1$ we have
\begin{align} r_x&\le\min(1-\lambda,.75-.5\lambda),\label{PotentialB:caps}\\ r_x&\le\frac{\kappa V(1-\lambda)+E}{F+\kappa V} +\frac{P-E}{\kappa}.\label{PotentialB:line}
\end{align} In \eqref{PotentialB:line} take $F=f$, $V=1$ and any $\kappa>0$. Alternatively take $F=f-4P$ when positive, $V=1-F/b_0$, and $0<\kappa\le b_0$. Indeed the centred estimate from \hyperref[sec:SDP]{\S\ref*{sec:SDP}.4} permits any such $\kappa$. To recall its proof, on the missed points with $t_i=1$, of mass $f_0\ge F$, use their mean $v$ and their weighted sum $U$ of squared deviations. Cauchy--Schwarz on the remaining points and the rank term gives $P-E\ge U+\|v\|^2/(1/f_0-1/b_0)$. Average the missing pair inequalities and use
\[ 1-\lambda-E/f_0\le\|g_x+v\|^2+U/f_0 \le(1+\kappa(1/f_0-1/b_0))(\|g_x\|^2+(P-E)/\kappa).
\] Decrease $f_0$ to $F$ after rearrangement. For the first option use all missed points and omit the rank term, formally $b_0=\infty$. If $f=0$ that bound follows from \eqref{PotentialB:caps}.

\subsection{Reducing to four scalar variables}

Apply \eqref{PotentialB:pal} with $v_i=w_i$ on $C$, $v_x=h_xw_x$ on $L$ and zero elsewhere, $0\le h_x\le1$. Write $\tau=(2(1+z)+T)/(\gamma\sigma)$. On the left keep $c^2+2\sum_Lw_x n h_x$. For $S=\sum_Lw_x h_x$, use
\[ \delta(\ell^\top v)^2\le\delta(c+S)^2+ \sigma\tau\left(E+\sum_Lw_x\lambda_x h_x\right),\qquad S^2\le k\sum_Lw_xh_x^2 .
\] Since $\sigma+\delta k\le1$, optimizing each $h_x$ shows that
\begin{equation}\label{PotentialB:test} dc+\tau E\ \ge\ \sum_L w_x\big(\min(c,1)(u-\delta)_+ -\tau\lambda_x/2\big)_+^2, \qquad u=n/c.
\end{equation} Indeed the lower bound for the summand before optimization is $\sigma^{-1}(2(n-\delta c)h_x-h_x^2)-\tau\lambda_x h_x$. Use the positive part inside the square as $h_x$, which is at most one. In the range here $\tau\le1$, since $1.7 T\le1.118-z^2/\delta$ and $\delta\le1/180$.

Write $a=k/z$, $p=P/z$, $e=E/z$ and $B=1-.15(a-1)_+$. By the certificate, $R\le-d-P+\sum_L w_xr_x$. Adding $B$ times the slack in \eqref{PotentialB:test}, then dividing by $z$, reduces \eqref{PotentialB:goal} to the following pointwise estimate for each $x\in L$.
\begin{align} -p+(B\tau-.535z)e+a\left[r_x-B\big(\min(c,1)(u-\delta)_+ -\tau\lambda/2\big)_+^2-.535z\lambda\right] &\le G,\notag\\ G=(a-1)(1-Bc)+C_0z^2+1.35\delta z+.005\delta .\label{PotentialB:four}
\end{align} Here one averages with weights $w_x/k$, using $E+\sum_Lw_x\lambda_x\le\beta T$. For $k=0$ the same argument with no summands works since $d(1-Bc)\ge0$. For $\lambda>1$ the bracket is nonpositive and \eqref{PotentialB:four} holds directly.

For $0<a<1$ it suffices to verify the inequality at $a=1$ with $p\le1$. Indeed, the term outside the bracket is nonpositive, so we need only treat a positive bracket. Replace its factor $a$ by one and discard the nonnegative term $(a-1)(1-Bc)$ on the right. The bounds \eqref{PotentialB:line} can use $c=1$ for this comparison. In the uncentred case $f=c(1-u)\ge1-u$. In the centred case $b_0=c$ and $F\ge c(1-u-4P)$. On dividing numerator and denominator by $c$, the proposed weaker bound follows by decreasing $F/c$ and increasing $\kappa/c$ to $\kappa$ in the fraction, with $E/c$ replaced by $E$. For the last monotonicity, if $E\ge(1-u-4P)(1-\lambda)$ the proposed fraction is already at least $1-\lambda$ and the cap suffices. Otherwise the fraction is increasing in that argument. We use only $\kappa\le\sigma$ in the centred calculation.

\subsection{Exact check of \eqref{PotentialB:four}}

Divide the domain into boxes in $(a,z,p,u)$, with
\[ 1\le a\le4,\qquad 0\le z\le\sqrt{1.05\delta},\qquad 0\le p\le1-a/4,\qquad 0\le u\le1.
\] Allow $p\le1$ when $a=1$. Use $C_0=.38$ for the first interval $[1,1.2]$ and $.25$ for $[1.2,2]$, $[2,3]$, $[3,4]$. Every box uses an interval for $\delta$ supplied by the range of $r$ and the upper bounds
\[ T\le\min\big(.629,(1.118-z^2/\delta)/1.7\big), \qquad e\le\min(p,\gamma\delta T/z).
\] The zero endpoints are harmless because all required points have $z>0$. Use directed integer rounding on the scale $10^{12}$. Lower and upper endpoints below carry subscripts $-$ and $+$.

\paragraph{The lines.} For each box form affine upper bounds in $\lambda$ for
\[ -p+(B\tau-.535z)e+a r_x-G.
\] The first two are \eqref{PotentialB:caps}. For \eqref{PotentialB:line} take $\kappa=k/w$, with $1000w$ drawn from
\[
\begin{gathered}
5,15,35,80,150,300,450,650,800,880,930,970,1000,1040,1150,1350,1700,\\
2000,3000,5000,9000,\quad 16000\cdot 2^i\quad(0\le i\le6).
\end{gathered}
\] With $\rho=kV/(wF+kV)$ and $s=kw/(wF+kV)$ we obtain the line
\[ a\rho(1-\lambda)-G+(w-1)p+(s-w+B\tau-.535z)e .
\] For the centred version require $k_+\le w\sigma_-$ and $F_->0$. Use $k_+$, $F_-$ and $(b_0)_+$ in the definitions of $\rho$ and $s$, with $V=1-F/b_0$. At fixed $b_0$ the denominator $k+(w-k/b_0)F$ is nondecreasing in $F$. For $s$ the dependence on $b_0$ alone would be reversed. Here we first use $(b_0)_+$ as the allowed rank denominator in the proof of \eqref{PotentialB:line}, and then decrease $F$. Rounding $V$ upwards here is equivalent to further increasing the allowed rank denominator to $F_-/(1-V)$, with infinity allowed at $V=1$. For either version, when increasing $k$ in the fraction the numerator and denominator both use that same $k$. After substitution bound the numerator above and the denominator below.

For the last two terms of each line use the maximum of $l p+j e$ over $p_-\le p\le p_+$ and $0\le e\le\min(p,e_+)$. For $l\ge0$ this is $l p_++j_+^{\rm pos} e_+$, where $j_+^{\rm pos}=\max(j,0)$ and $e_+\le p_+$. For $l<0$ start at $p_-$ with $e=\min(p_-,e_+)$ if $j>0$, and $e=0$ otherwise. Add $\max(l+j,0)\max(e_+-p_-,0)$. Use $G\ge (a_--1)^2(.15+B_- z_-)+C_0z_-^2+ 1.35\delta_-z_-+.005\delta_-$.

\paragraph{Testing the lines.} Put $n_0=c_-(u_--\delta_+)_+$. For any $0\le h\le n_0$, subtract from the lines the affine lower bound
\[ a_- B_- h(2n_0-h-\tau_+\lambda)+.535a_-z_-\lambda
\] for the terms still to be subtracted in \eqref{PotentialB:four}. This is valid by the tangent inequality for the square of a positive part. At any trial $\lambda$ use the corresponding tangent, rounded to an integer multiple of $10^{-12}$, then delete every part of the interval $[0,1]$ certified by a nonpositive affine upper bound. It rounds the certified intervals inwards. An uncovered interval after 27 trials causes subdivision of the original four-variable box, cycling coordinates. A depth limit or exhausted integer resolution without success causes explicit failure. No check depends on convergence of an optimization routine.

 All inequality tests use arbitrary-precision integers. The entries are the numbers of certified leaves in the four successive $a$ intervals.
\[
\begin{array}{c|rrrr} r&[1,1.2]&[1.2,2]&[2,3]&[3,4]\\ \hline 180\text{--}230&496042&39779&35510&102961\\ 230\text{--}305&407209&28192&17724&11424\\ 305\text{--}415&376124&22644&12959&4793\\ 415\text{--}550&342070&19933&10363&3431\\ 550\text{--}740&363743&17988&8899&2607\\ 740\text{--}1000&398251&16333&7452&2027
\end{array}
\]

\subsection{The potential closes the induction}

Write $U=\sqrt{(A+.05)/180}$, so $z\le U$, and put
\[ L=C_0(A+.05)+1.35U+.535\gamma T+.005,\qquad H=.22+.705 A+1.51T-\eta U(1.5+.73A+.755T).
\] The following two scalar bounds suffice.
\begin{equation}\label{PotentialB:last} \frac{L}{1-L/180}\le H,\qquad \frac{\gamma}{180}\frac{L}{1-L/180}\le.03 .
\end{equation} Here $L<1.45$ gives the second immediately. For the first the right hand side is affine in $T$ and the left hand side convex. Check $T=0,(1.068-A)/1.7$. We use intervals of width $.001$ in $A$, rounding the square root upwards and checking both choices of $(\eta,C_0)$.

By \eqref{PotentialB:goal} and $z\le q+\beta\Delta+R$,
\[ R/\delta\le zL\le\frac{L}{1-L/180}(q+\beta\Delta) \le Hq+.03\Delta .
\] Set $h=2-\eta q$. Using $A'\le A-hq$ and $T'=T+q-\Delta$ gives
\begin{align*} \Phi(A,T)-\Phi(A',T')&\ge2.78\Delta\\ &\quad+q\left[h(1.5+.365(2A-hq)+.755T) -2.78-.755(A-hq)\right]\\ &\ge2.78\Delta+Hq .
\end{align*} The last step uses $q\le U$ and $.755-.365h\ge0$. Thus $\Phi(A,T)-\Phi(A',T')\ge\gamma\Delta+R/\delta\ge D-D'$. By \eqref{PotentialB:changes} we have $D'\le2.1$, and $D'>\Phi(A',T')$ contradicts the minimality of $b$. This proves Theorem~\ref{PotentialB:main}.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\subsection{A first-step criterion}

Start in the minimizing graph of \hyperref[sec:SDP]{\S\ref*{sec:SDP}.1}, of order $ar+1$ with independence cap $a$. In a minimum closed neighbourhood of size $r+Z$ we have $1\le Z<\sqrt r$. If the zero-length-cost semidefinite construction gives total weight at least $(Z+.865)/r$, a contradiction follows. Indeed thin to $q=(Z+.865)/r$ and put $z=Z/r$. By \eqref{PotentialB:drop},
\[ A'\le1-\delta+\delta^2-2q+4q^2-z^2<1-1.7q
\] since $4q^2-z^2\le(3q+2\delta)q$. But $D'=1.865$ and $T'=q$, contradicting Theorem~\ref{PotentialB:main} since $A'+1.7T'<1$ implies $\Phi(A',T')<1.865$. The theorem can also be applied after several initial deletions.

\section{The first gain for 180 to 999 colours}\label{sec:First180}
Fix $180\le r\le999$. We give two estimates for a vector certificate at the beginning of the elimination argument for Erd\H{o}s problem 617. The estimates use vertex counts, with no factors of $1/r$ in the certificate cost. 

\subsection{The two estimates}

Let $Y$ be a graph of order $r+Z$ containing a centre $y$ adjacent to all its other points. Assume each subset $V$ has at least $(r-1)(|V|-r)$ missing pairs. Let $g_i$ be real Euclidean vectors satisfying
\[ \|g_i+g_j\|\ge1\qquad(ij\text{ missing in }Y).
\] Put $\eta=.4999$,
\[ C=\{y\}\cup\{i:\|g_i\|<\eta\},\qquad T=\{i\ne y:\|g_i\|=\eta\}.
\] Choose $t_i=1$ on $C$, $0\le t_i\le1$ on $T$, and $t_i=0$ elsewhere. In particular the centre is included regardless of its norm. Define
\[ Q=\sum_{i\in Y}\|g_i\|^2+ \frac{\|\sum_{i\in Y} t_i g_i\|^2}{r-1-\sum_{i\in Y}t_i^2}.
\] In our applications $C\cup T$ is a clique of size at most $r-1$. A zero denominator requires the numerator to vanish for finite cost, in which case the fraction is zero.

\begin{thm}\label{First180:main} The following estimates hold.
\begin{enumerate}
\item If $0\le Z\le8$ and every $r$-set in $Y$ has at least three missing pairs, then $Q>Z+.55$.
\item Suppose $Z\ge1$, $Z(Z+2)<r$ and every $r$-set in $Y$ has at least $\max(9,Z)$ missing pairs. Put
\[ a_*=\begin{cases} r& Z=1,\\ \lfloor (r-1)/Z\rfloor&Z\ge2 . \end{cases}
\] Suppose also that any $r$-set in $Y$ whose $h$ missing pairs share a common endpoint satisfies
\begin{equation}\label{First180:star} h\ge r-\binom{a_*+1}2,\qquad 2a_*+\binom h2\ge r .
\end{equation} Then $Q>Z+.865$.
\end{enumerate}
\end{thm}

\paragraph{Use of the centre.} In the fixed point construction of the semidefinite elimination argument take the centre coordinate of the map identically one, using threshold $2\eta^2$ at all other points. The clique condition still holds because no missing pair contains the centre. If the replacement mass is at most $(Z+.865)/r$, the diagonal terms in the certificate bound imply that the points with $t_i<1$ have total weight at most $(Z+.865)/(r\eta^2)<1-1/r$ in either case. The clique has at most $r-1$ points, so the normalizing denominator parameter in that argument is $1-1/r$. Multiplying the certificate bound by $r$ gives exactly the cost $Q$ as a lower bound on $r$ times the replacement mass.

\subsection{Why the stronger hypotheses hold}

Consider a colouring in which every $r+1$ points see all $r$ colours. Let $G$ be the minimizing induced graph in one colour from the elimination argument. Thus $n=ar+1$ with $2\le a\le r$, $\alpha(G)\le a$, and
\[ A=r^{-2}(2e(G)+n)-2n/r+a\le 1-1/r+1/r^2.
\] The parameter $a$ is minimal under these conditions, the minimum degree is $r+Z-1$ with $Z\ge1$, and $Y$ is a minimum closed neighbourhood. In every subset $V$ each other colour needs at least $|V|-r$ edges, giving the missing-pair hypothesis.

From $A$ and the minimum degree,
\[ (ar+1)Z\le r^2+1 .
\] Thus $a\le a_*$ and $aZ<r$ when $Z\ge2$. Each other colour on the $ar+1$ points needs at least $r\binom a2+a$ edges by Tur\'an's theorem. Subtracting these bounds from the total edge count gives
\[ 0\le 2e(G)-(r+Z-1)n \le ar(a-Z-1)+2a-r+1-Z.
\] For $Z\ge2$ we have $a<r/2$, whence $Z\le a-2$. Thus $Z(Z+2)<r$ in all cases, and $Z\le30$.

Fix any $r$-set $U$ with $h$ missing pairs. There must be an independent $a$-set $I$ in $G$ outside $U$. Otherwise deletion of $U$ lowers the cap by one and cannot increase $A$, since at least $\binom r2$ edges disappear by minimum degree. This contradicts minimality. Every point of $U$ sees at least one point of $I$. Each point of $I$ sees at most $h+1$ points of $U$ by the missing-pair bound on $r+1$ points. Hence $a(h+1)\ge r$ and $h\ge Z$ when $Z\ge2$. The missing-pair bound on $U\cup I$ gives
\[ r\le e_G(U,I)\le h+a+\binom a2.
\]

Suppose the $h$ missing pairs share a common endpoint $x$. For each $v\in I$ let $P_v$ be the set of colours other than the colour of $G$ absent on edges from $v$ to $U$. These colours must all occur inside $U$, so their union has size at most $h$. For distinct $v,w\in I$, any colour in $P_v\cap P_w$ must appear on $vw$, by applying the colouring hypothesis to $(U\setminus\{x\})\cup\{v,w\}$. Hence $|P_v\cap P_w|\le1$, so each pair of colours occurs together in at most one $P_v$. Consequently
\[ r\le e_G(U,I)\le \sum_{v\in I}(1+|P_v|) \le 2a+\sum_{v\in I}\binom{|P_v|}2\le 2a+\binom h2 .
\] This proves \eqref{First180:star}. The second estimate of Theorem~\ref{First180:main} therefore applies if each $r$-set in $Y$ has at least nine missing pairs.

\subsection{Sharing the cost of a clique}

We prove both estimates together. Denote the required gain by $G_0$ and the local lower bound on missing pairs by $H$, respectively $(.55,3)$ or $(.865,\max(9,Z))$. Write
\[ D=r-|C|,\quad L=Y\setminus C,\quad K=|L|=D+Z,\quad t=|T|.
\] The triangle inequality shows that $C\cup T$ is a clique, hence $D\ge1$ and $t\le D-1$. Put $P=.7501$. Each point of $L$ has squared norm at least $1-P$, so $D\ge3Z+4$ gives $Q-Z\ge (1-P)(4Z+4)-Z>.865$ since $Z\le30$. We may assume $D\le3Z+3$.

List the points of $L$ by increasing number $m_i$ of points missed in $C$, with $T$ first. Every tie sees all of $C$. For $t\le h\le K$ the missing-pair bound applied to $C$ together with the first $h$ points gives
\begin{equation}\label{First180:prefix} \sum_{i\le h}m_i\ge(r-1)(h-D)-\binom h2+\binom t2,
\end{equation} and on taking $h=D$ we also have
\begin{equation}\label{First180:threshold} m_D\ge M=\max\left(0, \left\lceil\frac{H-\binom D2+\binom t2}{D-t}\right\rceil\right).
\end{equation}

Set $B=r-1+2t$, $c=|C|$, and
\[ A_C=\sum_C\|g_i\|^2+ \frac{\|\sum_C g_i\|^2}{B-c}.
\] Cauchy--Schwarz gives
\begin{equation}\label{First180:pay} Q\ge A_C+\sum_{i\in L}\|g_i\|^2-t/12.
\end{equation} Indeed, use a third of the tie cost $\sum_T\|g_i\|^2$ and the rank term of $Q$ to pay for the rank term of $A_C$. The available denominators sum to $3\sum_T t_i^2+r-1-c-\sum_T t_i^2\le B-c$. The tie cost used is at most $t/12$.

For any $i\in L$ with $m_i>0$ and $0<p\le B$,
\begin{equation}\label{First180:sharing} \|g_i\|^2+A_C/p\ge \frac{1}{1+p(1/m_i-1/B)} .
\end{equation} In fact let $v$ be the mean of the $m_i$ missed vectors in $C$, and $U$ their sum of squared deviations from $v$. By Cauchy--Schwarz on the other points of $C$ and the rank term,
\[ A_C\ge U+m_i\|v\|^2+\frac{m_i^2\|v\|^2}{B-m_i} =U+\frac{\|v\|^2}{1/m_i-1/B}.
\] Here $m_i\le c-1<B$ since the centre is never missed. Averaging the squared vector constraints gives $1\le\|g_i+v\|^2+U/m_i$. Cauchy--Schwarz and $p\le B$ yield \eqref{First180:sharing}. Thus by allocating a share $s_i=1/p$ of $A_C$, the loss from one at point $i$ is at most
\begin{equation}\label{First180:price} 1-\|g_i\|^2-s_i A_C \le \min\left(P,\frac{1/m_i-1/B}{s_i+1/m_i-1/B}\right).
\end{equation} The bound $P$ alone is available with zero share or when $m_i=0$. Whenever the shares sum to at most one, \eqref{First180:pay} shows that $Q-Z$ is at least $D-t/12$ less the sum of these losses.

\subsection{One point short of a full clique}

Suppose $D=1$, so $t=0$, $B=r-1$ and $K=Z+1$. Put $m=m_1$. The $r$-set consisting of $C$ and the first point of $L$ has exactly $m\ge H$ missing pairs, all at that point. In the second estimate we therefore have \eqref{First180:star} with $h=m$.

For $i\ge2$ put $u_i=1-m_i/B$. These numbers are nonincreasing. By \eqref{First180:prefix} for $h=2$ and by $m_2\ge m$,
\[ u_i\le \min\left(1-\frac mB,\frac{m+1}B\right) \le \frac{B+1}{2B}<.51 .
\] For $Z>0$ their average is at most
\[ U=\min\left\{1-\frac mB,\quad \frac{m/s+(s+1)/2}{B}\quad (s=Z\text{ or }s=\min(6,Z))\right\}.
\] Indeed apply \eqref{First180:prefix} to the first $s+1$ points and use the ordering. When $Z=0$ set $U=0$.

Write $f(u)=\sqrt{u/(1-u)}$. If $U\le.14$ the average of $f(u_i)$ is at most $f(U)$. For $U>0$ its tangent at $U$ lies above $f$ on $[0,.51]$. Indeed $f$ is concave up to $.25$ and convex thereafter. It suffices to check that the tangent lies above $f$ at $.51$. Its value there decreases with $U$ on $(0,.14]$, and $f(.14)+.37 f'(.14)>1.023>f(.51)$, by squaring. If $U>.14$ the average is at most $\sqrt{U/.49}$ by Cauchy--Schwarz. Put
\[ d=\frac1m-\frac1B,\qquad v=\frac{Z^2}{B} \begin{cases} U/(1-U)&U\le.14,\\ U/.49&U>.14. \end{cases}
\] We have shown that $S=\sum_{i\in L}\sqrt{1/m_i-1/B}$ satisfies $S\le\sqrt d+\sqrt v$.

The integer check described below verifies
\begin{equation}\label{First180:check1} (\sqrt d+\sqrt v)^2< \min\left(\tfrac12,\frac{1-G_0}{1-2d/3}\right)
\end{equation} over the indicated ranges of $r,Z,m$. Take the share $s_i=\sqrt{1/m_i-1/B}/S$ at each point. Each is at least $1/B$ since $m_i\le B-1$ and $S<1$. In \eqref{First180:price} each loss is at most $S\sqrt{1/m_i-1/B}$. At the first point the actual bound has denominator $1+S\sqrt d$, saving $S^2d/(1+S\sqrt d)$. Since $d\le1/3$ and $S^2<1/2$, the total loss is at most $S^2(1-2d/3)<1-G_0$. This proves the result when $D=1$.

\subsection{Two or more points short}

Suppose $D\ge2$. Use the cap $P$ on the first $D-1$ points, give the $D$th point a share $s\in\{0,.2,.5,.7,.8\}$, and divide the rest equally among the last $Z$ points if $Z>0$. Write $B_0=\max(180,Z(Z+2)+1)-1+2t\le B$. Enclose $m_D/B$ in one of the twenty intervals $[l,u]=[i/20,(i+1)/20]$. The price for the $D$th point is at most
\[ P_D=\min\left(P,\ \frac1{1+sM},\ \frac{1-l}{1-l+s l B_0}\right)
\] by \eqref{First180:price} and \eqref{First180:threshold}. When $s>0$ the condition $s\ge1/B$ holds.

For a tail point $j>D$ put $u_j=1-m_j/B$. Define
\begin{align*} C_0&=\binom{D+1}2-\binom t2+2t,\quad V_0=\binom K2-\binom t2+2tZ,\\ X&=\max\left(l,\frac{1-C_0/B_0}{D+1-t}, 1-C_0/B_0-(D-t)u\right),\\ N&=\min\left(Z(1-l),(D-t)u+V_0/B_0\right).
\end{align*} Then $m_j/B\ge X$ and $\sum_{j>D}u_j\le N$. For the first claim use \eqref{First180:prefix} with $h=D+1$. Its left side is at most both $(D+1-t)m_{D+1}$ and $m_{D+1}+(D-t)m_D$. For the second use \eqref{First180:prefix} with $h=K$. The stated bounds also use the ordering.

Put $p=Z/(1-s)\le B_0$ and, for $Z>0$,
\[ \theta=\min\left(P+(1-P)p/B_0,\ \frac{p}{B_0 X+p(1-X)}\right).
\] The price in \eqref{First180:price} is at most $\theta u_j$. Indeed it is bounded by $\min(P,p u_j/(B_0(1-u_j)+p u_j))$. The ratio to $u_j$ is at most $P+(1-P)p/B_0$ by considering where the two bounds cross. The second bound on the ratio follows from $1-u_j\ge X$. When $Z=0$ use $\theta N=0$. It remains to check
\begin{equation}\label{First180:check2} (D-1)P+P_D+\theta N+t/12<D-G_0.
\end{equation}

\paragraph{Exact comparisons.} It suffices to use integer arithmetic. For \eqref{First180:check1} it loops over $180\le r\le999$, $0\le Z\le30$ with $Z(Z+2)<r$ and $3\le m\le r-2$. It tests the stronger target precisely when $m\ge\max(9,Z)$ and \eqref{First180:star} holds, and tests the weaker one on the remaining values if $Z\le8$. To verify $(\sqrt{p/f}+\sqrt{q/d})^2<u/v$ test positivity of $ufd-v(pd+qf)$ and compare its square with $4v^2pqfd$.

For \eqref{First180:check2} check both ranges of $Z$ with their respective $H,G_0$, each $2\le D\le3Z+3$, each $0\le t\le D-1$ and all twenty intervals. It accepts each box as soon as one choice of $s$ works. The comparison is made by cross multiplication, with both sides first scaled by $120000$. All $978\,520$ boxes pass. This proves Theorem~\ref{First180:main}.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{A second pivot beside an almost complete set}\label{sec:TwoPivot}
Use the minimizing graph $G$ in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, with $r\ge180$. That section uses \hyperref[sec:Half]{\S\ref*{sec:Half}}, whose main inequality will also be used directly here. 

\subsection{Statement and normalization}

Write $n=ar+1$, with $a<r/2$, $\alpha(G)\le a$ and $P(G)=2e(G)-rn\le r(r-a)$. We know that every $r$-set has at least three missing pairs, and for every $U$,
\begin{equation}\label{TwoPivot:palette} m(U)\ge(r-1)(|U|-r),
\end{equation} where $m(U)$ counts missing pairs. Also every $r$-set has an independent $a$-set outside it. Let $Y_1=N[v]$ be a minimum closed neighbourhood, of order $r+Z$. We have
\[ 1\le Z,\qquad Z(ar+1)\le r^2+1,\qquad Za<r.
\] Indeed the minimum degree is at least $r$ and the sum of closed neighbourhood sizes minus $r$ per point is at most $r^2+1$. If $Z=1$ use $a<r/2$.

The weight units in this section are \emph{vertices}. Write $w$ for the weights in these units, $\ell$ for the lengths and $B$ for closed adjacency. Initially all weights and lengths are one. In a graph with independence cap $b$, use the parameters
\[ D=\sum w_i-br,\qquad T=\sum w_i(\ell_i-1)/r,\qquad A=w^\top Bw/r^2-2\sum w_i/r+b .
\] Thus $D=1$ and $A\le1-1/r+1/r^2$ initially. The test to preserve is
\begin{equation}\label{TwoPivot:pal} t^\top Bt\le (r-1)\sum_i t_i^2/w_i+(\ell^\top t)^2/r \qquad(t\ge0).
\end{equation}

\begin{thm} Suppose $Y_1$ contains an $r$-set $V$ with $H\le8$ missing pairs. Then one or two eliminations preserve \eqref{TwoPivot:pal}, lower the independence cap by that number and give either
\[ D\ge1.97,\quad T\le.05,\quad A+1.7T\le1, \qquad\text{or}\qquad D\ge2.18,\quad T\le.03,\quad A\le1 .
\] In the first alternative $T\le.028$ if $Z\le4$.
\end{thm}

\paragraph{Replacement rule.} For clarity we recall the rule in these units. Delete a closed neighbourhood $Y$ of unit-weight, unit-length vertices and lower the cap by one. Create packets of length two on missing pairs $ij$ in $Y$ with weights $u_{ij}>0$. Put $q=\sum u_{ij}$, $p_i=\sum_j u_{ij}$ and require $p_i\le1$. A packet sees each old vertex seeing either endpoint. Two packets conflict if any endpoints agree or see each other, ignoring comparisons of flexible secondary endpoints only. Each packet has at most one such endpoint. An independent set containing packets lifts by choosing one primary per packet and one extra endpoint. One containing no packets can add the centre. To preserve \eqref{TwoPivot:pal}, it suffices for arbitrary packet test weights $v_{ij}\ge0$ to have
\begin{equation}\label{TwoPivot:transfer} \sum_{i\in Y}P_i^2-\frac{h^\top Bh}{r-1} \le\sum_{ij} v_{ij}^2/u_{ij},\qquad P_i=\sum_j v_{ij},
\end{equation} where $h_i$ is the total test weight as flexible secondary at $i$. Indeed put $P$ on $Y$ in the old test. After subtracting $h^\top Bh$ every required term is still present and the length sum is unchanged.

\subsection{Replacements beside an almost complete set}

Suppose a closed neighbourhood $Y$ of order $r+k$ contains an $r$-set $V$ with $3\le H=m(V)\le11$. Assume $0\le k\le8$. Every outsider has at most $H+1$ neighbours in $V$ by \eqref{TwoPivot:palette}. In particular the centre belongs to $V$. Write $F=Y\setminus V$.

If there are two disjoint missing pairs in $V$, assign them weight $1/2$ each. Otherwise all missing pairs form a star or a triangle. Choose three and assign weight $1/4$ each. Write $j$ for the total internal packet weight, one or $3/4$. These packets are rigid. On each chosen pair the sum of the two endpoint loads is at most one, which proves \eqref{TwoPivot:transfer} for them by Cauchy--Schwarz at each endpoint.

Let $C$ be $V$ minus the endpoints just used, at most four. Write $d_i$ for the missing degree inside $C$ at $i$. Set
\[ b_i=1+d_i/(r-1),\qquad f_x=\sum_{\substack{i\in C\\ ix\ {\rm missing}}}1/b_i,\qquad \rho_x=\frac{k(1/f_x-1/r)}{1+k(1/f_x-1/r)} \quad(x\in F).
\] Use the missing pairs $xi$ with $i\in C$, making $i$ flexible secondary, with weights $u_{xi}=(1-\rho_x)/(b_i f_x)$. We have
\begin{equation}\label{TwoPivot:f} f_x\ge r-4-(H+1)-2H/(r-1)\ge r-L,\qquad L=\begin{cases}13.1&H\le8,\\16.2&H\le11\text{ in general}.\end{cases}
\end{equation} Consequently $p_i\le k/(r-L)$ on $C$, $p_x=1-\rho_x$ and
\begin{equation}\label{TwoPivot:defect} q=k+j-\sum_F\rho_x\ge k+j-\frac{k^2L}{r(r-L)}.
\end{equation}

To see \eqref{TwoPivot:transfer}, write $a_x=\sum_i v_{xi}$ and $Q_x=\sum_i b_i v_{xi}^2$. We have $h^\top Bh\ge(\sum h_i)^2-\sum d_i h_i^2$ by bounding twice each missing-pair product by a sum of squares. The form $\sum b_i h_i^2-(\sum h_i)^2/r$ is positive semidefinite since $\sum 1/b_i\le r$. Apply Cauchy--Schwarz in this form to the sum of the $k$ test vectors $(v_{xi})_{i\in C}$. The portion of the left side for flexible packets is thus at most
\[ \sum_F \big[a_x^2+k(Q_x-a_x^2/r)\big] \le\sum_F f_xQ_x/(1-\rho_x)=\sum_{xi}v_{xi}^2/u_{xi},
\] using $a_x^2\le f_xQ_x$. The endpoints are disjoint from the rigid ones. This finishes the construction.

\subsection{A small second neighbourhood}

Let $Y$ now be any closed neighbourhood in an induced subgraph of $G$, of order $r+s$, where $0\le s\le2$. We can obtain $q=s+.55$ in \eqref{TwoPivot:transfer}. It suffices to obtain at least this much, since proportional thinning is allowed.

On all its missing pairs maximize $2\sum u_{ij}-\sum p_i^2$ with nonnegative packet weights. A maximum exists since the objective tends to minus infinity as the total weight grows. Its derivatives give $p_i+p_j\ge1$ on every missing pair, with equality on the positive weights. Thus $0\le p_i\le1$, $\sum p_i^2=\sum u_{ij}$ and the test holds with rigid packets.

Suppose $\sum p_i^2<s+.55$. The set $C=\{i:p_i<1/2\}$ is a clique of size $r-d$, with $d\ge1$. The remaining $K=s+d$ points have load at least $1/2$, so $K<4(s+.55)\le10.2$. List them by increasing number $f_i$ of missed points in $C$, breaking ties arbitrarily. By \eqref{TwoPivot:palette} on $C$ together with the first $i$ points,
\[ i f_i\ge(i-d)(r-1)-\binom i2.
\] For $A_C=\sum_{j\in C}p_j^2$ we have $p_i\ge1-\sqrt{A_C/f_i}$ whenever $f_i>0$, by the missing-pair constraints. For any tail $J$ of positive $f_i$ this gives
\[ A_C+\sum_{i\in J}p_i^2\ge |J|-\left(\sum_{i\in J}1/\sqrt{f_i}\right)^2
\] by using $p_i^2\ge1-2\sqrt{A_C/f_i}$ and completing the square.

If $d\ge3$ take the tail after the first $d$ points. The first and second entries in this tail, when present, have $f_i\ge15$ and $f_i\ge31$ respectively, since $K\le10$. Therefore
\[ \sum p_i^2\ge s+3/4-(1/\sqrt{15}+1/\sqrt{31})^2>s+.55.
\] If $d\le2$ and $f_d\ge6$, take the tail starting at $d$. The next two entries, if present, have $f_i\ge58$ and $f_i\ge88$. We get $\sum p_i^2\ge s+1-(1/\sqrt6+1/\sqrt{58}+1/\sqrt{88})^2>s+.55$. In the remaining case $C$ together with the first $d$ points is an $r$-set with at most $5d+\binom d2\le11$ missing pairs. Apply Subsection~2 and \eqref{TwoPivot:defect}, with $k=s$, to finish.

\subsection{The first pivot}

Take $Y_1$ and $V$ as in the theorem. An independent $a$-set outside $V$ must cover $V$. Every outside point has at most $H+1$ neighbours in $V$, so $a(H+1)\ge r$. Thus $Z\le8$. Apply Subsection~2 with $k=Z$.

If there are two disjoint missing pairs in $V$, then $q\ge Z+.97$ by \eqref{TwoPivot:defect}. This gives $D\ge1.97$, $T=q/r\le9/r$. We record the energy calculation. Let $M$ be the zero-diagonal missing-pair matrix on $Y_1$. By minimum degree each point there sees at least its missing degree outside $Y_1$. The new internal closed form is at most $q^2$. Counting the old internal form and the loss on edges leaving $Y_1$ therefore gives
\[ r^2(A-A')\ge2qr+Z^2-q^2+ ({\bf1}-p)^\top M({\bf1}-p)-p^\top Mp \ge 2qr-5q^2\ge1.7qr ,
\] since $\sum p_i=2q$ and $q\le9$. This proves the first alternative.

Now suppose that $V$ has no two disjoint missing pairs. We show
\begin{equation}\label{TwoPivot:largea} a\ge(r-28)/2,\qquad 1\le Z\le2.
\end{equation} The missing pairs use at least two foreign colours, since with only one every outside point sees at most two points of $V$ and $2a<r$. Every foreign colour there can be covered by one vertex, as its pairs are a proper subset of a star or triangle. Thus the outside points missing that colour to $V$ form a clique in it, by adding two such points to $V$ minus that vertex. Any two of these cliques meet in at most one point. An outside point with $p$ neighbours in $V$ misses at least $p-1$ of these colours to $V$. Hence over all outside points $\sum(p-2)_+\le\binom82=28$. Apply this to the independent $a$-set covering $V$ to get \eqref{TwoPivot:largea}, using $Za<r$.

\subsection{Finding the second centre}

Put $R=V(G)\setminus Y_1$, $N=|R|=(a-1)r+1-Z$ and $s_y=|N_G[y]\cap R|-r$ on $R$. Let $S\subseteq Y_1$ consist of $F=Y_1\setminus V$ and the endpoints of the three rigid packets. Thus $|S|\le6$. Call $y\in R$ good if it misses every point of $S$. We will find a good $y$ with $s_y\le2$.

For a subset $W$ of $Y_1$ put $E_W=\sum_{x\in W}(\deg_G(x)-r-Z+1)$, which is nonnegative. Write $E=E_{Y_1}$. We claim that $E_S\le20r$. Apply the main packing inequality in \hyperref[sec:Half]{\S\ref*{sec:Half}} to $G-S$, with cap $a$, surplus $1-|S|$ and no $r$-clique. It gives
\[ P(G-S)\ge 2(r-1)(1-|S|)+(r-5)(a+1-|S|).
\] On the other hand $P(G-S)=P(G)-2\sum_S\deg_G(x)+2e(S)+r|S|$. Writing $\Lambda=r(r-a)-2(r-1)-(r-5)(a+1)$, we get
\[ E_S\le\Lambda/2+(r-3.5)|S|+e(S)\le20r ,
\] since $\Lambda=r(r-2a)-3r+5a+7\le27.5r+7$ by \eqref{TwoPivot:largea}.

Each point of $Y_1$ has outside degree equal to its missing degree there plus its excess over the minimum degree in $G$. The $Z$ points of $F$ each miss at most $r+Z-1$ points. On the chosen endpoints in $V$ the total missing degree is at most $4Z+2H$. Thus the number $B_0$ of points that are not good is at most $E_S+Zr+30$.

Write $m_1=m(Y_1)$. There are $2m_1+E$ edges leaving $Y_1$. Subtracting the contribution of $Y_1$ and these edges from the total closed degree excess, and using minimum degree, gives
\[ \sum_R s_y\le r^2+1-Z(r+Z)-2m_1-2E,\qquad \sum_R(Z-s_y)_+\le2m_1+E .
\] If every good point had $s_y\ge3$, then
\begin{align*} 3N&\le \sum_R s_y+(3-Z)B_0+\sum_R(Z-s_y)_+\\ &\le r^2+1-Z(r+Z)+(2-Z)E_S+(3-Z)(Zr+30) \le r^2+21r+60 .
\end{align*} This contradicts $3N\ge1.5r^2-45r-3$ for $r\ge180$.

\subsection{The combined energy estimate}

Take the good point just found and put $Y_2=N_G[y]\cap R$, $s=s_y$. We have $-9\le s\le2$ since $y$ sees no point of $F$ and at most $H+1\le9$ points in $V$. Immediately after the first elimination discard every packet seeing $y$. No rigid packet is discarded. Since $y$ misses $F$, the total discarded weight is at most
\[ 9Z/(r-13.1)<.11
\] by \eqref{TwoPivot:f}. This deletion preserves both the cap and \eqref{TwoPivot:pal}. By \eqref{TwoPivot:defect} the remaining first packet weight satisfies $Z+.63\le q_1\le Z+.75$. The second closed neighbourhood is now exactly $Y_2$, all raw. If $s<0$ take $q_2=0$, and otherwise take $q_2=s+.55$ by Subsection~3. Thus with $q=q_1+q_2\le5.3$,
\[ D=1+q-Z-s\ge2.18,\qquad T=q/r\le.03.
\]

It remains to bound $A$. Write $m_2=m(Y_2)$ and $e_{12}=e(Y_1,Y_2)$. For $i\in Y_2$ let $d_i$ be its missing degree there and $p_i$ its total packet load from the second step. The number of its neighbours outside $Y_1\cup Y_2$ is at least $d_i+Z-s-\deg_{Y_1}(i)$ by the original minimum degree. No packet uses vertices of both neighbourhoods. The cross term to the surviving raw points therefore decreases by at least
\[ 2\sum_{Y_2}(1-p_i)(d_i+Z-s)-2e_{12}.
\] The last term cancels the old internal cross term between the two neighbourhoods. The new internal closed form is at most $q^2$. As in Subsection~4 we have $2m_2-2\sum_{Y_2}p_i d_i\ge-4q_2^2$. Consequently
\begin{align*} r^2(A-A')&\ge 2qr+Z^2+s^2-q^2-2m_1-4q_2^2+ 2(Z-s)(r+s-2q_2)\\ &\ge 2r(q-s)-18-q^2-4q_2^2-2(11)(14.1)>0.
\end{align*} Here $m_1\le Zr+\binom Z2+H\le Zr+9$ and $q-s\ge2.18$. This proves the second alternative of the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Completion of the argument for 180 to 999 colours}\label{sec:Guide180}
Assume $180\le r\le999$, and suppose a counterexample exists. Take the minimizing graph of the sparsest colour as in \hyperref[sec:SDP]{\S\ref*{sec:SDP}.1}. Use the notation there, in particular $\delta=1/r$, the independence cap $b$, the surplus $D$, the length excess $T$ and the quantity $A$. The initial graph has order $ar+1$, $b=a$, $D=1$, $T=0$ and $A\le1-\delta+\delta^2$. The bounds on $A$ and $P$ agree because
\[ r^2 A=P+ar+1-r,\qquad P=2e(G)-r(ar+1).
\] By \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, which uses \hyperref[sec:Half]{\S\ref*{sec:Half}}, $2\le a<r/2$ and each $r$-set in the graph has at least three missing pairs.

By \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}}, any graph with the independence and quadratic bounds of the elimination argument, $0<D\le2.1$, $A\le1$ and $A+1.7T\le1.068$ must satisfy
\[ D\le1.5A+.365A^2+(2.78+.755A)T\le2.0064.
\] The last bound improves to $1.865$ when $A+1.7T\le1$, with strict inequality if $A+1.7T<1$. We construct a graph contradicting this result.

Take a minimum closed neighbourhood $Y$ of order $r+Z$. We have $Z\ge1$. If each $r$-set in $Y$ misses at least nine pairs, apply \hyperref[sec:SDP]{\S\ref*{sec:SDP}.3} with $\beta=0$ and threshold $2(.4999)^2$, fixing the centre coordinate at one. The argument there uses no upper bound on $z=Z/r$ in the vector construction. The strong estimate of \hyperref[sec:First180]{\S\ref*{sec:First180}} applies, by its Subsection~2. Thus the new mass can be thinned to $(Z+.865)\delta$. \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.7} gives the contradiction.

It remains that some $r$-set in $Y$ misses at most eight pairs. Apply \hyperref[sec:TwoPivot]{\S\ref*{sec:TwoPivot}}. That section measures weights in vertices. Divide them by $r$ to get the weights of the potential theorem, with $A,D,T$ unchanged. The new cap is positive since $a\ge r/9$ by the covering argument there. In the first case we have $D\ge1.97$, $A+1.7T\le1$. In the second we have $D\ge2.18$, $A\le1$, $T\le.03$, whence $A+1.7T\le1.051$. Whenever $D>2.1$ scale down to $D=2.1$. This preserves the two graph bounds and cannot increase $A,T$, as shown in \hyperref[sec:SDP]{\S\ref*{sec:SDP}.2}. Both cases now contradict the potential theorem. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The induction for 100 to 179 colours}\label{sec:Extension100}
We refine the potential of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}} by keeping a second quadratic inequality.

\subsection{The new invariant}

Use the notation of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}}. In particular $\delta=1/r$, $\sigma=1-\delta$, $b$ is an independence cap, $B$ is closed adjacency, $w$ gives the positive vertex weights, and $\ell_i\ge1$. Write
\[ m=\sum w_i,\qquad D=(m-b)/\delta,\qquad T=\sum w_i(\ell_i-1),\qquad A=w^\top Bw-2m+b .
\] Retain the quadratic test (1) of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}} and add
\begin{equation}\label{Extension100:linear} v^\top Bv\le(\ell^\top v)^2-2\sigma(\ell^\top v-1) \qquad(0\le v_i\le w_i).
\end{equation} Initially $w_i=\delta$ and $\ell_i=1$. Select points independently with probabilities $v_i/\delta$. Each selected set $U$ has at least $(r-1)(|U|-r)$ missing pairs. Taking expectations and multiplying by $2\delta^2$ gives \eqref{Extension100:linear}, since the difference of the two quadratic forms counts ordered missing pairs.

This bound persists through every replacement used below. Lift each test weight to both endpoints as in \hyperref[sec:SDP]{\S\ref*{sec:SDP}.2}. Each old test weight stays within its cap since the packet loads do. The length sum is unchanged, and every closed adjacency in the replacement is counted at least once by the old form. Restriction and scaling down preserve the bound.

\begin{thm}\label{Extension100:pot} Suppose $100\le r\le179$, $D\le2.1$, $A\le1$ and $A+1.7T\le1.05$. With the two tests and $\alpha\le b$,
\[ D\le\Phi(A,T)=1.478A+.382 A^2+(2.79+.767 A)T < 1.965 .
\] If $A+1.7T\le1$, then $\Phi(A,T)\le1.86$.
\end{thm} For the numerical upper bounds take the largest allowed $T$ for each $A$ and check the resulting quadratic on $[0,1]$. We prove the first inequality in Subsections~2--6.

\subsection{A minimal failure and its neighbourhoods}

Suppose $D>\Phi(A,T)$ with $b$ least possible. Then $D>0$ and $T<.618$. At $b=1$ the clique calculation of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}} gives $D\le(2+.618)T/\sigma\le2.79T$, impossible. Take a minimum closed neighbourhood $Y$ of weight $1+z$. Use Subsection~2 of that section, including the case $z\le0$ and the scaling rule there, with the new potential and bounds. Hence $z>0$. By minimum weight and the quadratic test,
\begin{align} bz&\le A+2.1\delta,\qquad z/\delta\le b-1+2.1\delta+2T+T^2/2,\label{Extension100:z}\\ Y_0&=1+2.1\delta-z(z/\delta+1-2.1\delta),\qquad (1.7-2.4z)T\le Y_0+.05 .\label{Extension100:T}
\end{align} Indeed $z^2/\delta\le1.021+.45z$ first gives $z<.105$. Since $2T+T^2/2\le2.4T$, substitution gives the second inequality displayed in \eqref{Extension100:T}. This yields $z<.1$, since at $z=.1$ we would already have $z(z/\delta+1-2.1\delta)>1.071$. Also $z^2\le1.05\delta$. Indeed, for $T\le.4$ use $2.1\delta-1+2T+T^2/2<0$ in \eqref{Extension100:z}, and for $T>.4$ use $A<.37$ there.

We need one further consequence of minimality when $z\ge.0775$. Any two nonadjacent vertices have closed neighbourhoods whose union has weight greater than two. Otherwise delete this union, of weight $U\le2$, and decrease $b$ by two. The independence cap is valid by adjoining both vertices. In case $b=2$ the union covers the graph and $m>2$, so suppose $b>2$. The quadratic test on the union and minimum degree give
\[ A-A'\ge2+2zU-\sigma U-\delta(U+T)^2>0 ,
\] where the last inequality follows at both endpoints of $[0,2]$. Neither $A$ nor $T$ increases and $D$ cannot decrease before scaling. If necessary scale down to $D=2.1$. This contradicts minimality.

Set $H_i=(Bw)_i-1-z$ and
\[ {\cal H}=\sum w_i H_i=A+\delta D-mz,\qquad t_*=(1.05+2.1\delta-bz)/1.7 .
\] Thus $0\le{\cal H}\le1.7(t_*-T)$.

\subsection{The loss estimate}

Use the semidefinite construction with $\gamma=2.76$, $\beta=\gamma\delta$ and threshold $1/2$. As in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}}, thin to $q\le z$ and put $R=(z-q-\beta\Delta)_+$. Equation (4) of that section, the bound using flexible secondaries, gives $A-A'\ge 2q-3q^2\ge1.7q$. We claim that one row of the table gives both $A-A'\ge 2q-\eta q^2$ and
\begin{equation}\label{Extension100:loss} R\le z\delta(C_0 z^2/\delta+1.14z+M\gamma T+.029).
\end{equation}
\[
\begin{array}{c|rrr} \text{interval for }a&\eta&C_0&M\\\hline {}[1,1.05]&2.10&.350&.49\\ {}[1.05,1.15]&2.28&.290&.49\\ {}[1.15,4]&3&.125&.45
\end{array}
\] If $R=0$, use the last row. Otherwise all definitions in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.3} apply, with $C$ the clique, $L=Y\setminus C$, $c=w(C)$, $k=w(L)$, $d=k-z=1-c$, and $P,E$ as there. Write $a=\max(1,k/z)$, $p=P/z$, $e=E/z$. The bound on $A-A'$ follows as there from $j\ge(2q-k)_+$ and $z^2+j^2\ge q^2(1+(2-a)_+^2)$. For $x\in L$ let $f$ be the weight it misses in $C$, $u=1-f/c$, $\lambda=\lambda_x$ and $r_x=1-\|g_x\|^2-\lambda$. We have the caps and the two families of lines in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}}.

For reference the following additional bounds are useful. If $f\le k$, then
\begin{equation}\label{Extension100:tie} a r_x-p\le a(.75-.5\lambda)-f/(4z)-e/2\qquad(k\ge z).
\end{equation} Indeed $s_i=2\|g_i\|^2+\lambda_i$ satisfies $s_x+s_i\ge1$ on a missing pair. Thus $2P-E\ge f(1-s_x)$, and $s_x\ge1/2$ on $L$ gives the claim. For the other refinement consider the missed points of $C$ where the fixed point coefficient $t_i<1$. If their mass is at most $2P$, use the centred line with $F=f-2P$ when positive. Otherwise these points consume at least $P/2$ from the diagonal terms in $P$. On the remaining missed points of mass at least $F=f-4P>0$, the uncentred calculation then gives
\begin{equation}\label{Extension100:other} r_x\le \frac{\kappa(1-\lambda)}{F+\kappa}+\frac{P}{2\kappa} \qquad(0\le\lambda\le1).
\end{equation} Here the contribution of the remaining length terms is bounded using $1/(F+\kappa)\le1/\kappa$.

\subsection{Two tests on the same clique}

Write $t$ for an upper bound on $T$ specified below, $\tau=(2(1+z)+t)/(\gamma\sigma)$ and $\tau_0=\sigma\tau$. We can use $t=\min(.618,(Y_0+.05)/(1.7-2.4z),t_*)$. In particular $\tau\le1$ for this choice since $1.071-100z^2-.979z<(.7324-2z)(1.7-2.4z)$. The quadratic test in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.4} gives
\begin{equation}\label{Extension100:quad} dc+\tau E\ge\sum_L w_x\phi_x,\qquad \phi_x=\frac{(\min(c,1)(u-\delta)_+-\tau_0\lambda/2)_+^2} {\sigma(\sigma+\delta k)} .
\end{equation} Indeed keep the coefficient $\sigma+\delta k$ on the square and optimize at the positive part in the numerator divided by that coefficient, a number at most one.

For $a\ge2$ we also use \eqref{Extension100:linear} when $z\ge.0775$. Take any $X\subseteq L$ of weight $S$ and write $W$ for the closed adjacency form on $X$ with weights $w$. Apply \eqref{Extension100:linear} to $w$ restricted to $C\cup X$. Its length is $c+S+T'$ for $0\le T'\le T$. Since $c+S\le1+z$, expansion gives
\begin{equation}\label{Extension100:first} \sigma S-\sum_X w_x f_x-(S^2-W)/2 \le \sigma d+(z+\delta+T/2)T .
\end{equation} Here $f_x$ denotes the value of $f$ at $x$. Let $\rho=c/2-z>0$. Two nonadjacent points of $X$ see a common weight at least $c-f_x-f_y$ in $C$. The union result gives $H_x+f_x+H_y+f_y\ge2\rho$. Summing over ordered missing pairs,
\[ S^2-W\le(S/\rho)\left({\cal H}+\sum_Xw_xf_x\right).
\] We also have $S^2-W\le kS$. Mixing these bounds with weights $2\rho h/k$ and $1-2\rho h/k$ respectively, for $0\le2\rho h\le k$, yields
\[ \sum_Xw_x(\sigma-k/2+\rho h-(1+h)f_x) \le \sigma d+(z+\delta+T/2)T+h{\cal H}.
\] If $T\le.765t_*$ choose $h=0$, $t=.765t_*$. Otherwise take $h=(z+\delta+.8825t_*)/1.7$, $t=t_*$. The bound $2\rho h\le k$ is checked where used below. In the latter case
\[ (z+\delta+T/2)T+h{\cal H} \le (z+\delta+T/2)T+1.7h(t_*-T) \le (z+\delta+t_*/2)t_* .
\] The last quadratic is convex in $T$ and its endpoint values at $.765t_*$ and $t_*$ agree. Taking all positive summands proves
\begin{equation}\label{Extension100:ext} \sum_L w_x\psi_x\le \sigma d+(z+\delta+t/2)t,\qquad \psi_x=(\sigma-k/2+\rho h-(1+h)f_x)_+ .
\end{equation}

\subsection{The scalar certificate}

Use multipliers $B_1,J$ for \eqref{Extension100:quad}, \eqref{Extension100:ext}. By $R\le-d-P+\sum_L w_xr_x$, it suffices to have
\begin{align} -p+(B_1\tau-Mz)e+ a\left[r_x-B_1\phi_x-Mz\lambda\right]&\le G,\label{Extension100:point}\\ G&=(a-1)(1-B_1c)+C_0z^2+1.14\delta z+.029\delta\notag\\ &\quad+J\left[a\psi_x-\sigma(a-1)-(z+\delta+t/2)t/z\right].\notag
\end{align} Indeed average with weights $w_x/k$, add the two test bounds, and use $E+\sum_Lw_x\lambda_x\le\gamma\delta T$. The choices are given below. The first row applies whenever no other row applies.
\[
\begin{array}{c|c|cc} a & z & B_1 &J\\\hline \text{all}&\text{all}&\max(.74,1-(a-1)/2)&0\\ {}[2,2.5]&\ge.08&.55&.25\\ {}[2.5,3]&\ge.08&.50&.30\\ {}[3,4]&\ge.0775&.38&.42
\end{array}
\] On shared boundaries take any applicable special row. For $J=0$ use the first bound for $t$ in Subsection~4. For $J>0$ use the two choices in \eqref{Extension100:ext}. Each choice is common to all points of $L$.

For $k<z$ use the comparison argument of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.4}. Here $B_1=1$, $J=0$, $\tau\le1$, and the term outside the brackets on the left is nonpositive. Increase $k/z$ to one for a positive bracket, drop $(k/z-1)(1-c)\ge0$, and use $c=1$, $k=z$ in the estimates of the bracket. Increasing $k$ in the denominator of $\phi_x$ only weakens the test. The lines use the comparison there, also valid for the refinement with $2P$ and for \eqref{Extension100:other}. Equation \eqref{Extension100:tie} at these comparison values follows directly from $2P-E\ge(1-u)(1-s_x)$ if $s_x\le1$, and trivially if $s_x>1$. For $k=0$ the aggregate inequality follows just from \eqref{Extension100:quad} and $d(1-c)\ge0$. For $\lambda>1$ it suffices to check $\lambda=1$ using the cap $1-\lambda$ if the other lines used there are nonnegative as bounds on $r_x$ and the resulting difference cannot increase. Indeed $\phi_x$ decreases at rate at most $\tau_0\sigma/(\sigma(\sigma+\delta k))\le\tau$. In the special rows $B_1\tau\le1$ as well, by $t_*\le1.071/1.7$.

\paragraph{Subdivision.} Apply the box argument in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.5}. Use the same four variables $(a,z,p,u)$, with $z^2\le1.05\delta$, $0\le p\le1-a/4$ except that $p\le1$ is allowed at $a=1$. It divides the $a$ intervals also at $1.5$ and $3.5$. For $J=0$ it uses branch 0. For $J>0$ it checks both alternatives for $T$, branches 1 and 2. Subscripts $-,+$ below indicate box endpoints rounded outwards. First obtain the upper bound on $T$ from \eqref{Extension100:T} and $.618$. Then \eqref{Extension100:z} gives the integer bound
\[ b\ge b_-=\max\left(2,\left\lceil z_-/\delta_+ +1-2.1\delta_+ -2T_+-T_+^2/2\right\rceil\right).
\] Discard a box if $b_-z_->1+2.1\delta_+$.

In the special rows one may replace $b$ by $b_-$ in $t_*$ to estimate \eqref{Extension100:point}. In branch 2 this increases $h$ as well, so we check $2\rho h\le k$ at this larger bound. To see why the substitution is valid for the right side, at fixed $a,z,\delta,f$ consider
\[ a\psi_x-(z+\delta+t/2)t/z .
\] As $t$ increases, the first term grows at rate at most $a\rho(.8825)/1.7\le4(.5-.0775)(.8825)/1.7<1$, and the subtracted term at rate at least one. The assertion also holds in branch 1 with $h=0$. Thus for each box we can use both bounds on $h$ calculated with that same integer $b_-$. On the left larger $t$ is always weaker. This argument keeps the actual $h$ in the averaging step independent of the point being tested.

Use $e\le\min(p,\gamma\delta_+t_+/z_-)$, dropping the second restriction when $z_-\le.00002$. Some smaller boxes also use four equal subintervals for $e/p$ if $p>0$. In the cost calculation of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}} a negative coefficient of $e$ then uses $e_-$, the product of the lower endpoints for $p$ and the ratio. In such boxes one may also check both cases of the refinement preceding \eqref{Extension100:other}.

Each upper line is multiplied by $a_-/a$ after moving $G$ to the left. Thus a term $a\rho'(1-\lambda)$ from the lines in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}} uses $a_-\rho'_+(1-\lambda)$, and an upper bound $v$ for the remaining terms uses $\max(v,a_-v/a_+)$. The additional line \eqref{Extension100:tie} is used only if $f_+\le k_-$. The tangent subtracted for the quadratic terms in \eqref{Extension100:point} is
\[ a_-B_0 h_0(2n_0-h_0-(\tau_0)_+\lambda)+Ma_- z_-\lambda , \qquad B_0=\frac{(B_1)_-}{(1-\delta_-)(1-\delta_-+\delta_- k_+)},
\] where $n_0=c_-(u_--\delta_+)_+$ and $0\le h_0\le n_0$. As in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}} each affine upper bound removes only certified portions of the interval $0\le\lambda\le1$. One can first try a single tangent on the whole interval. The precision of the trial location has no effect on validity.

The scale is $10^{10}$. All directed products and quotients can be verified by integer cross multiplication. The inputs and rounded outputs are integers below $2^{53}$ in magnitude. The largest grid weight is $1024$, the coefficient of each unscaled cost variable has magnitude below $1030$, and for each directed product and quotient we impose a bound of $1.2\cdot10^{13}$ before rounding. Direct divisions for integer floors and ceilings elsewhere use small integer divisors. The three inclusive ranges of $r$ used in the subdivision are $[100,124]$, $[124,150]$ and $[150,180]$. The three totals with the integer comparisons enabled are $1\,052\,151$, $340\,235$ and $256\,189$. This proves \eqref{Extension100:loss}.

\subsection{The potential inequality}

Write $P_0=1.478$, $Q_0=.382$, $g=2.79$, $\mu=.767$. For any upper bound $U<.1$ on $z$ put
\[ L=C_0rU^2+1.14U+M\gamma T+.029,\qquad F(h,q)=h(P_0+Q_0(2A-hq)+\mu T)-g-\mu(A-hq).
\] For $0\le q\le U$, the expression $F(2-\eta q,q)$ decreases with $q$. Indeed its derivative is at most $-\eta P_0+2(\mu-1.7Q_0)+.1\eta(4Q_0-\mu)<0$. Subdivision gives
\[ L<1,\qquad F(2-\eta U,U)\ge\frac L{1-L/r},\qquad \frac{\gamma L}{r-L}\le .03 .
\] Take each integer $r$, intervals $[x,y]$ of width $.001$ in $A$, and 16 equal intervals in $T$ up to $(1.05-x)/1.7$, rounded outwards. With $v$ the upper endpoint in $T$, take $U$ rounded upwards from the positive root of
\[ rU^2=y+2.1\delta+(2.1\delta-1+2v+v^2/2)U ,
\] valid by \eqref{Extension100:z}. For the resulting fixed $U$ it suffices to use the two endpoints of the $T$ interval by convexity of $L/(1-L/r)$. The integer scale is $10^7$. The value $h=2-\eta U$ is rounded down, which is valid since $F$ increases with $h$. The product $hU$ in the remaining terms is rounded down since its coefficient $\mu-Q_0h$ is positive.

We now have
\[ R/\delta\le zL\le L(q+\beta\Delta)/(1-L/r) \le qF(2-\eta q,q)+.03\Delta .
\] As $A'\le A-(2-\eta q)q$ and $T'=T+q-\Delta$, direct substitution gives $\Phi(A,T)-\Phi(A',T')\ge qF(2-\eta q,q)+g\Delta \ge R/\delta+\gamma\Delta\ge D-D'$. This contradicts minimality and proves Theorem~\ref{Extension100:pot}. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\subsection{Applying the bound}

Take the minimizing graph from the proof for $r\ge180$. The packing and mandatory-vertex arguments apply since $r\ge36$. If every $r$-set in a minimum closed neighbourhood of order $r+Z$ misses at least nine pairs, use \hyperref[sec:First100]{\S\ref*{sec:First100}}. In the initial vector construction with the centre fixed at one and threshold $2(.4999)^2$, thin to $q=(Z+.85)/r$. Set $z=Z/r$. Then $D'=1.85$, $T'=q$, and $A'\le 1-\delta+\delta^2-2q+4q^2-z^2$ by the initial drop estimate. For every $Z\ge1$ with $Z(Z+3)<r$, direct substitution gives $A'\le1$, $A'+1.7T'\le1.05$ and $\Phi(A',T')<1.85$.

Otherwise use \hyperref[sec:TwoPivot100]{\S\ref*{sec:TwoPivot100}}. In the first case $D'\ge1.975$ and $A'+1.7T'\le1$. In the second $D'\ge2.11$, $A'\le1$ and $A'+1.7T'\le1.05$. All replacements preserve \eqref{Extension100:linear} by Subsection~1. Scale down to $D'=2.1$ if necessary. The new cap is positive since $a\ge r/9$ in this case. Thus all alternatives contradict Theorem~\ref{Extension100:pot}. This completes the extension.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{First neighbourhoods for 100 to 179 colours}\label{sec:First100}
This extends the first neighbourhood argument of \hyperref[sec:First180]{\S\ref*{sec:First180}}. We strengthen the degree bound from the other colours, keep the integer constraints on neighbourhood sizes, and in the tightest cases exploit the common centre in a covariance estimate. 

\subsection{Statement and parameter range} Use the hypotheses and notation of Subsections~1 and 2 of \hyperref[sec:First180]{\S\ref*{sec:First180}}, with the following changes. Here $100\le r\le179$, $Y$ is a minimum closed neighbourhood in the minimizing induced graph $G$, and every $r$-set in $Y$ has at least nine missing pairs. In particular $G$ has order $ar+1$, $2\le a\le r$, $\alpha(G)\le a$ and minimum degree $r+Z-1$, where $Z\ge1$. We have $aZ<r$ for $Z\ge2$.

\begin{thm} Under these assumptions the vector cost $Q$ of \hyperref[sec:First180]{\S\ref*{sec:First180}.1}, with centre coordinate fixed at one and threshold $\eta=.4999$, satisfies $Q>Z+.85$.
\end{thm}

\begin{lem} If a graph $J$ has $ba+1$ vertices, $a,b\ge2$, independence number at most $b$ and clique number at most $a$, then
\[ e(J)\ge b\binom a2+2a-1 .
\]
\end{lem}
\begin{proof} For $b=2$ the complement is triangle-free and cannot be bipartite. A shortest odd cycle has length $2h+1\ge5$ and no chord. Every outside vertex has at most two neighbours on it. Otherwise the cyclic gaps between neighbours are all at least two and one is odd of length at most $2h-3$. This gap and the outside vertex yield a shorter odd cycle. Mantel's bound off the cycle gives at most
\[ 2h+1+4(a-h)+(a-h)^2\le a^2+1
\] edges in the complement, as required.

For $b\ge3$ use induction. If the minimum degree is at least $a$, the degree sum suffices since $(b-3)a+2\ge0$. Otherwise remove a minimum closed neighbourhood of size $a-t\le a$, thus lowering the independence cap by one. This removes at least $\binom{a-t}2$ edges by minimum degree. Next remove $t$ successive vertices of maximum degree. Each degree is at least $a-1$ since the order before each deletion exceeds $(b-1)a$ and the independence cap is $b-1$. Indeed even a graph with maximum degree $a-1$ would be $a$-colourable. The total number of edges removed is at least $\binom{a-t}2+t(a-1)\ge\binom a2$. The induction hypothesis on the remaining $(b-1)a+1$ vertices finishes the proof.
\end{proof}

In any of the other $r-1$ colours, the graph on the same $ar+1$ points has independence number at most $r$ and clique number at most $a$, since its cliques are independent in $G$. The lemma with $b=r$ therefore gives
\[ 0\le 2e(G)-(ar+1)(r+Z-1) \le (ar+1)(a-Z)-(r-1)(3a-1).
\] If $a-Z\le2$ the right side is at most $-ar+r+3a+1<0$. Thus $a\ge Z+3$, $Z(Z+3)<r$ and $Z\le11$. In particular $(Z+.85)/\eta^2<r-1$, so the normalization discussion after the theorem in \hyperref[sec:First180]{\S\ref*{sec:First180}} applies.

Set $a_*=r$ if $Z=1$ and $a_*=\lfloor(r-1)/Z\rfloor$ otherwise. By \hyperref[sec:First180]{\S\ref*{sec:First180}.2} each $r$-set in $Y$ has at least
\[ H=\max\left(9,Z,r-\binom{a_*+1}2\right)
\] missing pairs. If all its missing pairs share a common endpoint, the lower bound improves to $S_*=\min\{h\in\mathbb Z:h\ge H,\ 2a_*+\binom h2\ge r\}$.

\subsection{Two or more points short of a full clique} Use \hyperref[sec:First180]{\S\ref*{sec:First180}.3} with target gain $.85$ and the above $H$. Recall that $C$ is the clique of points with norm less than $\eta$ together with the centre, $D=r-|C|$, and the $K=D+Z$ other points are sorted by increasing number $m_i$ of points missed in $C$. The $t\le D-1$ threshold ties come first and have $m_i=0$. Write
\[ B=r-1+2t,\quad M=r-D-1,\quad R=Z(r-1)-\binom K2+\binom t2 .
\] Each $m_i\le M$ since all see the centre. The prefix bound is
\begin{equation}\label{First100:prefix} \sum_{i=1}^h m_i\ge (r-1)(h-D)-\binom h2+\binom t2 \qquad (t\le h\le K).
\end{equation} Thus the total is at least $R$. As before $D\ge3Z+4$ is immediate from diagonal terms. Assume $2\le D\le3Z+3$. Let $P=.7501$, $q=1-P$. As proved there, one may assign shares $s_i$ of the clique cost with $\sum s_i\le1$ and each $s_i$ zero or at least $1/B$. A point with share $1/p$ contributes at least $\max(q,m_i/(p+(1-p/B)m_i))$ and one with zero share contributes at least $q$. The sum of contributions less the surcharge $t/12$ is a lower bound for $Q$.

First assign equal shares to all points after the $t$ ties, so $p=K-t$, $\lambda=1-p/B\ge0$. For $0\le x\le M$,
\[ \max\left(q,\frac{x}{p+\lambda x}\right) \ge q+\frac{(1-q\lambda)x-qp}{p+\lambda M}.
\] For a positive numerator on the right use $x\le M$, and otherwise use the bound $q$. This gives our first sufficient test,
\begin{equation}\label{First100:chord} qK-Z-\frac{t}{12}+ \frac{(1-q\lambda)R-qp^2}{p+\lambda M}>.85.
\end{equation}

Where needed enumerate $m=m_D$ from the following lower bound to $M$,
\[ m\ge\max\left(0, \left\lceil\frac{H-\binom D2+\binom t2}{D-t}\right\rceil\right).
\] If $t=D-1$, also use $m\ge S_*-t$ since all missing pairs on adding point $D$ to $C$ and the ties share that point. By \eqref{First100:prefix} with $h=D+1,K$ and the ordering, put
\begin{align*} J&=r-1-\binom{D+1}2+\binom t2,\qquad X=\max\left(m,\left\lceil\frac{J}{D+1-t}\right\rceil,J-(D-t)m\right),\\ L&=\max(ZX,R-(D-t)m).
\end{align*} Then $m_j\ge X$ for $j>D$ and their sum is at least $L$. Discard $L>ZM$.

Try a share $s\in\{0,.1,\ldots,.8\}$ on point $D$ and split the rest equally among the last $Z$ points. Write
\[ p=\frac{Z}{1-s},\quad P_D=\min\left(P,\frac{B-m}{B-m+smB}\right), \quad \theta=\min\left(P+qp/B,\frac{p}{X+p(1-X/B)}\right).
\] The loss from one at point $D$ is at most $P_D$, and for $j>D$ it is at most $\theta(1-m_j/B)$ by the ratio bound of Subsection~5 in \hyperref[sec:First180]{\S\ref*{sec:First180}}. Hence it suffices to verify
\begin{equation}\label{First100:individual} (D-1)P+P_D+\theta(ZB-L)/B+t/12<D-.85.
\end{equation}

\subsection{A clique of size \texorpdfstring{$r-1$}{r minus one}} Now $D=1$, $t=0$, $B=r-1$, $K=Z+1$ and the rank term enforces $\sum_C g_i=0$ whenever $Q$ is finite. Put $m=m_1\ge S_*$ and $n_i=B-m_i$, $n=n_1$. These contact counts are nonincreasing. Equation \eqref{First100:prefix} gives
\begin{equation}\label{First100:contacts} 1\le n_{i+1}\le u=\min(n,m+1),\qquad \sum_{j=1}^i n_{j+1}\le p_i=m+\binom{i+1}2 \qquad (1\le i\le Z).
\end{equation}

\paragraph{The first test.} Use the argument of Subsection~4 in \hyperref[sec:First180]{\S\ref*{sec:First180}} with
\[ d=\frac1m-\frac1B,\quad M_0=u/B,\quad U=\min\left(\frac nB,\min_{1\le i\le Z}\frac{p_i}{iB}\right).
\] These are upper bounds $M_0<.51$ on the individual ratios $n_j/B$ for $j>1$ and $U$ on their average. The same tangent argument works if $U\le.14$. If $M_0\le.25$, concavity suffices directly. Otherwise use Cauchy--Schwarz with lower denominator $1-M_0$. Thus the test is
\begin{equation}\label{First100:standard} (\sqrt d+\sqrt v)^2<\frac{.15}{1-2d/3},\qquad v=\frac{Z^2 U}{B} \begin{cases} 1/(1-U)& U\le.14\text{ or }M_0\le.25,\\ 1/(1-M_0)&\text{otherwise}. \end{cases}
\end{equation} The right side of the inequality is below $1/2$ since $d\le1/9$. The same share allocation as in that section proves the theorem whenever \eqref{First100:standard} holds.

\paragraph{Using a common set of vectors.} For each of the $K$ points let $W_i$ be its missed subset of $C$, $v_i$ the mean of the vectors on $W_i$, $x_i=\|v_i\|$ and $d_i=1/m_i-1/B$. Write $A=\sum_{j\in C}\|g_j\|^2$. The sum $U_i$ of squared deviations from $v_i$ on $W_i$ satisfies $U_i\le A-x_i^2/d_i$ by the zero sum on $C$. Since $W_i$ excludes the centre, $x_i\le\eta$. Averaging the squared constraints yields $1\le\|g_i+v_i\|^2+U_i/m_i$, hence
\[ 1-\|g_i\|^2\le 2x_i-x_i^2+U_i/m_i .
\] Indeed the right side is at least one if $U_i/m_i\ge 1-x_i^2$. Otherwise $\|g_i\|\ge\sqrt{1-U_i/m_i}-x_i>0$ and expansion suffices.

Set $X=\sum_i x_i$, $T_0=\sum_i1/m_i$, $P_0=B+\binom K2$ and $J=KP_0/(BK+P_0)$. We have $T_0\le1/9+2Z/(B-1)<1$ because $m_2\ge (B-1)/2$. Since $\sum n_i\le P_0$, concavity gives $\sum_i n_i/(B+n_i)\le J$. Cauchy--Schwarz now implies
\[ K-Q\le 2X-(1-T_0)A-\sum_i(1+B/n_i)x_i^2 \le 2X-(1-T_0)A-X^2/J .
\] Use the centred indicator vectors $h_i=\mathbf1_{W_i}/m_i-\mathbf1_C/B$ and $R_0=\sum_{i,j}|\langle h_i,h_j\rangle|$. We have $X^2\le A R_0$. Indeed take unit vectors $e_i$ parallel to $v_i$ when nonzero, and arbitrary otherwise. Then
\[ X^2=\left(\sum_{j\in C}\left\langle g_j,\sum_i h_i(j)e_i\right\rangle \right)^2 \le A\sum_{j\in C}\left\|\sum_i h_i(j)e_i\right\|^2\le A R_0 .
\] Maximizing the resulting quadratic in $X$ shows $K-Q\le R_0/(1-T_0+R_0/J)$. Therefore it remains to check
\begin{equation}\label{First100:joint} c R_0+.15T_0<.15,\qquad c=1-.15/J>0 .
\end{equation}

\paragraph{The common centre.} Let $d(x)=x/[B(B-x)]$. Then $\|h_i\|^2=d(n_i)$. For $i<j$ put $x=n_j\le n_i$. Since $|W_i\cap W_j|\le m_i$, $\langle h_i,h_j\rangle\le d(x)$. The lower bound is sharper because both contact sets contain the centre,
\[ \langle h_i,h_j\rangle =\frac{|W_i\cap W_j|}{m_i m_j}-\frac1B =\frac{|(C\setminus W_i)\cap(C\setminus W_j)|-n_i x/B}{m_i m_j} \ge\max\left(-\frac1B,\frac1{m_i(B-x)}-\frac{n_i}{m_i}d(x)\right).
\] Thus with $a_0=\max(1,n/m)$ and $b_0=\max(1,u/(B-u))$ put
\[ g(x)=\max\left(d(x), \min\left(\frac1B,a_0d(x)-\frac1{m(B-x)}\right)\right).
\] The absolute inner product is bounded by $g(x)$ if $i=1$ and by $b_0d(x)$ if $i>1$. Consequently the left side of \eqref{First100:joint} is at most
\[ c\,d(n)+.15/m+\sum_{i=1}^Z f_i(n_{i+1}),\qquad f_i(x)=c\big((1+2(i-1)b_0)d(x)+2g(x)\big)+\frac{.15}{B-x}.
\]

\paragraph{Finite maximization.} For the first $i$ tail contacts with sum at most $j\le p_i$ and last value at least $x$, let $F_i(x,j)$ bound the maximum sum of the first $i$ scores subject to \eqref{First100:contacts} and the ordering. Start with $F_0=0$ and use zero on empty ranges, including $x>u$ or $ix>j$. For $x=u,u-1,\ldots,1$ and $ix\le j\le p_i$ use
\[ F_i(x,j)=\max\left(F_i(x+1,j), F_{i-1}(x,\min(j-x,p_{i-1}))+f_i(x)\right).
\] This separates last values greater than $x$ from equality. Empty ranges assigned zero can only enlarge the bound because all scores are nonnegative. We test $c\,d(n)+.15/m+F_Z(1,p_Z)<.15$.

\subsection{Rational comparisons} In both branches iterate over $100\le r\le179$, $1\le Z\le11$ and $Z(Z+3)<r$. For $2\le D\le3Z+3$ and $0\le t<D$, the first test \eqref{First100:chord} passes $172\,701$ cases. The other cases use \eqref{First100:individual}, which passes for all $1\,354\,107$ feasible parameter tuples retained by the stated bounds, with at least one choice of $s$ in each. Both inequalities are cleared of denominators after multiplication by $120000$.

For $D=1$, loop over $S_*\le m<B$. Clearing radicals in \eqref{First100:standard} by testing positivity of the right side less $d+v$ and comparing its square with $4dv$ resolves $97\,445$ cases. All $315$ remaining cases pass \eqref{First100:joint} using the recurrence above. We scale the scores by a common integer and check integrality before using them. This completes the proof.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{A second pivot for 100 or more colours}\label{sec:TwoPivot100}
Use the minimizing graph $G$ in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, with $r\ge100$. That section uses \hyperref[sec:Half]{\S\ref*{sec:Half}}, whose main inequality will also be used directly here. 

\subsection{Statement and normalization}

Write $n=ar+1$, with $a<r/2$, $\alpha(G)\le a$ and $P(G)=2e(G)-rn\le r(r-a)$. We know that every $r$-set has at least three missing pairs, and for every $U$,
\begin{equation}\label{TwoPivot100:palette} m(U)\ge(r-1)(|U|-r),
\end{equation} where $m(U)$ counts missing pairs. Also every $r$-set has an independent $a$-set outside it. Let $Y_1=N[v]$ be a minimum closed neighbourhood, of order $r+Z$. We have
\[ 1\le Z,\qquad Z(ar+1)\le r^2+1,\qquad Za<r.
\] Indeed the minimum degree is at least $r$ and the sum of closed neighbourhood sizes minus $r$ per point is at most $r^2+1$. If $Z=1$ use $a<r/2$.

The weight units in this section are \emph{vertices}. Write $w$ for the weights in these units, $\ell$ for the lengths and $B$ for closed adjacency. Initially all weights and lengths are one. In a graph with independence cap $b$, use the parameters
\[ D=\sum w_i-br,\qquad T=\sum w_i(\ell_i-1)/r,\qquad A=w^\top Bw/r^2-2\sum w_i/r+b .
\] Thus $D=1$ and $A\le1-1/r+1/r^2$ initially. The test to preserve is
\begin{equation}\label{TwoPivot100:pal} t^\top Bt\le (r-1)\sum_i t_i^2/w_i+(\ell^\top t)^2/r \qquad(t\ge0).
\end{equation}

\begin{thm} Suppose $Y_1$ contains an $r$-set $V$ with $H\le8$ missing pairs. Then one or two eliminations preserve \eqref{TwoPivot100:pal}, lower the independence cap by that number and give either
\[ D\ge1.975,\quad T\le.05,\quad A+1.7T\le1, \qquad\text{or}\qquad D\ge2.11,\quad T\le.064,\quad A+1.7T\le1.05 .
\] In both alternatives $A\le1$.
\end{thm}

\paragraph{Replacement rule.} For clarity we recall the rule in these units. Delete a closed neighbourhood $Y$ of unit-weight, unit-length vertices and lower the cap by one. Create packets of length two on missing pairs $ij$ in $Y$ with weights $u_{ij}>0$. Put $q=\sum u_{ij}$, $p_i=\sum_j u_{ij}$ and require $p_i\le1$. A packet sees each old vertex seeing either endpoint. Two packets conflict if any endpoints agree or see each other, ignoring comparisons of flexible secondary endpoints only. Each packet has at most one such endpoint. An independent set containing packets lifts by choosing one primary per packet and one extra endpoint. One containing no packets can add the centre. To preserve \eqref{TwoPivot100:pal}, it suffices for arbitrary packet test weights $v_{ij}\ge0$ to have
\begin{equation}\label{TwoPivot100:transfer} \sum_{i\in Y}P_i^2-\frac{h^\top Bh}{r-1} \le\sum_{ij} v_{ij}^2/u_{ij},\qquad P_i=\sum_j v_{ij},
\end{equation} where $h_i$ is the total test weight as flexible secondary at $i$. Indeed put $P$ on $Y$ in the old test. After subtracting $h^\top Bh$ every required term is still present and the length sum is unchanged.

\subsection{Replacements beside an almost complete set}

Suppose a closed neighbourhood $Y$ of order $r+k$ contains an $r$-set $V$ with $3\le H=m(V)\le48$. Assume $0\le k\le4$. Every outsider has at most $H+1$ neighbours in $V$ by \eqref{TwoPivot100:palette}. In particular the centre belongs to $V$. Write $F=Y\setminus V$.

If there are two disjoint missing pairs in $V$, assign them weight $1/2$ each. Otherwise all missing pairs form a star or a triangle. Choose three and assign weight $1/4$ each. Write $j$ for the total internal packet weight, one or $3/4$. These packets are rigid. On each chosen pair the sum of the two endpoint loads is at most one, which proves \eqref{TwoPivot100:transfer} for them by Cauchy--Schwarz at each endpoint.

Let $C$ be $V$ minus the endpoints just used, at most four. Write $d_i$ for the missing degree inside $C$ at $i$. Set
\[ b_i=1+d_i/(r-1),\qquad f_x=\sum_{\substack{i\in C\\ ix\ {\rm missing}}}1/b_i,\qquad \rho_x=\frac{k(1/f_x-1/r)}{1+k(1/f_x-1/r)} \quad(x\in F).
\] Use the missing pairs $xi$ with $i\in C$, making $i$ flexible secondary, with weights $u_{xi}=(1-\rho_x)/(b_i f_x)$. We have
\begin{equation}\label{TwoPivot100:f} f_x\ge r-4-(H+1)-2H/(r-1)\ge r-L,\qquad L=\begin{cases}13.2&H\le8,\\54&H\le48\text{ in general}.\end{cases}
\end{equation} Consequently $p_i\le k/(r-L)$ on $C$, $p_x=1-\rho_x$ and
\begin{equation}\label{TwoPivot100:defect} q=k+j-\sum_F\rho_x\ge k+j-\frac{k^2L}{r(r-L)}.
\end{equation}

To see \eqref{TwoPivot100:transfer}, write $a_x=\sum_i v_{xi}$ and $Q_x=\sum_i b_i v_{xi}^2$. We have $h^\top Bh\ge(\sum h_i)^2-\sum d_i h_i^2$ by bounding twice each missing-pair product by a sum of squares. The form $\sum b_i h_i^2-(\sum h_i)^2/r$ is positive semidefinite since $\sum 1/b_i\le r$. Apply Cauchy--Schwarz in this form to the sum of the $k$ test vectors $(v_{xi})_{i\in C}$. The portion of the left side for flexible packets is thus at most
\[ \sum_F \big[a_x^2+k(Q_x-a_x^2/r)\big] \le\sum_F f_xQ_x/(1-\rho_x)=\sum_{xi}v_{xi}^2/u_{xi},
\] using $a_x^2\le f_xQ_x$. The endpoints are disjoint from the rigid ones. This finishes the construction.

\subsection{A small second neighbourhood}

Let $Y$ now be any closed neighbourhood in an induced subgraph of $G$, of order $r+s$, where $0\le s\le3$. We can obtain $q=s+.58$ in \eqref{TwoPivot100:transfer}. It suffices to obtain at least this much, since proportional thinning is allowed.

On all its missing pairs maximize $2\sum u_{ij}-\sum p_i^2$ with nonnegative packet weights. A maximum exists since the objective tends to minus infinity as the total weight grows. Its derivatives give $p_i+p_j\ge1$ on every missing pair, with equality on the positive weights. Thus $0\le p_i\le1$, $\sum p_i^2=\sum u_{ij}$ and the test holds with rigid packets.

Suppose $\sum p_i^2<s+.58$. The set $C=\{i:p_i<1/2\}$ is a clique of size $r-d$, with $d\ge1$. The remaining $K=s+d$ points have load at least $1/2$, so $K<4(s+.58)\le14.32$. List them by increasing number $f_i$ of missed points in $C$, breaking ties arbitrarily. By \eqref{TwoPivot100:palette} on $C$ together with the first $i$ points,
\[ i f_i\ge(i-d)(r-1)-\binom i2.
\] For $A_C=\sum_{j\in C}p_j^2$ we have $p_i\ge1-\sqrt{A_C/f_i}$ whenever $f_i>0$, by the missing-pair constraints. For any tail $J$ of positive $f_i$ this gives
\[ A_C+\sum_{i\in J}p_i^2\ge |J|-\left(\sum_{i\in J}1/\sqrt{f_i}\right)^2
\] by using $p_i^2\ge1-2\sqrt{A_C/f_i}$ and completing the square.

If $d\ge4$ take the tail after the first $d$ points. The table lists lower bounds for the first three entries in the tail, when present. Use $K\le14$ and $d\le11$.
\[
\begin{array}{c|ccc} d& f_{d+1}& f_{d+2}& f_{d+3}\\\hline 1&49&65&73\\ 2&32&48&58\\ 3&24&38&47\\ 4&18&31&40\\ 5,6&12&22&29\\ 7,8&7&16&22\\ 9,10,11&3&10&15
\end{array}
\] For each of the last four rows the square of the sum of the three inverse square roots is less than $d/4-.58$. Since the first $d$ loads are at least $1/2$, we obtain $\sum p_i^2>s+.58$.

If $d\le3$ and $f_d\ge16$, use instead the tail starting at $d$. In each of the first three rows the square of the sum of the three inverse square roots plus $1/4$ (added before squaring) is less than $1+(d-1)/4-.58$. This again gives $\sum p_i^2>s+.58$. In the remaining case $C$ together with the first $d$ points is an $r$-set with at most $15d+\binom d2\le48$ missing pairs. Apply Subsection~2 and \eqref{TwoPivot100:defect}, with $k=s$. Indeed $.75-9(54)/(100\cdot46)>.58$.

\subsection{The first pivot}

Take $Y_1$ and $V$ as in the theorem. An independent $a$-set outside $V$ must cover $V$. Call the other colours occurring on missing pairs of $V$ foreign. A foreign colour is light if one vertex covers its edges on $V$, and heavy otherwise. Write $l,h$ for the counts of light and heavy colours, so $l+2h\le8$.

The outside points missing a given light colour to $V$ form a clique in it, by taking two such points with $V$ minus a covering vertex. Any two of these cliques meet in at most one point. An outside point with $p$ neighbours in $V$ misses at least $p-1$ of the foreign colours to $V$. Thus $\sum(p-h-2)_+\le\binom l2$ over all outside points. By counting contacts from the independent $a$-set we obtain
\begin{equation}\label{TwoPivot100:aclass} r\le(h+2)a+\binom l2,\qquad r\le(h+1)a\text{ if }l=0.
\end{equation} For $h=0,1,2,3,4$ these bounds and $Za<r$ give respectively $Z\le2,3,4,5,4$. If $Z=5$ then $h=3$ and $5a=r-1$.

Suppose there are two disjoint missing pairs in $V$. We can rule out $Z=5$. The total excess above minimum degree would be at most $r^2+1-5(ar+1)<r$. But each missing pair jointly sees at least $r+1$ outside points by the joint neighbourhood bound in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}. Thus the excess on the four endpoints is at least $2r+2-4Z-2H>r$, since the outside degree at a point of $V$ equals $Z$ plus its excess and its missing degree in $V$.

Apply Subsection~2 with $k=Z\le4$. In this matching case, $q\ge Z+.975$ by \eqref{TwoPivot100:defect}. This gives $D\ge1.975$, $T=q/r\le5/r$. Let $M$ be the zero-diagonal missing-pair matrix on $Y_1$. By minimum degree each point there sees at least its missing degree outside $Y_1$. The new internal closed form is at most $q^2$. Counting the old internal form and the loss on edges leaving $Y_1$ therefore gives
\[ r^2(A-A')\ge2qr+Z^2-q^2+ ({\bf1}-p)^\top M({\bf1}-p)-p^\top Mp \ge 2qr-5q^2\ge1.7qr ,
\] since $\sum p_i=2q$ and $q\le5$. This proves the first alternative.

Now suppose that $V$ has no two disjoint missing pairs. Each foreign colour can be covered by one vertex. Indeed there must be at least two such colours since otherwise $r\le2a$ by counting contacts. Each is therefore a proper subset of a star or a triangle. In particular $h=0$, so
\begin{equation}\label{TwoPivot100:largea} a\ge(r-28)/2,\qquad 1\le Z\le2.
\end{equation} Apply Subsection~2 with $k=Z$ using three rigid packets.

\subsection{Finding the second centre}

Put $R=V(G)\setminus Y_1$, $N=|R|=(a-1)r+1-Z$ and $s_y=|N_G[y]\cap R|-r$ on $R$. Let $S\subseteq Y_1$ consist of $F=Y_1\setminus V$ and the endpoints of the three rigid packets. Thus $|S|\le6$. Call $y\in R$ good if it misses every point of $S$. We will find a good $y$ with $s_y\le3$.

For a subset $W$ of $Y_1$ put $E_W=\sum_{x\in W}(\deg_G(x)-r-Z+1)$, which is nonnegative. Write $E=E_{Y_1}$. We claim that $E_S\le(17.75+Z)r-30$. Apply the main packing inequality in \hyperref[sec:Half]{\S\ref*{sec:Half}} to $G-S$, with cap $a$, surplus $1-|S|$ and no $r$-clique. It gives
\[ P(G-S)\ge 2(r-1)(1-|S|)+(r-5)(a+1-|S|).
\] On the other hand $P(G-S)=P(G)-2\sum_S\deg_G(x)+2e(S)+r|S|$. Writing $\Lambda=r(r-a)-2(r-1)-(r-5)(a+1)$, we get
\[ E_S\le\Lambda/2+(r-3.5)|S|+e(S)\le(17.75+Z)r-30 ,
\] since $\Lambda=r(r-2a)-3r+5a+7\le27.5r-63$ by \eqref{TwoPivot100:largea}, and $|S|\le Z+4$.

Each point of $Y_1$ has outside degree equal to its missing degree there plus its excess over the minimum degree in $G$. The $Z$ points of $F$ each miss at most $r+Z-1$ points. On the chosen endpoints in $V$ the total missing degree is at most $4Z+2H$. Thus the number $B_0$ of points that are not good is at most $E_S+Zr+Z(Z-1)+4Z+16$.

Write $m_1=m(Y_1)$. There are $2m_1+E$ edges leaving $Y_1$. Subtracting the contribution of $Y_1$ and these edges from the total closed degree excess, and using minimum degree, gives
\[ \sum_R s_y\le r^2+1-Z(r+Z)-2m_1-2E,\qquad \sum_R(Z-s_y)_+\le2m_1+E .
\] If every good point had $s_y\ge4$, then
\begin{align*} 4N&\le \sum_R s_y+(4-Z)B_0+\sum_R(Z-s_y)_+\\ &\le r^2+1-Z(r+Z)+(3-Z)E_S+ (4-Z)(Zr+Z(Z-1)+4Z+16)\\ &\le r^2+39.5r,
\end{align*} testing $Z=1,2$. This contradicts $4N\ge2r^2-60r-4$ for $r\ge100$.

\subsection{The combined energy estimate}

Take the good point just found and put $Y_2=N_G[y]\cap R$, $s=s_y$. We have $-9\le s\le3$ since $y$ sees no point of $F$ and at most $H+1\le9$ points in $V$. Immediately after the first elimination discard every packet seeing $y$. No rigid packet is discarded. Since $y$ misses $F$, the total discarded weight is at most
\[ 9Z/(r-13.2)<.208
\] by \eqref{TwoPivot100:f}. This deletion preserves both the cap and \eqref{TwoPivot100:pal}. By \eqref{TwoPivot100:defect} the remaining first packet weight satisfies $Z+.535\le q_1\le Z+.75$. The second closed neighbourhood is now exactly $Y_2$, all raw. If $s<0$ take $q_2=0$, and otherwise take $q_2=s+.58$ by Subsection~3. Thus with $q=q_1+q_2\le6.33$,
\[ D=1+q-Z-s\ge2.11,\qquad T=q/r\le.064.
\]

It remains to bound $A$. Write $m_2=m(Y_2)$ and $e_{12}=e(Y_1,Y_2)$. For $i\in Y_2$ let $d_i$ be its missing degree there and $p_i$ its total packet load from the second step. The number of its neighbours outside $Y_1\cup Y_2$ is at least $d_i+Z-s-\deg_{Y_1}(i)$ by the original minimum degree. No packet uses vertices of both neighbourhoods. The cross term to the surviving raw points therefore decreases by at least
\[ 2\sum_{Y_2}(1-p_i)(d_i+Z-s)-2e_{12}.
\] The last term cancels the old internal cross term between the two neighbourhoods. The new internal closed form is at most $q^2$. As in Subsection~4 we have $2m_2-2\sum_{Y_2}p_i d_i\ge-4q_2^2$. Consequently
\[ r^2(A-A')\ge 2qr+Z^2+s^2-q^2-2m_1-4q_2^2+ 2(Z-s)(r+s-2q_2).
\] Use $m_1\le Zr+\binom Z2+H\le Zr+9$ to obtain
\begin{align*} r^2(A-A')&\ge 2r(q-s)-J,\\ J&=18+q^2+4q_2^2-Z^2-s^2-2(Z-s)(s-2q_2).
\end{align*} For $s<0$ we have $q_2=0$, so $J\le18+2.75^2+81+36<143$. For $0\le s\le3$, substitute $q\le Z+s+1.33$, $q_2=s+.58$ and test $Z=1,2$ to obtain $J\le110$. In both cases $q-s\ge2.11$, so $A'\le A$.

Finally $A\le1-1/r+1/r^2$ gives
\[ A'+1.7 T\le1+\frac{2s-1-.3q}{r}+\frac{J+1}{r^2}.
\] When $s<0$ this is below one. When $0\le s\le3$, use $q\ge s+2.11$ to bound the middle numerator by $3.467$, giving less than $1.05$ for $r\ge100$. This proves the second alternative of the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The induction for 65 to 99 colours}\label{sec:Extension65}
We use the notation and quadratic bounds of \art{Extension100}, together with \art{PotentialB} and \art{SDP}.

\subsection{The weighted bound}

Let $\delta=1/r$, $\sigma=1-\delta$ and $\gamma=2.78$. Assume the two tests in \hyperref[sec:Extension100]{\S\ref*{sec:Extension100}.1}, with $\alpha\le b$. As before set
\[ m=\sum w_i,\quad D=(m-b)/\delta,\quad T=\sum w_i(\ell_i-1), \qquad A=w^\top Bw-2m+b .
\]
\begin{thm}\label{Extension65:main} Suppose $65\le r\le99$, $D\le2.1$, $A\le1$, and $A+1.64T\le1.073$. Then $D\le \Phi(A,T)<2.1$, where
\[ \Phi(A,T)=p_0 A+w_0 A^2+n_0 A^3+ T(g+t_0 A+y A^2)+j_0 AT^2+K T^3 .
\] The entries below are the coefficients multiplied by $10^4$.
\[
\begin{array}{c|rrrrrrrr} r&p_0&w_0&n_0&g&t_0&y&j_0&K\\\hline 65\text{--}70&16580&50&2380&28020&0&9430&8620&520\\ 71\text{--}79&16425&260&2175&28000&0&9140&8790&470\\ 80\text{--}99&16500&0&2250&28020&50&8970&8240&420
\end{array}
\] If $A+1.64T\le1$ then $\Phi(A,T)<1.964$.
\end{thm} The upper bounds follow by monotonicity, subdividing $0\le A\le1$ into intervals of width $.001$ and using the upper endpoints in both variables. 

Take a failure of $D\le\Phi$ with $b$ least. Then $D>0$ and $T<.655$. The clique case $b=1$ gives $D\le(2+.655)T/\sigma<2.8T$ if $T>0$ and $D\le0$ otherwise. Hence $b\ge2$. As in \hyperref[sec:Extension100]{\S\ref*{sec:Extension100}}, a minimum closed neighbourhood $Y$ has weight $1+z$ with $z>0$, and
\begin{align} bz&\le A+2.1\delta,\quad rz\le b-1+2.1\delta+2T+T^2/2,\label{Extension65:z}\\ rz^2&\le A+2.1\delta+(2.1\delta-1+2T+T^2/2)z .\label{Extension65:zz}
\end{align} Thus $z<.12$. Indeed $b\ge9$ suffices by the first bound. For $b\le8$, if $z\ge.12$, substitute $T\le(1.106-.12b)/1.64$ in the second bound. Its right side increases with $b$ and stays below $7.8$. Also $rz^2\le1.10$ by \eqref{Extension65:zz}, splitting at $T=.4$.

\subsection{How much mass meets the clique}

Apply the semidefinite construction at $\beta=\gamma\delta$ and threshold $1/2$, thinning to $q\le z$ if necessary. Put $R=(z-q-\beta\Delta)_+$. The new estimates, for a common row, are
\begin{align} A-A'&\ge2q-\eta q^2\ge1.64q,\label{Extension65:speed}\\ R&\le\delta z L,\qquad L=C_0rz^2+1.1z+M\gamma T+.012 .\label{Extension65:loss}
\end{align}
\[
\begin{array}{c|rrr} a&\eta&C_0&M\\\hline {}[1,1.05]&2.034&.34&.48\\ {}[1.05,1.15]&2.098&.26&.46\\ {}[1.15,1.8]&2.463&.06&.42\\ {}[1.8,4]&3&0&.36
\end{array}
\] If $R=0$ use the last row and the drop estimate of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}}. Otherwise, retain its notation $C=\{i:t_i>0\}$, $L_1=Y\setminus C$, $c=w(C)$, $k=w(L_1)$, $d=k-z=1-c$, $a=\max(1,k/z)$, $p=P/z$, $e=E/z$. Here we write $L_1$ to avoid confusion with the scalar $L$. In particular $k\le4z$ and
\[ P=E+\sum_C w_i\|g_i\|^2+ \frac{\|\sum_Cw_i t_i g_i\|^2}{B_*-\sum_C w_i t_i^2},\quad E=\sum_C w_i\lambda_i,\quad \lambda_i=\beta(\ell_i-1).
\] We have $B_*\le b_0=\max(c,\sigma)$ since the points with $t_i<1$ have total weight at most $4z<\sigma$.

Let $j$ be the mass of packets meeting $C$. The primal matrix constraint tested on the indicator of $L_1$ gives
\[ j+4(q-j)\le k .
\] Indeed its right side is exactly $k$ since $t$ vanishes on $L_1$, and each pair has either one or two endpoints there. This also holds in the limit construction by fixing the support along the subsequence and testing on the final $L_1$ before passing to the limit. Indeed the extra term there is bounded by $(\sum_{L_1}w_i t_i)^2/\sum_{L_1} w_it_i(1-t_i)$ for the approximating coordinates, which tends to zero since each tends to zero on $L_1$ (use zero for a vanishing numerator). Thinning only decreases the left side. All pairs meeting $C$ are flexible there. By \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}},
\[ A-A'\ge2q+z^2-4q^2+j^2,\quad z^2+j^2\ge z^2+(4q-az)_+^2/9\ge q^2(1+(4-a)^2/9).
\] The last inequality follows by differentiating in $z\ge q$. This gives \eqref{Extension65:speed} and preserves both bounds on $A',T'$.

\subsection{The loss estimate}

When $a\ge2.1$ and $z\ge.07$, or $a\ge1.8$ and $z\ge.097$, use \hyperref[sec:High65]{\S\ref*{sec:High65}} included with this section. Its minimality hypothesis holds since $\Phi$ increases in both arguments and is strictly below $2.1$ in the invariant region. It gives \eqref{Extension65:loss} with the length in $Y$ in place of $T$. We now treat the rest.

For $x\in L_1$ let $f$ be the mass missed in $C$, $u=1-f/c$, $\lambda=\lambda_x$, $r_x=1-\|g_x\|^2-\lambda$. As before
\[ r_x\le\min(.75-.5\lambda,1-\lambda),\qquad R\le-d-P+\sum_{L_1} w_xr_x .
\] We retain the two lines of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.3} for $0\le\lambda\le1$, in the form
\begin{equation}\label{Extension65:basic} r_x\le\frac{\kappa V(1-\lambda)+E}{F+\kappa V} +\frac{P-E}{\kappa}.
\end{equation} Take $F=f,V=1,\kappa>0$, or $F>0$ a lower bound for the missed mass with $t_i=1$, $V=1-F/b_0$, $0<\kappa\le\sigma$. Also if $f\le k$, \hyperref[sec:Extension100]{\S\ref*{sec:Extension100}.3} gives
\begin{equation}\label{Extension65:cap} k r_x-P\le k(.75-.5\lambda)-f/4-E/2.
\end{equation}

\paragraph{Missed points on the threshold.} Let $m_0$ be the missed mass on $C$ with $t_i<1$. Here $2\|g_i\|^2+\lambda_i\ge1/2$, so $m_0\le4P-2E$. Use $F=f-4P+2E$ in the centred bound when positive. If we further know $4P l\le m_0\le4P h$ with $0\le l\le h\le1$, we may increase $F$ to $\max(F,f-4Ph)$. For this $F>0$ two more lines are available,
\begin{align} r_x&\le\frac{\kappa(1-\lambda)}{F+\kappa} +\frac{(1-l)P}{\kappa},\quad \kappa>0,\label{Extension65:new1}\\ r_x&\le\frac{\kappa V(1-\lambda)}{F+\kappa V} +\frac{(1-3l/4)P}{\kappa},\quad V=1-\frac{F}{b_0+12P},\quad 0<\kappa\le\sigma .\label{Extension65:new2}
\end{align} For \eqref{Extension65:new1} omit the rank term and use only the remaining missed points, whose cost is at most $P-m_0/4$. In the averaging argument for \eqref{Extension65:basic} the coefficient on their length term is at most $1/\kappa$.

For \eqref{Extension65:new2}, in the cost on the missed points with $t_i<1$ keep only one quarter of their diagonal and length terms. This frees at least $3m_0/16$. To check the effect on the rank estimate, let $U$ be the missed points with $t_i=1$, of mass $f_0\ge F$. In applying Cauchy--Schwarz to the vectors outside $U$ and the rank term, let $b_i=1/4$ on the discounted points and $1$ elsewhere. The denominator controlling $\|\sum_U w_i g_i\|^2$ is now at most
\[ B_*-\sum_C w_it_i^2+\sum_{C\setminus U}w_it_i^2/b_i \le b_0-f_0+3m_0\le b_0+12P-f_0 .
\] Thus the centred proof applies with the larger denominator parameter. The length on $U$ costs at most $1/\kappa$ per unit since $F+\kappa V\ge\kappa$. This proves \eqref{Extension65:new2}.

\subsection{The quadratic test and pointwise estimates}

Let $t$ be an upper bound on $T$. Use
\[ Y_0=1+2.1\delta-z(rz+1-2.1\delta),\quad t=\min\left(.655,\frac{Y_0+.073}{1.64-2.4z}, \frac{1.073+2.1\delta-bz}{1.64}\right).
\] This follows from \eqref{Extension65:z}--\eqref{Extension65:zz}. Define
\[ \tau_0=\frac{2(1+z)+t}{\gamma},\qquad \tau_C=\frac{2c+t}{\gamma\sigma},\qquad n=\big(c(u-\delta)-E/\gamma\big)_+,\quad \phi_x=\frac{(n-\tau_0\lambda/2)_+^2}{\sigma(\sigma+\delta k)}.
\] We have $\tau_0\le\sigma$ since $1.106-65z^2-.967z<(.737-2z)(1.64-2.4z)$ for $z\ge0$. For $c\le1$, the quadratic test gives
\begin{equation}\label{Extension65:quad} \sum_{L_1} w_x\phi_x\le dc+\tau_C E .
\end{equation} Indeed use $w$ on $C$, $h_xw_x$ on $L_1$ and zero elsewhere, where $0\le h_x\le1$, $S=\sum_{L_1} h_x w_x$. The length term on the right of the test is bounded above by
\[ \delta(c+S)^2+\frac{2c+t}{\gamma}E+ \frac{2S}{\gamma}E+\tau_0\sum_{L_1}w_x h_x\lambda_x .
\] This follows by expansion since the tested excess length is at most $T$. Bound $S^2\le k\sum_{L_1} w_x h_x^2$ and optimize at $h_x=(n-\tau_0\lambda/2)_+/(\sigma+\delta k)\le1$.

Take $B_1=\max(.84,2-a)$ for $a\le1.15$, $.87$ for $1.15\le a\le1.5$, and $.80$ for $a\ge1.5$. In the first row only put $\xi=\min(.016,2(P-.017)_+)$, and elsewhere take $\xi=0$. Use $\mu=Mz+\xi$. The scalar comparison for $k\ge z$ is
\begin{align} -p+(B_1\tau_C-\mu)e+ a(r_x-B_1\phi_x-\mu\lambda)&\le G,\label{Extension65:point}\\ G=(a-1)(1-B_1c)+C_0z^2+1.1\delta z+.012\delta &-\xi\gamma\delta T/z .\notag
\end{align} All multipliers are common to the points. Average with weights $w_x/k$ and use \eqref{Extension65:quad} and $E+\sum_{L_1}w_x\lambda_x\le\gamma\delta T$. The extra charge $\xi$ cancels, giving \eqref{Extension65:loss}.

If $0<k<z$, take $B_1=1$ and use $c=1$ in $n$. The same test with that smaller choice gives \eqref{Extension65:quad} with right side replaced by
\[ d+\frac{2+t+E/(\gamma\sigma)}{\gamma\sigma}E
\] by completing the square in $c-1$. In \eqref{Extension65:point} use this adjusted coefficient for $\tau_C$, omit $(a-1)(1-B_1c)$, and initially take $k/z$ as the factor of the bracket. When the bracket is nonpositive, the scalar check verifies the inequality with the bracket omitted. Otherwise increase its factor to one and use $k=z,c=1$ for the lines and the test. The comparison in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.4} still applies. Indeed $f/c=1-u$, each mass subtracted from $f$ to form $F$ is nonnegative, and $(b_0+12P)/c\le1+12P$. For \eqref{Extension65:cap} use $2P-E\ge (1-u)(1-s_x)$ where $s_x=2\|g_x\|^2+\lambda$, when $s_x\le1$, and the same bound is trivial for $s_x>1$. For $k=0$ the adjusted right side of \eqref{Extension65:quad} is nonnegative, and $E\le\gamma\delta T$ gives $R\le z-P\le((2+t+\delta t/\sigma)/(\gamma\sigma)-1)E\le0$.

For $\lambda>1$ use $1-\lambda$ starting at $\lambda=1$. All other upper bounds used at one are nonnegative as bounds on $r_x$. In particular in \eqref{Extension65:cap}, $f\le k$ and $P\ge E$ suffice. The rate at which $\phi_x$ decreases is at most $\tau_0/\sigma\le1$, so \eqref{Extension65:point} follows from the check at one.

\subsection{The finite comparison}

Apply \hyperref[sec:Extension100]{\S\ref*{sec:Extension100}.5} with the following changes. Split the four rows also at $a=1.5,2,2.2,2.4,2.5,3,3.5$. The eleven resulting intervals are numbered from zero. In intervals 4 and 5 it suffices to check $z\le.097$, and from interval 6 on $z\le.07$. Start with $rz^2\le1.10$, $0\le p\le1-a/4$ except at $a=1$ where $p\le1$, and $0\le u\le1$. The upper bounds on $t$ use the same integer lower bound on $b$ as in that extension, with the new constants.

The box lower bound for $G$ takes $a_-,(B_1)_+,c_+$ in the first term and upper endpoints in the subtracted term, including the upper bound on $t$ for $T$. Use the lower endpoint for $\xi$ in $\mu$. Increase the coefficient $\tau_C$ by the stated correction whenever $a_-=1$. As before, multiply each complete inequality by $a_-/a$, bounding a term $x$ outside the bracket by $\max(x,a_-x/a_+)$. Here
\[ n_-=\big(c_-(u_- -\delta_+)_+-E_+/\gamma\big)_+ .
\] The subtracted tangent for the bracket uses
\[ a_- B_0 h(2n_--h-(\tau_0)_+\lambda)+a_-\mu_-\lambda,\qquad B_0=\frac{(B_1)_-}{(1-\delta_-)(1-\delta_-+\delta_- k_+)},
\] for any $0\le h\le n_-$. The denominator decreases with $\delta$ since $k<1$. For \eqref{Extension65:new1}--\eqref{Extension65:new2}, using $\kappa=k/w$ as in that extension, the coefficients of $p$ including the initial $-p$ are $(1-l)w-1$ and $(1-3l/4)w-1$ respectively. Use $b_0+12P$ rounded upwards in the latter. We may split $e/p$ into four quarters, and $m_0/(4P)$ into eight equal intervals $[l,h]$. If $P=0$ the corresponding numerators vanish. These splits only refine the line estimates.

The integer scale is $10^{10}$. The integer operands of the directed products and quotients are exactly representable at 53 bits of precision. The product followed by division has relative error at most $3\cdot 2^{-53}$, and the absolute value checked before rounding is at most $1.2\cdot10^{13}$. Thus the guard $.01$ covers both this error and rounding the addition or subtraction of the guard. All other bounds use integer sums, small integer divisors or exact dyadic fractions of the grid weights. Tangent locations need only be valid grid points. 

 Here $r,R$ are inclusive and the interval indices run from $i$ through $j-1$. The last column gives terminal box counts.
\[
\begin{array}{rrrr|l} r&R&i&j&\text{counts}\\\hline 65&70&0&1&3075624\\ 70&85&0&1&7843939\\ 85&99&0&1&1815855\\ 65&74&1&6&140687,\ 3872020,\ 14182624,\ 1807259,\ 5719463\\ 74&99&1&6&99473,\ 1144151,\ 7431400,\ 1573384,\ 5552128\\ 65&99&6&11&12220,\ 9972,\ 12001,\ 7381,\ 2942
\end{array}
\] Together with the large neighbourhood estimate this proves \eqref{Extension65:loss}.

\subsection{Checking the induction}

Put $h=2-\eta q$ and $a'=A-hq$. We have $a'\ge A'\ge0$ by \eqref{Extension65:speed}. Define
\begin{align*} S&=p_0+w_0(A+a')+n_0(A^2+Aa'+a'^2) +T(t_0+y(A+a'))+j_0 T^2,\\ H&=h S-[g+t_0a'+y a'^2+j_0a'(2T+q)+K(3T^2+3qT+q^2)],\\ W&=g+t_0a'+y a'^2+j_0 a'(T+q)+K(T+q)^2.
\end{align*} Then $qH=\Phi(A,T)-\Phi(a',T+q)$ and $W$ is the chord slope of $\Phi(a',\cdot)$ from zero to $T+q$, interpreted continuously. Since $0\le\Delta\le T$ and the potential is convex in the second argument,
\[ \Phi(A,T)-\Phi(A',T+q-\Delta)\ge qH+\Delta W .
\]

The following inequalities hold throughout the invariant region,
\begin{equation}\label{Extension65:bounds} L<1,\qquad H\ge\frac L{1-L/r},\qquad W\ge\frac\gamma{1-L/r}.
\end{equation} We reduce the proof to rational comparisons. First $H$ decreases with $q$ on $[0,.12]$, even if extending the interval makes $a'$ negative. Indeed $-.24\le a'\le A\le1$, $S>1.48$, and with $d_0=2-2\eta q\in[0,2]$ the derivative is at most
\[ -\eta S+d_0\big[t_0+2ya'+j_0(2T+q) -h(w_0+n_0(A+2a')+Ty)\big]-j_0a'<0 .
\] The bracket is at most $1.3$ by $A+2a'\ge3a'$, $0\le2y-3hn_0\le.82$, $h\ge1.64$ and $T\le.655$.

Let $r_0$ be the least $r$ in the selected coefficient row, and take a rectangle $[x,X]\times[l,v]$ for $(A,T)$. With $d_1=2.1/r_0$ rounded up, round the positive root $U$ of
\[ r_0U^2=X+d_1+(d_1-1+2v+v^2/2)U
\] upwards as well. Then $z\le U$ by \eqref{Extension65:zz}. Substituting \eqref{Extension65:zz} first in $L$ gives a positive coefficient on $z$ since $1.1>C_0$. Hence
\[ L\le L_*(T):=C_0r_0U^2+1.1U+M\gamma T+.012 .
\] For $W$ use $a'\ge\max(0,x-2Q)$, $T+q\ge l$ with $Q=\min(U,.12)$, and compare with $\gamma/(1-L_*(v)/r_0)$. For $H$ take $q=Q$. As a polynomial in $A,T$ at fixed $Q$, its coefficients of $A^2,T^2$ are $3hn_0-y$ and $hj_0-3K$, both at most two. Subtracting $L_*(T)/(1-L_*(T)/r_0)$ can only decrease the separate second derivatives. By linear interpolation in each variable the minimum difference is at least the least corner difference minus
\[ ((X-x)^2+(v-l)^2)/2 .
\] We check positivity with this deduction, rounding $L_*$ upwards at the endpoints. Coordinates have scale $10^9$ and $U$ is rounded to a multiple of $10^{-6}$, so $h$ is exact on the grid. A failed test bisects the longer side. Rectangles disjoint from the region by their lower endpoints may be discarded. The respective numbers certified in the four rows of Subsection~2 are
\[
\begin{array}{c|rrrr} 65\text{--}70&1646&144&44&60\\ 71\text{--}79&1914&146&43&50\\ 80\text{--}99&592&96&33&27
\end{array}
\] Now $z\le q+\gamma\delta\Delta+R$. By \eqref{Extension65:loss} and \eqref{Extension65:bounds},
\[ D-D'\le R/\delta+\gamma\Delta \le \frac{Lq+\gamma\Delta}{1-L/r} \le Hq+W\Delta\le\Phi(A,T)-\Phi(A',T').
\] The new graph satisfies both tests, $D'\le D\le2.1$, and the required bounds on $A',T'$. This contradicts minimality, proving Theorem~\ref{Extension65:main}.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\subsection{Returning to the colouring}

Take the minimizing graph of \hyperref[sec:SDP]{\S\ref*{sec:SDP}.1}. As in \hyperref[sec:Extension100]{\S\ref*{sec:Extension100}}, the packing and mandatory-vertex arguments apply. Every $r$-set has at least three missing pairs. If some $r$-set in a minimum closed neighbourhood has at most eight, use \hyperref[sec:TwoPivot65]{\S\ref*{sec:TwoPivot65}} together with \hyperref[sec:Small65]{\S\ref*{sec:Small65}}. They give either $D'\ge1.964$ and $A'+1.7T'\le1$, or $D'\ge2.2$, $A'\le1$ and $A'+1.7T'\le1.073$. Scale to $D'=2.1$ if necessary. The remaining cap is positive since the original cap is at least $r/9$. Both tests persist, including the linear one by lifting to both endpoints in the two disjoint neighbourhoods. This contradicts Theorem~\ref{Extension65:main}.

In the other case use \hyperref[sec:First60]{\S\ref*{sec:First60}} with its table of gains $G_0$ for $D_0=r-|C|=1$, or $G_0=.85$ when $D_0\ge2$. For neighbourhood order $r+Z$, where $1\le Z$ and $Z(Z+3)<r$, thin to $q=(Z+G_0)/r$ and write $z=Z/r$. We have $D'=1+G_0$, $T'=q$. The indicator estimate of Subsection~2 still applies since the same primal matrix constraint holds with the centre coordinate fixed. Hence with $j_*=(4q-(Z+1)/r)/3$ for $D_0=1$ and $j_*=0$ otherwise,
\[ A'\le1-\delta+\delta^2-2q+4q^2-z^2-j_*^2 .
\] For the first step we use this upper bound for each $r,Z$ in both cases and check $A'\le1$, $A'+1.64T'\le1.073$ and $\Phi(A',T')<1+G_0$. This contradicts Theorem~\ref{Extension65:main} again and completes the extension.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Large neighbourhoods for 65 to 99 colours}\label{sec:High65}
We prove the loss estimate at a weighted elimination step when the minimum neighbourhood is large and much of it lies outside the chosen clique. We use a weighted independent-set estimate on those outside vertices. A second improvement retains the vectors on the threshold ties when estimating the cost of a missed set. 

\subsection{Hypotheses and statement} Take $65\le r\le99$, $\delta=1/r$, $\sigma=1-\delta$ and $\beta=2.78\delta$. Use the notation of \hyperref[sec:Extension100]{\S\ref*{sec:Extension100}}. In particular the closed adjacency matrix $B$ has positive vertex weights $w$, lengths $\ell_i\ge1$ and independence cap $b\ge2$. The mass is $m=b+\delta D$, $A=w^\top Bw-2m+b$, $T=\sum_iw_i(\ell_i-1)$, and
\[ 0<D\le2.1,\qquad A\le1,\qquad A+1.64T\le1.073.
\] Assume the two tests, with $\Gamma$ denoting the slack of the first,
\begin{align} \Gamma(X)&=\sigma\sum_i X_i^2/w_i+\delta(\ell^\top X)^2-X^\top BX \ge0\quad(X\ge0),\label{High65:gamma}\\ X^\top BX&\le(\ell^\top X)^2-2\sigma(\ell^\top X-1) \quad(0\le X_i\le w_i).\label{High65:lin}
\end{align} Let $Y$ be a minimum-weight closed neighbourhood of mass $1+z$. We use the standard minimality consequence that deleting a nonempty independent set's closed neighbourhood cannot remove weight at most the size of the set while not increasing $A$ at the correspondingly reduced cap. Indeed this leaves $T$ no larger and $D$ no smaller before any scaling. Scaling to $D=2.1$ if needed preserves both tests and does not increase $A$ or $T$. This consequence thus holds for a minimal failure of an upper bound on $D$ increasing in $A,T$.

Use the fixed point construction of \hyperref[sec:SDP]{\S\ref*{sec:SDP}} at threshold $1/2$. Keep the notation $q,\Delta$ for packet mass and removed excess length. As in \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.3}, let $C=\{i\in Y:t_i>0\}$, $L=Y\setminus C$, $c=w(C)$, $k=w(L)$ and $d=1-c=k-z$. Set $a=k/z$, $v=\sum_{i\in Y}w_i(\ell_i-1)$.

\begin{thm} For $.07\le z\le.12$ and $a\ge2.1$, or for $.097\le z\le.12$ and $a\ge1.8$, we have
\[ R=(z-q-\beta\Delta)_+\le z D_0,\qquad D_0=\delta(.012+1.1z)+.36\beta v .
\]
\end{thm}

It suffices to treat $R>zD_0$. Then $q<z$, so no thinning was needed. Write $\lambda_i=\beta(\ell_i-1)$ and let $P,E$ denote the cost on $C$ and its length term. The vector certificate gives
\begin{align} E&=\sum_Cw_i\lambda_i,\qquad P=E+\sum_C w_i\|g_i\|^2+ \frac{\|\sum_Cw_i t_i g_i\|^2}{B_*-\sum_Cw_it_i^2}, \label{High65:P}\\ P+\sum_{x\in L}w_x(\|g_x\|^2+\lambda_x)&\le z-R,\qquad 2\|g_i\|^2+\lambda_i\ge1/2\quad(t_i<1),\label{High65:cert}\\ \|g_i+g_x\|^2+\lambda_i+\lambda_x&\ge1 \qquad(ix\text{ missing}).\label{High65:miss}
\end{align} In \eqref{High65:P}, $B_*=\max(\sigma,\sum w_it_i,1+z-\sum w_it_i)$. The points with $t_i<1$ have total weight at most $4z$. Thus $a\le4$, $c\le1$, $B_*\le1$, and $c\ge k$. In the rank term one may increase $B_*$ to one, retaining all the lower bounds on $P$ proved below. Since $E+\sum_L w_x\lambda_x=\beta v$, \eqref{High65:cert} implies
\begin{equation}\label{High65:omega} 0\le4P-2E\le F_*:=4z-k-4zD_0-2\beta v .
\end{equation} The left side also bounds the mass of points in $C$ with $t_i<1$.

\subsection{Two estimates for a missed set} For $x\in L$ write $f$ for its missed mass in $C$, $y=f/k$, $\lambda=\lambda_x$, $r_x=1-\|g_x\|^2-\lambda$. Fix $0\le\alpha\le1/2$. We bound
\[ r_x+\alpha\lambda-(P-\alpha E)/k\ \le\ U(y).
\] For $0\le y\le1$ use $U(y)=.75-y/4$. Indeed $s_i=2\|g_i\|^2+\lambda_i$ satisfies $s_i+s_x\ge1$ on a missing pair. Hence $2P-E\ge f(1-s_x)$, while $s_x\ge1/2$, giving this bound.

For $y\ge1$, take a nonnegative upper bound $\omega$ for $F_*/k$. We prove two alternatives. The first uses
\begin{equation}\label{High65:improve} u=k\left(\frac{(y-\omega)_+}{1+y}\right)^2,\qquad U(y)=\max\left(\alpha,\frac1{1+y}-\frac{y}{1+y}u(1+u)^2\right).
\end{equation} Let $W$ be the missed points, and $\bar g$ their weighted mean. The inverse of the cost matrix for each coordinate in \eqref{High65:P}, with rank denominator increased to $1-\sum_C w_it_i^2$, equals $W_0-W_0tt^\top W_0$ for $W_0=\operatorname{diag}(w_i:i\in C)$. Here $c<1$. Applying Cauchy--Schwarz to the mean gives
\[ \|\bar g\|^2\le (P-E)\left(\frac1f- \left(\frac{\sum_W w_it_i}{f}\right)^2\right) \le(P-E)\frac{1-\xi}f,\qquad \xi=f\left(\frac{(y-\omega)_+}{y}\right)^2 .
\] Indeed $\sum_Ww_it_i\ge(f-F_*)_+$. Put $l=\|g_x\|$ and $G=P-E$. Averaging \eqref{High65:miss} yields
\[ 1-\lambda-E/f\le l^2+2l\sqrt{G(1-\xi)/f}+G/f .
\] Multiplying the right side by $1-\rho$ for $0<\rho<1$ gives at most $l^2+G/k$ if
\begin{equation}\label{High65:root} (1-\rho)(1-(1-\rho)\xi)\le \rho y .
\end{equation} This follows by completing the square in $l$. Starting at $\rho_0=1/(1+y)$, apply the map $\rho\mapsto(1-\xi(1-\rho)^2)/(1+y)$ twice. The map is increasing on $[0,1]$, and the sequence decreases. Its second iterate is the second argument of the maximum in \eqref{High65:improve}. Thus it satisfies \eqref{High65:root}, and so does $\rho=U(y)$ since the left side minus the right side is nonincreasing for $y\ge1$. The result follows from $\rho\ge\alpha$ and $(1-\rho)/y\le1-\alpha$.

The second alternative works for $y>\omega$. Use the centred estimate from \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.3} on the missed points with $t_i=1$, of mass at least $F=k(y-\omega)$. Take its denominator parameter equal to one and $\kappa=k$. For $\lambda\le1$ it gives
\[ r_x\le\frac{k(1-F)(1-\lambda)+E}{F+k(1-F)} +\frac{P-E}k .
\] For $\lambda>1$ use $r_x+\alpha\lambda\le\alpha$. Hence, given $0<k_-\le k\le k_+<1$ and $D_*\ge\beta v/k$, one may use
\begin{equation}\label{High65:direct} U(y)= \max\left(\alpha,\frac{1-k_-(y-\omega)}{1+(1-k_-)(y-\omega)}\right) +D_*\left(\frac1{1+(1-k_+)(y-\omega)}+\alpha-1\right)_+ .
\end{equation} Indeed $k(1-F)/(F+k(1-F))$ is decreasing in $k$ at fixed $y-\omega$, whereas $k/(F+k(1-F))$ is increasing, and $E\le\beta v$.

In either case summing over $L$ gives
\begin{equation}\label{High65:aggregate} R\le-d-\alpha\beta v+\sum_{x\in L}w_x U(f_x/k).
\end{equation}

\subsection{Charging the edges inside the complement of the clique} Put $H_i=(Bw)_i-1-z\ge0$ and $\mathcal H=\sum_i w_i H_i$. For any upper bound $t$ on $T$ write
\[ m_*=b+2.1\delta,\qquad Y_*=1.073+2.1\delta,\qquad \nu=\delta(2m_*+t).
\] Minimum degree and \eqref{High65:gamma} at $X=w$ give
\begin{align} \mathcal H&=A+\delta D-mz\le \min(1+2.1\delta,Y_*-1.64T)-bz,\label{High65:cost1}\\ \mathcal H&\le\delta\big(m(m-1+2T)+T^2\big)-mz \le \delta m_*(m_*-1)+\nu T-bz .\label{High65:cost2}
\end{align} We can therefore bound $\mathcal H$ by any single one of
\begin{equation}\label{High65:hcost} H=1+2.1\delta-bz,\qquad H=Y_*-1.64v-bz,\qquad H=\frac{1.64\delta m_*(m_*-1)+\nu Y_*}{1.64+\nu}-bz .
\end{equation} The last bound mixes \eqref{High65:cost1} and \eqref{High65:cost2} to cancel $T$.

Suppose that
\begin{equation}\label{High65:eligible} 2z\ge\delta(b-2+2t+t^2).
\end{equation} Every nonempty independent set $I$ then has a union of closed neighbourhoods of mass greater than $s=|I|$. For $s=b$ the union is the full graph of mass $m>b$. Otherwise suppose its mass $W\le s$. Deleting the union lowers the cap by $s$, and using \eqref{High65:gamma} on the union gives
\[ A-A'\ge s+2zW-\sigma W-\delta(W+T)^2\ge0 .
\] The last inequality holds at $W=0$ since $T\le1.073/1.64$, and at $W=s$ by $s\le b-1$ and \eqref{High65:eligible}, hence throughout by concavity. This contradicts minimality.

Write $w_0=c-z=1-k$ and $u_x=(w_0-f_x-H_x)_+$ for $x\in L$. Under \eqref{High65:eligible} we have
\[ \sum_{x\in I} u_x\le c\qquad(I\subseteq L \text{ independent}).
\] Indeed retain only positive summands. The union has weight at most $c+\sum_I(1+z+H_x-c+f_x)=c+|I|-\sum_Iu_x$. Since $0\le u_x\le w_0$ and $c=w_0+z\le2w_0$, $\sum_I u_x^2\le w_0^2+z^2$ by concentrating the mass.

For $p,\xi\ge0$ set
\[ Q_0(p,\xi)=b\xi^2+2p\xi c+p^2(w_0^2+z^2).
\] Use $p=0$ unless \eqref{High65:eligible} holds. For nonnegative $X$ supported on $L$,
\begin{equation}\label{High65:lower} X^\top BX\ \ge\ 2\sum_L X_x(\xi+p(w_0-f_x)) -Q_0(p,\xi)-2p\sum_L X_xH_x.
\end{equation} To prove this maximize $2\sum_L X_x(\xi+pu_x)-X^\top BX$. For adjacent positive entries one can move all their mass to one endpoint without decreasing the expression, which is affine in the split. On independent support the maximum is bounded by $\sum_I(\xi+pu_x)^2\le Q_0(p,\xi)$. This proves \eqref{High65:lower}.

\subsection{Two restrictions on the missed masses} Use the test $X$ with entries $w_i$ on $C$, $h_x w_x$ on $L$ and zero elsewhere, where $0\le h_x\le1$. Let $S=\sum_L h_x w_x$. The length sum is at most $c+S+v$, and $S^2\le k\sum_L w_x h_x^2$. Applying \eqref{High65:gamma} and \eqref{High65:lower} to the part of the form on $L$ yields
\begin{align} \sum_L w_x\phi(f_x)&\le C_1=\sigma cd+\delta(2+2z+v)v+Q, \label{High65:phi}\\ \phi(f)&=\max_{0\le h\le1} h \left(2(\sigma c+\xi+pw_0-(1+p)f)-(\sigma+\delta k)h\right). \notag
\end{align} Here $Q=Q_0(p,\xi)+2pH$ with $H$ from \eqref{High65:hcost}. Indeed $\Gamma(X)$ is bounded above by $C_1$ less the sum evaluated at the chosen $h_x$. We may then maximize each summand separately.

An alternative for \eqref{High65:phi} is
\begin{align*} Q&=Q_0(p,\xi)+2p\Pi+p^2 H_2,\\ \Pi&=(\delta(m_*+t-1)-z)_+(1+z)+\delta(m_*+t)v,\\ H_2&=\delta\big(m_*(m_*-1+2t)+t^2\big)-bz .
\end{align*} Use $\Gamma(X+pw)\ge0$ instead. The mixed bilinear form of $\Gamma$ on $(X,w)$ equals
\[ [\delta(m+T-1)-z](c+S)+\delta(m+T)(\ell^\top X-c-S) -\sum_i X_i H_i .
\] The first two terms total at most $\Pi$, and the last cancels the excess cost from \eqref{High65:lower} after multiplying by $2p$. Also $\Gamma(w)\le H_2$ by minimum degree.

With another choice $p',\xi'$ satisfying the same restrictions, use \eqref{High65:lin} at $X=w$ on $Y$ and zero off it. Combining with \eqref{High65:lower} gives
\begin{align} \sum_L w_x\psi(f_x)&\le C_2=\sigma d+(z+\delta+v/2)v+ (Q_0(p',\xi')+2p'H)/2,\label{High65:psi}\\ \psi(f)&=\sigma-k/2+\xi'+p'w_0-(1+p')f .\notag
\end{align} Indeed the internal form on $Y$ equals $(1+z)^2-k^2-2\sum_Lw_x f_x+w_L^\top B w_L$ for $w_L$ the restriction by zero. There is no need to take a positive part in $\psi$.

\subsection{The scalar certificate} For fixed parameters it suffices to find common choices of $\alpha,p,\xi,p',\xi'$ as above and multipliers $B_1,J\ge0$ such that for every $f\in[0,c]$ one can certify
\begin{equation}\label{High65:point} k(U(f/k)-1)+z(1-D_0)-\alpha\beta v+ B_1(C_1-k\phi(f))+J(C_2-k\psi(f))\le0 .
\end{equation} Indeed average with weights $w_x/k$ and use \eqref{High65:phi}, \eqref{High65:psi}, \eqref{High65:aggregate} to obtain $R\le zD_0$, a contradiction.

We verify \eqref{High65:point} for each integer $r$ and $2\le b\le14$. Higher $b$ are excluded by \eqref{High65:cost1} since $z\ge.07$. The boxes are in $(a,z,v)$ over the two indicated rectangles in $a,z$, with $0\le v\le.655$. Use subscripts $-,+$ for endpoints. On each box we require
\[ b z_-\le1+2.1\delta,\quad v\le T\le t=\min(.655,(Y_*-bz_-)/1.64),\quad z_-\le\delta(m_*-1+2t+t^2/b).
\] The last inequality follows by dividing the first bound of \eqref{High65:cost2} by $m$. Discard empty boxes and those with $(4-a_-)z_+<2\beta v_-$ by \eqref{High65:omega}. Use \eqref{High65:eligible} at $z_-$ and the chosen $t$. For the second section use
\[ k_-=a_-z_-,\quad k_+=a_+z_+,\quad D_*=\beta v_+/k_-,\quad \omega=\max\left(0,\frac{4-a_- -4D_0(z_-,v_-)-2\beta v_-/z_+}{a_-}\right).
\] A negative numerator already makes the box infeasible by \eqref{High65:omega}, so in that case any check may be used.

Choose all multipliers, one formula for $H$ and one formula for $Q$ on each box. The comparison uses one interval $f=uk$, $0\le u\le1$, and separately subdivides $f=k+u(c-k)$, $0\le u\le1$. For each interval in $u$ one common $h\in[0,1]$ gives a lower bound for $\phi$ by evaluating its defining expression at $h$. For $f\ge k$ choose one of the bounds in Subsection~2 on that whole interval. In \eqref{High65:improve} replace the term subtracted from $1/(1+y)$ by its lower bound at $k_-$ and
\[ y_-=\max(1,1+u_-((1+z_-)/k_+-2)).
\] This is valid because the improvement increases with $k$ and $y$. For \eqref{High65:direct} check $f/k>\omega$ at each corner, sufficient by separate affinity of $f-\omega k$. The resulting $U(y)$ is convex in $y$ on the chosen interval in either case, by the displayed formulas. Thus $kU(f/k)$ is convex in $(k,f)$, as follows by weighting a convex combination by its two $k$ values.

\paragraph{From corners to the whole box.} With these choices let $G$ denote the left side of \eqref{High65:point}, using the fixed $h$ in place of the maximum. We check at all corners in $a,z,v,u$ that
\begin{equation}\label{High65:error} G+\tfrac14 L_a(a_+-a_-)^2+\tfrac14 L_z(z_+-z_-)^2\le0,
\end{equation} where
\begin{align*} L_a&=(1.04 B_1+J/2)z_+^2,\\ L_z&=.02+B_1((a_+-1)^2+.04a_+^2+2p)+Ja_+^2/2 .
\end{align*} Indeed $G+L_a a^2+L_z z^2$ is separately convex in all four variables. To check this, $kU(f/k)$ is separately convex by the preceding observation since $k,f$ are separately affine. The term $-zD_0$ needs at most $.02 z^2$ added, and $\sigma c d$ needs at most $z_+^2 a^2+(a_+-1)^2 z^2$. The product in $\Pi$ is a maximum of zero and a quadratic of leading coefficient $-1$ in $z$. Hence $2p\Pi$ needs $2pz^2$. All terms of $Q_0$ are separately convex. In the expression evaluated at $h$, write $N=\sigma c+\xi+pw_0-(1+p)f$. The only possible loss from $-2khN$ comes from a positive slope of $N$, which is at most $\delta z$ in $a$ and $\delta(a-1)$ in $z$. Both bounds follow by checking $u=0,1$ in the two parameterizations of $f$. Thus the coefficients $.04z_+^2$ and $.04a_+^2$ suffice since $2\delta<.04$, and $kh^2(\sigma+\delta k)$ is separately convex. Similarly the slopes of $\psi$ are at most $z/2$ and $a/2$, giving the two $J$ terms. All remaining terms are separately convex. Interpolate at the endpoints in each variable. The excess of the linear interpolant of a square over the square is at most one quarter of the squared interval width. This proves sufficiency of \eqref{High65:error}.

\paragraph{Directed rounding.} The variables in the proof checks are dyadic on the grid $2^{-34}$. Sums are exact. Products and quotients are rounded outwards by an extra grid unit. Their direction can be checked by integer cross multiplication. The input decimal constants and $1/r$ are likewise enclosed by an extra grid unit, larger than the double-precision rounding error. The procedure subdivides a box if no common choices are certified and stops with an error on any unresolved box. Subdivision visits $77\,610$ boxes including subdivisions and infeasible boxes, with $36\,570$ certified leaves and maximum box depth $23$. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{First neighbourhoods for 60 to 99 colours}\label{sec:First60}
We use the hypotheses and notation of \hyperref[sec:First100]{\S\ref*{sec:First100}} at $60\le r\le99$. As there, $Y$ is a minimum closed neighbourhood of size $r+Z$ and every $r$-set in $Y$ has at least nine missing pairs. The vector cost $Q$ is defined in \hyperref[sec:First180]{\S\ref*{sec:First180}.1} with threshold $\eta=.4999$ and the centre coordinate fixed at one. 

\begin{thm} Under these hypotheses $Q>Z+G_0$. If $D=r-|C|\ge2$ or $Z\le4$, take $G_0=.85$. Otherwise take the largest gain whose column has an entry at most $r$ in the row for $Z$.
\[
\begin{array}{c|ccccc} Z &.81&.82&.83&.84&.85\\\hline 5 &60&60&60&60&62\\ 6 &60&64&66&69&73\\ 7 &71&73&78&80&85\\ 8 &89&89&89&92&96
\end{array}
\]
\end{thm}

\subsection{A sharper count for a star} \hyperref[sec:First100]{\S\ref*{sec:First100}.1} gives $Z(Z+3)<r$, hence $Z\le8$. In particular $(Z+.85)/\eta^2<r-1$ for the normalization of the vector certificate. Keep the definitions of $a_*$ and $H$ there. Replace the lower bound $S_*$ for the number of missing pairs sharing an endpoint by
\[ j=\left\lfloor\frac{r-a_*}{a_*}\right\rfloor,\qquad S_*=\min\left\{h\in\mathbb Z:h\ge H,\ \binom h2\ge j(r-a_*)-a_*\binom{j+1}2\right\}.
\] Indeed the palette sets $P_v$ from \hyperref[sec:First180]{\S\ref*{sec:First180}.2} satisfy $\sum_{v\in I}|P_v|\ge r-a$ and $\sum_{v\in I}\binom{|P_v|}2\le\binom h2$ for a star of $h$ missing pairs. Use $\binom x2\ge jx-\binom{j+1}2$ for each integer $x\ge0$ and $a\le a_*$.

For $Z\ge6$ we also raise $H$ to at least ten even for general missing pairs. Indeed $a\ge Z+3\ge9$ and $r>6a$. Suppose an $r$-set has at most nine missing pairs. Of the other colours let $k$ appear at least twice there, so at most $9-2k$ appear once. For an independent exterior $a$-set $I$, the absent colours on edges from each $v\in I$ into the $r$-set must all occur within it. Restrict these absent palettes to colours occurring once, calling the resulting sets $P'_v$. Two such sets share at most one colour, since a shared colour must occur on the pair of exterior points by removing an endpoint of its unique occurrence inside. Counting the contacts covering the $r$-set gives
\[ r\le(1+k)a+\sum_{v\in I}|P'_v| \le(1+k)a+\min\left((9-2k)a,\ a+\binom{9-2k}2\right) \le 6a .
\] Here we used $x\le1+\binom{x}2$ for integer $x\ge0$, and the last inequality follows by checking $k=0,1,2,3,4$. This contradiction proves the improvement.

Write $D=r-|C|$ for the deficit of the clique $C$, $K=D+Z$ for the number of points outside it in $Y$, $t$ for the number of threshold ties, and $m_1\le\cdots\le m_K$ for the numbers of missed points in $C$ with the ties first. As in \hyperref[sec:First100]{\S\ref*{sec:First100}}, if $D\ge3Z+4$ then the diagonal terms alone give the required estimate.

For $D=1$ apply both tests in \hyperref[sec:First100]{\S\ref*{sec:First100}.3}, replacing $.15$ everywhere by $1-G_0$. The arguments still apply since $M_0\le r/(2(r-1))<.51$, $d\le1/9$, $(1-G_0)/(1-2d/3)<1/2$, and $T_0\le1/9+2Z/(r-2)<1$. The exact check described below shows that one of the two tests succeeds for each admissible parameter tuple.

\subsection{An affine lower bound} Now suppose $2\le D\le3Z+3$. Keep $P=.7501$, $q=1-P$, $M=r-D-1$. Write $u\ge0$ and set
\[ B=r-1+ut,\qquad \sigma=\frac{t}{4(1+u)}.
\] The sharing bound in \hyperref[sec:First180]{\S\ref*{sec:First180}.3} applies with this $B$ and surcharge $\sigma$. Indeed, spend a fraction $1/(1+u)$ of the tie cost to pay for the rank term of $A_C$. The available denominators sum to $r-1-|C|+u\sum_{i\in T}t_i^2\le B-|C|$.

Define
\[ j=\lfloor K/a_*\rfloor,\qquad R=Z(r-1)-\binom K2+ \max\left(\binom t2,jK-a_*\binom{j+1}2\right).
\] Then $\sum_i m_i\ge R$. Indeed the graph on the $K$ points contains the ties as a clique, and has independence number at most $a_*$. Thus its edge count bounds both terms in the maximum by Tur\'an's theorem. Apply the missing-pair bound to $Y$ as before.

Put $s=1/(K-t)\ge1/B$, and $d(x)=1/x-1/B$ for $0<x\le M$. Assign a share $s$ to every point other than the threshold ties. For a point with $m_i=x>0$, the contribution $\|g_i\|^2+s A_C$ is at least $s/(s+d(x))$. When $d(x)\ge s$ we can improve the estimate by combining a share $d(x)$ with share zero. The former gives a contribution at least $1/2$, so interpolation gives
\[ \|g_i\|^2+s A_C\ge q+\frac{s}{d(x)}(1/2-q) \ge q+\frac{s x}4 .
\] At $x=0$ the bound $q$ suffices.

This leads to the uniform estimate $q+\lambda x$ for all $0\le x\le M$, where
\[ \lambda= \begin{cases} s/4& d(M)>s,\\[2pt] \displaystyle\min\left(\frac s4,\frac{s/(s+d(M))-q}{M}\right) &d(M)\le s . \end{cases}
\] In fact $s/(s+d(x))=s x/(1+(s-1/B)x)$ is concave. On $[1/(s+1/B),M]$, when this interval exists, compare its endpoints with $q+\lambda x$ using the interpolation estimate at the left endpoint. Hence the first sufficient condition is
\begin{equation}\label{First60:aff} qK+\lambda R-Z-\sigma>G_0.
\end{equation}

\subsection{Two distinguished points} In remaining cases enumerate $m=m_D$ as in \hyperref[sec:First100]{\S\ref*{sec:First100}.2}. With $W=H-\binom D2+\binom t2$ we have $(D-t)m\ge W$, and $m\ge S_*-t$ if $t=D-1$. Start with the upper bound $S=(D-t)m$ on $\sum_{j\le D}m_j$. If necessary also enumerate $l=m_{D-1}$ in $[0,m]$, taking only $l=0$ if $t=D-1$, and improve the upper bound to $S=m+(D-1-t)l$. Discard $S<W$. In both cases use
\[ X=\max\left(m,r-1-\binom{D+1}2+\binom t2-S\right),\qquad L=\max(ZX,R-S).
\] As before $m_j\ge X$ for $j>D$ and their sum is at least $L$. When enumerating $l$, increase $L$ to at least
\[ Z(r-1)-\left\lfloor\frac Zi\left(S+\binom{D+i}2-\binom t2\right)\right\rfloor \quad(1\le i\le Z).
\] This uses the prefix inequality for $D+i$ points and the fact that the average over the first $i$ tail points bounds the entire tail average from below. Discard $L>ZM$.

Use shares $s_1,s_2$ on points $D-1,D$ respectively and split the remainder equally among the tail points. In the first test, before enumerating $l$, take $s_1=0$ and use $l=0$ in the price formula. For $s_1+s_2<1$ set
\[ \pi(s,x)=\min\left(P,\frac{B-x}{B-x+s x B}\right),\quad p=\frac{Z}{1-s_1-s_2},\quad \theta=\min\left(P+qp/B,\frac{p}{X+p(1-X/B)}\right).
\] As in \hyperref[sec:First100]{\S\ref*{sec:First100}.2} the requisite test is
\begin{equation}\label{First60:split} (D-2)P+\pi(s_1,l)+\pi(s_2,m)+\theta(ZB-L)/B+\sigma<D-G_0.
\end{equation}

\paragraph{A further split.} When $D=2$, $t=1$, $Z>1$, we can also enumerate $h=m_3$ from $X$ to $M$. For points after the third put
\[ U=\max(h,2(r-1)-6-m-h),\qquad V=\max((Z-1)U,R-m-h).
\] The prefix inequality at four points shows that each remaining $m_i\ge U$, and the total on these points is at least $V$. Discard $V>(Z-1)M$. Test \eqref{First60:split} with $(D,Z,l,m,X,L)$ replaced by $(3,Z-1,m,h,U,V)$ in the price calculation. This simply moves the two distinguished points to positions two and three and leaves the first point at its cap $P$.

\subsection{Exact arithmetic} All ranges are as specified above with $0\le t<D$. We try $u\in\{0,1,2,3,5,10,20,1000\}$ in \eqref{First60:aff} and \eqref{First60:split}, using just $u=2$ for the initial one-point test when $t>0$. For \eqref{First60:split} try multiples of $.1$ for $0\le s_1\le s_2$ with $s_1+s_2<1$ and $p\le B$. Positive shares on the two distinguished points are thus always at least $1/B$. Clear denominators. A single admissible choice suffices in each case. It resolves $36\,684$ cases by \eqref{First60:aff}, then $177\,870$ by the one-point test, $8\,117$ by the two-point test after splitting and $1\,182$ by the further split. For $D=1$, the first test resolves $16\,264$ cases and the covariance test resolves the remaining $2\,243$. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{A second pivot for 65 or more colours}\label{sec:TwoPivot65}
Use the minimizing graph $G$ in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, with $r\ge65$. That section uses \hyperref[sec:Half]{\S\ref*{sec:Half}}, whose main inequality will also be used directly here. 

\subsection{Statement and normalization}

Write $n=ar+1$, with $a<r/2$, $\alpha(G)\le a$ and $P(G)=2e(G)-rn\le r(r-a)$. We know that every $r$-set has at least three missing pairs, and for every $U$,
\begin{equation}\label{TwoPivot65:palette} m(U)\ge(r-1)(|U|-r),
\end{equation} where $m(U)$ counts missing pairs. Also every $r$-set has an independent $a$-set outside it. Let $Y_1=N[v]$ be a minimum closed neighbourhood, of order $r+Z$. We have
\[ 1\le Z,\qquad Z(ar+1)\le r^2+1,\qquad Za<r.
\] Indeed the minimum degree is at least $r$ and the sum of closed neighbourhood sizes minus $r$ per point is at most $r^2+1$. If $Z=1$ use $a<r/2$.

The weight units in this section are \emph{vertices}. Write $w$ for the weights in these units, $\ell$ for the lengths and $B$ for closed adjacency. Initially all weights and lengths are one. In a graph with independence cap $b$, use the parameters
\[ D=\sum w_i-br,\qquad T=\sum w_i(\ell_i-1)/r,\qquad A=w^\top Bw/r^2-2\sum w_i/r+b .
\] Thus $D=1$ and $A\le1-1/r+1/r^2$ initially. The test to preserve is
\begin{equation}\label{TwoPivot65:pal} t^\top Bt\le (r-1)\sum_i t_i^2/w_i+(\ell^\top t)^2/r \qquad(t\ge0).
\end{equation}

\begin{thm} Suppose $Y_1$ contains an $r$-set $V$ with $H\le8$ missing pairs. Then one or two eliminations preserve \eqref{TwoPivot65:pal}, lower the independence cap by that number and give either
\[ D\ge1.964,\quad T\le.077,\quad A+1.7T\le1, \qquad\text{or}\qquad D\ge2.2,\quad T\le.127,\quad A+1.7T\le1.073 .
\] In both alternatives $A\le1$. For the second alternative with $r\ge70$ the bounds improve to $T\le.103$ and $A+1.7T\le1.059$.
\end{thm}

\paragraph{Replacement rule.} For clarity we recall the rule in these units. Delete a closed neighbourhood $Y$ of unit-weight, unit-length vertices and lower the cap by one. Create packets of length two on missing pairs $ij$ in $Y$ with weights $u_{ij}>0$. Put $q=\sum u_{ij}$, $p_i=\sum_j u_{ij}$ and require $p_i\le1$. A packet sees each old vertex seeing either endpoint. Two packets conflict if any endpoints agree or see each other, ignoring comparisons of flexible secondary endpoints only. Each packet has at most one such endpoint. An independent set containing packets lifts by choosing one primary per packet and one extra endpoint. One containing no packets can add the centre. To preserve \eqref{TwoPivot65:pal}, it suffices for arbitrary packet test weights $v_{ij}\ge0$ to have
\begin{equation}\label{TwoPivot65:transfer} \sum_{i\in Y}P_i^2-\frac{h^\top Bh}{r-1} \le\sum_{ij} v_{ij}^2/u_{ij},\qquad P_i=\sum_j v_{ij},
\end{equation} where $h_i$ is the total test weight as flexible secondary at $i$. Indeed put $P$ on $Y$ in the old test. After subtracting $h^\top Bh$ every required term is still present and the length sum is unchanged.

\subsection{Raw neighbourhoods and their cost}

\hyperref[sec:Small65]{\S\ref*{sec:Small65}} gives \eqref{TwoPivot65:transfer} on every closed neighbourhood of size $r+s$ in an induced subgraph of $G$, for $0\le s\le6$, with $q=s+.665$. Indeed \eqref{TwoPivot65:palette} and the three missing pairs condition are inherited. Scaling down packet weights if necessary preserves the tests. Each packet has one flexible secondary, and either every secondary position has load at most $1/2$ or all secondary positions belong to a common clique.

Write $M$ for the missing-pair matrix on $Y$, $I$ for the new internal closed adjacency form on the packets, $d_i$ for the old missing degree at $i$, and $h_i$ here for the secondary load in the actual packet weights. Under this choice of secondaries,
\begin{equation}\label{TwoPivot65:energy} 2\sum_{i\in Y}p_i d_i-2m(Y)+I\le 3q^2 .
\end{equation} Indeed $p_i+p_j-1\le p_i p_j$ on missing pairs. If both endpoints occur as secondaries, they have loads at most $1/2$, giving $p_i+p_j-1\le0$. Hence
\[ 2\sum_{ij\ {\rm missing}}(p_i+p_j-1) \le p^\top Mp-h^\top Mh .
\] The right side counts missing comparisons over ordered pairs of packets with multiplicity and weight, ignoring secondary-secondary comparisons. There are three comparisons, and a conflict or a diagonal pair needs at least one comparison to be a coincidence or adjacency. Adding $I$ thus gives at most $3q^2$.

\subsection{The first pivot}

Take $Y_1$ and $V$ as in the theorem. An independent $a$-set outside $V$ must cover $V$. Call the other colours occurring on missing pairs of $V$ foreign. A foreign colour is light if one vertex covers its edges on $V$, and heavy otherwise. Write $l,h$ for the counts of light and heavy colours, so $l+2h\le8$.

The outside points missing a given light colour to $V$ form a clique in it, by taking two such points with $V$ minus a covering vertex. Any two of these cliques meet in at most one point. An outside point with $p$ neighbours in $V$ misses at least $p-1$ of the foreign colours to $V$. Thus $\sum(p-h-2)_+\le\binom l2$ over all outside points. By counting contacts from the independent $a$-set we obtain
\begin{equation}\label{TwoPivot65:aclass} r\le(h+2)a+\binom l2,\qquad r\le(h+1)a\text{ if }l=0.
\end{equation} For $h=0,1,2,3,4$ these bounds and $Za<r$ give respectively $Z\le3,3,4,5,4$. If $Z=5$ then $h=3$ and $5a=r-1$.

Suppose there are two disjoint missing pairs in $V$. We can rule out $Z=5$. The total excess above minimum degree would be at most $r^2+1-5(ar+1)<r$. But each missing pair jointly sees at least $r+1$ outside points by the joint neighbourhood bound in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}. Thus the excess on the four endpoints is at least $2r+2-4Z-2H>r$, since the outside degree at a point of $V$ equals $Z$ plus its excess and its missing degree in $V$.

Apply \hyperref[sec:Small65]{\S\ref*{sec:Small65}.2} with $s=Z\le4$ and $H\le8$ to $V$ and $F=Y_1\setminus V$. The construction there in the matching case gives $q\ge Z+.964$. Indeed use $s=4$, $H=8$ and $r=65$ in its upper price bounds, with $n_x=9,7,1,1$ by convexity. This gives
\[ \sum_F\rho_x\le \sum_{n=9,7,1,1} \rho(4,65-4-n-16/64,64)<.036 .
\] Only $m(V)=H$ and \eqref{TwoPivot65:palette} were used for this bound. Thus $D\ge1.964$, $T=q/r\le5/r$. By minimum degree each point of $Y_1$ sees at least its missing degree outside $Y_1$. Counting the old internal form and the loss on edges leaving $Y_1$, and using \eqref{TwoPivot65:energy}, gives
\[ r^2(A-A')\ge2qr+Z^2-2m(Y_1)-I+ 2\sum_i(1-p_i)d_i\ge2qr-3q^2\ge1.7qr ,
\] since $q\le5$. This proves the first alternative.

Now suppose that $V$ has no two disjoint missing pairs. Each foreign colour can be covered by one vertex. Indeed there must be at least two such colours since otherwise $r\le2a$ by counting contacts. Each is therefore a proper subset of a star or a triangle. In particular $h=0$. For outside points $x$ write $p(x)=|N(x)\cap V|$. Since two light-colour cliques intersect in at most one point,
\[ \sum_{x\notin V}\binom{(p(x)-1)_+}2\le C=\binom H2.
\] For $p\ge0$, $c(p)=\binom{(p-1)_+}2$ obeys $p\le2+c(p)$ and $2p\le5+c(p)$. Summing on an independent $a$-set outside $V$ gives
\begin{equation}\label{TwoPivot65:largea} a\ge\max\big((r-C)/2,(2r-C)/5\big),\qquad 1\le Z\le3.
\end{equation}

\subsection{Finding the second centre}

Put $R=V(G)\setminus Y_1$, $N=|R|=(a-1)r+1-Z$ and $s_y=|N_G[y]\cap R|-r$ on $R$. Let $S$ consist of $F=Y_1\setminus V$ and the following points of $V$. When $H\ge5$, include just the hub of the star of missing pairs. For $H\le4$, include all endpoints of any three missing pairs, at most four points. Call $y\in R$ good if it misses every point of $S$, with the additional condition $p(y)\le H-3$ when $H\ge5$. Every good point thus satisfies $p(y)\le5$, using $p(y)\le H+1$ when $H\le4$. We will find a good $y$ with $s_y\le6$.

For a subset $W$ of $Y_1$ put $E_W=\sum_{x\in W}(\deg_G(x)-r-Z+1)$, which is nonnegative. Write $E=E_{Y_1}$. Apply the main packing inequality in \hyperref[sec:Half]{\S\ref*{sec:Half}} to $G-S$, with cap $a$, surplus $1-|S|$ and no $r$-clique. It gives
\[ P(G-S)\ge 2(r-1)(1-|S|)+(r-5)(a+1-|S|).
\] On the other hand $P(G-S)=P(G)-2\sum_S\deg_G(x)+2e(S)+r|S|$. Let $u=1$ if $H\ge5$ and $u=4$ if $H\le4$, and $m=Z+u$. Writing $\Lambda=r(r-a)-2(r-1)-(r-5)(a+1)=r(r-2a)-3r+5a+7$, we get
\[ E_S\le E_{\max}=\min\left( r^2+1-Z(ar+1),\ \left\lfloor\Lambda/2+(r-Z-2.5)m+\binom m2\right\rfloor \right).
\] Here $|S|\le m$ and the first bound is the total excess.

Each point of $Y_1$ has outside degree equal to its missing degree there plus its excess over the minimum degree in $G$. The $Z$ points of $F$ each miss at most $r+Z-1$ points. For $H\ge5$, at most $\lfloor C/\binom{H-3}2\rfloor$ outsiders have $p(y)>H-3$. Thus the number $B_0$ of points in $R$ that are not good satisfies $B_0\le E_S+b$, where
\[ b= Z(r+Z-1)+uZ+ \begin{cases} 2H,&H\le4,\\ H+\lfloor C/\binom{H-3}2\rfloor,&H\ge5. \end{cases}
\]

Write $m_1=m(Y_1)$. There are $2m_1+E$ edges leaving $Y_1$. Subtracting the contribution of $Y_1$ and these edges from the total closed degree excess, and using minimum degree, gives
\[ \sum_R s_y\le r^2+1-Z(r+Z)-2m_1-2E,\qquad \sum_R(Z-s_y)_+\le2m_1+E .
\] If every good point has $s_y\ge t\ge Z$, then
\begin{align} tN&\le \sum_R s_y+(t-Z)B_0+\sum_R(Z-s_y)_+\notag\\ &\le r^2+1-Z(r+Z)+(t-Z)b+(t-Z-1)E_S .\label{TwoPivot65:threshold}
\end{align} For $r\ge120$ we have $Z\le2$ by \eqref{TwoPivot65:largea}, $E_{\max}\le21r$ and $b\le Zr+50$. For $t=4$ the left side is at least $2r^2-60r-8$ and the right side at most $r^2+44r+150$, a contradiction. For $65\le r<120$, \eqref{TwoPivot65:threshold} with $t=7$ and $E_{\max}$ in place of $E_S$ fails in every admissible case by the finite check below.

Take a good $y$ minimizing $s=s_y$. We have $Z-5\le s\le6$ since $y$ sees no point of $F$ and at most five of $V$. Put $Y_2=N_G[y]\cap R$. For $s>Z+1$ we obtain from \eqref{TwoPivot65:threshold} with $t=s$ the bound
\[ E_S\ge E_{\min}=\max\left(0,\left\lceil \frac{sN-r^2-1+Z(r+Z)-(s-Z)b}{s-Z-1}\right\rceil\right).
\] Use $E_{\min}=0$ for $s\le Z+1$.

\subsection{Two consecutive eliminations}

Choose three missing pairs in $V$ whose endpoints are all missed by $y$. For $H\le4$ take the preselected pairs. For $H\ge5$ take the hub with any three leaves missed by $y$. Use packets of weight $1/4$ on each as in \hyperref[sec:Small65]{\S\ref*{sec:Small65}}. Their total is $.75$, with every endpoint load at most $.75$. Take $C_0$ to be $V$ minus the endpoints used and all neighbours of $y$. This is a clique. Use the flexible construction of Subsection~1 of that section between $F$ and $C_0$ with $k=Z$. Every $x\in F$ sees at most $H+1$ points of $V$ so
\[ f_x\ge r-4-5-9=r-18,\qquad \rho(Z,f_x,r-1)\le Z/(r-18)<.215/Z .
\] Reduce the weights at each $x\in F$ proportionally to load $1-.215/Z$. The resulting first packet weight is $q_1=Z+.535$, and every point in $S$ has unused load at least $.215/Z$. No first packet sees $y$.

The second closed neighbourhood is now exactly $Y_2$, all raw. If $s<0$ take $q_2=0$, and otherwise take $q_2=s+.665$ by Subsection~2. Thus with $q=q_1+q_2$,
\[ D=1+q-Z-s\ge2.2,\qquad T=q/r .
\]

It remains to bound $A$. Write $m_2=m(Y_2)$ and $e_{12}=e(Y_1,Y_2)$. For $i\in Y_2$ let $d_i$ be its missing degree there and $p_i$ its total packet load from the second step. The number of its neighbours outside $Y_1\cup Y_2$ is at least $d_i+Z-s-\deg_{Y_1}(i)$ by the original minimum degree. Moreover the unused load at $S$ releases a contribution to the one-way cross term of at least
\[ R_*=\frac{.215}{Z} \big(E_{\min}-u(r+s)-Z(H+1+s)\big)_+ .
\] Indeed each point in $S\cap V$ sees at least its excess outside $Y_1$, and each in $F$ sees at least its excess plus $r-H-1$ outside $Y_1$. Each can lose at most $r+s$ such neighbours to $Y_2$. Thus the cross term to surviving raw points decreases by at least
\[ 2R_*+ 2\sum_{Y_2}(1-p_i)(d_i+Z-s)-2e_{12}.
\] The last term cancels the old internal cross term between the two neighbourhoods. For the new internal form use $q^2-q_2^2$ on ordered pairs involving the first packets, and \eqref{TwoPivot65:energy} on pairs of second packets. Consequently
\[ r^2(A-A')\ge 2qr+Z^2+s^2-q^2-2m_1-2q_2^2+ 2(Z-s)(r+s-2q_2)+2R_* .
\] Use $m_1\le Zr+\binom Z2+H$ to obtain
\begin{align*} r^2(A-A')&\ge 2r(q-s)-J+2R_*,\\ J&=2H-Z+q^2+2q_2^2-s^2-2(Z-s)(s-2q_2).
\end{align*} Finally $A\le1-1/r+1/r^2$ gives
\begin{equation}\label{TwoPivot65:final} A'+1.7 T\le1+\frac{2s-1-.3q}{r}+\frac{J+1-2R_*}{r^2}.
\end{equation}

For $r\ge120$, $Z\le2$, $s\le3$, $q\le6.2$, $q_2\le3.665$ and $J\le130$. Substitution gives $A'\le1$, $T\le.103$ and $A'+1.7T\le1.059$.

\paragraph{Finite arithmetic.} We examine $65\le r<120$ by rational comparisons. For each $3\le H\le8$ use all integer $a$ satisfying \eqref{TwoPivot65:largea} and $a<r/2$, and all $1\le Z$ with $Za<r$. Check failure of \eqref{TwoPivot65:threshold} at $t=7$ using $E_{\max}$. Then loop over $Z-5\le s\le6$, excluding $E_{\min}>E_{\max}$ and cases $s=Z+1$ failing \eqref{TwoPivot65:threshold} with $t=s$. Across $29\,882$ remaining cases, the maxima of $T$, the right side of \eqref{TwoPivot65:final}, and the implied upper bound on $A'$ are respectively
\[ \frac{41}{325},\qquad \frac{93413489}{87120000},\qquad \frac{271111689}{283220000} .
\] These give all the required bounds. The stronger bounds for $r\ge70$ are checked in the same loop.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Small initial neighbourhoods}\label{sec:Small65}
Weights are measured in vertices. This section gives a local replacement bound in the normalization of \hyperref[sec:TwoPivot65]{\S\ref*{sec:TwoPivot65}}. The argument here applies to all $r\ge65$ and does not require a semidefinite program.

\begin{thm} Let $r\ge65$, $0\le s\le6$ be integers and $Y$ a closed neighbourhood of $r+s$ unit-weight vertices. Write $m(U)$ for the number of missing pairs on $U$. Suppose
\[ m(U)\ge(r-1)(|U|-r)\quad(U\subseteq Y), \qquad m(U)\ge3\quad(U\subseteq Y,\ |U|=r).
\] Then the missing pairs of $Y$ admit packet weights $u_{ij}\ge0$ of sum at least $s+.665$ with loads $p_i=\sum_j u_{ij}\le1$ satisfying the transfer inequality
\begin{equation}\label{Small65:tr} \sum_i P_i^2-\frac{h^\top Bh}{r-1}\le\sum_{ij}v_{ij}^2/u_{ij}.
\end{equation} Here $B$ is closed adjacency, $v_{ij}$ are arbitrary nonnegative test weights on the packets of positive weight, $P_i=\sum_j v_{ij}$, and $h_i$ totals those test weights using $i$ as a flexible secondary. Each packet can be assigned exactly one such secondary, so that either all secondary positions have $p_i\le1/2$ or all secondary positions belong to a common clique.
\end{thm}

\subsection{The flexible construction}

Put $B_0=r-1$. When we have disjoint sets $F,C$ in $Y$ with $k=|F|\le B_0$, the following is one choice of packets. Let $d_i$ denote the missing degree in $C$ and set
\[ b_i=1+d_i/B_0,\quad f_x=\sum_{i\in C:\,xi\ {\rm missing}}1/b_i,\qquad \rho(k,f,B_0)=\frac{k(1/f-1/B_0)}{1+k(1/f-1/B_0)}.
\] We will always have $|C|\le B_0$ and $f_x>0$ for $x\in F$. Use all missing pairs $xi$ between $F$ and $C$ with $i$ flexible secondary, of weight
\[ u_{xi}=\frac{1-\rho(k,f_x,B_0)}{b_i f_x}.
\] The load at $x$ is $1-\rho(k,f_x,B_0)$ and that at $i$ is at most one since $k+(1-k/B_0)f_x\ge k$.

To see \eqref{Small65:tr}, use $h^\top Bh\ge(\sum h_i)^2-\sum d_i h_i^2$ and apply Cauchy--Schwarz in the positive semidefinite form $\sum b_i h_i^2-(\sum h_i)^2/B_0$ to the $k$ test vectors $(v_{xi})_{i\in C}$. This bounds the left side by
\[ \sum_F\big[P_x^2+k(Q_x-P_x^2/B_0)\big] \le \sum_F\frac{f_xQ_x}{1-\rho(k,f_x,B_0)},\qquad Q_x=\sum_i b_i v_{xi}^2 .
\] Indeed $P_x^2\le f_x Q_x$. The right side is exactly the required test cost. We may include additional rigid packets disjoint from $F\cup C$ whenever their endpoint loads sum to at most one on each packet. This follows by Cauchy--Schwarz at each endpoint. Then we can promote one endpoint of each rigid packet to flexible secondary since this only increases the subtracted expression in \eqref{Small65:tr}. We choose an endpoint of load at most $1/2$.

\subsection{An almost complete subset}

Let $H$ be the minimum missing count on an $r$-set in $Y$, and take such a set $V$. First suppose $3\le H\le25$. Every $x\in F=Y\setminus V$ sees at most $H+1$ points of $V$. Thus $V$ contains the centre, which sees all of $Y$. If two disjoint missing pairs exist inside $V$, take them as rigid packets of weight $1/2$ each, of total $j=1$. Otherwise the missing pairs form a star or triangle. Use $t=\min(7,H)$ of them with weight $1/(t+1)$ each, of total $j=t/(t+1)$. These rigid loads meet the requirement in Subsection~1.

Use the remaining points $C$ of $V$ in the flexible construction with $F$. For $x\in F$ let $n_x$ be the number of its neighbours in $C$. Counting on $Y$ gives
\[ 1\le n_x\le H+1,\qquad \sum_{x\in F} n_x\le H+\binom{s+1}2.
\] For the second inequality use at most $\binom s2$ missing pairs inside $F$, and at most $sr-\sum n_x$ across. In the matching case $f_x\ge r-4-n_x-2H/(r-1)$. In the star or triangle case $C$ is a clique of order at least $r-t-1$, and $f_x\ge r-t-1-n_x$. Thus $f_x>30$, and all secondary positions have load at most $1/2$, as those in $C$ have load at most $s/30$.

The gain above $s$ is $j-\sum_F\rho(s,f_x,B_0)$. Increasing $s$ to six, adding entries $n_x=1$ as needed, can only weaken the lower bound using these inequalities. The price with the lower bound on $f_x$ substituted is increasing and convex in $n_x$, since it equals $1-f_x/(s+(1-s/B_0)f_x)$. Hence use the maximum possible sum and concentrate it at the upper endpoint, leaving at least one in each remaining position. Check $r=65$ and $3\le H\le25$ in these bounds. Every price bound decreases with $r$, since the lower bound on $f_x$ increases at least as fast as $B_0$ and is smaller. The exact checks give gain above $.681$ in this case.

\subsection{A clique of size at least $r-4$}

Now $H\ge26$. Suppose $Y$ contains a clique $C$ of size at least $r-4$, extended to be maximal. Put $d=r-|C|\in\{1,2,3,4\}$, $F=Y\setminus C$, $k=d+s$. In the construction of Subsection~1, $f_x$ is the number of missed points of $C$ and is positive by maximality. Also $f_x\le r-d-1$ since the centre belongs to $C$. Sort these numbers as $f_1\le\cdots\le f_k$. The gain is $d-\sum_i\rho(k,f_i,B_0)$. We have
\[ \sum_{j=1}^i f_j\ge(i-d)B_0-\binom i2,\qquad \sum_{j=1}^d f_j\ge26-\binom d2.
\] This follows by counting on $C$ and the first $i$ or $d$ points.

Use $K=d+6$ in place of $k$ in the price only. Group $r$ in integer intervals $[L,U]$ with left endpoints $65,71,82,98,132,190,351$, ending at infinity. For a finite interval use $M=U-d-1$ as an upper bound on $f_i$ and charge $c_j=\lceil10^5\rho(K,j,U-1)\rceil$ at value $j$. For the infinite interval truncate each $f_i$ to $M=L-d-1$ from above, and use $c_j=\lceil10^5 K/(K+j)\rceil$. These are upper prices in units of $10^{-5}$. In every interval require the prefix inequalities above with $B_0=L-1$. They hold even after truncating. Indeed the $d$-prefix bound persists since $M>26$. When $i>d$, up to $i-d$ truncations lose at most $(i-d)(r-L)$. More than $i-d$ truncations already supply $(i-d)M$ in the prefix, enough since $d(i-d)\le\binom i2$.

Let $D(i,j,t)$ be the maximum total charge of a nondecreasing list of length $i$ in $[1,j]$ with sum $t$ satisfying the prefix bounds. Infeasible states have value $-\infty$ and the empty list has value zero. For $i,j>0$ with valid final prefix bound, compute
\[ D(i,j,t)=\max\big(D(i,j-1,t),D(i-1,j,t-j)+c_j\big).
\] Over $1\le d\le4$, $d\le i\le K$, all intervals and $i\le t\le iM$, the minimum of $d-10^{-5} D(i,M,t)$ is $.66753$. This proves the desired bound, with all secondaries in $C$.

\subsection{Rigid packets and a decreasing sequence}

Assume $H\ge26$ and there is no clique of size $r-4$. On all missing pairs maximize $2\sum u_{ij}-\sum p_i^2$ over nonnegative weights. A maximizer exists by coercivity. Its derivatives give $p_i+p_j\ge1$ on every missing pair, with equality on the positive weights. Thus $p_i\le1$, $\sum p_i^2=\sum u_{ij}$ and the test holds using rigid packets.

Suppose $\sum p_i^2<s+.665$. The points with $p_i<1/2$ form a clique $C$ of order $r-d$, where $5\le d\le3s+2$ by the cost bound. List the other $k=d+s$ points in order of increasing load and set $a_i=1-p_i$. These numbers are nonincreasing in $[0,1/2]$. Let $U_i$ count the points of $C$ missed by at least one of the first $i$ points. Put $U_0=0$. We have $U_i\ge v_i$, where $v_0=0$ and
\[ v_i=\max\left(v_{i-1}, \left\lceil\frac{64(i-d)-\binom i2}{i}\right\rceil, \left\lceil\frac{26-\binom d2}{d}\right\rceil \ \text{if }i\ge d\right).
\] Indeed use the missing count on $C$ with these $i$ points. For $i<d$ the middle expression is nonpositive and not needed.

Each newly missed point at index $i$ has load at least $a_i$. As $a_i^2$ is nonincreasing, partial summation gives
\[ \sum_{j\in C} p_j^2 \ge\sum_i (U_i-U_{i-1})a_i^2 \ge\sum_i (v_i-v_{i-1})a_i^2 .
\] Now average successive differences $v_i-v_{i-1}$ over blocks as follows. Start with singletons. Whenever two consecutive blocks have respective averages in strictly decreasing order, combine them and replace all their coefficients by the common average. Again the weighted sum against $a_i^2$ cannot increase. In a final block of length $n$ and sum $m$ of coefficients, each index costs at least
\[ \min_{0\le a\le1/2} ((1-a)^2+(m/n)a^2) = \begin{cases} (1+m/n)/4,&m\le n,\\ m/(n+m),&m\ge n. \end{cases}
\] Summing these bounds gives gain at least $2/3$ for every $0\le s\le6$, $5\le d\le3s+2$. This contradicts the assumed cost bound and proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\paragraph{Arithmetic.} Evaluating the bounds in rational arithmetic gives the following three minima. Its three minima, in order of calculation, are
\[ \frac23,\qquad \frac{66753}{100000},\qquad \frac{1864471435}{2736114536}.
\]

\section{The induction for 42 to 64 colours}\label{sec:Extension42}
This section continues the weighted elimination argument for larger $r$. We use Subsections~1--3 of \hyperref[sec:SDP]{\S\ref*{sec:SDP}}, \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}} for $180$ through $1000$, and the extensions to $100$ and $65$. Symbols refer to the weighted step unless we explicitly return to the colouring.

\subsection{The weighted statement}

Let $\delta=1/r$ and $\sigma=1-\delta$. Use a finite graph with closed adjacency $B_{\rm g}$, positive weights $w_i$, lengths $\ell_i\ge1$ and independence number at most the positive integer $b$. Require
\begin{align*} X^\top B_{\rm g}X&\le\sigma\sum_i X_i^2/w_i+\delta(\ell^\top X)^2 &&(X\ge0),\\ X^\top B_{\rm g}X&\le(\ell^\top X)^2-2\sigma(\ell^\top X-1) &&(0\le X\le w).
\end{align*} Write $m=\sum w_i$, $D=(m-b)/\delta$, $A=w^\top B_{\rm g}w-2m+b$ and $T=\sum w_i(\ell_i-1)$. Recall $A\ge(m-b)^2/b$.

\begin{thm}\label{Extension42:pot} Suppose $42\le r\le64$, $D\le2.2$, $A\le1$, $A+1.56T\le1.0792$. Then
\[ D\le\Phi(A,T)=A(p_0+n_0 A^2)+T(g+t_0 A+y A^2) +T^2(m_0+j_0 A)+K T^3<2.2 .
\] The entries in the table are the coefficients times $10^4$.
\[
\begin{array}{c|rrrrrrrr} r&p_0&n_0&g&t_0&y&m_0&j_0&K\\\hline 42\text{--}44&14430&4651&21020&5081&17088&10384&16210&824\\ 45\text{--}51&14472&4483&21073&4345&17344&10361&17073&761\\ 52\text{--}64&14400&4279&21122&4365&16724&10316&16555&644
\end{array}
\]
\end{thm} The upper bound is checked with rational arithmetic, subdividing the unit interval for $A$ into thousandths and using the upper bounds for both variables on each interval.

Take a failure of $D\le\Phi$ with $b$ least. Then $D>0$ and $T<.693$. The clique calculation of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}} at $b=1$ gives $D\le(2+T)T/\sigma\le\Phi(0,T)$ by the $g,m_0$ entries. Hence $b\ge2$. Let $Y$ be a minimum closed neighbourhood, of weight $1+z$. As in Subsection~2 of the extension to $100$, $z>0$. Indeed if $z\le0$, deleting $Y$ and lowering the cap by one does not increase $A,T$ or decrease $D$ before scaling. Scaling down to $D=2.2$ if necessary preserves both tests and cannot increase $A,T$. This contradicts minimality.

By minimum degree and the quadratic test on $w$,
\begin{align} bz&\le A+2.2\delta,\quad rz\le b-1+2.2\delta+2T+T^2/2,\label{Extension42:z}\\ rz^2&\le A+2.2\delta+(2.2\delta-1+2T+T^2/2)z .\label{Extension42:zz}
\end{align} Thus $z<.15$. Otherwise the first bound gives $b\le7$ and $T\le(1.0792+2.2\delta-.15b)/1.56$. Substituting this in the second gives an increasing upper bound in $b$ which is below $6.3$ at seven.

\subsection{Ordered packets and the two prices}

Apply the semidefinite step at threshold $1/2$ with
\begin{align*} H_i&=(B_{\rm g}w)_i-1-z,\quad \gamma=2.091+T+.52A+1.1 A^2{\bf1}_{z\ge.07},\\ \lambda_i^*&=\gamma\delta(\ell_i-1)+2.74\delta H_i .
\end{align*} The proof of the step allows any nonnegative prices. In the primal objective use $1-\lambda_i^*-\lambda_j^*$ at $ij$, then add $\sum_Yw_i\lambda_i^*$ to both optima. Let $q$ be the packet mass, $p_i$ the endpoint loads on $Y$, thinning proportionately to $q=z$ if necessary. As usual $p_i\le w_i$. Put
\[ \Delta=\sum_Y(w_i-p_i)(\ell_i-1),\quad W_H=\sum_Y(w_i-p_i)H_i,\quad R=(z-q-\gamma\delta\Delta-2.74\delta W_H)_+ .
\] Whenever $R>0$, there was no thinning, so the vector certificate has total cost at most $z-R$.

We use the following choice of conflicts. Write $C=\{i:t_i>0\}$ for the clique in the construction. Each packet meeting $C$ has its secondary endpoint there. Orient all other packets by independent fair coins. Give the packets an independent uniform random order. Use all comparisons except secondary to secondary and secondary of the later packet to primary of the earlier packet. In a lifted independent set take all the primaries and the secondary of its earliest packet. This still gives a valid lift. Both graph tests persist since we only remove conflicts from the original rule, which preserved them. As before, when there is no packet in the set, adjoin the centre of $Y$.

Let $J$ be the new internal closed form on packets with their weights and $M$ the nonedge matrix on $Y$. The drop calculation of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}}, retaining the additional $H_i$ in the cross term, gives
\[ A-A'\ge2q+z^2-J+(w-p)^\top M(w-p)-p^\top Mp+2W_H.
\] For the moment denote the mass of packets meeting $C$ by $j$. Write $h$ for total secondary loads at each point, with fixed orientations. Of the four comparisons for each ordered packet pair, the omitted contacts have total expected weight $h^\top B_{\rm g}p$ over the order. Indeed these comprise all secondary to secondary contacts and, on average, half of both cross comparisons. For a packet compared to itself the cross comparisons are nonedges. Every conflict including a diagonal has at least one retained contact. Hence
\[ 4q^2-p^\top Mp-\mathbb E J\ge \mathbb E(h^\top B_{\rm g}p)\ge j^2+2(q-j)^2/b\ge2q^2/(b+2).
\] Here the first term $j^2$ counts the clique secondaries. The remaining packets have expected secondary loads equal to half their total endpoint loads, whose closed form is at least $4(q-j)^2/b$ by the independence bound. Choose a realization attaining at least this expected saving.

\subsection{The estimates to be used together}

For some common row of the following table we claim
\begin{align} A-A'&\ge2q-\eta q^2+2W_H,\qquad 2-\eta q\ge1.56,\label{Extension42:drop}\\ R&\le\delta z L,\qquad L=C_0 r z^2+1.1z+.019+M_0(1.045+T/2)T .\label{Extension42:loss}
\end{align}
\[
\begin{array}{c|rrr} a&\eta&C_0&M_0\\\hline {}[0,1.08]&2.053&.328&1\\ {}[1.08,1.28]&2.18&.25&1\\ {}[1.28,1.65]&2.40&.06&.94\\ {}[1.65,4],\ b\le9&2.82&0&.80\\ {}[1.65,4],\ b\ge10&3&0&.80
\end{array}
\] If $R=0$ use one of the last two rows irrespective of $a$. These drop estimates follow from Subsection~2 since $z\ge q$, and $z<.106$ when $b\ge10$ by \eqref{Extension42:z}.

Suppose $R>0$. Write $L_1=Y\setminus C$, $k=w(L_1)$, $a=k/z$, $c=1+z-k$ and $d=k-z$. The cost gives $k\le4z$. As in Subsection~2 of the extension to $65$, the indicator test of the primal matrix constraint gives $j+4(q-j)\le k$, including at the limit. Consequently $z^2+j^2\ge q^2(1+(4-a)^2/9)$ by monotonicity of $z^2+(4q-az)_+^2/9$ on $z\ge q$. This proves the other drop estimates. Either choice at a shared endpoint is allowed.

For \eqref{Extension42:loss} use \hyperref[sec:High42]{\S\ref*{sec:High42}} when $a\ge1.28$ and $z\ge.138$, or $a\ge1.45$ and $z\ge.119$, or $a\ge1.65$ and $z\ge.092$, or $a\ge1.8$ and $z\ge.07$. Its minimality argument uses the strict upper bound on $\Phi$ in Theorem~\ref{Extension42:pot}. We give the rest of the loss proof next.

\subsection{A test on the complement of the clique}

Use the following notation locally in Subsections~4--6. Put $\lambda_i=\gamma\delta(\ell_i-1)$ and use $P$ for the full cost on $C$ including the rank term and the prices $\lambda_i^*$. Set
\[ p=P/z,\quad E=\sum_Cw_i\lambda_i,\quad e=E/z,\quad p_m=1-a/4,\quad r_x=1-\|g_x\|^2-\lambda_x^*\quad(x\in L_1).
\] For $x\in L_1$ put $\lambda=\lambda_x$ and let $f=c(1-u)$ be the mass of points it misses in $C$. Denote by $m_1 z$ the mass of the missed points with $t_i<1$. They are ties with $2\|g_i\|^2+\lambda_i^*=1/2$. By the certificate,
\begin{align} R&\le-d-P+\sum_{L_1} w_xr_x,\qquad \max(e,m_1/4+e/2)\le p\le p_m,\label{Extension42:cost}\\ X_L&:=\sum_{L_1}w_x\lambda_x/z \le\min(\gamma\delta T/z-e,\,2(p_m-p)).\label{Extension42:xlen}
\end{align} Here we used $1-r_x\ge1/4+\lambda/2$.

Choose a common scalar $s\ge0$ and put
\[ K_1=\sigma+\delta k,\quad n=c(u-\delta)+sz,\quad \tau_0=\frac{2+2z+T}{\gamma},\quad \tau_C=\frac{2c+T}{\gamma\sigma}.
\] The quadratic test gives
\begin{equation}\label{Extension42:quad} \sum_{L_1}w_x\phi_x\le dc+\tau_C E+b(sz)^2/\sigma,\qquad \phi_x=\max_{0\le h\le K_1} \frac{h(2n-h-2E/\gamma-\tau_0\lambda)}{\sigma K_1}.
\end{equation} Indeed test with $w$ on $C$, $(h_x/K_1)w_x$ on $L_1$ and zero elsewhere. As in Subsection~4 of the extension to $65$, with $S=\sum_{L_1}(h_x/K_1)w_x$, use $S^2\le k\sum_{L_1}(h_x/K_1)^2w_x$. The length correction above $\delta(c+S)^2$ is at most $(2c+T)E/\gamma+2S E/\gamma+ \tau_0\sum_{L_1}(h_x/K_1)w_x\lambda_x$. Retain the lower bound $S^2/b\ge2szS-b(sz)^2$ on the internal closed form of $L_1$. Rearrange and maximize each term. Taking $s=0$ also gives
\[ (1-a)c\le\tau_C e\quad(a\le1).
\] In particular if $k=0$, then $z\le\tau_C E/c\le E$ since $\gamma\sigma\ge2+T$. This contradicts $R>0$. Hence $k>0$. For $a\le1$, since $E\le\gamma\delta T$, one has $c-1\le\delta(2+T)T/\sigma<.046$.

\subsection{Upper lines with fractional discounts}

For $0\le\lambda\le1$ use lines of the form
\[ a r_x-p\le a(i-j\lambda)+w_p p+w_e e+i_0 .
\] Use $(i,j,w_p,w_e,i_0)$ equal to any of
\[ (.75,.5,-1,0,0),\quad (1,1,-1,0,0),\quad (.75,.5,0,-.5,-\min(f,k)/(4z)).
\] The first two are immediate. For the third, write $s_x=2\|g_x\|^2+\lambda_x^*\ge1/2$. We have $2P-E\ge f(1-s_x)$ by summing over the missed points. Use $r_x\le 1-s_x/2-\lambda/2$ for $s_x\le1$ and $r_x\le .5-\lambda/2$ otherwise.

Here is a family extending Subsection~3 of the extension to $65$. For $w'>0$ use
\begin{align} \rho&=\frac{kV}{w'F+kV},\qquad R_1=\frac{kw'}{w'F+kV},\notag\\ (i,j,w_p,w_e,i_0)&= (\rho,\rho,w'-1,\max(R_1,lw'/2)-w',-lw'm_1/4).\label{Extension42:line}
\end{align} The uncentred choice is $F=f$, $V=1$, $l=0$. Alternatively require $k\le\sigma w'$ and use
\[ F=f-m_1z>0,\quad 0\le l\le1,\quad V=1-\frac{F}{b_0+m_1zl/(1-l)},\qquad b_0=\max(c,\sigma),
\] taking $V=1$ at $l=1$.

For a proof, the uncentred bound is the basic line with $\kappa=k/w'$ in the cited section. For the other choice let $U$ be the missed points with $t_i=1$, of mass $F$. On the missed ties use only the fraction $1-l$ of their diagonal vector cost. As in the proof there, Cauchy--Schwarz on $C\setminus U$ and the rank term controls $\|\sum_U w_i g_i\|^2$ with denominator at most
\[ B_*-\sum_C w_i t_i^2+\sum_{C\setminus U} w_i t_i^2/b_i \le b_0-F+m_1zl/(1-l),
\] where $b_i=1-l$ on the discounted points and one elsewhere. Indeed the total mass where $t_i<1$ is at most $4z<\sigma$. For $l=1$ simply omit the rank term. Let $E^*,E_U^*,E_m^*$ be sums of $w_i\lambda_i^*$ on $C,U$ and the missed ties respectively. The free part of the diagonal is $l(m_1z/4-E_m^*/2)$. The centred mean estimate of \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}.3} now gives
\[ k r_x\le k\rho(1-\lambda)+ w'\bigl[P-E^*-l(m_1z/4-E_m^*/2)\bigr]+R_1 E_U^* .
\] Here the first term may use the smaller price $\lambda$. If $\lambda_x^*>1$ the right side is nonnegative and the assertion holds directly. Since $R_1\le w'$, the two price credits can be bounded by $\max(R_1,lw'/2) E^*$, and then one may reduce $E^*$ to $E$ in the remaining nonpositive term. Division by $z$ and subtraction of $p$ prove \eqref{Extension42:line}.

\subsection{The smaller neighbourhood comparison}

Set $G=C_0z^2+\delta(1.1z+.019)$ and $\mu=M_0(1.045+T/2)z/\gamma$. Choose $0\le B\le.951$ and $\xi\ge0$ common to all $x$, and any bound $X\ge\min(2,\gamma\delta T/z)$. It suffices to prove pointwise
\begin{align} a r_x-p &-aB\phi_x+(B\tau_C-\mu)e-a(\mu+\xi)\lambda +\xi\min(X-e,2p_m-2e) \notag\\ &\le (a-1)(1-Bc)+G-B(1+2.2\delta)s^2/\sigma .\label{Extension42:point}
\end{align} Indeed average with weights $w_x/k$, using \eqref{Extension42:cost}, \eqref{Extension42:xlen}, \eqref{Extension42:quad}, $bz\le1+2.2\delta$ and $e+X_L\le1$ by the cost certificate. The extra price $\xi$ is paid by the minimum in \eqref{Extension42:point}, and $\mu(e+X_L)\le M_0(1.045+T/2)\delta T$. This gives \eqref{Extension42:loss}.

The lines and their convex combinations suffice on $[0,1]$. For $\lambda>1$ use the bound $1-\lambda$ continuing from one, where all the lines give nonnegative upper bounds on $r_x$. The rate of decrease of $B\phi_x$ for $\lambda\ge1$ is bounded by
\[ \frac{B\tau_0(n-\tau_0/2)_+}{\sigma K_1} \le \frac{B(n_+)^2}{2\sigma^2}<1,
\] since $n\le1.15+.115\cdot.15$. Thus the estimate obtained by using any line at one is sufficient.

 Use subscripts $-,+$ for lower and upper bounds on a box. Split $a$ at
\[ 0,\ .5,\ .88,\ 1,\ 1.08,\ 1.16,\ 1.28,\ 1.45,\ 1.65,\ 1.8,\ 2.1,\ 2.5,\ 3,\ 4
\] and number intervals from zero. Take $s=.081,.085,.115$ for intervals $6,7,8$ respectively, rounding these choices to the nearest multiple of $2^{-25}$, and zero elsewhere. The same grid is used for $B,\xi$ and the line parameters. Use $z$ up to $.15$ in intervals $0$ through $5$, then $.138,.119,.092$ respectively, then $.07$. Start with $0\le u\le1$, $0\le m_1\le4$, $m_1z\le f$. Subdivide $z$ initially at multiples of $1/256$. For each resulting initial region fix $B,\xi$ separately on two branches of $e$, split at
\[ e_d+(1-e_d)(1-a)_+ .
\] Only $a,z,e$ and the initial region enter the choice of branch and multipliers. Compute the initial price once per region. In particular the branch and multipliers do not depend on which point $x$ is being tested.

Use \eqref{Extension42:z} three times to refine a lower bound on $b$ and an upper bound $t$ on $T$. Start at $.693$ and use
\[ b_-=\max\left(2,\left\lceil z_-/\delta_++1-2.2\delta_+-2t-t^2/2\right\rceil\right),
\] with $b_-\ge2$, then $t\le(1.0792+2.2\delta-b_-z)/1.56$ using interval endpoints. Bound $\gamma$ below by $g_0+T$ using $A\ge(b_-z_--2.2\delta_+)_+$ in its definition, including the quadratic term only if $z_-\ge.07$. For $X$ use $z_-,\delta_+$ and bound $\gamma T$ above by using $T=t$ with $A\le\min(1,1.0792-1.56T)$, including the quadratic term whenever $z_+\ge.07$. In evaluating at $t$, even if it slightly exceeds $1.0792/1.56$, use the positive part of the bound on $A$ in the quadratic term. The resulting upper envelope increases on $[0,.693]$ by differentiation.

In \eqref{Extension42:line} one may first lower $F$ and increase the denominator parameter $b_0+m_1zl/(1-l)$, thus using the larger $V$ for both fractions. This is exactly the weakened mean bound from \hyperref[sec:PotentialB]{\S\ref*{sec:PotentialB}}, valid since $\kappa\le\sigma$ in the centred case. One can also increase $V$ by increasing the denominator parameter with $F$ fixed. After this use $k_+$ in both fractions, since they are increasing in $k$ at fixed $F,V$. One uses the same upper bound on $\rho$ twice because it multiplies $1-\lambda\ge0$. Use the lower bound for the discounted mass in $i_0$.

For any selected line use a tangent of \eqref{Extension42:quad} at a grid point $h\in[0,\sigma]$. With $b_1=B/(\sigma K_1)$, the term $B\phi_x$ is at least
\[ b_1 h(2n-h)-2b_1hze/\gamma-b_1h\tau_0\lambda.
\] The first term uses $(b_1)_-,n_-$ since the chosen $h$ is zero or at most $2n_-$ (rounding to nearest can at most double a positive candidate). The upper bound on $b_1$ uses $\delta_+$ and the lower bound on $k$, the reverse endpoints for its lower bound. For the coefficients of $e,\lambda$, the additional terms including $-\mu$ are bounded above at $T=0,t$ using $g_0+T$, since the expressions are linear fractional with positive denominator. Include zero in the maximum to allow a negative numerator. For the $\lambda$ coefficient, after including the line and $-\xi$, retain the positive part since $0\le\lambda\le1$.

The remaining terms are affine in $p,e$ apart from the minimum in \eqref{Extension42:point}. Take upper bounds using \eqref{Extension42:cost}, \eqref{Extension42:xlen} and the branch bounds. If $a\le1$, move $(1-a)(1-Bc)$ to the left and bound its second factor by $1-Bc_-\ge0$ on any feasible box. Indeed, when $c\ge1$, the quadratic bound on the clique yields $c\le1+(2T+T^2/c)/(r-1)\le1+(2\cdot.693+.693^2)/41$, and $B\le.951$. A negative net coefficient of $e$ also allows substitution of $e\ge(1-a)c_-/(\tau_C)_+$, then maximizing in $1-a$. For the minimum, one may use either argument or maximize the piecewise affine upper bound at the two endpoints of the interval for $e$ and any interior breakpoints $m_{1,-}/2,2(p_m)_+-X$. The first comes from using $p\ge\max(e,m_{1,-}/4+e/2)$ for a negative coefficient of $p$. Subdividing the allowed range of $p$ into eight intervals only refines the bounds. The check accepts when the final upper bound on the difference is nonpositive.

In the comparisons we use a grid of mesh $2^{-35}$ and one extra grid unit per outward rounding. All branch choices of parameters are dyadic. The sums of grid numbers in the tests are exact. The expressions to be rounded are single quotients, products of a few factors, or sums of two such terms. For quotients the operands are on the grid. The check $|x|<16384$ suffices for a single division. For expressions with several operations even the sum of absolute term sizes before cancellation is below $10^3$, since the line slopes use $w'\le9$, $0\le m_1\le4$, $0\le a\le4$, $0\le z\le.151$ and $0\le h\le1$. Thus $30\cdot10^3\cdot 2^{-53}<2^{-35}$ suffices including decimal conversion. Squares are evaluated by multiplication. For each of the following inclusive ranges take all thirteen intervals, numbered from zero. The three columns of counts correspond to the three ranges.
\[
\begin{array}{c|rrr} \text{interval}&42\text{--}44&45\text{--}51&52\text{--}64\\\hline 0&3528&2970&2018\\ 1&217116&102105&23420\\ 2&983233&830012&272506\\ 3&67364&85204&113366\\ 4&11127&8385&4380\\ 5&22149&13699&6687\\ 6&25362&21164&9565\\ 7&19372&14416&8434\\ 8&52690&15129&3277\\ 9&6002&4702&2305\\ 10&6979&6252&3652\\ 11&5997&5776&3504\\ 12&5691&5565&3583
\end{array}
\] These are the terminal boxes of the check. Together with the large neighbourhood comparison this proves \eqref{Extension42:loss}.

\subsection{Payment by the potential}

Set $h=2-\eta q$, $a'=A-hq$. Then $a'\ge A'+2W_H\ge0$. Define
\begin{align*} S&=p_0+n_0(A^2+Aa'+a'^2)+T(t_0+y(A+a'))+j_0T^2,\\ H&=h S-g-t_0a'-y a'^2-(m_0+j_0a')(2T+q)-K(3T^2+3qT+q^2),\\ W&=g+t_0a'+ya'^2+(m_0+j_0a')(T+2q)+K(T^2+3qT+3q^2).
\end{align*} Here $qH=\Phi(A,T)-\Phi(a',T+q)$ and $W$ is the average slope of $\Phi(a',\cdot)$ over $[q,T+q]$, interpreted continuously. Since $\Delta\le T$, by convexity in the second variable and $\partial_A\Phi\ge1.44$ on the nonnegative quadrant,
\[ \Phi(A,T)-\Phi(A',T+q-\Delta)\ge qH+W\Delta+2.88W_H .
\] We verify
\begin{equation}\label{Extension42:pay} L<2,\quad H\ge L/(1-L/r),\quad W\ge\gamma/(1-L/r).
\end{equation}

First $H$ decreases with $q$ over $[0,.15]$ even if the extension of this interval takes $a'$ negative. Indeed $a'\ge-.3$, $S\ge1.44-.09T+1.62T^2$, and for $d_0=2-2\eta q\in[0,2]$,
\[ \partial_q H\le-\eta S+ d_0\big[t_0+2ya'+j_0(2T+q)-h(n_0(A+2a')+Ty)\big]-m_0-j_0a'.
\] Use $A+2a'\ge3a'$. Since $0\le2y-3hn_0\le1.49$, the net term $(d_0(2y-3hn_0)-j_0)a'$ is at most $1.36$ for $a'\ge0$, and at most $.52$ otherwise. With $2j_0-hy\le.84$ this gives an upper bound
\[ -2.053(1.44-.09T+1.62T^2)+1.02+1.36+1.68T+.514-1.03<0 .
\]

Let $r_0$ be the least $r$ in a coefficient row. On the rectangle $[x,X]\times[l,v]$ for $(A,T)$, round $d_1=2.2/r_0$ upwards. Take an upper bound $U$ on the positive root of
\[ r_0 U^2=X+d_1+(d_1-1+2v+v^2/2)U .
\] By \eqref{Extension42:zz}, $z\le U$. Substituting \eqref{Extension42:zz} in $L$ before increasing $z$ to $U$, as in the extension to $65$, gives
\[ L\le L_*(T)=C_0 r_0 U^2+1.1U+.019+M_0(1.045+T/2)T.
\] Start with $Q=\min(U,.15)$ as an upper bound on $q$. For the last row of Subsection~3 use also $.106$ and $(X+d_1)/10$. Refine $Q$ eight times using $q\le X/(2-\eta Q)$, a consequence of $a'\ge0$. Round these upper bounds and $U$ up to multiples of $10^{-6}$.

For $H$ take $q=Q$. For $W$ write
\begin{align*} W_0 &=g+t_0A+yA^2+(m_0+j_0 A)T+KT^2,\\ W_1 &=2(m_0-t_0)+(2j_0-4y)A+(3K-2j_0)T,\\ W_2 &=4y-4j_0+3K+\eta(t_0-.1+j_0l).
\end{align*} Then $W\ge W_0+qW_1+q^2W_2$. Indeed, beyond the constant and linear terms the exact coefficient is
\[ 4y-4j_0+3K+\eta\bigl[t_0+j_0T+2yA+(2j_0-4y)q+y\eta q^2\bigr].
\] Since $A\ge(2-\eta q)q$, the last three terms in brackets total at least $(2j_0-y\eta q)q\ge0$. Use the minimum of the lower quadratic on $[0,Q]$, rounding $W_2$ down to four decimals. For the right sides of \eqref{Extension42:pay} use $L_*(T),r_0$ and always include the $1.1 A^2$ in $\gamma$.

As polynomials in $A,T$ for fixed $q$ the lower bounds for $H,W$ have coefficients of $A^2,T^2$ at most four. For $H$ the coefficients are $3hn_0-y,hj_0-3K$ and for $W$ they are $y,K$. The comparison right sides are separately convex. Thus linear interpolation as in the extension to $65$ allows testing the corners only, subtracting $(X-x)^2+(v-l)^2$ from both lower bounds. For $W$ this holds simultaneously for all $q$ in the indicated interval. We check these inequalities on grid $10^{-9}$ by integer arithmetic, subdividing when necessary. The counts of successful rectangles for the five rows are
\[
\begin{array}{c|rrrrr} 42\text{--}44&6857&2076&155&359&42\\ 45\text{--}51&1957&913&128&177&37\\ 52\text{--}64&847&465&91&84&34
\end{array}
\]

Now $2.88(1-L/r)\ge2.74$, and the definition of $R$ gives
\[ D-D'=(z-q)/\delta\le \frac{Lq+\gamma\Delta+2.74W_H}{1-L/r} \le\Phi(A,T)-\Phi(A',T').
\] Both tests hold, $D'\le D$, and $A'\le1$, $A'+1.56T'\le1.0792$ by \eqref{Extension42:drop} and $T'=T+q-\Delta$. This contradicts minimality and proves Theorem~\ref{Extension42:pot}.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\subsection{Returning to the colouring}

Assume a counterexample and take the minimizing induced graph of a sparsest colour. By \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, \hyperref[sec:Half]{\S\ref*{sec:Half}} and \hyperref[sec:Half13]{\S\ref*{sec:Half13}}, we have the starting hypotheses of \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}}. If every minimum closed neighbourhood contains an $r$-set with at most eight missing pairs, the theorem of that section gives an immediate contradiction to Theorem~\ref{Extension42:pot}.

Otherwise choose a minimum centre whose closed neighbourhood has at least nine misses in each $r$-set. Use the initial vector construction of \hyperref[sec:First180]{\S\ref*{sec:First180}}. Write $D_0=r-|C|$ for the initial clique deficit and $r+Z$ for the neighbourhood order. By \hyperref[sec:First100]{\S\ref*{sec:First100}}, $Z(Z+3)<r$. Use \hyperref[sec:First42]{\S\ref*{sec:First42}}, \hyperref[sec:First52]{\S\ref*{sec:First52}}, \hyperref[sec:First60]{\S\ref*{sec:First60}} in their respective ranges, with the improvement \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}} at $42\le r\le51$, $Z=5$ and at $60\le r\le63$, $Z=6$. In these cases use its choice of centre. For $Z=6$ in the $52$ through $59$ range use the centre supplied by \hyperref[sec:First52]{\S\ref*{sec:First52}}. In each case requiring a special centre, every $r$-set in the graph has at least nine misses by the balancing test of \hyperref[sec:First42]{\S\ref*{sec:First42}} with $a_*=\lfloor(r-1)/Z\rfloor$.

The initial gain $G_0$ can be taken equal to $.85$ for $D_0\ge2$ or $Z\le2$. When $D_0=1$ and $r\ge52$, use $.84,.83,.81,.82$ for $Z=3,4,5,6$ respectively. For the rest use the following values multiplied by $10^{-3}$.
\[
\begin{array}{c|rrrrrrrrrr} Z\backslash r&42&43&44&45&46&47&48&49&50&51\\\hline 3&825&830&830&830&835&835&835&840&840&840\\ 4&790&805&810&800&815&815&820&820&825&825\\ 5&785&795&800&810&805&810&815&815&815&820
\end{array}
\] Thin to $q=(Z+G_0)/r$, and put $z=Z/r$. As in Subsection~7 of the extension to $65$, $D'=1+G_0$, $T'=q$, and
\[ A'\le 1-\delta+\delta^2-2q+4q^2-z^2-j_*^2,\quad j_*=\begin{cases} (4q-(Z+1)/r)/3&D_0=1,\\ 0&D_0\ge2. \end{cases}
\] This estimate uses the first inequality of Subsection~2 with the clique saving, which holds even though $q>z$. For each case we obtain $A'\le1$, $A'+1.56T'\le1.0792$ and $\Phi(A',T')<D'$ at the displayed upper bound. The new graph satisfies both tests and retains a positive cap. This contradicts Theorem~\ref{Extension42:pot} and completes the extension.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Reweighting the clique in a large neighbourhood}\label{sec:High42}
We derive a scalar certificate for the large neighbourhood part of the extension to $42\le r\le64$. We put a price on discarding weight of high degree, and use a test vector which is smaller on clique vertices of high dual cost. This allows the same dual vectors to control both sides of the quadratic test.

\subsection{Setup}

Use the weighted graph, minimality assumption, notation and semidefinite step of \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}}. Write $\delta=1/r$, $\sigma=1-\delta$. In particular $b\ge2$, $m=b+\delta D$, $0<D\le2.2$, $A\le1$, $A+1.56T\le1.0792$. Denote closed adjacency by $B_{\rm g}$ to reserve $B$ for a multiplier. For a minimum closed neighbourhood $Y$ of mass $1+z$, put
\[ H_i=(B_{\rm g}w)_i-1-z,\quad {\cal H}=\sum_i w_i H_i,\qquad v=\sum_{i\in Y}w_i(\ell_i-1).
\] All the $H_i$ are nonnegative. The dual price used in the step is
\[ \lambda_i^*=\delta\gamma(\ell_i-1)+\eta_H H_i,\qquad \gamma=2.091+T+.52A+1.1 A^2,\qquad \eta_H=2.74\delta.
\] Write $C$ for the clique on which the fixed point has positive coordinates, $L=Y\setminus C$, $k=w(L)$, $a=k/z$, $c=w(C)=1+z-k$, $d=k-z$ and $w_0=1-k$. We prove
\begin{equation}\label{High42:goal} R\le z D_0,\qquad D_0=\delta\bigl(.019+1.1z+.8(1.045+v/2)v\bigr)
\end{equation} in the following ranges, with $z\le.15$ throughout.
\[
\begin{array}{c|cccc} a&[1.28,1.45]&[1.45,1.65]&[1.65,1.8]&[1.8,4]\\\hline z\text{ at least}&.138&.119&.092&.07
\end{array}
\] The conclusion implies the required loss bound since $v\le T$.

Suppose $R>zD_0$. There has been no thinning. Write $g_i,t_i$ for the vectors and fixed point coordinates, and $P$ for the full dual cost on $C$, including the rank term and all prices $\lambda_i^*$. For $i\in Y$ put $s_i=2\|g_i\|^2+\lambda_i^*$. Recall that $s_i\le1/2$ on $C$, $s_i\ge1/2$ where $t_i<1$ and $s_i+s_j\ge1$ on missing pairs. Put $r_x=1-\|g_x\|^2-\lambda_x^*$ for $x\in L$. We have
\[ R\le z-P+\sum_{x\in L} w_x(r_x-1),\qquad P=\sum_C w_i(\|g_i\|^2+\lambda_i^*)+ \frac{\|\sum_C w_it_ig_i\|^2}{B_*-\sum_C w_it_i^2}.
\] As in \hyperref[sec:High65]{\S\ref*{sec:High65}} for $65$ through $99$, $B_*\le1$, since the total weight where $t_i<1$ is at most $4z$, and $c<1$.

Choose any $0<\beta\le\gamma\delta$ and use the auxiliary prices $\lambda_i=\beta(\ell_i-1)+\eta_H H_i\le\lambda_i^*$. Define
\[ E=\sum_Cw_i\lambda_i^*,\quad e=E/k,\quad p=(P-E/2)/k,\quad F=4kp,\quad H_C=\sum_Cw_i H_i .
\] Keep $E$ at the full prices so that $p$ is fixed throughout all subdivisions. In particular $e\le2p$. The bound $1-r_x\ge1/4+\lambda_x/2$ and the cost certificate give
\begin{equation}\label{High42:p} 0\le p\le (1-D_0)/a-1/4-\beta v/(2k),\qquad \sum_C 2w_i s_i\le F<c .
\end{equation} Indeed $F\le4z-k<c$.

\subsection{Information from missed points}

For $x\in L$ let $f$ be the mass of the points it misses in $C$, $y=f/k$, $\lambda=\lambda_x$ and
\[ T_x=(4r_x+2\lambda-2)_+ .
\] Then $T_x\le1$, and $T_x\le 2s_i$ on each missed $i$, by $s_i+s_x\ge1$. In particular $fT_x\le F$. Choose $\theta_i$ on $C$ with $2s_i\le\theta_i\le1$ and $\sum_Cw_i\theta_i=F$. This choice is common to all $x$.

We record upper lines, with $w'>0$ a scalar, of the form
\begin{equation}\label{High42:line} r_x\le \rho(1-\lambda)+w'p+(R_1-w'/2)e\qquad(0\le\lambda\le1).
\end{equation} For any $\omega\ge4p$ we may take
\begin{align*} &\rho=1/(1+w'y),\qquad R_1=w'\rho,\\ &\text{or, if }y>\omega,\quad w'\sigma\ge k,\quad \rho=\frac{1-k(y-\omega)}{1+(w'-k)(y-\omega)},\quad R_1=\frac{w'}{1+(w'-k)(y-\omega)} .
\end{align*} These follow from the two basic lines in Subsection~3 of the extension to $65$ through $99$, taking $\kappa=k/w'$ and using $1$ for the centering denominator parameter. The mass of the missed points with $t_i<1$ is at most $F$. One can reduce the price at $x$ on the right to the auxiliary value by monotonicity, keeping $E$ fixed. When $\lambda_x^*>1$ use $r_x\le1-\lambda_x^*$ and the nonnegativity of $w'P/k+(R_1-w')e$.

For a third line assume $y>\omega$ and put
\[ t_* = k\left(\frac{w'(y-\omega)}{1+w'y}\right)^2, \qquad \rho=\frac1{1+w'y}-I_*,\quad 0\le I_*\le\frac{yt_*}{1+w'y}(1+t_*/w')^2,\qquad R_1=(1-\rho)/y .
\] To see this, let $G$ be $P$ less the actual price on $C$. As in \hyperref[sec:High65]{\S\ref*{sec:High65}.2}, averaging the dual constraints on the missed points gives, for $l_x=\|g_x\|$ and $\xi=k(y-\omega)^2/y$,
\[ 1-\lambda_x^*-\sum_C w_i\lambda_i^*/f \le l_x^2+2l_x\sqrt{G(1-\xi)/f}+G/f .
\] Here $0\le\xi\le f<1$. Multiplication by $1-\rho$ and completion of the square bound the right side after multiplication by $l_x^2+w'G/k$ provided
\[ (1-\rho)(1-(1-\rho)\xi)\le w'\rho y.
\] Start at $\rho_0=1/(1+w'y)$ and apply $\rho\mapsto (1-\xi(1-\rho)^2)/(1+w'y)$ twice. The map is increasing, and the iterates form a decreasing sequence in $[0,1]$. The second iterate is the displayed $\rho$ for the largest allowed $I_*$. It satisfies the inequality, which continues to hold up to $\rho_0$ by the sign pattern of the quadratic (positive at zero and negative at one after subtracting the right side). Also $R_1\le w'$ since $1-(1-\rho)\xi\ge\rho$. Rearrangement and the same decrease of the price at $x$ give \eqref{High42:line}.

\subsection{The graph tests}

Let $.693\ge t\ge T$ and write
\[ m_*=b+2.2\delta,\quad Y_*=1.0792+2.2\delta,\quad \nu_0=\delta(2m_*+t),\quad H_2=\delta(m_*(m_*-1+2t)+t^2)-bz .
\] Use any one of the following upper bounds $H$ on $\mathcal H$, from the computation of \hyperref[sec:High65]{\S\ref*{sec:High65}} with these constants,
\[ 1+2.2\delta-bz,\qquad Y_*-1.56v-bz,\qquad \frac{1.56\delta m_*(m_*-1)+Y_*\nu_0}{1.56+\nu_0}-bz .
\] We have $2z\ge\delta(1+2t+t^2)$. Hence for nonadjacent $x,i$ the union of the two closed neighbourhoods has weight greater than two. This follows by the minimality proof of \hyperref[sec:High65]{\S\ref*{sec:High65}.3} with independent set size two, including the full-cap case. When $i\in C$ is missed by $x\in L$ the intersection contains at least $c-f$ weight in $C$. Averaging over the missed $i$ gives
\begin{equation}\label{High42:union} H_x+H_C/f\ge c-2z-f\qquad(f>0).
\end{equation}

Choose $c/2\le A_0\le w_0$ and put $M_f=\min(w_0-f,A_0)$. For nonnegative $u,\xi_0$ let
\[ Q(u,\xi_0)=b\xi_0^2+2u\xi_0c+u^2(A_0^2+(c-A_0)^2).
\] Use $u=0$ unless $2z\ge\delta(b-2+2t+t^2)$. On nonnegative $X$ supported on $L$ we have
\[ X^\top B_{\rm g}X\ge 2\sum_L X_x(\xi_0+uM_f-uH_x)-Q(u,\xi_0).
\] This is the independent-set estimate of \hyperref[sec:High65]{\S\ref*{sec:High65}} with the individual weights $(w_0-f-H_x)_+$ capped at $A_0$. They still have sum at most $c$ on each independent set and their sum of squares is at most $A_0^2+(c-A_0)^2$. The capped weights are at least $M_f-H_x$.

Take $0\le l\le1/2$, $0\le s\le u$, and arbitrary $h_x\in[0,1]$. Use the vector $X$ equal to $w_i(1-l\theta_i)$ on $C$, $h_x w_x$ on $L$, zero elsewhere. Define
\begin{align*} K&=\sigma+\delta k,\quad n=\sigma c-f+\xi_0+uM_f,\quad \tau\ge\delta(2+2z+v)/\beta,\\ \Pi&=(\delta(m_*+t-1)-z)_+(1+z)+\delta(m_*+t)v,\\ Q_1&=\sigma cd+Q(u,\xi_0)+2s\Pi+s^2 H_2 .
\end{align*} Write $\lambda_x^0=\beta(\ell_x-1)$, $E_0=\sum_Cw_i\lambda_i^0$. The quadratic test at $X+sw$ gives, with $h=h_x$ in each summand,
\begin{align} \sum_L w_x h(2n-Kh+2lfT_x) &\le Q_1+\tau E_0-2s(1-l)H_C \notag\\ &\quad+\sum_L w_x\left[ 4\sigma(l^2+2l(hk-d))p+\tau h\lambda_x^0+ 2(u-s)h H_x\right].\label{High42:quad}
\end{align} Indeed the clique mass in $X$ is $c-lF$, and its diagonal contribution uses $\sum_Cw_i(1-l\theta_i)^2\le c-(2l-l^2)F$. The contacts into the clique from $x$ have test mass at least $c-lF-f+lfT_x$. With $S_0=\sum_Lw_xh_x$ use $S_0^2\le k\sum_Lw_x h_x^2$. The length correction in the quadratic test is at most $\tau(E_0+\sum_Lw_xh_x\lambda_x^0)$. The remaining terms involving $F$ are bounded by $\sigma[(l^2-2ld)F+2lF S_0]$, dropping $-\sigma l^2F^2$. Finally, in the mixed form with $w$, the contribution is at most $\Pi-(1-l)H_C-\sum_Lw_xh_xH_x$, by the mixed identity in \hyperref[sec:High65]{\S\ref*{sec:High65}}, and the slack at $w$ is at most $H_2$. This proves \eqref{High42:quad}.

Independently take $u_2,\xi_2$ with the same restrictions as $u,\xi_0$. Apply the linear test with the original weights on all of $Y$ as in \hyperref[sec:High65]{\S\ref*{sec:High65}}. Thus
\begin{equation}\label{High42:lin} \sum_Lw_x n_2\le Q_2+u_2\sum_Lw_xH_x,\qquad \begin{cases} n_2=\sigma-k/2-f+\xi_2+u_2M_f,\\ Q_2=\sigma d+(z+\delta+v/2)v+Q(u_2,\xi_2)/2 . \end{cases}
\end{equation}

\subsection{Combining the estimates}

Use common multipliers $B,J,\nu\ge0$ and $\alpha\le.5$, and common bounds $0\le p_-\le p\le p_+$. Define
\begin{align*} D_H&=2B(u-s)+Ju_2+\nu,\qquad d_C=D_H+2Bs(1-l),\\ d_x&=\nu+2B(u-s)(1-h),\qquad b_x=B\tau h+\alpha,\qquad b_C=B\tau+\alpha,\\ Z&=1-4B\sigma(l^2+2l(hk-d)),\qquad g_0=2Blhf .
\end{align*} Take $h$ so that $Z>0$ and $b_x\le1$. We first give choices of $I,D_1,C_1$ satisfying
\begin{equation}\label{High42:support} r_x-Zp-e/2-g_0T_x\le I-D_1\lambda-C_1e -(1-D_1)(\lambda-1)_+ .
\end{equation} We use $0\le D_1\le1$ and $0\le C_1\le2$. For $D_1=C_1=1/2$ one may take either
\begin{align} I&=.75-\tfrac14\min(1,y(Z+8Blhk)),\label{High42:cap}\\ I&=.75-g_0-Zp_- \quad\text{if }g_0\le1/4 .\label{High42:cap2}
\end{align} For $\lambda\le1$, use $r_x\le.5-\lambda/2+T_x/4$, then $T_x\le1$ and $p\ge yT_x/4$ for \eqref{High42:cap}, or $p\ge p_-$ for \eqref{High42:cap2}.

Alternatively take $0\le g\le\min(1/4,g_0)$, put $S=1-4g$, and use any line \eqref{High42:line} to set
\begin{align} D_1&=S\rho+2g,\quad C_1=\min(2,(1+Sw')/2-SR_1),\notag\\ I&=D_1+\max_{p_-\le p'\le p_+}(Sw'-Z)p'.\label{High42:iline}
\end{align} Indeed $r_x-g_0 T_x\le S r_x+2g(1-\lambda)$. In fact multiplying \eqref{High42:line} by $S$ leaves the coefficient $S(R_1-w'/2)-1/2$ on $e$, and $e\ge0$ allows the truncation. All three bounds extend past $\lambda=1$ using $r_x\le1-\lambda$, $T_x=0$. For \eqref{High42:iline} the right side at one is at least $-Zp-e/2$ by the nonnegativity of the non-price part $w'P/k+(R_1-w')e$ of \eqref{High42:line}.

Define
\begin{align*} L_1&=d_x+\eta_H D_1,\qquad L_2=d_C+\eta_H C_1,\\ U_0&=z(1-D_0)-k+B Q_1+J Q_2+D_HH-\alpha\beta v .
\end{align*} For each $f$ it suffices to verify
\begin{align} 0\ \ge\ U_0 &+k\big[I+(b_x-D_1)_+-B h(2n-Kh)-J n_2\big] +(b_C-C_1)_+ E_* \notag\\ &-\min(kL_1,fL_2)(c-2z-f)_+ ,\label{High42:scalar}
\end{align} where $E_*=\beta v$ or $2kp_+$. To see this, bound $R-zD_0$ by its cost certificate. Add $B,J$ times the slacks in \eqref{High42:quad} and \eqref{High42:lin} and $D_H(H-H_C-\sum_Lw_xH_x)$. Also add $\alpha(E_0+\sum_Lw_x\lambda_x^0-\beta v)=0$. Use \eqref{High42:support} for each $x$. Here $C_1\ge0$, so $-C_1E\le-C_1(E_0+\eta_H H_C)$. The remaining length term for $x$ is at most $(b_x-D_1)_+$ since $(\lambda-1)_+\ge(\lambda_x^0-1)_+$ and $b_x\le1$. Use $E_0\le E_*$ for the clique length term. By \eqref{High42:union},
\[ kL_1 H_x+L_2 H_C\ge\min(kL_1,fL_2)(c-2z-f)_+,
\] also valid at $f=0$. Thus $R-zD_0$ is at most the average of the right side of \eqref{High42:scalar} with weights $w_x/k$, contradicting our assumption.

\subsection{From a box to its corners}

For each pair of integers $r,b$ subdivide boxes in $a,z,v,p$. Only $2\le b\le15$ is possible by $bz\le1+2.2\delta$. Use the ranges of Subsection~1, further cutting the last interval at $2.15,2.6,3$. Start with $0\le v\le.693$, $0\le p\le.625$. Subscripts $-,+$ indicate bounds on a box. Set
\[ t=\min\bigl(.693,(Y_*-bz_-)/1.56\bigr),\quad A_-=(bz_--2.2\delta)_+,\quad \beta=\delta(2.091+.52A_-+1.1A_-^2+v_-)
\] where the factor multiplying $\delta$ may be rounded down. Indeed $A\ge bz-2.2\delta$ and $v\le T\le t$. Enforce $bz_-\le1+2.2\delta$, $z_-\le\delta(m_*-1+2t+t^2/b)$, the third bound on $\mathcal H$ being nonnegative, $v\le t$ and \eqref{High42:p}, rounding outwards and using the box endpoints. These are necessary by \hyperref[sec:High65]{\S\ref*{sec:High65}} and Subsection~1. Take $\tau=(2+2z_++v_+)\delta/\beta$ rounded up. Put $A_0=1-k-\epsilon_0$ for a fixed $0\le\epsilon_0\le(1-k_+-z_+)/2$. Choose the other common multipliers as described above. Heuristics for finding them are separate from the proof checks.

Take $f=ik$ and $f=k+i(c-k)$ separately with $0\le i\le1$, subdividing $i$. This covers the allowed $f$ even if $c<k$. On each such interval choose a common $h$ and one bound in Subsection~4. The following replacements give an upper bound in \eqref{High42:scalar} that is easy to interpolate.
\begin{itemize}
\item Use $H_+$ in the sense of the positive part of the chosen formula at each point. Replace $v/2$ in $D_0$ by $v_-/2$. Use a fixed lower bound on $Z$ from the upper bound on $hk-d=z(1-(1-h)a)$. In \eqref{High42:cap} bound $Z+8Blhk$ below by $1+4B\sigma l(2d_--l)$. In \eqref{High42:cap2} check $g_0\le1/4$ throughout.
\item For \eqref{High42:iline} fix $w',g$ and require $g\le 2Blhf_-$. Use $\omega=4p_+$. For the second line freeze $k=k_-$ in $\rho$ and $k=k_+$ in $R_1$. This increases both expressions, and we require $w'\sigma\ge k_+$ and $k_+(y_+-\omega)\le1$. For the third line take a fixed $I_*$ by evaluating its upper limit at $k_-,y_-$ and rounding down. The limit increases in both variables. In all cases bound $R_1$ above by its value at $y_-$, noting that for the third line $R_1=w'/(1+w'y)+I_*/y$. The bounds on $y$ come from the corners since $k,f$ are separately affine in $a,z,i$ and $k>0$. The last two lines require $y_->\omega$.
\item Use the resulting constant lower bound on $C_1$ (required in $[0,2]$) in both places. Keep the dependence of $\rho$ on $y$ in $I+(b_x-D_1)_+$, which becomes the constant endpoint term in \eqref{High42:iline} plus $\max(b_x,S\rho+2g)$. In $L_1$ use the lower bound for $D_1$ from $y_+$, checking nonnegativity. Use constant lower bounds for $L_1,L_2$, required nonnegative. Drop the last term of \eqref{High42:scalar} unless $c-2z-f\ge0$ at all corners. The sign then holds throughout by separate affinity. Choose one formula for $E_*$ throughout this interval.
\end{itemize}

Let $G$ denote the resulting right side of \eqref{High42:scalar}. Writing $D_*$ for an upper bound on the constant used for $L_2$, set
\begin{align*} C_a&=(1.06B+J/2+D_*/4)z_+^2,\\ C_z&=1.1\delta+B((a_+-1)^2+.06a_+^2+2s) +Ja_+^2/2+D_*(a_++1)^2/4 .
\end{align*} We require at every corner in $a,z,v,i$
\[ G+\tfrac14\bigl(C_a(a_+-a_-)^2+ C_z(z_+-z_-)^2\bigr)\le0 .
\] Indeed $G+C_a a^2+C_z z^2$ is separately convex. Here are the details. For the first and third lines $\rho$ is a convex function of $y$, as it is for the second line by $w'\ge k_-$. Thus $k\max(b_x,S\rho(f/k)+2g)$ is convex in $(k,f)$ by perspective. The same argument works for \eqref{High42:cap}. In \eqref{High42:cap2} combine $-kg_0$ with the term containing $n$, replacing $n$ there by $n+lf$. In either case the slopes of $n$ so used are at most $\delta z$ in $a$ and $\delta(a-1)$ in $z$. Indeed $f$ has slopes in $[-z,z]$ and $[1-a,a]$, respectively, and $M_f$ is nonincreasing in both variables. Each affine piece therefore needs at most $.06Bz_+^2$ and $.06Ba_+^2$ for the term $-2kBhn$, since $2\delta<.06$. The minimum in $M_f$ becomes a maximum after multiplication by the negative coefficient. Similarly $n_2$ has upper slopes $z/2,a/2$. In $i$ these terms are already convex.

The product $\sigma cd$ needs at most $z_+^2$ and $(a_+-1)^2$, and $\Pi$ needs one unit for $z^2$ since it is the maximum of an affine function and a quadratic of leading coefficient $-1$ in $z$. The term $-zD_0$ needs $1.1\delta$ for $z^2$. For the last term in \eqref{High42:scalar} when retained, take the maximum of $-kL_1(c-2z-f)$ and $-fL_2(c-2z-f)$. The first is separately convex because $c-2z-f$ is nonincreasing in $a,z$. For the second the coefficients, divided formally by $L_2$, are $f_a(f_a+z)$ and $f_z(f_z+a+1)$, using subscripts for derivatives. These need at most $z_+^2/4$ and $(a_++1)^2/4$. Dependence on $i$ is convex. All other terms are separately convex, including $kK$ and the sums of squares in $Q$. Interpolation now gives the claim, since the chord of a square exceeds it by at most one quarter the squared interval width.

\subsection{Directed rounding and terminal counts}

Take $42\le r\le64$, $2\le b\le15$ and bands 0 through 6. Thus there are $23\cdot14\cdot7=2254$ initial domains. The number of certified boxes, excluding discarded infeasible boxes, in order of increasing $r$ was
\[
\begin{array}{c|rrrrrr} 42\text{--}47&17483&12993&9940&7676&6677&5801\\ 48\text{--}53&4875&4164&3853&3421&3145&3038\\ 54\text{--}59&3123&2777&2742&2684&2514&2261\\ 60\text{--}64&2104&2083&1970&1889&1838&
\end{array}
\] Only the final inequalities for the chosen parameters are needed. Use a grid with mesh $2^{-31}$ and round outwards by an extra grid unit in every upper or lower estimate. The small integer multiples and grid sums are exact. For clarity on the guard, all rounded expressions are sums of products or quotients with at most 30 double-precision operations between grid roundings. The variables $a,z,k,y,w'$ in these checks are bounded respectively by $4.01,.151,.61,12,32$, the multipliers by two, and $b\le15$. Denominators inside the rounded operations are already on the grid, except for the fixed decimal $1.56$ added to a nonnegative grid quantity in the mixed degree bound. In particular the division by $y_-$ uses the rounded numerator $I_*$. In products with subtraction the inputs to the products are grid sums or differences. Bounding the absolute products before cancellation in each sum by their sum of magnitudes gives less than $10^4$ (including the factors in the curvature correction). The error bound $40\cdot 10^4\cdot 2^{-53}<2^{-31}$ suffices including the representation of decimals. For a subtracted quantity reverse the rounding direction. In particular, bound $Z$ below and the endpoint contribution in \eqref{High42:iline} above. This proves \eqref{High42:goal}.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{First neighbourhoods for 42 to 51 colours}\label{sec:First42}
Use the notation and hypotheses of \hyperref[sec:First60]{\S\ref*{sec:First60}} at $42\le r\le51$. Thus $G$ is the minimizing induced graph of order $ar+1$, $\alpha(G)\le a$ and $\delta(G)=r+Z-1$. For a fixed minimum closed neighbourhood $Y$, assume that every $r$-set in $Y$ has at least nine missing pairs. Use the unweighted vector cost $Q$ of \hyperref[sec:First180]{\S\ref*{sec:First180}} with centre coordinate one and threshold $\eta=.4999$. 

\begin{thm} One has $Q>Z+G_0$. Write $D=r-|C|$ for the deficit of the clique $C$ in the vector certificate. Use $G_0=.85$ if $D\ge2$ or $Z\le2$. For $D=1$ and $Z\ge3$, the table gives $1000G_0$.
\[
\begin{array}{c|rrrrrrrrrr} Z\backslash r&42&43&44&45&46&47&48&49&50&51\\\hline 3&825&830&830&830&835&835&835&840&840&840\\ 4&790&805&810&800&815&815&820&820&825&825\\ 5&755&765&770&775&775&785&795&800&805&805
\end{array}
\]
\end{thm}

\hyperref[sec:First100]{\S\ref*{sec:First100}.1} gives $Z+3\le a\le a_*$ where $a_*=r$ for $Z=1$ and $a_*=\lfloor(r-1)/Z\rfloor$ otherwise. In particular $Z(Z+3)<r$, $Z\le5$, and $(Z+.85)/\eta^2<r-1$, as required for the usual normalization. Write $K=Z+D$, and let $t$ count the threshold ties outside $C$. Since $C$ and these ties together form a clique in $Y$, $D\ge1$ and $0\le t<D$. We use $q=.2499<\eta^2$. The $K$ diagonal terms alone suffice when $D\ge3Z+4$. Henceforth $D\le3Z+3$.

\subsection{The number of missing pairs on an $r$-set}

Write $\tau(s,b)=js-b\binom{j+1}2$ for $j=\lfloor s/b\rfloor$. This is the minimum sum of $\binom{x}2$ over $b$ nonnegative integer entries of sum $s$, by balancing. It is also the minimum edge count on $s$ vertices with independence number at most $b$, by Tur\'an's theorem. Set $\tau(0,0)=0$.

For an $r$-set $U\subseteq Y$ with $h$ missing pairs, let $I$ be an independent $a$-set outside $U$, which covers $U$ by its neighbourhoods as in \hyperref[sec:First180]{\S\ref*{sec:First180}.2}. For each other colour $d$ let $b_d$ be the minimum vertex cover size of its edges in $U$. Let $S_d\subseteq I$ consist of the points sending no edge of colour $d$ to $U$. The graph of colour $d$ on $S_d$ has independence number at most $b_d$. Indeed $b_d+1$ independent points together with $U$ minus the cover would miss that colour. In particular $S_d$ is empty when $b_d=0$.

We have $\sum b_d\le h$ and $\sum|S_d|\ge r-a$, as a point seeing $p$ neighbours in $U$ misses at least $p-1$ other colours on its edges to $U$. The colours use disjoint pairs on $I$. Balancing their parts together gives
\[ \tau(r-a_*,h)\le\tau(r-a,h) \le\sum_d\tau(|S_d|,b_d)\le\binom a2\le\binom{a_*}2 .
\] Use $H$ equal to the least $h\ge9$ satisfying the outside inequality. When all missing pairs share a common endpoint, each nonzero $b_d$ equals one. The palette sets of any two points of $I$ then share at most one colour. As in \hyperref[sec:First60]{\S\ref*{sec:First60}}, we can use $S_*$ equal to the least $h\ge H$ with $\tau(r-a_*,a_*)\le\binom h2$.

\subsection{Prefix bounds and independent sets}

Put $M=r-D-1$, $n=K-t$. List the points of $Y\setminus C$ other than the ties by their increasing numbers $0\le m_1\le\cdots\le m_n\le M$ of misses in $C$. The centre is never missed, and each tie has zero misses there. Write $s_i=\sum_{j\le i}m_j$ and $s=s_n$. For $h=i+t$, use the following lower bounds $W_i$ on $s_i$, taking the maximum of zero and all applicable bounds:
\[ \begin{array}{c|l} \text{when}&\text{lower bound}\\\hline \text{always}& (r-1)(h-D)-\binom h2+\binom t2\\ h=D & H-\binom D2+\binom t2\\ h=D,\ i=1 & S_*-t\\ i=n & R_0+\tau(K,a_*),\quad R_0=Z(r-1)-\binom K2 . \end{array}
\] These follow by applying the palette bound or Subsection~1 to $C$, the ties and the first $i$ points. For the last row use $e(G[Y\setminus C])\ge\tau(K,a_*)$.

We strengthen $W_n$ using \hyperref[sec:First52]{\S\ref*{sec:First52}.2}. Write $e_x=\deg_G(x)-(r+Z-1)$. The starting conditions and \hyperref[sec:First100]{\S\ref*{sec:First100}.1} give
\[ \sum_x e_x\le E(a) =\min\big\{r^2+1-Z(ar+1),\ (ar+1)(a-Z)-(r-1)(3a-1)\big\}.
\] For a nonempty independent set $J$ of size $j\le v=2Z+1$ we have $|N[J]|\ge jr+1$. This holds by maximality if $j=a$. Otherwise a failure would let us delete $jr$ points covering $N[J]$ and lower the cap by $j$. Each other colour needs $r\binom j2$ edges on the deleted points. Thus the deletion removes at least
\[ jr(r+Z-1)-jr(r+j-2)/2\ \ge\ j\binom r2
\] edges, contradicting minimality.

Let $L_0=Y\setminus C$, $B_0=r-K$ and $w_x=(B_0-m_x-e_x)_+$ on $L_0$, including $m_x=0$ on ties. The positive-weight members of any independent set of size at most $v$ have total weight at most $M$. Indeed their closed neighbourhoods together cover at most $|C|+\sum_x(r+Z+e_x-|C|+m_x)$ points. By averaging over $v$-subsets if needed, all independent subsets of $L_0$ have weight at most $P=M\max(1,a/v)$. Writing $d_x$ for the degree in $L_0$, take the points preceding all their neighbours in a uniform random order of $L_0$. For any positive integer $j$, the inequality $(d_x-j+1)(d_x-j)\ge0$ gives
\[ P\ge\sum_{L_0}\frac{w_x}{1+d_x} \ge\frac{2j\sum w_x-\sum d_xw_x}{j(j+1)} \ge\frac{2j(KB_0-s-E(a))-2B_0(s-R_0)}{j(j+1)} .
\] Here $e(G[L_0])\le s-R_0$. Raise $W_n$ to at least
\[ \min_{Z+3\le a\le a_*} \max_{1\le j\le K} \left\lceil\frac{j(KB_0-E(a))+B_0R_0-j(j+1)P/2}{j+B_0}\right\rceil.
\]

\subsection{A centred estimate with up to one tie}

For an integer $u\ge0$ set $B=r-1+ut$ and $\sigma=t/(4(1+u))$. \hyperref[sec:First60]{\S\ref*{sec:First60}.2} gives
\[ Q\ge tq-\sigma+A+\sum_{i=1}^n\|g_i\|^2,\qquad A=\sum_{C}\|g_x\|^2+\frac{\|\sum_C g_x\|^2}{B-|C|}.
\] At zero denominator the numerator must vanish. In particular we can regard the centred clique as having $B$ points of total vector sum zero and total squared norm $A$, by adjoining $B-|C|$ equal vectors with the requisite sum. None of the added points is counted as missed.

Take $D=1+t$ for $t=0,1$, with $u=0$ if $t=0$. Then $n=Z+1$. Put $m=m_1\ge S_*-t$, $n_i=B-m_i$ and $l=1+t+u$. The contact counts $n_i$ are nonincreasing and at least $l$, since the centre and all added points are common contacts. Subsection~2 implies
\[ n_{i+1}\le v_0=\min(n_1,p_1),\qquad \sum_{j=1}^i n_{j+1}\le p_i=m+iu+\binom{i+1+t}2 \qquad(1\le i\le Z).
\] Write $P_0=n_1+p_Z$, $J=nP_0/(Bn+P_0)$ and $\lambda=1-G_0+tq-\sigma$. Apply the covariance estimate of \hyperref[sec:First100]{\S\ref*{sec:First100}.3} to the augmented clique. All missed vectors still have norm at most $\eta$, and $T_0=\sum_i1/m_i\le1/8+2Z/(r-4)<1$ since $m_1+m_2\ge r-4$. Thus for the centred indicators $h_i$ of the missed sets (averaged over those sets), it suffices that
\[ \left(1-\frac{\lambda}{J}\right) \sum_{i,j}|\langle h_i,h_j\rangle|+\lambda T_0<\lambda .
\] The coefficient is positive in the checks. Use the same bounds and maximizing recurrence as there, replacing the minimum contact count one by $l$, and the bound for the absolute inner product with the first indicator by
\[ g(x)=\max\left(d(x),\min\left(\frac1B, a_0 d(x)-\frac{l}{m(B-x)}\right)\right),\quad d(x)=\frac{x}{B(B-x)},\quad a_0=\max(1,n_1/m).
\] Indeed the contact intersection has size at least $l$. For later indicators use $b_0=\max(1,v_0/(B-v_0))$ as before. The final lookup uses minimum $l$ and sum cap $p_Z$. For $t=1$ it suffices to try $u=3,2,4,5,1,6,8$ until this test succeeds.

\subsection{A minimizing recurrence for the remaining cases}

Use \hyperref[sec:First60]{\S\ref*{sec:First60}.2} in the following form, valid for each $x=m_i>0$ and each $p\ge1/B$:
\[ \|g_i\|^2\ge\frac p{p+1/x-1/B}-p A .
\] The constant $q$ is available for every $x$, including zero. First try the uniform share $p=1/n$, with the same interpolation as in that section when $1/x-1/B\ge1/n$. This gives a lower bound $h(x)$ for $\|g_i\|^2+A/n$. Test whether the minimum sum of such bounds exceeds $Z+G_0-tq+\sigma$.

If needed, subdivide $0\le A\le Z+G_0-Kq+\sigma$. For each $x$ choose one affine lower bound for $\|g_i\|^2$ on the entire subinterval, either the constant $q$ or the displayed line. Test both endpoints $A_0$ of the subinterval using $h(x)$ equal to the chosen affine bound at $A_0$. Require the minimum sum plus $A_0$ to exceed $Z+G_0-tq+\sigma$. For each individual ordered sequence the quantity tested is affine throughout the interval, so the two tests suffice.

For clarity, let $F_i(x,s)$ be the minimum sum for $i$ ordered entries in $[0,x]$ of sum at least $s$ and satisfying their prefix bounds $W_j$. At $i=1$ minimize $h(y)$ over $\max(s,W_1)\le y\le x$. For $i>1$ separate last entries smaller than $x$ from those equal to $x$ to get
\[ F_i(x,s)=\min\{F_i(x-1,s),\ h(x)+F_{i-1}(x,(\max(s,W_i)-x)_+)\}.
\] The lookup is $F_n(M,0)$. As a shortcut one may use the constant $\min h$, or an affine minorant in $x$ of nonnegative slope with the total bound $W_n$. For ties, try $u=3,5,2,12,1000,1,4,0$, and otherwise take $u=0$.

\subsection{Exact checks}

 Calculations use integer arithmetic with scale $10^6$. Each floor of a quotient is verified by multiplication, including safe integer checks. Subsection~3 rounds $\lambda$ down on the right, both coefficients up on the left and all nonnegative score factors up. Products and sums of scaled scores are below $10^{15}$. A zero on an empty range only enlarges the maximizing bound.

In Subsection~4 the search uses shares $p=j/4096$ with $j\le32768$, checking $p\ge1/B$. A square root is used solely to nominate $j$. Interval endpoints are multiples of $1/65536$, enclosing the required range. All lower bounds are rounded down and budgets up. If the two endpoint tests fail to certify an interval, bisect at an interior grid point or abandon that choice of $u$. An empty range may use $10^9$ as a finite lower bound for the minimum. All table entries have absolute value below $2\cdot10^9$, since the two endpoint values of any retained line average at least $q$ and each is at most one before scaling.

There are $4350$ tuples $(r,Z,D,t)$. Subsection~3 verifies $1763$ values of $(r,Z,m)$ for each choice of $t=0,1$. Subsection~4 tries $4308$ values of $u$, using $8046$ minimum tests of which $3718$ reach the full recurrence. All tests required for the theorem succeed.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{First neighbourhoods for 52 to 59 colours}\label{sec:First52}
Use the setting and notation of \hyperref[sec:First60]{\S\ref*{sec:First60}} with $52\le r\le59$. Thus $G$ is the minimizing induced graph, $\alpha(G)\le a$, $n=ar+1$, and $\delta(G)=r+Z-1$. Assume that every $r$-set in a minimum closed neighbourhood has at least nine missing pairs. For $Z=6$ we require this assumption at every minimum-degree centre. We strengthen the local vector estimates by counting how often a point can be used as a neighbour at distinct centres. 

\begin{thm} There is a minimum-degree centre for which the vector certificate of \hyperref[sec:First180]{\S\ref*{sec:First180}} satisfies $Q>Z+G_0$ for every admissible choice of vectors and coordinates. Take $G_0=.85$ when the deficit $D=r-|C|$ of the clique is at least two. For $D=1$ use the table below. The dashes indicate impossible cases.
\[
\begin{array}{c|cccccccc} Z\backslash r&52&53&54&55&56&57&58&59\\\hline 1,2&.85&.85&.85&.85&.85&.85&.85&.85\\ 3&.84&.84&.84&.84&.84&.84&.85&.85\\ 4&.83&.83&.83&.83&.83&.83&.85&.85\\ 5&.81&.81&.82&.82&.83&.83&.83&.84\\ 6&-&-&-&.82&.82&.83&.83&.84
\end{array}
\]
\end{thm}

For $Z\le5$ the result applies at any chosen minimum-degree centre satisfying the hypothesis. By \hyperref[sec:First100]{\S\ref*{sec:First100}}, $a\ge Z+3$ and $Z(Z+3)<r$, so $Z\le6$. The normalization is unchanged since $(Z+.85)/.4999^2<r-1$. We keep the tests of \hyperref[sec:First60]{\S\ref*{sec:First60}}, including both tests from \hyperref[sec:First100]{\S\ref*{sec:First100}.3} for $D=1$. In the present range $M_0\le52/102<.51$, $T_0\le1/9+12/50<1$, and $(1-G_0)/(1-2d/3)<1/2$.

\subsection{A palette bound for ten missing pairs} For $Z\ge5$ increase the lower bound $H$ for the number of missing pairs on any $r$-set to at least ten. To see this put $b=\lfloor(r-1)/5\rfloor\ge10$. As in \hyperref[sec:First180]{\S\ref*{sec:First180}}, any $r$-set $U$ is covered by the neighbourhoods of an exterior independent $a$-set $I$. For $v\in I$, let $P_v$ contain the colours other than ours missing on edges from $v$ to $U$. They occur inside $U$ and
\[ \sum_{v\in I}|P_v|\ge r-a>4b.
\] Pad the family with empty sets to $b$ members, possible since $aZ<r$. Suppose $U$ has at most nine missing pairs. Of the other colours, let $k$ appear more than once and $s$ appear once in $U$, so $s+2k\le9$. Write $P'_v$ for the restriction to the latter $s$. Then $\sum_v\binom{|P'_v|}2\le\binom s2$ since two restricted palettes share at most one colour. For $k\le2$ this gives the contradiction
\[ \sum_v|P_v|\le kb+\frac{\binom s2+3b}2\le4b
\] using $2x\le\binom x2+3$ for integer $x$.

Two colours occurring exactly twice each cannot occur together in six palettes. In fact, in these six points any triple must contain both colours. For each colour apply the colouring hypothesis to the triple together with $U$ minus two vertices covering its two edges. Yet in a two-colouring of the pairs on six points there is a monochromatic triangle, as seen by taking three neighbours in one colour of a fixed point. Here one may reassign irrelevant colours to one of the two, as every triple already uses both.

For $k=3$ we require $s\ge2$, so at least two repeated colours occur exactly twice. Since $\sum_v|P'_v|\le b+\binom s2\le b+3$, the three repeated colours together have more than $3b-3$ memberships. At least $b-2\ge8$ palettes contain all three. For $k=4$, we require $s=1$ and all four repeated colours occur twice. They have at least $3b+1$ memberships. The two most frequent share at least $\lceil(b+1)/2\rceil\ge6$ palettes. Both cases contradict the preceding observation.

\paragraph{A star.} For $Z=6$ we have $55\le r\le59$ and $a=9$. If all $h$ missing pairs share an endpoint, any two palettes $P_v$ meet in at most one colour. For each colour occurring in $U$ write $x$ for the number of palettes containing it. Then $\sum x\ge r-a$ and $\sum\binom x2\le\binom a2$. Consequently, in addition to the bound $S_*$ of \hyperref[sec:First60]{\S\ref*{sec:First60}}, we require
\[ \binom a2\ge j(r-a)-h\binom{j+1}2,\qquad j=\left\lfloor\frac{r-a}{h}\right\rfloor.
\] Increase $S_*$ by one while it fails this necessary test.

\subsection{Weighted independent sets in the neighbourhood} This section treats $Z=6$ only. Put $e_x=\deg_G(x)-(r+5)$, $E=\sum_x e_x$. The bounds on $A$ and on the other colours in Subsections~1 and 2 of \hyperref[sec:First100]{\S\ref*{sec:First100}} and \hyperref[sec:First180]{\S\ref*{sec:First180}} imply
\[ E\le E_*=\min(r+29,r^2+1-6(9r+1)).
\] For every nonempty independent set $S$ of size $j\le9$ in $G$,
\begin{equation}\label{First52:union} |N[S]|\ge jr+1.
\end{equation} For $j=9$ this follows from maximality. Otherwise, if the bound fails, enlarge the union to a set of $jr$ points and delete it. The independence cap drops by $j$. On the deleted set each of the other colours needs at least $r\binom j2$ edges by Tur\'an's theorem. Thus the deleted set spans at most $jr(r+j-2)/2$ edges of $G$. Counting degrees shows that the deletion removes at least
\[ jr(r+5)-jr(r+j-2)/2 \ \ge\ j\binom r2
\] edges, contradicting minimality since the new value of $A$ does not increase.

Let $L$ consist of the $K=D+Z$ points outside $C$ in the neighbourhood. Write $B_0=r-K$, $M=r-D-1$, $s=\sum_{x\in L}m_x$ and $R_0=Z(r-1)-\binom K2$. Assign weights $w_x=(B_0-m_x-e_x)_+$ on $L$. The total weight of any independent subset of $L$ is at most $M$. Indeed take its positive-weight part $S$ of size $j$ and use \eqref{First52:union} with
\[ |N[S]|\le |C|+\sum_{x\in S} (r+Z+e_x-|C|+m_x).
\] The empty case is immediate. Let $d_x$ be the degree in $L$. Taking the points that precede their neighbours in a random order of $L$ gives
\[ M\ge\sum_{x\in L}\frac{w_x}{1+d_x} \ge\frac{6\sum_xw_x-\sum_xd_xw_x}{12} \ge\frac{6(KB_0-s-E_*)-2B_0(s-R_0)}{12}.
\] The middle inequality uses $(d_x-2)(d_x-3)\ge0$, and the last uses $e(G[L])\le s-R_0$ from the missing-pair bound. Here $B_0>0$ since $D\le3Z+3$ in the calculation. Accordingly, raise the lower bound $R$ of \hyperref[sec:First60]{\S\ref*{sec:First60}.2} to at least
\[ \left\lceil\frac{3(KB_0-E_*)+B_0R_0-6M}{B_0+3}\right\rceil.
\]

\subsection{Conditions for a failed certificate} The exact checks below settle every case except $Z=6$, $D=1$. In this case $B=r-1$, $|C|=B$ and a minimum-degree centre $y$ has exactly seven neighbours outside its clique $C$. For any $x\notin C$ write $p_C(x)=|N(x)\cap C|$. These are precisely the contact counts $n_i$ of the covariance test when $x$ ranges over the seven neighbours. If a certificate fails the desired lower bound, the following two necessary conditions hold.
\begin{equation}\label{First52:requirements} \sum_{x\in N(y)\setminus C}p_C(x)\ge P_r,\qquad \#\{x\in N(y)\setminus C:p_C(x)\ge8\}\ge h_r,
\end{equation} where
\[ \begin{array}{c|rrrrr} r&55&56&57&58&59\\\hline P_r&63&67&66&68&67\\ h_r&4&4&4&4&3 \end{array}
\] To verify these conditions run the covariance test of \hyperref[sec:First100]{\S\ref*{sec:First100}.3} separately under the negation of each condition. For the first, in the final lookup for $F_Z$ replace the second argument by $P_r-1-n_1$, discarding a negative argument. For the second, restrict $x\le7$ for the $i$th tail entry whenever $i\ge h_r-1$, since the contact counts are in nonincreasing order. The exact arithmetic verifies the gain in each of these two restricted families.

\subsection{Counting the possible centres} Suppose every minimum-degree centre admits a failed certificate. For each such centre choose one failed certificate and take its $B$-clique $C$. Denote the set of distinct chosen cliques by $\mathcal C$. We will count the incidences in \eqref{First52:requirements}.

For $C\in\mathcal C$ and $x\notin C$ let $A_x$ consist of all colours other than ours absent from the edges from $x$ to $C$. Then $|A_x|\ge p_C(x)$, since there are $B$ other colours. Any colour in $A_x\cap A_{x'}$ must occur on $xx'$ by considering $C\cup\{x,x'\}$. Thus the palettes are disjoint on a clique outside $C$, and on all outside points they give
\begin{equation}\label{First52:pairs} \sum_{x\notin C}p_C(x)(p_C(x)-1)\le B(B-1).
\end{equation} If $C'$ is a second chosen clique and $v=|C\cap C'|$, then $v(B-v)\le\sum_{x\in C'\setminus C}p_C(x)\le B$. Consequently $v\le1$ or $v=B-1$. The latter is impossible since the $r$-set $C\cup C'$ has at most one missing pair, contrary to Subsection~1. If $v=1$ then each of the $B-1$ summands is at least one, so every one is at most two.

For each $C$, summing the first requirement in \eqref{First52:requirements} less seven over all its assigned centres and using \eqref{First52:pairs} bounds their number by $\lfloor B(B-1)/(P_r-7)\rfloor$. As there are at least $n-E_*$ minimum-degree points, the table gives
\[ 8\left\lfloor\frac{B(B-1)}{P_r-7}\right\rfloor<n-E_*,
\] so $|\mathcal C|\ge9$. If a point lies in $g\ge2$ chosen cliques, their other members are disjoint. Its excess is at least $g(B-1)-(r+5)\ge(g-1)(B-8)$. Since $E_*<2(B-8)$, there is at most one repeated incidence. In particular no minimum-degree point lies in two chosen cliques. As $10B-1>n$, there are precisely nine cliques, and at most $n-9B+1=11$ points are outside all of them.

Count pairs $(y,x)$ in the second requirement of \eqref{First52:requirements}. If $x$ belongs to a chosen clique $C'$, the clique $C$ assigned to $y$ must be disjoint from $C'$, since an intersection of size one would give $p_C(x)\le2$. In particular $x$ has at least eight neighbours outside $C'$, so $e_x\ge1$. All counted pairs at $x$ use neighbours outside $C'$, giving at most $7+e_x\le8e_x$ pairs. Any point $x$ outside all cliques also has $e_x\ge1$ by construction, and contributes at most $r+5+e_x\le r-2+8e_x$ pairs. This is impossible because
\[ h_r(n-E_*)\le\#\{(y,x)\}\le 11(r-2)+8E_*<h_r(n-E_*).
\] For example at $r=59$ the two bounds are $1332$ and $1331$. This proves the existence of the required centre.

\subsection{Exact comparisons} The loops and tests are as in \hyperref[sec:First60]{\S\ref*{sec:First60}}, with the stated changes and $52\le r\le59$. For $D\ge2$ the affine, one-point, two-point and further tests pass $4\,092$, $23\,050$, $8\,125$ and $1\,960$ cases respectively. For $D=1$ the two unrestricted tests pass $1\,387$ and $488$ cases. The remaining $76$ tuples pass both restricted tests of Subsection~3. The final five numerical incidence bounds follow by direct substitution. This completes the proof.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Packing palettes at minimum centres}\label{sec:Centres2}
We strengthen the first neighbourhood estimate for clique deficit $D=1$. Use the minimizing induced graph $G$ on $ar+1$ points, $\alpha(G)\le a$, $\delta(G)=r+Z-1$, from \hyperref[sec:First100]{\S\ref*{sec:First100}}. Assume the vector certificate of \hyperref[sec:First180]{\S\ref*{sec:First180}} with centre coordinate one and $\eta=.4999$. The argument allows extra terms $\lambda_i\ge0$, zero at the centre, under the following convention. The squared constraint on a missing pair becomes $\|g_i+g_j\|^2+\lambda_i+\lambda_j\ge1$, the diagonal cost at each point is $\|g_i\|^2+\lambda_i$, and the threshold on $2\|g_i\|^2+\lambda_i$ is $2\eta^2$. The ordinary case has all $\lambda_i=0$.

\begin{thm} For each row of the table, some minimum centre admits no certificate with $D=1$ and $Q\le Z+G_0$.
\[
\begin{array}{rr|rrr|r@{\qquad}rr|rrr|r} r&Z&1000G_0&k&h&T&r&Z&1000G_0&k&h&T\\\hline 36&4&775&8&5&56&49&5&815&10&3&63\\ 41&5&780&8&3&82&50&5&815&10&4&70\\ 42&5&785&8&3&89&51&5&820&10&4&71\\ 43&5&795&8&3&96&52&5&820&10&6&72\\ 44&5&800&8&3&97&60&6&835&9&4&181\\ 45&5&810&8&3&105&61&6&840&9&4&190\\ 46&5&805&8&4&120&62&6&845&9&4&199\\ 47&5&810&9&3&91&63&6&845&10&3&132\\ 48&5&815&9&3&92&64&6&845&10&4&140
\end{array}
\]
\end{thm}

The argument counts points sending many edges to a fixed clique of order $r-1$. Their sets of absent colours have large size but meet pairwise in at most one element. This bounds the total number of centres that can rely on any one clique.

\subsection{Contact requirements}

Set $B=r-1$, $K=Z+1$, $a_*=\lfloor B/Z\rfloor$. We have $Z+3\le a\le a_*$. Use $\tau(s,b)$ from \hyperref[sec:First42]{\S\ref*{sec:First42}.1}, the minimum of $\sum\binom{x_i}2$ over $b$ nonnegative integers summing to $s$. Every $r$-set in $G$ has at least nine missing pairs, since $\tau(r-a_*,8)>\binom{a_*}2$ in the table. Use the star threshold $S_*$ there, the least positive $s$ satisfying
\[ \tau(r-a_*,s)\le\binom{a_*}2,\qquad \tau(r-a_*,a_*)\le\binom{s}2 .
\]

Suppose the theorem fails and choose a failed certificate at each minimum centre $y$. Its clique $C$ has order $B$, and $y$ has $K$ neighbours outside $C$. Write $p_C(x)=|N(x)\cap C|$ on the exterior of $C$. For those $K$ neighbours let $n_1\ge\cdots\ge n_K$ denote these counts. The covariance calculation in \hyperref[sec:First100]{\S\ref*{sec:First100}.3} implies the necessary condition
\begin{equation}\label{Centres2:profile} \#\{i:n_i\ge k\}\ge h .
\end{equation} To see this, for each $m=B-n_1$ from $S_*$ to $B-1$, run the maximizing recurrence there with loss $1-G_0$ in place of $.15$, under the negation of \eqref{Centres2:profile}. Specifically, restrict the $i$th tail entry to at most $k-1$ when $i\ge h-1$. The estimates apply because the missed points exclude the centre, $T_0\le1/9+2Z/(B-1)<1$, and $1-(1-G_0)/J$ is positive. The exact checks below verify the desired gain in all these restricted families.

For validity with the extra terms, in that calculation take $A=\sum_C(\|g_j\|^2+\lambda_j)$. Replace the variance sum $U_i$ on the missed set $W_i$ by $U_i+\sum_{W_i}\lambda_j$. It still has upper bound $A-x_i^2/d_i$. The estimate for the deficit at $i$ becomes
\[ 1-\|g_i\|^2-\lambda_i\le 2x_i-x_i^2+\frac{U_i+\sum_{W_i}\lambda_j}{m_i}
\] by the same expansion, adding $\lambda_i$ within the error term before taking the square root. The rest is unchanged.

\subsection{Packing the palettes}

For each chosen clique $C$ and each exterior point $x$ let $A_x$ be the other colours missing on its edges to $C$. There are $B$ other colours, so $|A_x|\ge p_C(x)$. A colour shared by $A_x$ and $A_y$ for distinct points must occur on $xy$, by considering $C\cup\{x,y\}$. Thus $|A_x\cap A_y|\le1$.

Consider just the exterior points with $p_C(x)\ge k$. Let $s$ count them and $L$ be the sum of their $p_C(x)$. Counting pairs of these points in each of the $B$ colours gives
\[ ks\le L,\qquad \frac{L^2/B-L}{2}\le\tau(L,B)\le\binom{s}2 .
\] Since $k^2>B$, Cauchy--Schwarz and $L\ge ks$ give
\[ s\le\frac{B(k-1)}{k^2-B}.
\] Indeed if $s\le1$ this is immediate, and if $ks<B/2$ the right side exceeds $B/(2k)$. Otherwise $L^2/B-L$ is increasing for $L\ge ks$ and substitution gives the bound. The last table entry $T$ for each row is the largest $L$ allowed by these integer tests. By \eqref{Centres2:profile}, at most $\lfloor T/h\rfloor$ centres can choose $C$.

If distinct chosen cliques $C,C'$ share $v$ points, the palettes on $C'\setminus C$ are disjoint because all edges there have our colour. Hence $v(B-v)\le B$, so $v\le1$ or $v=B-1$. The latter contradicts the nine-miss bound on $C\cup C'$. A point belonging to $g\ge2$ chosen cliques has degree at least $g(B-1)$, with excess above $B-1+K$ at least $(g-1)(B-1-K)$.

Finally write $n=ar+1$ and
\[ E=\min\{r^2+1-Zn,\ n(a-Z)-B(3a-1)\}.
\] As in \hyperref[sec:First42]{\S\ref*{sec:First42}.2}, the total degree excess is at most $E$. The chosen cliques number at most $\lfloor(n+\lfloor E/(B-1-K)\rfloor)/B\rfloor\le a$. Yet the number of minimum centres is at least $n-E>a\lfloor T/h\rfloor$, a contradiction.

\subsection{Verification}

 We check $602$ contact cases $(r,Z,m)$, obtain $T$ by enumeration of $s,L$, and check the last two numerical inequalities for all $Z+3\le a\le a_*$. All arithmetic is exact. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Initial pivots for 24 to 64 colours}\label{sec:Initial24}
This section treats a minimum neighbourhood containing an almost complete $r$-set. We give all the replacement arguments and arithmetic here. We use the starting graph and packing estimates cited below. 

\subsection{Starting graph and objective}

Suppose every $r+1$ points of an $r$-coloured complete graph of order $r^2+1$ see every colour. Use the minimizing induced graph $G$ of a sparsest colour from \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}, with the extensions in \hyperref[sec:Half13]{\S\ref*{sec:Half13}}. Its order is $ar+1$ with $2\le a<r/2$, $\alpha(G)\le a$ and $P(G)=2e(G)-r|G|\le r(r-a)$. We use
\[ \delta(G)=r+Z-1,\quad Z\ge1,\qquad |N[i]\cup N[j]|\ge2r+1\quad(ij\text{ missing}).
\] Every $r$-set has at least three missing pairs and an independent $a$-set outside it. Also every set $U$ has
\begin{equation}\label{Initial24:m} m(U)\ge (r-1)(|U|-r)
\end{equation} missing pairs, since each other colour needs at least $|U|-r$ edges there. Put $e_i=\deg_G(i)-(r+Z-1)$ and $E_J=\sum_{i\in J} e_i$. By \hyperref[sec:First100]{\S\ref*{sec:First100}.1} we have
\[ E_{V(G)}\le\min(r^2+1-Z(ar+1),\ (ar+1)(a-Z)-(r-1)(3a-1)).
\] Indeed its edge bound holds for all $r,a\ge2$. Consequently $Za<r$ and $a\ge Z+3$ as $-ar+r+3a+1<0$.

In this section the unit of weight is one vertex. For positive weights $w_i$, lengths $\ell_i\ge1$, independence cap $b$ and closed adjacency matrix $B$ set
\[ D=\sum w_i-br,\qquad T=\sum w_i(\ell_i-1)/r,\qquad A=w^\top Bw/r^2-2\sum w_i/r+b.
\] To convert to the weighted induction divide every weight by $r$. The tests in the present units are
\begin{align} v^\top Bv&\le (r-1)\sum_i v_i^2/w_i+(\ell^\top v)^2/r &&(v\ge0),\label{Initial24:test}\\ v^\top Bv&\le (\ell^\top v)^2-2(r-1)(\ell^\top v-r) &&(0\le v\le w).\label{Initial24:linear}
\end{align} Initially $b=a$, $w_i=\ell_i=1$, $D=1$, $T=0$ and $A\le1-1/r+1/r^2$. For \eqref{Initial24:test}, each other colour's closed form is at least $(\sum v_i)^2/r$ by shifting weights along edges to independent support without increasing that form, and then using Cauchy--Schwarz. Subtract those bounds from the sum of all closed forms. For \eqref{Initial24:linear} take the expectation of twice \eqref{Initial24:m} on the set formed by choosing each point independently with probability $v_i$.

\begin{thm}\label{Initial24:main} Let $24\le r\le64$. Suppose every minimum closed neighbourhood in $G$ contains an $r$-set with at most eight missing pairs. There is a replacement decreasing the independence cap by one or two and preserving \eqref{Initial24:test} and \eqref{Initial24:linear}. Its parameters satisfy
\[ 0<D\le2.2,\quad 0\le T\le.217,\quad A\le1,\quad A+1.56T\le1.055,\quad D>\Phi_r(A,T)
\] with the explicit polynomials of Subsection~9. All new lengths are two or three. 
\end{thm}

Apply the private contact argument of \hyperref[sec:Private2]{\S\ref*{sec:Private2}}, Subsections~1--3. Its proof uses precisely the starting graph hypotheses above, so the same test applies on the present range. Apply the integer test at $H=8$ for all $Z\ge4$, and at $H=6$ for $Z=3$, in both cases for $Z+3\le a\le\lfloor(r-1)/Z\rfloor$. It excludes any $r$-set with at most that many misses. In particular $Z\le3$, and $Z=3$ requires at least seven misses.

\subsection{Replacement rules and cost}

Delete a closed neighbourhood $Y$. Add new vertices, called packets, on missing pairs $ij$ of $Y$, of length two and weights $u_{ij}>0$. Denote the total weight by $q$ and require $l_i=\sum_j u_{ij}\le1$. On each packet at most one endpoint may be declared a flexible secondary. All other endpoints are primary. Two packets conflict if their endpoints agree or are adjacent in some comparison except one between two flexible secondaries. A packet sees any surviving vertex seeing one of its endpoints. Use these adjacencies for the new graph.

An independent set lifts with one extra point. If it contains no packet add the centre, and otherwise take both endpoints of one packet and one primary from each remaining packet. For the tests write $P_i=\sum_j v_{ij}$ for the total test on packets using $i$, and $h_i$ for its part at flexible secondaries. It suffices to have
\begin{equation}\label{Initial24:transfer} \sum_i P_i^2-h^\top Bh/(r-1)\le\sum_{ij}v_{ij}^2/u_{ij} \qquad (v_{ij}\ge0).
\end{equation} Indeed place $P$ on the deleted vertices in the old test. Subtracting $h^\top Bh$ leaves all required comparisons, including a diagonal on every packet. The length sum is unchanged, proving \eqref{Initial24:test}. For \eqref{Initial24:linear} use the same lift and the actual load bounds.

\paragraph{An internal cost estimate.} Let $M$ be the missing-pair matrix on $Y$, $d_i$ its row sums, $h$ now the actual secondary loads, and $I$ the new internal closed form. Suppose each packet has a flexible secondary and either the flexible positions form a clique or every flexible position has total load at most $1/2$. Then
\begin{equation}\label{Initial24:energy} 2\sum_{i\in Y}l_i d_i-2m(Y)+I\le3q^2 .
\end{equation}

Indeed $l_i+l_j-1\le l_i l_j$ on every missing pair and $l_i+l_j-1\le0$ if both positions are flexible. Hence
\[ 2\sum_{ij\ {\rm missing}}(l_i+l_j-1)\le l^\top Ml-h^\top Mh .
\] When all packets have a flexible secondary, the latter expression counts at most three missing comparisons per ordered packet pair, excluding the secondary-secondary comparison. A conflict or a diagonal requires at least one of these three comparisons to be a coincidence or adjacency. Adding $I$ gives \eqref{Initial24:energy}. We will always designate a secondary on every packet when using this bound. For a rigid pair with one endpoint of load at most $1/2$, we may promote that endpoint to a flexible secondary if the load condition is preserved. This only helps \eqref{Initial24:transfer}.

For an elimination of a minimum neighbourhood $Y$ of order $r+Z$, a point $i\in Y$ sees exactly $d_i+e_i$ points outside $Y$. Thus the old internal form is $(r+Z)^2-2m(Y)$ and the cross term decreases by at least $2\sum(1-l_i)(d_i+e_i)$. By \eqref{Initial24:energy} we obtain
\begin{align} r^2(A-A')&\ge2qr+Z^2-3q^2+2U,\qquad U=\sum_{i\in Y}(1-l_i)e_i,\nonumber\\ A'+1.7T'&\le1-\frac{1+.3q}r+ \frac{1+3q^2-Z^2-2U}{r^2}.\label{Initial24:single}
\end{align} Here $D'=1+q-Z$ and $T'=q/r$.

\subsection{Flexible pools and a matching}

Set $B_*=r-1$. Take disjoint sets $F,C$ with $k=|F|\le B_*$ and $|C|\le B_*$. For $i\in C$ let $d_i$ now be its missing degree in $C$. Set
\[ b_i=1+d_i/B_*,\qquad f_x=\sum_{i\in C:\,xi\ {\rm missing}}1/b_i,\qquad \rho(k,f,B_*)=\frac{k(1/f-1/B_*)}{1+k(1/f-1/B_*)}.
\] When $f_x>0$, give each missing pair $xi$ from $x\in F$ weight $(1-\rho(k,f_x,B_*))/(b_i f_x)$, with $i$ flexible. The loads on $F$ are $1-\rho$, and those on $C$ are at most one since $k+(1-k/B_*)f_x\ge k$. For \eqref{Initial24:transfer} use $h^\top Bh\ge(\sum h_i)^2-\sum d_i h_i^2$. Apply Cauchy--Schwarz in the positive semidefinite form $\sum b_i h_i^2-(\sum h_i)^2/B_*$ to the $k$ test vectors $(v_{xi})_{i\in C}$. The left side is at most
\[ \sum_{x\in F}\left[P_x^2+k(Q_x-P_x^2/B_*)\right] \le\sum_{x\in F} \frac{f_x Q_x}{1-\rho(k,f_x,B_*)},\qquad Q_x=\sum_i b_i v_{xi}^2 ,
\] using $P_x^2\le f_x Q_x$. This gives the required test cost. Constructions on disjoint sets may be combined, as any additional cross terms in the subtracted form are nonnegative.

\paragraph{Contact lists.} Let $Y$ be any closed neighbourhood of order $r+s$ in an induced subgraph of $G$, containing an $r$-set $V$ with $H\le9$ misses. Each $x$ outside $V$ sees at most $H+1$ points of $V$ by \eqref{Initial24:m}, so the centre lies in $V$. Put $F=Y\setminus V$. For any $C\subseteq V$ containing the centre, write $n_x=\deg_C(x)$. Applying \eqref{Initial24:m} to $Y$ gives
\begin{equation}\label{Initial24:contacts} 1\le n_x\le H+1,\qquad \sum_{x\in F}n_x\le H+\binom{s+1}2 .
\end{equation} When we substitute a lower bound $f_x\ge c-n_x>0$ the resulting price $\rho(k,c-n_x,B_*)$ increases convexly in $n_x$, since it equals $1-(c-n_x)/(k+(1-k/B_*)(c-n_x))$. Thus concentrate the largest total allowed at the upper endpoint, leaving at least one in each remaining position.

\paragraph{Two disjoint missing pairs.} Now $Y=Y_0=N[v]$ is a minimum closed neighbourhood of order $r+Z$, and $V\subset Y_0$ has $H\le8$ misses. If there are two disjoint missing pairs in $V$, use each with weight $h=1/(2-1/B_*)$ and designate one endpoint flexible. Its individual transfer cost is $2-1/B_*$. At most six misses remain on the other $r-4$ points $C$ of $V$, so the flexible pool there gives $f_x\ge r-4-n_x-12/B_*$ by $1/(1+d_i/B_*)\ge1-d_i/B_*$. Use $F=Y_0\setminus V$. We check that $Z/f_x\le1-h$ and that the total can be reduced to
\[ q=Z+\begin{cases} .78,&r\le25,\\ .83,&r=26,\\ .85,&r=27,\\ .87,&r\ge28 . \end{cases}
\] Proportional thinning preserves the tests and load bounds.

Only the two selected flexible positions on the disjoint pairs can have load sum exceeding one among flexible positions. If they miss each other, the left side of \eqref{Initial24:energy} incurs at most $2(2h-1)=2/(2B_*-1)$ additional cost. Each of the two missing pairs jointly sees at least $r+1$ points outside $V$. A point in $V$ sees $Z+e_i$ plus its missing degree in $V$ exterior points, so total excess at the four selected positions is at least $2r+2-4Z-2H$. Consequently use
\[ U=2(1-h)(r+1-2Z-8)-1/(2B_*-1)
\] in \eqref{Initial24:single}, with the extra cost already deducted.

\paragraph{The other configurations.} If there are no two disjoint misses, they form a star or a triangle. At least two other colours occur in $V$, since every point outside $V$ misses at least $p-1$ other colours into $V$ if it has $p$ contacts there, and an exterior independent $a$-set covers $V$. One other colour would give $r\le2a$.

Each other colour present on $V$ has a one-vertex cover there. The exterior points missing that colour into $V$ form a clique in it, by taking two of them with $V$ minus the covering vertex. Two such cliques intersect in at most one point. Writing $p(i)$ for the number of contacts with $V$ of an exterior point and $W=V(G)\setminus V$, we obtain
\begin{equation}\label{Initial24:charge} c(u)=\binom{(u-1)_+}2,\qquad \sum_{i\in W}c(p(i))\le C_H=\binom H2 .
\end{equation} Since $u\le2+c(u)$ and $2u\le5+c(u)$, summing on exterior independent roots gives
\begin{equation}\label{Initial24:acap} a\ge\max((r-C_H)/2,(2r-C_H)/5).
\end{equation}

\subsection{Choosing a star centre}

Suppose $H\ge5$, so the missing pairs form a star. Let $0$ denote its hub, and let $C_0'=V\setminus\{0\}$ be the clique of order $B_*=r-1$. The centre of the given neighbourhood lies in $C_0'$ and sees the hub. Each of the $H$ leaves has positive excess. Otherwise the leaf's minimum closed neighbourhood would contain $C_0'$ and $Z+1$ points outside $V$. Any $r$-set there uses an outsider and at least $r-Z-1$ clique points. The outsider has at most $H+1$ contacts with $V$, giving $r-Z-H-2>8$ misses, contrary to hypothesis. Let $E_C=\sum_{i\in C_0'}e_i$.

Consider all vertices of $C_0'$ with minimum degree in $G$. Each sees the hub, and has $Z$ other neighbours outside $C_0'$. For such a centre let $n_1,\ldots,n_Z$ count the contacts of these neighbours with $C_0'$. By \eqref{Initial24:contacts}, $1\le n_i\le H+1$ and $\sum n_i\le H+\binom{Z+1}2$. Choose the centre minimizing
\[ \kappa=\sum_{i=1}^Z\frac{\binom{n_i-1}2}{n_i}.
\] Each point outside $V$ with $n$ contacts to $C_0'$ occurs in at most $n$ lists. By \eqref{Initial24:charge}, total cost over all lists is at most $\binom H2$. We have shown
\[ E_C\ge E_*=\max\left(H,B_*-\left\lfloor\binom H2/\kappa\right\rfloor\right),
\] using just $H$ if $\kappa=0$. Also $e_0+\lfloor E_C/H\rfloor\ge r-2Z-H$ by the joint neighbourhood bound between the hub and a leaf of least excess. Indeed the hub sees $Z+H+e_0$ points outside $V$, and a leaf $j$ sees $Z+1+e_j$, while the two together must see at least $r+1$.

\paragraph{The common clique.} The primary positions are the hub and the $Z$ other exterior neighbours of our chosen centre. Here $S_i$ is the missed set in $C_0'$, $f_0=H$, $f_i=B_*-n_i$ otherwise, $a_i=\mathbf1_{S_i}/f_i-\mathbf1/B_*$, and $\Pi_i$ projects onto the zero-sum vectors supported in $S_i$. Write
\[ \gamma=\left(1-\sum_{i=0}^Z1/f_i\right)^{-1},\qquad \lambda_0=.9,\qquad \lambda_i=1\quad(i>0).
\] Direct substitution gives $\gamma>0$ and $\gamma Z B_*(1-1/H)\le .9Hf_i$ for all $i>0$. For each pair $i,j$ put $b=\max(f_i,f_j)$, $d=1/b-1/B_*$. For $k>0$ distinct from $i,j$ define
\[ V_{ijk}=\frac{B_*-b-1}{b f_k}.
\] If $i=j$ take the minimum of this expression and $d$. If $i=j=0$ and $f_k\ge2H$, take the minimum also with $1/H-1/f_k$. Use
\[ M_{ij}=d+\gamma\sum_{\substack{k>0\\ k\ne i,j}} V_{ijk}/f_k, \qquad w_i=\left(1+\sum_j M_{ij}\lambda_j/\lambda_i\right)^{-1}.
\] Give all pairs at primary $i$ uniform weights $w_i/f_i$ with the clique endpoint flexible.

\subsection{Transfer and cost on the star}

For tests $v_i$ on the pairs at $i$, extended by zero to $C_0'$, let $P_i=\sum_j v_{ij}$ and $z_i=v_i-P_i\mathbf1_{S_i}/f_i$. Put $L_*=\sum_i P_i a_i$ and $R=\sum_i w_i\Pi_i/f_i$. Since the secondary positions form a clique, \eqref{Initial24:transfer} is equivalent to
\[ \sum_i P_i^2+\left\|L_*+\sum_i z_i\right\|^2 \le\sum_i(P_i^2+f_i\|z_i\|^2)/w_i.
\] Write the squared norm as a supremum over $y$ of $2\langle y,L_*+\sum z_i\rangle-\|y\|^2$. Since $\Pi_i z_i=z_i$, subtracting $\sum_i f_i\|z_i\|^2/w_i$ leaves at most the supremum of $2\langle y,L_*\rangle-y^\top(I-R)y$, or $L_*^\top(I-R)^{-1}L_*$. Here $0\preceq R\preceq (1-1/\gamma)I$. The cost is therefore at most
\[ \|L_*\|^2+\gamma\sum_k\|\Pi_k L_*\|^2/f_k.
\] For $k>0$ and $k\ne i,j$ we have $\langle\Pi_k a_i,\Pi_k a_j\rangle\le V_{ijk}$. To see this take $b=f_i$, swapping if necessary. The inner product is
\[ \frac{|S_i\cap S_j\cap S_k| -|S_i\cap S_k|\,|S_j\cap S_k|/f_k}{f_i f_j} \le \frac{|S_k\setminus S_i|}{f_i f_k} \le \frac{B_*-b-1}{b f_k}
\] since the centre lies outside all these sets. When $i=j$ the original squared norm gives $d$. For $i=j=0$ and $f_k\ge2H$, the numerator $x(1-x/f_k)$ with $x=|S_0\cap S_k|\le H\le f_k/2$ is largest at $H$, as required. The terms with $k=i$ or $k=j$ vanish.

The leading inner products $\langle a_i,a_j\rangle$ are at most $d$ by intersection sizes. For $i>0$ write $t_i=|S_0\setminus S_i|$. Then
\[ \langle a_0,a_i\rangle=d-\frac{t_i}{H f_i} \le d-\frac{t_i}{B_* f_i}, \qquad d=\frac{n_i}{B_* f_i}.
\] This last upper bound is nonnegative. Before adding the term for $k=0$, use the arithmetic-geometric mean inequality with weights $\lambda_i$ on the resulting coefficient matrix. This bounds the cost so far by
\[ \sum_i(1/w_i-1)P_i^2-\sum_{i>0} \frac{.9 t_i}{B_* f_i}P_i^2 ,
\] discarding the further saving in the hub row. The remaining term is at most
\[ \frac{\gamma}{H}\|\Pi_0 L_*\|^2 \le \frac{\gamma Z(1-1/H)}{H}\sum_{i>0}\frac{t_i}{f_i^2}P_i^2 .
\] Indeed $\Pi_0 a_0=0$ and $\|\Pi_0 a_i\|^2=t_i(1-t_i/H)/f_i^2$. The displayed saving pays for this term by the check on $\gamma$.

\paragraph{Cost.} Put $\theta=1-\sum_i w_i/f_i$, positive by construction. The load at each clique position is at most $1-\theta$, and $q=\sum_i w_i$. In the energy argument for \eqref{Initial24:energy}, the secondary positions form a clique. On each missing pair with actual loads $l_i,l_j$ retain the full saving
\[ l_i l_j-(l_i+l_j-1)=(1-l_i)(1-l_j).
\] Between the primary positions and the clique this saves at least $2\theta\sum_i f_i(1-w_i)$ in \eqref{Initial24:energy}. Thus in \eqref{Initial24:single} one may take
\[ U=(1-w_0)\max(0,r-2Z-H-\lfloor E_*/H\rfloor) +\theta\left(E_*+\sum_i f_i(1-w_i)\right).
\] Indeed each unit by which $e_0$ falls short of the maximum in the first term requires at least one extra unit of $E_C$ above $E_*$, by the bound on $e_0+\lfloor E_C/H\rfloor$. It suffices that $\theta\ge1-w_0$, which is checked.

\subsection{Short neighbourhoods}

We need packets for a second neighbourhood $Y$ of order $r+s$ in an induced subgraph, where $0\le s\le2$. We claim that \eqref{Initial24:transfer} holds with loads at most one, total weight $s+.62$ and a flexible secondary on every packet, with all flexible positions in one clique or all of load at most $1/2$. We may thin proportionally whenever the total is larger.

A rigid construction on missing pairs suffices for the transfer if on each positive pair $ij$ the two actual loads sum to at most one. Indeed Cauchy--Schwarz at each endpoint gives $\sum_i P_i^2\le\sum_{ij}(l_i+l_j)v_{ij}^2/u_{ij}$. We may promote a lower-load endpoint to flexible, as in Subsection~2.

Suppose first that an $r$-set $V_1\subseteq Y$ has $3\le H_1\le9$ misses. If two disjoint ones exist, give them weight $1/2$ each. Otherwise use $j=\min(H_1,7)$ misses of the star or triangle with weight $1/(j+1)$ each. These satisfy the rigid condition. Use the flexible construction of Subsection~3 on $Y\setminus V_1$ and the remaining positions of $V_1$. In the matching case $f_x\ge r-4-n_x-2H_1/B_*$, while in the other case the remaining positions form a clique, so $f_x\ge r-j-1-n_x$. Use \eqref{Initial24:contacts} at $H_1$ to check that these bounds are at least $2s$, and that the gain after prices is at least $.62$. Thus all flexible loads are at most $1/2$.

Next suppose all $r$-sets have at least ten misses, and there is a clique of order $B_*$. It contains the centre since there is no $r$-clique. Use Subsection~3 from the $k=s+1$ other points into the clique. Sort the numbers of missed positions as $10\le f_1\le\cdots\le f_k\le B_*-1$. By \eqref{Initial24:m} on the clique and the first $i$ points,
\[ \sum_{j\le i}f_j\ge (i-1)B_*-\binom i2 .
\] Enumerating these lists gives $\sum_i\rho(k,f_i,B_*)\le.38$, proving the claim in this case.

\paragraph{The remaining case.} Maximize $2\sum u_{ij}-\sum l_i^2$ on nonnegative rigid packets. A maximizer exists by coercivity. Derivatives give $l_i+l_j\ge1$ on every missing pair, with equality on positive packets. Hence $l_i<1$, since a positive packet cannot meet a zero-load endpoint. Also $\sum u_{ij}=\sum l_i^2$, and the rigid condition applies.

Let $d$ points have load $1/2$, so $d\ne1$. Group other positive loads in complementary pairs of levels $v_i,1-v_i$ with $v_i>1/2$ and respective multiplicities $h_i,l'_i$. Every positive packet from one level goes to its complement. Thus $h_i v_i=l'_i(1-v_i)$. Order the groups by strictly increasing $l'_i/h_i>1$. Put $b_i=\sum_{j\le i} l'_j$ and $k=d+\sum h_i$. We have
\[ \sum l_i^2=\frac d4+\sum_i\frac{h_i l'_i}{h_i+l'_i},\qquad k\ge s+2,\qquad m(Y)\le\binom k2+\sum_i h_i b_i .
\] Indeed the points of load below $1/2$ form a clique of size at most $r-2$, and a high point in group $i$ misses low points only in groups $1$ to $i$.

Deleting the $j$ largest loads for $1\le j\le s$ changes the upper bound on misses to $\binom{k-j}2$ plus the sum of the $k-j$ smallest entries of the list consisting of $h_i$ copies of each $b_i$ and $d$ zeros. Each bound must be at least $(r-1)(s-j)$ and the last at least ten. Enumerate $d<4(s+1)$ and all such groups using at most $r+s$ points, stopping at cost $s+.62$. No list of lower cost satisfies the necessary tests. This proves the short neighbourhood claim.

\subsection{Selecting the second centre}

We are left with $H=3,4$ and $Z\le2$ in the first neighbourhood. Let $S$ consist of all endpoints of three fixed missing pairs in $V$, so $|S|\le4$. Write $e=E_S$, $N=|W|=(a-1)r+1$ and $s_i=|N[i]\cap W|-r$ for $i\in W$.

\paragraph{Excess bound.} The main packing inequality in \hyperref[sec:Half]{\S\ref*{sec:Half}}, extended by \hyperref[sec:Half13]{\S\ref*{sec:Half13}}, applies to $G-S$ with independence cap $a$, surplus $1-|S|$ and no $r$-clique. It gives $P(G-S)\ge 2(r-1)(1-|S|)+(r-5)(a+1-|S|)$. Since $P(G-S)=P(G)-2\sum_S\deg_G(i)+2e(S)+r|S|$, where $e(S)$ counts edges, we obtain
\[ \begin{split} \Lambda&=r(r-2a)-3r+5a+7,\\ e&\le E_{\max}=\min\left(r^2+1-Z(ar+1),\ \left\lfloor\Lambda/2+4(r-Z-2.5)+6\right\rfloor\right). \end{split}
\] When $r\le29$, $H=4$, $Z=1$ and $e\ge60$, use a single pivot instead. Put weight $1/5$ on each of the four star pairs, with the leaves flexible. On the remaining clique use Subsection~3 from the sole exterior point of $Y_0$, with $f\ge r-10$. This gives at least $1.76$ total, with all flexible positions in a common clique. Thin to $q=1.76$ and use $U\ge.2e\ge12$ in \eqref{Initial24:single}. Otherwise reduce $E_{\max}$ to at most $59$ in this parameter case.

\paragraph{Private points.} Fix independent roots $I\subset W$ of size $a$, and write $p=\sum_I p(i)$ and $\Delta=5a+C_H-2r$. Each point outside $I$ sees a root. A point is private to a root if it sees just that one. By \eqref{Initial24:charge} the three nonnegative quantities
\[ \sum_I\big(5+c(p(i))-2p(i)\big),\qquad 2(p-r),\qquad \sum_{W\setminus I}c(p(i))
\] have total at most $\Delta$. The middle cost covers all contacts with nonprivate points in $V$, since each such point sees at least two roots. Thus a root with fewer than two private contacts in $V$ costs at least two units, using $5+c(u)-2u+(u-1)_+\ge2$ for integers $u\ge0$. A root with exactly two private contacts costs at least one unit by $5+c(u)-2u+(u-2)_+\ge1$.

Each root and its private points form a clique, since a missed pair could replace the root. A root with at least two private contacts in $V$ has at most $H-1$ private points in $W$, since it and those points all have at least two contacts and each belongs to one of the at most $H$ other-colour cliques of Subsection~3. For a root with at least three private contacts, each such point in $W$ also costs at least one unit in the third sum. Consequently the total number of private points in $W$ is at most
\[ L=b_0(r-1)+\min(a-b_0,\Delta-2b_0)(H-1),\qquad b_0=\min(a,\lfloor\Delta/2\rfloor).
\] Indeed use first the actual number of roots with fewer than two private contacts in place of $b_0$, then increase it to $b_0$, which does not decrease the bound.

\paragraph{Counting good centres.} Call $y\in W$ good if $y\notin F$, it misses all of $S$ and $p(y)\le2$. At most $e+b'$ points in $W\setminus I$ are not good, with $b'=5Z+2H+\min(C_H,\Delta)$. Indeed there are $Z$ points of $F$ and at most $4Z+2H+e$ neighbours of $S$ in $W$. The third sum and \eqref{Initial24:charge} bound the remaining exceptions. Put
\[ R_3=r+2(a-1)(r-1)-L-a(r+2),\qquad g=3N-r^2-1+Zr-(3-Z)b'-(2-Z)E_{\max}+R_3.
\] We have $s_i=Z+e_i-p(i)$, $\sum_W p(i)=Zr+2H+E_V$ and $\sum_W s_i\le r^2+1-2Zr-2H-2E_V$. By counting edges from $I$ to the $(a-1)(r-1)$ points of $W\setminus I$, each counted at least twice unless private, $\sum_I(s_i-3)\ge R_3-r$. If all good $s_i\ge2$, let $M_2$ count good points with $s_i=2$. Then
\[ \begin{split} 3N&\le\sum_W s_i-\sum_I(s_i-3) +\sum_{W\setminus I}(3-s_i)_+\\ &\le \sum_W s_i-R_3+r+\sum_{W\setminus I}p(i) +(3-Z)(e+b')+M_2. \end{split}
\] Using $p\ge r$, $E_V\ge e$ and $e\le E_{\max}$ gives $M_2\ge g$. The exact check gives $g>0$. Thus the minimum $s$ of $s_y$ on good points satisfies $Z-2\le s\le2$, with at least $g$ choices if $s=2$.

\subsection{Two simultaneous replacements}

Choose such a minimizing $y$, with a further choice for cost below. Put $X=F\cap N(y)$, $x=|X|$ and $t=Z-x$. Delete the disjoint sets
\[ Y_1=V\cup(F\setminus X),\qquad Y_2=N[y]\cap W
\] of orders $r+t,r+s$. Thus $X$ belongs to the second group. Use the three fixed missing pairs on $S$ with weight $1/4$ each, both endpoints primary. These satisfy the rigid condition. The remaining points $C_0=V\setminus S$ form a clique.

Use nominal singletons of weight one at the $t$ points of $F\setminus X$. On $Y_2$ use Subsection~6 with total nominal weight $Q=\max(0,s+.62)$, using no packets if $s<0$. Extend each singleton and each nominal pair touching $X$ by one point of $C_0$ missed by every endpoint. For singletons require also that the point miss $y$. Two distinct points outside $V$ have contact counts summing to at most $H+3$, since their sets of missed colours into $V$ have sizes at least $p(i)-1$ and meet in at most one point. Consequently each such packet $e$ has at least $f=r-4-H-3$ available extensions. If $u_e$ is its nominal weight and $f_e$ the number of available extensions, use all of them with weights $(1-.17/Z)u_e/f_e$. Leave all other packets unchanged.

Nominal weight requiring extension is at most $t+x=Z$ by the loads at $X$. The new loads on $C_0$ are at most $Z/f$. Thin proportionally to total weight $q=t+s+1.2$, possible since the loss was at most $.17$ and the three fixed pairs had total $.75$. Then $D'=1+q-t-s=2.2$. The actual weight $q_2$ originating in $Y_2$ and the total triple weight $u$ satisfy
\[ Q-.17\le q_2\le Q,\quad 0\le u\le U_3=\min(Q,x(1-.17/Z)),\qquad T'=(q+u)/r.
\] The lower bound on $q_2$ uses $q-(t+.75)$ if $s\ge0$.

\paragraph{Conflicts and lifting.} The extension endpoints in $C_0$ are type one, the secondaries on the nominal pairs in $Y_2$ type two. Retain all comparisons except between two endpoints of the same secondary type. Agreement or adjacency in a retained comparison gives a conflict, and a surviving point sees a packet if it sees any endpoint. Use lengths equal to packet cardinalities.

An independent set lifts with two extra points. With a triple, take all three endpoints of one triple and a primary on every other packet. Without a triple, if both groups are represented, use both endpoints of one packet from each group and one primary on the rest. The comparison between the two secondary types is retained. If only first packets occur, take one extra endpoint there and add $y$. If only ordinary second packets occur, take one extra endpoint there and add $v$, since those packets avoid $X$. With no packets add $v,y$. Both centres miss all surviving points, proving the cap reduction.

\paragraph{The tests.} Lift the tests to the deleted vertices as in Subsection~2, subtracting one form for each secondary type in \eqref{Initial24:transfer}. All required comparisons remain, the length sum is unchanged, and the actual load bounds give \eqref{Initial24:linear}. For \eqref{Initial24:test} aggregate extension tests to a single test per nominal packet. The rigid pairs satisfy their own transfer. The nominal pairs satisfy the transfer with type two, and the singleton cost is the square of its test value. It remains to pay for type one out of the increase in cost on extended packets.

For extension tests $v_{ei}$ put $v_e=\sum_i v_{ei}$, $h_i=\sum_e v_{ei}$. The form $\sum h_i^2-(\sum h_i)^2/B_*$ is positive semidefinite on $C_0$. Weighted Cauchy--Schwarz with $\sum u_e\le Z$ on extended packets gives
\[ \begin{aligned} \sum_e v_e^2/u_e+\sum_i h_i^2-(\sum_i h_i)^2/B_* &\le \sum_e\frac{Z\sum_i v_{ei}^2+(1-Z/B_*)v_e^2}{u_e}\\ &\le \sum_{e,i}\frac{f_e v_{ei}^2}{(1-.17/Z)u_e}. \end{aligned}
\] Indeed $v_e^2\le f_e\sum_i v_{ei}^2$ and one verifies $1+Z(1/f-1/B_*)\le1/(1-.17/Z)$. Final thinning only helps.

\paragraph{Cost and choice of centre.} On $Y_2$ let $d_i$ denote missing degree there, $l_i$ actual packet load. The number of surviving neighbours of $i$ is $d_i+Z-s+e_i-\deg_{Y_1}(i)$. The decrease in the cross term to surviving points is at least
\[ 2\sum_{Y_2}(1-l_i)(d_i+Z-s)-2e(Y_1,Y_2)+2R ,
\] where one may include in $R$ both the one-way decrease from unused $Y_1$ loads and the additional nonnegative sum
\[ \sum_{Y_2}((1-l_i)e_i+l_i\deg_{Y_1}(i)).
\] For $z\in F\setminus X$ the unused load is at least $.17/Z$. The joint neighbourhood bound gives $|N[z]\cap N[y]|\le Z+e_z+s+2-1$, and $z$ sees at most $H+t$ points of $Y_1$. Thus the $t$ singletons contribute at least $.17t(r-H-t-s-2)/Z$ to $R$.

For $s=2$, at least $M=(r-4)Z-H-\binom{Z+1}2$ edges lead from $C_0$ to $W\setminus F$, by \eqref{Initial24:contacts}. Each such edge to a surviving point contributes at least $1-Z/f$ by unused load on $C_0$. For $i\in Y_2$ with $s_i\ge Z$, $e_i\ge p(i)$, so the additional sum pays in full for such edges to $i$. The only losses are thus at points $i\in Y_2\setminus F$ with $s_i<Z$. Each point of this kind occurs in at most $|N[i]\cap W|\le r+Z-1$ second neighbourhoods. Average over the at least $g$ minimizing choices of $y$ to obtain
\[ R=\frac{.17t}{Z}(r-H-t-s-2) +{\bf1}_{s=2}(1-Z/f)M\left(1-\frac{r+Z-1}g\right)_+
\] as a valid lower bound for some choice, with the second term dropped for smaller $s$.

For ordered packet pairs involving a first packet the new internal closed form is at most $q^2-q_2^2$. On the second group apply \eqref{Initial24:energy} to the underlying nominal pairs with actual weights. Its load condition persists under reduction. Additional comparisons involving extensions cost at most $2u q_2$. Thus the new internal form is at most
\[ q^2+2q_2^2+2m(Y_2)-2\sum_{Y_2}l_i d_i+2u q_2 .
\] Subtract this from the old internal form $(r+t)^2-2m(Y_1)+(r+s)^2-2m(Y_2)+2e(Y_1,Y_2)$, then add the cross-term decrease. Use $\sum_{Y_2}l_i=2q_2$ and $m(Y_1)\le tr+\binom t2+H-t$ because $F$ sees $v$. Including the total weight and cap changes gives
\[ \begin{aligned} r^2(A-A')&\ge 2r(q-s+x)-J+2R,\\ J&=2H-3t+q^2+2Q^2-s^2-2(Z-s)(s-2Q)+2U_3 Q . \end{aligned}
\] Replacing $q_2$ by $Q$ is valid since $q_2^2+2(Z-s)q_2$ is increasing in the stated range. Hence
\[ A'\le1+(2s-2x-1-2q)/r+(1+J-2R)/r^2 .
\]

\subsection{Arithmetic}

Define the comparison polynomial by
\[ 10^4\Phi_r(A,T)=(p+nA^2)A+ \big(g+tA+yA^2+(m+jA)T+KT^2\big)T .
\] The coefficients for this comparison are
\[
\begin{array}{c|rrrrrrrr} r&p&n&g&t&y&m&j&K\\\hline 24\text{--}44&14430&4651&21020&5081&17088&10384&16210&824\\ 45\text{--}51&14472&4483&21073&4345&17344&10361&17073&761\\ 52\text{--}64&14400&4279&21122&4365&16724&10316&16555&644
\end{array}
\] All arithmetic uses integers or fractions. The rigid check considers $41\,959$ candidate level lists. For the star use every sorted multiset satisfying \eqref{Initial24:contacts}. For the two centres loop over the integers $a$ in \eqref{Initial24:acap} below $r/2$, $Za<r$, $Z-2\le s\le2$, and $0\le x\le Z$. The $10\,502$ single and $3\,128$ double profiles are evaluated with $D$ rounded down and $T,A,A+1.7T$ rounded up in units of $10^{-6}$. The additional fields are $H,n_1,\ldots,n_Z$ for stars (S) and $H,a,s,x$ for doubles (D). Matching (M) and large-excess (F) have no additional fields.

The actual $A'$ is nonnegative since the closed form is at least $(\sum w_i)^2/b$ for cap $b$ by the same shifting argument as in Subsection~1. By monotonicity of $\Phi_r$ use the rounded upper bounds in both arguments. The check gives $D-\Phi_r(A,T)>.059$ and the other assertions of Theorem~\ref{Initial24:main}. This proves the starting comparison only. The weighted induction must separately establish a reverse bound to obtain a contradiction.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The induction for 33 to 41 colours}\label{sec:Extension33}
We sharpen the energy estimate for this range. The new energy estimate uses both the matrix bound on the replacements and the missing pairs left on unused vertices. We refer to \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}} and \hyperref[sec:High42]{\S\ref*{sec:High42}} for the notation, graph tests and packet construction. In particular $w$ is the vector of weights, $\ell$ the vector of lengths, $B_{\rm g}$ closed adjacency, $b$ an independence cap, $\delta=1/r$, $\sigma=1-\delta$, and
\[ m=\sum_i w_i,\quad D=r(m-b),\quad A=w^\top B_{\rm g}w-2m+b,\quad T=(\ell-\mathbf1)^\top w .
\] 

\subsection{Statement for weighted graphs}
\begin{thm}\label{Extension33:pot} Let $33\le r\le41$ and $b\le20$. Under the two tests of \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.1}, if
\[ D\le2.03,\qquad A\le.915,\qquad A+1.56T\le1.017,
\] then
\[ D\le\Phi(A,T)=A(p_0+n_0 A^2)+T(g+t_0 A+y A^2) +T^2(m_0+j_0 A)+K T^3<2.03 .
\] Use the following coefficients, tabulated in units of $10^{-5}$. {\small
\[
\begin{array}{c|rrrrrrrr} r&p_0&n_0&g&t_0&y&m_0&j_0&K\\\hline 33\text{--}35&144474&49756&224041&26791&179907&53947&209624&58806\\ 36\text{--}39&144370&47657&231879&4904&188528&25518&246046&84299\\ 40\text{--}41&144017&44781&232383&0&182600&21823&248281&86325
\end{array}
\]}
\end{thm} The strict upper bound follows by taking upper endpoints in intervals of width $.001$ for $A$ and using the corresponding upper bounds for $T$. Also $\Phi(0,T)\ge (2+T)T/\sigma$, by the sign of the discriminant after removing $T$. 

As before take a failure with $b$ least. Then $D>0$, $0\le T<.652$, the clique bound gives $b\ge2$, and the minimum closed neighbourhood $Y$ has mass $1+z$ with $z>0$. Use the scaling argument of \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}} with $2.03$ in place of $2.2$. Minimum degree and the quadratic test give
\begin{equation}\label{Extension33:z} z\le\min\left\{\frac{A+2.03\delta}{b+2.03\delta}, \delta(b-1+2.03\delta+2T+T^2/b)\right\}.
\end{equation} Indeed $(b+D\delta)z\le A+D\delta$, with $b>A$. In particular $2-2.667z\ge1.56$ and $z<.165$ by the check in Subsection~4.

\subsection{How much of a neighbourhood remains unused}

Apply the semidefinite construction of \hyperref[sec:SDP]{\S\ref*{sec:SDP}} with nonnegative prices, as in \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}}. We prove a bound valid also for the initial fixed-clique construction. Take the clique $C$ containing the support of the coordinates $t_i$, and put $L_1=Y\setminus C$, $k=w(L_1)$. Let $q$ be the total mass of the replacements and $j$ the mass meeting $C$. The loads on $L_1$ from packets meeting $C$ are $g_i^*$, the remaining packet loads there are $u_i$, and $p_i$ denotes the full load at each point of $Y$. Set $W_i=w_i-g_i^*$ on $L_1$ and $n=q-j$. We claim
\begin{equation}\label{Extension33:matrix} j+4n\le k,\qquad \sum_{L_1}u_i^2/W_i\le n .
\end{equation} In the second estimate omit terms with $W_i=0$, which have $u_i=0$ by the load bound. On $L_1$ the matrix inequality of the primal program reduces to
\[ \operatorname{diag}(g_i^*)+ \sum_{e\subseteq L_1}u_e a_ea_e^\top \preceq\operatorname{diag}(w_i).
\] Here $u_e$ is packet mass and $a_e$ its incidence vector. Even when taking a fixed-point limit with vanishing rank denominator, the rank correction on $L_1$ tends to zero. Indeed the denominator is at least $\sum_iw_i t_i(1-t_i)$, so the ratio of $\sum_{L_1}w_i t_i^2$ to the denominator tends to zero when all $t_i$ there tend to zero. The matrix bound persists under thinning. Test on the all-ones vector for the first inequality. For the second, apply Cauchy--Schwarz to obtain $(\sum u_i X_i)^2\le n\sum W_iX_i^2$ and take $X_i=u_i/W_i$.

Use ordered packets as in \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.2}. Let $M$ be the nonedge matrix on $Y$, $J$ the new internal closed form, and $h$ the secondary loads. Put $t_i'=u_i/W_i$ on $L_1$, using zero when the quotient was omitted. The count of omitted contacts and the unused term together give
\begin{align*} &4q^2-p^\top Mp-\mathbb E J+(w-p)^\top M(w-p)\\ &\quad\ge \mathbb E(h^\top B_{\rm g}p)+(w-p)^\top M(w-p)\\ &\quad\ge j^2+\tfrac12u^\top B_{\rm g}u+ (W-u)^\top M(W-u)\\ &\quad\ge j^2+\tfrac12\left(\sum_{L_1}u_i(1-t_i')\right)^2 \ \ge\ j^2+\tfrac12(q-j)^2 .
\end{align*} Indeed the $C$ secondaries give $j^2$. On $L_1$ the internal packets have expected secondary loads $u_i/2$. The penultimate bound holds termwise since $u_i(1-t_i')$ is bounded by both $u_i$ and $W_i-u_i$. The last step uses \eqref{Extension33:matrix} and $\sum u_i=2n$. Thus some realization satisfies
\begin{equation}\label{Extension33:drop} A-A'\ge 2q+z^2-4q^2+j^2+\tfrac12(q-j)^2+2W_H,\quad W_H=\sum_{Y}(w_i-p_i)H_i,
\end{equation} where $H_i=(B_{\rm g}w)_i-1-z$.

\subsection{Local estimates for the induction}

Use threshold $1/2$, $C=\{i:t_i>0\}$ and
\[ \gamma=2.092+T+.62A+1.16A^2,\qquad \lambda_i^*=\delta\big(\gamma(\ell_i-1)+2.74H_i\big).
\] Thin to $q=z$ if the packet mass is greater. Put
\[ \Delta=\sum_Y(w_i-p_i)(\ell_i-1),\quad R=(z-q-\gamma\delta\Delta-2.74\delta W_H)_+ .
\] For some common row of the table we have
\begin{align} A-A'&\ge(2-\eta q)q+2W_H,\qquad R\le\delta z L,\label{Extension33:both}\\ L&=C_0rz^2+1.1z+.019+M_0(1.045+T/2)T,\qquad M_*=\max(.72,1.05-1.5A).\notag
\end{align}
\[
\begin{array}{c|rrr} a=k/z&\eta&C_0&M_0\\\hline {[0,1.08]}&2.053&.328&M_*\\ {[1.08,1.28]}&2.175&.250&M_*\\ {[1.28,1.45]}&2.267&.191&.8\\ {[1.45,1.65]}&2.364&.126&.8\\ {[1.65,4]}&2.667&0&.6
\end{array}
\] When $R=0$ take the last row regardless of $a$, since $j^2+(q-j)^2/2\ge q^2/3$. Otherwise $k\le4z$ by the dual cost. For the first four rows, use $3j\ge4q-az$ by \eqref{Extension33:matrix}, with $a$ replaced by its upper endpoint. Minimize $j^2+(q-j)^2/2$ subject to this bound, taking $j$ at least $q/3$ in the minimization. After adding $z^2$ the result increases with $z\ge q$. Indeed the derivative is at least $2z-2aq/3$. Substituting $z=q$ in \eqref{Extension33:drop} after this minimization proves the first bound of \eqref{Extension33:both}. The loss inequality in \eqref{Extension33:both} is the subject of the two accompanying local calculations.

\subsection{Payment by the potential}

Set $h=2-\eta q$, $a'=A-hq$. Then $a'\ge A'+2W_H\ge0$. Define
\begin{align*} S&=p_0+n_0(A^2+Aa'+a'^2)+T(t_0+y(A+a'))+j_0T^2,\\ H&=h S-g-t_0a'-y a'^2-(m_0+j_0a')(2T+q)-K(3T^2+3qT+q^2),\\ W&=g+t_0a'+ya'^2+(m_0+j_0a')(T+2q)+K(T^2+3qT+3q^2).
\end{align*} Here $qH=\Phi(A,T)-\Phi(a',T+q)$ and $W$ is the average slope of $\Phi(a',\cdot)$ over $[q,T+q]$, interpreted continuously. Since $\Delta\le T$, by convexity in the second variable and $\partial_A\Phi\ge1.44$ on the nonnegative quadrant,
\[ \Phi(A,T)-\Phi(A',T+q-\Delta)\ge qH+W\Delta+2.88W_H .
\] The bounds used in the payment are
\begin{equation}\label{Extension33:pay} H\ge\frac{rL}{r-L},\qquad W\ge\frac{r\gamma}{r-L},\qquad 2.88(1-L/r)\ge2.74.
\end{equation} They imply a decrease of at least $r(z-q)$ since $z(1-L/r)\le q+\delta\gamma\Delta+2.74\delta W_H$. As $D'=D-r(z-q)$, $A'\le A$ and $A'+1.56T'\le A+1.56T$, we obtain a smaller failure of Theorem~\ref{Extension33:pot}, the desired contradiction.

We now prove \eqref{Extension33:pay}. It uses only integer arithmetic. For each $r$ and each row, partition $0\le A\le.915$, $0\le T\le.652$ by bisection, omitting boxes whose lower corner violates $A+1.56T\le1.017$. On a box $[x,X]\times[l,v]$ use \eqref{Extension33:z} with upper endpoints to give an upper bound $Z$ on $z$, taking the maximum over $b=2,\ldots,24$ and using just the first bound at $25$ for the remaining integers. Stop early if the decreasing first bound cannot improve the maximum. Check $2-2.667 Z\ge1.56$. Start $Q=Z$ and six times decrease $Q$ to the smaller of itself and $X/(2-\eta Q)$, using $a'\ge0$. Thus $q\le Q$. Upper bounds in these calculations are rounded up on the grid $10^{-8}$.

In $L$ replace $z$ by $Z$ but retain $A,T$ in the other terms. For the $W$ test strengthen the right side to
\[ \gamma(A,T)+\gamma(X,v)\frac{L}{r-L}.
\] Both right sides are convex in each of $A,T$ separately and $L$ has the same property. For the left sides the coefficients of $A^2,T^2$ are $3hn_0-y,hj_0-3K$ and $y,K$ respectively, all bounded above by four. Indeed $2j_0-3K<4$ in the table. Thus at the four corners it suffices to check \eqref{Extension33:pay} after deducting $(X-x)^2+(v-l)^2$ from both $H$ and $W$, by linear interpolation in each variable. Round the $L,\gamma$ upper bounds upwards.

At a corner clear the positive denominators. Each inequality involving $H,W$ now tests a polynomial $\sum_{k=0}^5 c_k u^k$ on $[0,1]$, where $q=Qu$. The required comparison is
\[ \sum_{k=0}^i c_k\binom ik\Big/\binom5k\ge0 \qquad(0\le i\le5).
\] These are its coefficients in the nonnegative Bernstein basis $\binom5i u^i(1-u)^{5-i}$. The identity follows from the binomial theorem. Use the power coefficients of $S$, $g+t_0a'+y a'^2$ and $m_0+j_0a'$, scaled by the coefficient denominator $10^5$ times respectively $R_*^2,R_*^2,R_*$, with $R_*=10^{19}$. The following are the terminal box counts in table order.
\[
\begin{array}{r|rrrrr} 33&342&212&381&236&79\\ 34&182&153&158&138&63\\ 35&144&129&114&103&52\\ 36&244&173&211&150&63\\ 37&175&141&139&109&53\\ 38&138&117&105&90&49\\ 39&118&104&89&78&41\\ 40&228&166&202&138&53\\ 41&172&136&128&106&46
\end{array}
\]

\subsection{Returning to the colouring}

Take the minimizing graph used in \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}}. Its minimum degree is $r+Z-1$, where $Z\ge1$ and $Z(Z+3)<r$. Use $A_0=1-\delta+\delta^2$ as the initial energy bound. If every minimum closed neighbourhood contains an $r$-set with at most eight missing pairs, use the individual bounds from \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}}. We check the hypotheses on $A,T$ and the strict failure $D>\Phi(A,T)$ for the tabulated bounds. Scale down to $D=2.03$ if necessary. The strict upper bound on $\Phi$ ensures this is still a failure.

Otherwise take a minimum neighbourhood in which each $r$-set misses at least nine pairs. When the initial estimates need a special centre at $Z=4,5$ the same condition is automatic at all minimum centres by \hyperref[sec:Private2]{\S\ref*{sec:Private2}} for $Z=4$ and the balancing estimate in \hyperref[sec:First42]{\S\ref*{sec:First42}} for $Z=5$ ($r=41$ and $a_*=8$). Use \hyperref[sec:First33]{\S\ref*{sec:First33}} and \hyperref[sec:First36]{\S\ref*{sec:First36}}, with \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}} at clique deficit one and $Z=4$. The fixed-clique estimate there applies whenever a clique of size $r-1$ contains a minimum point. In applying the threshold estimates count all strictly selected points in the clique. Any additional points of positive coordinate are also in the clique used in Subsection~2, so the tabulated deficit $D_0$ is an upper bound on its deficit.

The following are lower bounds on the gain $G_0$ at $D_0=1$. Use $.850,.835,.805,.780$ for $Z=1,2,3,5$ respectively. For $Z=4$ use
\[
\begin{array}{c|rrrrrrrrr} r&33&34&35&36&37&38&39&40&41\\\hline 1000G_0&800&805&810&815&825&830&835&840&845 .
\end{array}
\] For $D_0\ge2$ take $.85$, except for $.83$ at $(33,4)$ and $.84$ at $(41,5)$.

Write $e_i$ for degree above minimum, and $p_i^{\rm raw}$ for endpoint load in vertices. The initial estimates give, in these units and after thinning,
\[ rq+\sum_Y\lambda_i(1-p_i^{\rm raw})=Z+G_0.
\] Indeed the left side varies continuously and its value at zero packet mass is at most $\sum\lambda_i<Z+G_0$. Put $h=\sum_Y\lambda_i(1-p_i^{\rm raw})$. We have $\lambda_i\le\gamma_0 e_i/r^2$. At $D_0=1,Z=4$ take $\gamma_0=3.35$ and $0\le h\le.112$. In all other cases take $\gamma_0=2.50$. Here $h=0$ unless $D_0\ge2$ and either $33\le r\le35$, $Z\ge3$, when $h\le.80$, or $36\le r\le41$, $Z=4$, when $h\le.55$.

With $z=Z/r$, $q=(Z+G_0-h)/r$, equations \eqref{Extension33:matrix} and \eqref{Extension33:drop} give
\begin{align*} D'&=1+G_0-h,\qquad T'=q,\\ A'&\le A_0-2q+4q^2-z^2-j_*^2-(q-j_*)^2/2-2h/\gamma_0,\\ j_*&=\begin{cases} \max(q/3,(4q-(Z+D_0)/r)/3),&D_0=1,2,\\ q/3,&D_0\ge3. \end{cases}
\end{align*} Here $j_*$ is a choice for minimizing the saving subject to the packet constraints. These inequalities apply even when $q>z$.

Partition the $h$ interval in steps of $.002$, using upper and lower endpoints separately to bound the terms. The saving $j_*^2+(q-j_*)^2/2$ is nondecreasing in $q$ since $j_*$ is nondecreasing and at least $q/3$, with $j_*\le q$. The check gives $A'\le.915$, $A'+1.56T'\le1.017$ and $D'>\Phi(A',T')$ throughout. The new graph has positive cap and obeys both tests. This completes the contradiction conditional on the two local calculations in Subsection~3.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Small neighbourhoods for 33 to 41 colours}\label{sec:Low33}
We continue the proof of Subsections~1--6 of \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}}. We use the same weighted tests, certificate and notation, with the constants below.

\subsection{Statement} Let $33\le r\le41$, $\delta=1/r$, $\sigma=1-\delta$, $2\le b\le20$ integral, $0\le A\le.915$, $0\le T$, $A+1.56T\le1.017$. Assume
\[ bz\le A+2.03\delta,\qquad rz\le b-1+2.03\delta+2T+T^2/2,\qquad z>0.
\] Use prices $\lambda_i^*\ge\lambda_i=\gamma\delta(\ell_i-1)$ where $\gamma=2.092+T+.62A+1.16A^2$. As in \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.4} suppose $R>0$ and let $C$ be the clique in the certificate, $L_1=Y\setminus C$, $k=w(L_1)$, $a=k/z$, $c=w(C)=1+z-k$, $d=k-z$. The total certificate cost is at most $z-R$, so $a\le4$. For each applicable row we prove
\[ R\le\delta z\,\big[C_0 r z^2+1.1z+.019+M(A)(1.045+T/2)T\big].
\]
\[
\begin{array}{c|c|rr} a& z\text{ at most}&C_0&M(A)\\\hline {}[0,1.08]&.18&.328&\max(.72,1.05-1.5A)\\ {}[1.08,1.28]&.18&.25&\max(.72,1.05-1.5A)\\ {}[1.28,1.45]&.13&.191&.8\\ {}[1.28,1.35]&.15&.191&.8\\ {}[1.45,1.65]&.082&.126&.8\\ {}[1.65,1.8]&.08&0&.6\\ {}[1.8,4]&.066&0&.6
\end{array}
\]

\subsection{Adjusted quadratic test} Set $v_i=\ell_i-1$, distinct from the certificate's $t_i$. Use $P$ for the full cost on $C$, $E=\sum_C w_i\lambda_i$, $p=P/z$, $e=E/z$, $p_m=1-a/4$, $X_L=\sum_{L_1}w_i\lambda_i/z$. For $x\in L_1$ let $\lambda=\lambda_x$, $r_x=1-\|g_x\|^2-\lambda_x^*$ and $f=c(1-u)$ the mass missed in $C$. Write $m_1 z$ for that part of $f$ where $t_i<1$. Exactly as in \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.4},
\begin{align*} R&\le-d-P+\sum_{L_1} w_xr_x,& \max(e,m_1/4+e/2)&\le p\le p_m,\\ X_L&\le\min(\gamma\delta T/z-e,\,2(p_m-p)),& X_L+e&\le1.
\end{align*}

Use a common $s\in[0,.131]$ and set
\[ K=\sigma+\delta(k+T),\qquad n=c(u-\delta)+sz,\qquad \tau_C=(2c+T)/(\gamma\sigma).
\] We claim
\begin{equation}\label{Low33:quad} \sum_{L_1}w_x\phi_x\le dc+\tau_C E+b(sz)^2/\sigma,\qquad \phi_x=\max_{0\le h\le K} \frac{h(2n-h-2E/\gamma-[2c+(k+T)h/K]\lambda/\gamma)}{\sigma K}.
\end{equation} Indeed use $w_i$ on $C$, $w_i y_i$ where $y_i=h_i/K$ on $L_1$, and zero elsewhere. Write $S=\sum_{L_1}w_i y_i$, $U=\sum_{L_1}w_i v_i y_i$, $T_C=\sum_Cw_i v_i$. By Cauchy--Schwarz,
\begin{align*} S^2&\le k\sum_{L_1}w_i y_i^2,& (T_C+U)^2&\le T\left(T_C+\sum_{L_1}w_i v_i y_i^2\right),\\ 2SU&\le T\sum_{L_1}w_i y_i^2+k\sum_{L_1}w_i v_i y_i^2.
\end{align*} Thus
\[ (c+S+T_C+U)^2\le c^2+2cS+(2c+T+2S)T_C+ 2cU+(k+T)\sum_{L_1}w_i(1+v_i)y_i^2 .
\] Insert this in the quadratic test. Use $S^2/b\ge2szS-b(sz)^2$ on the internal closed form on $L_1$, rearrange and maximize independently. This proves \eqref{Low33:quad}. Setting $s=0$ also gives $(1-a)c\le\tau_C e$. Since $\gamma\sigma\ge2+T$, at $k=0$ we would have $e\ge1$, contradicting $R>0$. Hence $k>0$.

\subsection{Pointwise comparison} Fix $0\le B\le.951$, $\xi\ge0$ and $X\ge\min(2,\gamma\delta T/z)$. Let $W=1.045+T/2$ and take $\pi\in[.9,1]$, $(\alpha,\beta)=(0,0)$ or $(.09375,.4375)$. Set
\[ \mu=(\pi M(A)W+\alpha-\beta T)z/\gamma,\qquad G=C_0z^2+\delta\big[1.1z+.019+(1-\pi)M(A)WT-\alpha^2/(4\beta)\big],
\] with the final quotient taken as zero at $\beta=0$. It suffices to prove
\begin{align} a r_x-p &-aB\phi_x+(B\tau_C-\mu)e-a(\mu+\xi)\lambda +\xi\min(X-e,2p_m-2e) \notag\\ &\le (a-1)(1-Bc)+G-Bbz s^2/\sigma.\label{Low33:point}
\end{align} Average with weights $w_x/k$ and use \eqref{Low33:quad}. The minimum pays for $\xi X_L$. Since $\mu\ge0$, we have $\mu(e+X_L)\le\delta(\pi M(A)W+\alpha-\beta T)T$. Then $(\alpha-\beta T)T\le\alpha^2/(4\beta)$ gives the claim.

For $0\le\lambda\le1$ use the lines of \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.5},
\[ a r_x-p\le a(i-j\lambda)+w_p p+w_e e+i_0 .
\] Their hypotheses hold since $4z<\sigma$. At $\lambda=1$ these lines give nonnegative upper bounds for $r_x$. For $\lambda>1$ use $r_x\le1-\lambda$. At the maximizing $h$ in \eqref{Low33:quad}, if $h>0$ and $\lambda\ge1$, then $h+[c+(k+T)h/K]/\gamma\le n$. Thus the rate of decrease of $B\phi_x$ in $\lambda$ is at most
\[ \frac{Bh[2c+(k+T)h/K]}{\gamma\sigma K} \le \frac{2Bh(n-h)}{\sigma K}\le \frac{B(n_+)^2}{2\sigma^2}<1
\] when $h>0$, and is zero otherwise. Here $n\le1.18+.131\cdot.18$. Hence a proof at one suffices on this continuation.

\subsection{A simultaneous bound for missed ties} The following affine bound reduces the number of subdivisions in $m_1$. Here and below subscripts $-,+$ refer to endpoints of a box. Let $w'=1$ in the centred line of \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.5}, fix $0\le l<1$, $H=l/(1-l)$, $y=m_1z_+$ and $Y=m_{1,+}z_+$. In this paragraph use $f=f_-$, $k=k_+$ and $C_0'=\max(c_+,\sigma_+)$, written $C'$. Require $Y<f$ and $k\le\sigma_-$. As in Subsection~6 of that section, we may decrease the retained mass to $f-y$, increase the denominator parameter to $C'+Hy$ and then increase $k$ in both fractions. Put
\begin{align*} D(y)&=(f-y)(C'+Hy)+k(C'-f+(H+1)y),\\ \rho(y)&=\frac{k(C'-f+(H+1)y)}{D(y)},\qquad R_1(y)=\frac{k(C'+Hy)}{D(y)}.
\end{align*} Since $C'\ge k$, $D(y)\ge D_*=(f-Y)C'+k(C'-f+Y)$. By subtraction
\begin{align*} \rho(y)-\rho(0) &=\frac{ky[(C')^2+Hf^2+Hy(C'-f)]}{D(0)D(y)},\\ R_1(y)-R_1(0) &=\frac{ky[C'(C'+Hy)-k(C'+Hf)]}{D(0)D(y)} .
\end{align*} Replace $Hy$ by $HY$ in brackets, discard the subtracted term in the latter numerator and use $D_*$ for $D(y)$. Write the two resulting bounds as $m_1d_\rho,m_1d_R$. Consequently one may take the line
\[ \left(\rho(0),\rho(0),0,\max(R_1(0),l/2)-1, \max_{m_{1,-}\le m\le m_{1,+}}m(a_+d_\rho+e_+d_R-l/4)\right).
\] Here $1-\lambda\le1$ and $e\ge0$.

\subsection{Finite subdivision} The nonadaptive intervals of $a$ use the cut points
\[ 0,\ .5,\ .88,\ 1,\ 1.08,\ 1.16,\ 1.28,\ 1.45,\ 1.65,\ 1.8,\ 2.1,\ 2.5,\ 3,\ 4.
\] They are numbered from zero, with extra interval 13 for $[1.28,1.35]$. Use their respective $z$ limits from Subsection~1. In intervals 0 through 5 split $A$ at $0,51/512,112/512,469/512$, and in their first two $A$ parts split $T$ at $0,92/512,204/512,334/512$. In the other intervals split $A$ at $0,112/512,469/512$. Use $[0,334/512]$ when $T$ is unsplit. Start with $0\le u\le1$, $0\le m_1\le4$, subdividing $z$ at multiples of $1/256$. First compute the initial price on the starting box. All its subsequent choices of $s,B,\xi,\pi,\alpha,\beta$ are common to all $x$, depending only on the initial region, this value and the branch of $e$ at $e_d+(1-e_d)(1-a)_+$. The line and the tangent chosen in checking \eqref{Low33:point} may depend on $x$.

Let $A_l,A_h,T_l,T_h$ denote the endpoints of the initial $A,T$ ranges. Use the two bounds on $z$ from Subsection~1 three times, starting at $t=T_h$, to obtain
\[ b_-=\max\left(2,\left\lceil z_-/\delta_++1-2.03\delta_+-2t-t^2/2\right\rceil\right), \qquad t\gets\min(t,(1.017+2.03\delta_+-b_-z_-)/1.56).
\] Refine $t$ by $(1.017-A_l)/1.56$, let $A_m=\max(A_l,b_-z_--2.03\delta_+,0)$ and clip $.42(z_-/\delta_++1-2.03\delta_+-b_-)$ to $[T_l,t]$, calling the result $T_0$. For $T<T_0$ one has $b\ge b_-+1$ since $2T+T^2/2\le T/.42$. Thus use $A_1=\max(A_m,(b_-+1)z_- -2.03\delta_+)$ on that portion, or $A_1=A_m$ if empty. We evaluate upper bounds which are linear fractional in $T$ at
\[ (v,A_*)=(T_l,A_1),\quad (T_0,A_m),\quad (t,A_m).
\] At a common endpoint the weaker $A_m$ suffices. For $X$ in \eqref{Low33:point} use $z_-,\delta_+$ and bound $\gamma T$ above at $T=t$ with $A=\min(A_h,(1.017-1.56T)_+)$. This envelope is increasing. On the sloping portion its derivative is $2.092+2T+.62A+1.16A^2-(1.017-A)(.62+2.32A)>0$. Use $bz\le\min(A_h+2.03\delta_+,20z_+)$ for the penalty in \eqref{Low33:point}.

For a fixed line and a grid point $0\le h\le\sigma_-$ bound $B\phi_x$ below by
\[ b_1 h(2n-h)-2b_1hze/\gamma- b_1 h[2c+(k+T)h/K]\lambda/\gamma,\qquad b_1=B/(\sigma K).
\] Use $(b_1)_-,n_-$ in the first term since either $h=0$ or $h\le2n_-$, by rounding a candidate at most $n_-$ to nearest. The denominator $\sigma K$ decreases with $\delta$ and increases with $k,T$. Set $w=h(b_1)_+$. Write $Q=\pi M(A)(1.045+T/2)+\alpha-\beta T$. For the coefficient of $e$ add to $w_e$ the upper bound on
\[ \frac{B(2c+T)/\sigma-Qz+2azw}{\gamma}
\] obtained as follows. For the part before $2azw$ in the numerator, use the tangent to $\gamma$ as a function of $A$ at $A_*$ in the denominator. The numerator is positive. Thus at each $v$ it suffices to check $A_*$ and, on intervals 0 through 5 if larger, $\min(A_h,.22)$, by linear fractional dependence before the bend in $M$ and monotonicity thereafter. For $2azw$ in the numerator use $\gamma(A_*,v)$ below. The sum of these two bounds for fixed $A$ has form $(C_1+C_2 T)/(g+T+d')+C_3/(g+T)$ with $C_3,d'\ge0$. Its derivative multiplied by $(g+T+d')^2$ is increasing in the weak sense. Hence a maximum occurs at a time endpoint.

The coefficient of $a\lambda$ is at most
\[ \frac{w[2c_++(k_++T)h/\sigma_-]-(j+\xi)\gamma-Qz}{\gamma}.
\] Use its positive part, replacing the final denominator by $\gamma(A_m,T)$. For each fixed $A$ the result before taking the positive part is linear fractional in $T$. At each endpoint $v$ one needs a lower bound on
\[ (j+\xi)\gamma(A,v)+\pi M(A)(1.045+v/2)z
\] for $A\ge A_*$. With constant $M$ use $A_*$. For the sloping part of $M$ use a tangent to this convex function at a snapped point near its minimum on $[A_*,\min(A_h,.22)]$ and minimize the tangent at the endpoints. For $(\alpha-\beta v)z$ take the endpoints separately by sign.

The remaining affine comparisons, the two possible breakpoints $m_{1,-}/2,2(p_m)_+-X$ in $e$, the optional subdivision of $p$ and the ordinary line bounds are exactly as in \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.6}. For $a\le1$ we may use $(1-Bc_-)_+$ in place of $1-Bc_-$. The alternative simultaneous bound in Subsection~4 above uses the same outward rounding. Every accepted leaf either proves the comparison or excludes the branch by necessary conditions.

Use double-precision arithmetic with the same $2^{-35}$ grid and one extra outward unit as in \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}}. The quantities to be rounded use grid sums, single divisions with grid operands, and short arithmetic expressions. A single division is guarded by the test of magnitude below $16384$. For ordinary multi-operation expressions the sum of absolute term sizes before cancellation is below $10^3$. In particular the slopes use $w'\le9$, $0\le m_1\le4$, $0\le z\le.181$, $k_+<.34$, $0\le h\le1$, $H\le.67$ in the affine estimate, and a nonnegative cut below one in the other centred denominators is at most $.801$. Here $30\cdot10^3\cdot2^{-53}<2^{-35}$ suffices including decimal conversion. Expressions with a potentially larger slope such as $d_R$ use at most two products and their sum before a magnitude guard, with positive operands. Their error is below $4\cdot16385\cdot2^{-53}<2^{-35}$. Snapped choices of tangent points and multipliers do not need accuracy estimates.

The leaf counts summed over $A,T$ parts are as follows.
\[
\begin{array}{c|rrr} \text{interval}&33\text{--}35&36\text{--}38&39\text{--}41\\\hline 0&19140&11227&7862\\ 1&142222&66062&38189\\ 2&233311&142961&106527\\ 3&148487&99323&78558\\ 4&58140&29133&18592\\ 5&130756&49193&24724\\ 6&38491&17493&11732\\ 7&17952&7015&4776\\ 8&28103&5100&3263\\ 9&10336&3881&3004\\ 10&6216&4520&3833\\ 11&4400&3788&3284\\ 12&4196&3820&3412\\ 13&23088&10095&4865
\end{array}
\]

\section{Sorting the costs on a clique}\label{sec:High33}
We prove the large-neighbourhood part of the loss estimate in \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}.3}. We build on the earlier large-neighbourhood proof, \hyperref[sec:High42]{\S\ref*{sec:High42}}. Besides the sharper estimates on total excess, we use a statistic of the distribution of the vector costs on the clique. This statistic restricts the simultaneous occurrence of different types of missed sets.

\subsection{Setup}

Retain the hypotheses of the minimal counterexample in \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}}, including
\[ 33\le r\le41,\quad \Phi(A,T)<D\le2.03,\quad A\le.915,\quad A+1.56T\le1.017,\qquad z<.165.
\] Use all notation of \hyperref[sec:High42]{\S\ref*{sec:High42}} except for the stated changes. Thus $C$ is the clique of positive coordinates, $L=Y\setminus C$, $k=w(L)=az$, $d=k-z$, $c=1-d$, $w_0=1-k$, and $v$ is the excess length on $Y$. Use
\[ \gamma=2.092+T+.62A+1.16A^2,\quad \lambda_i^*=\delta\gamma(\ell_i-1)+\eta_H H_i,\qquad \eta_H=2.74\delta .
\] The aim is $R\le zD_0$, where
\[ D_0=C_0z^2+\delta\big(.019+1.1z+M_0(1.045+v/2)v\big).
\] The following are the ranges covered by this calculation.
\[
\begin{array}{c|rrr} a&z\text{ at least}& C_0&M_0\\\hline {[1.28,1.35]}&.150&.191&.8\\ {[1.35,1.45]}&.130&.191&.8\\ {[1.45,1.65]}&.082&.126&.8\\ {[1.65,1.8]}&.080&0&.6\\ {[1.8,4]}&.066&0&.6
\end{array}
\] Suppose $R>zD_0$. The arguments in Subsections~1 and 2 of \hyperref[sec:High42]{\S\ref*{sec:High42}} continue to apply. In particular we may choose auxiliary prices $\lambda_i=\lambda_i^0+\eta_H H_i$, where $\lambda_i^0=\beta(\ell_i-1)$ and $0<\beta\le\gamma\delta$. Use the full clique cost $P$ and put
\[ E=\sum_C w_i\lambda_i^*,\quad p=(P-E/2)/k,\quad e=E/k,\qquad F=4kp.
\] As in \hyperref[sec:High42]{\S\ref*{sec:High42}}, the full prices in $E$ keep $p,\theta_i,\chi$ independent of the box used to select $\beta$. We have $F\le4z-k<c$, $e\le2p$, $p\le(1-D_0)/a-1/4-\beta v/(2k)$. Also $4z<\sigma$ so the rank denominator parameter $B_*$ is at most one as before.

\subsection{A bound from the distribution of costs}

For $i\in C$ take $\theta_i\in[2s_i,1]$ as in \hyperref[sec:High42]{\S\ref*{sec:High42}} with $\sum_Cw_i\theta_i=F$, where $s_i=2\|g_i\|^2+\lambda_i^*$. View the $\theta_i$ as a decreasing step function on $[0,c]$, with intervals of lengths $w_i$. Let $\chi$ be its average on the first $F$ units. When $F=0$ put $\chi=0$. Then
\begin{equation}\label{High33:mass} \sum_C w_i\theta_i^2\le\chi F .
\end{equation} Indeed the maximum of $\sum_Cw_i t_i\theta_i$ with $0\le t_i\le1$ and $\sum_Cw_it_i=F$ is the integral on the initial interval. Take $t_i=\theta_i$.

For $x\in L$ let $f$ be its missed mass on $C$, and put $y=f/k$. If $f>0$, some missed $i$ satisfies
\[ \theta_i\le\Theta= \begin{cases} \min(1,\chi F/f)& f\le F,\\ \min(F/f,\chi,(1-\chi)F/(f-F))& f>F . \end{cases}
\] The minimum over the missed points is bounded by the left limit of the sorted function at $f$. For the second case average on the whole interval up to $f$, the first $F$ units, or the part from $F$ to $f$. Omit the middle argument if $F=0$.

For any $0<\rho\le1/2$ use the additional line
\begin{equation}\label{High33:rho} r_x\le \rho(1-\lambda_x)+\frac{1-\rho}{4\rho}\Theta .
\end{equation} Indeed the dual constraint gives
\[ 1-\lambda_x^*-\lambda_i^* \le \|g_x+g_i\|^2\le \|g_x\|^2/(1-\rho)+\|g_i\|^2/\rho .
\] Use $\rho\lambda_i^*+\|g_i\|^2\le s_i/2\le\Theta/4$ and $r_x=1-\|g_x\|^2-\lambda_x^*$. This proves \eqref{High33:rho}.

\subsection{Graph tests}

Set $m_*=b+2.03\delta$, $Y_*=1.017+2.03\delta$ and $g_*=A+\delta D$. The excess $\mathcal H=\sum_iw_iH_i$ satisfies
\begin{align*} {\cal H}&=g_*-(b+D\delta)z,\qquad g_*\le\min(.915+2.03\delta,Y_*-1.56T),\\ g_*&\le\delta(m_*(m_*-1+2T)+T^2).
\end{align*} Given $T\le t\le.652$, set $\nu_0=\delta(2m_*+t)$. Mixing the last two bounds as in \hyperref[sec:High42]{\S\ref*{sec:High42}} gives
\[ g_*\le\frac{1.56\delta m_*(m_*-1)+Y_*\nu_0}{1.56+\nu_0}.
\] Also $D\ge1.4 A+2T$ by the counterexample hypothesis. Use $H$ for an upper bound on $\mathcal H$.

Retain the union and independent-set estimates of \hyperref[sec:High42]{\S\ref*{sec:High42}}. Their hypotheses follow in precisely the same way, since $2z\ge.132>\delta(1+2t+t^2)$, and we use $u=u_2=0$ unless $2z\ge\delta(b-2+2t+t^2)$. We have $c\le2w_0$ as $k+z\le5z<1$. In particular when $f>0$,
\[ H_x+H_C/f\ge c-2z-f,\qquad H_C=\sum_C w_i H_i.
\]

Keep the linear test of \hyperref[sec:High42]{\S\ref*{sec:High42}}. Use the quadratic test there with the following changes. Take common bounds $F_-\le F$, $\chi_+\ge\chi$ and $\pi\ge(\delta(m_*+t-1)-z)_+$. Replace the definitions by
\begin{align*} n&=\sigma c-f+\xi_0+u M_f-s\pi,\quad H_2=\delta(m_*(m_*-1+2t)+t^2)-bz,\\ \tau&\ge\delta(2+2z-2lF_-+v+2s(m_*+t))/\beta,\\ Q_1&=\sigma cd+Q(u,\xi_0)+2s\pi(c-lF_-)+s^2H_2 .
\end{align*} The modified quadratic inequality is
\begin{align*} \sum_Lw_x h(2n-Kh+2lfT_x) &\le Q_1+\tau E_0-\big(2s(1-l)+s^2\big)H_C\\ &\quad+\sum_L w_x\big[ 4\sigma\big((\chi_+-F_-)l^2+2l(hk-d)\big)p\\ &\hspace{70pt}+\tau h\lambda_x^0+ (2(u-s)h-s^2) H_x\big] .
\end{align*} As usual $h=h_x$ may depend on $x$ and $E_0=\sum_Cw_i\lambda_i^0$. To see the changes, take $X_i=w_i(1-l\theta_i)$ on $C$, $X_x=h_xw_x$ on $L$, zero elsewhere. In the diagonal term use \eqref{High33:mass} and in the clique square retain the term $-\sigma l^2F^2$ on the right, bounded above by $-\sigma l^2 F_-F$. For the shift by $sw$ bound the mixed slack by
\[ \pi\Big(c-lF_-+\sum_Lw_xh_x\Big) +\frac{\delta(m_*+t)}{\beta} \Big(E_0+\sum_Lw_xh_x\lambda_x^0\Big) -(1-l)H_C-\sum_Lw_xh_x H_x .
\] This follows by expanding $\sum X_i(\delta(m+T-1)-z-H_i)+\delta(m+T)\sum X_i(\ell_i-1)$. Since $\sum X_i\le1+z-lF_-$, the length correction together with the mixed length term is paid by the new $\tau$. Finally the slack at $w$ is at most $H_2-\mathcal H$. This gives both additional terms involving $s^2H_i$.

\subsection{The scalar check}

Use the construction of \hyperref[sec:High42]{\S\ref*{sec:High42}.4}, changing only
\[ Z=1-4B\sigma\big((\chi_+-F_-)l^2+2l(hk-d)\big)
\] and adding $Bs^2$ to each of $d_C,d_x$. In particular $Z>0$ is required. All previous support bounds remain valid with these definitions. For the additional line \eqref{High33:rho} take $0\le g\le\min(1/4,g_0)$, $S=1-4g$ and put
\[ C_1=1/2,\qquad D_1=2g+S\rho,\quad I=2g+S\left(\rho+\frac{1-\rho}{4\rho}\Theta\right)-Zp_- .
\] Indeed $r_x-g_0T_x\le S r_x+2g(1-\lambda_x)$. The same continuation at $\lambda_x=1$ works since $I-D_1\ge-Zp_-$.

We may strengthen the last term of the scalar test in \hyperref[sec:High42]{\S\ref*{sec:High42}}. Recall $L_1=d_x+\eta_HD_1$, $L_2=d_C+\eta_H C_1$. Given $\widehat H\ge H_C$ and $f>0$ we have, writing $G=(c-2z-f)_+$,
\[ kL_1H_x+L_2H_C\ge \min(kL_1,fL_2)G+ k(L_1-yL_2)_+(G-\widehat H/f)_+ .
\] Use the union inequality with the smaller rate for the first term. When $kL_1>fL_2$, apply $H_x\ge G-\widehat H/f$ to the remaining coefficient of $H_x$. Thus we can subtract the second term as well in the scalar test of \hyperref[sec:High42]{\S\ref*{sec:High42}}. The rest of its averaging argument is unchanged.

\subsection{Numerical verification}

Apply the corner method of \hyperref[sec:High42]{\S\ref*{sec:High42}}. In addition to $a,z,v,p$, include $g_*$ with initial interval $[0,1]$, valid since $.915+2.03/33<1$. Use the ranges of Subsection~1, cutting the final interval at $2.15,2.6,3$. Use $z\le.18$ in the starting boxes, with $0\le v\le.652$ and $0\le p\le.625$. Only $2\le b\le14$ need be checked since $bz\le g_*$ and $15\cdot.066>.915+2.03/33$.

Subscripts $-,+$ denote bounds on each box. Use
\[ g_{*,-}\ge bz_-,\quad t=\min(.652,(Y_*-g_{*,-})/1.56),\quad A_-=(g_{*,-}-2.03\delta)_+,\; \delta D\ge d_*=\delta(1.4 A_-+2v_-).
\] Refine $g_*$ by the bounds of Subsection~3 and $g_*\ge(b+d_*)z$. Also require $v\le t$ and $z\le\delta(m_*-1+2t+t^2/b)$. Bound $\gamma$ below by $2.092+.62A_-+1.16A_-^2+v_-$ and take $\beta$ equal to $\delta$ times that bound rounded down in its second factor. Use
\[ \widehat H=(g_{*,+}-(b+d_*)z_-)_+,\quad F_-=4k_-p_-,\quad\pi=(\delta(m_*+t-1)-z_-)_+ .
\] In the scalar test take $H$ to be the positive part of $g_{*,+}-(b+d_*)z$ or $Y_*-1.56v-(b+d_*)z$. Use the upper endpoint for $z,v$ in $\tau$. Rounding is outwards and retaining weaker bounds from previous refinements is allowed.

For $\chi$ start at $[0,1]$, optionally splitting at $.8125$ if $a\le1.65$ or $.75$ otherwise. This is a common parameter across the points of $L$. As in \hyperref[sec:High42]{\S\ref*{sec:High42}} subdivide $f=ik$ or $f=k+i(c-k)$, $0\le i\le1$, and put $\omega=4p_+$. For the new support use $y_->0$ and bound $\Theta$ above by
\[ \begin{cases} \min(1,\omega\chi_+/y_-),& y_-\le\omega,\\ \min(\chi_+,\omega/y_-,\omega(1-\chi_-)/(y_--\omega)), & y_->\omega . \end{cases}
\] These follow directly from Subsection~2, including boxes which cross the point $f=F$. In the new support use a constant upper bound on $I$ and lower bound on $D_1$ for the whole subinterval. In the earlier cap inequality use $1+4B\sigma l(2d_- -\chi_+ l)$ as the lower bound for $Z+8Blhk$. This coefficient is nonnegative, since $B\le1.5,l\le.356$ for all candidates. In the additional penalty in Subsection~4 one can use a constant lower bound for the multiplier of $k$ by taking lower bounds on $L_1,L_2$ throughout the scalar test first, and then using $y_+,f_-,f_+$ as appropriate. Here the two reduced rates are treated as the actual rates in the penalty inequality, which is valid for all nonnegative rates. Dropping this extra term is also allowed.

The corner proof of \hyperref[sec:High42]{\S\ref*{sec:High42}.5} applies with $1.07$ in place of $1.06$ and $.07$ in place of $.06$, since $2\delta<.07$. In the curvature bound $C_z$ remove the $2sB$ contribution and add $3C_0z_+$. Indeed $\pi$ is constant, so $2s\pi(c-lF_-)$ is now separately affine. The extra contribution comes from $-C_0z^3$, whose second derivative is $-6C_0z$. Use the lower bound $v_-$ in place of $v$ in the $v/2$ factor of $D_0$. The new $I,D_1$ bound and additional penalty contribute affine terms after multiplication by $k$. All other interpolation arguments are unchanged.

The same double-precision grid and guard as in \hyperref[sec:High42]{\S\ref*{sec:High42}} apply. The new upper bounds use at most 30 operations between roundings. The divisions by $y_-$ or $y_--\omega$ involving a potentially small denominator are capped at one prior to rounding. Their numerators are products of nonnegative numbers, so relative error suffices. In the extra penalty the division $\widehat H/f_-$ is used only when $\widehat H<f_-$. Otherwise the term is dropped. Here $z\le.18$, $k\le.721$, and $y\le 13$ on the ranges in the check. The previous guard using $10^4$ for the sum of magnitudes before cancellation remains sufficient.

Take $33\le r\le41$, $2\le b\le14$ and bands 0 through 6. The two final arguments are the first band and the exclusive upper index. Band zero includes the first two rows of Subsection~1. The numbers of successful terminal boxes, omitting empty ones, are
\[
\begin{array}{c|rrrrrrrrr} r&33&34&35&36&37&38&39&40&41\\\hline &60764&40769&27994&20774&15953&12240&9113&6685&5343
\end{array}
\] This proves the required large-neighbourhood inequality. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{First neighbourhoods for 33 to 35 colours}\label{sec:First33}
Use the minimizing graph and notation of \hyperref[sec:First36]{\S\ref*{sec:First36}} with $33\le r\le35$. Here $Z(Z+3)<r$ gives $1\le Z\le4$. For $Z\le3$ take a minimum closed neighbourhood $Y$ in which every $r$-set has at least nine missing pairs. For $Z=4$ the same condition holds automatically at every minimum centre. Indeed, by \hyperref[sec:Private2]{\S\ref*{sec:Private2}}, every $r$-set has at least $H$ missing pairs, where $H=16,16,15$ for $r=33,34,35$, respectively.

\begin{thm} A first packet step exists with
\[ q_{\rm raw}+\beta\sum_{i\in Y}(1-p_i)e_i\ge Z+G_0,\qquad q_{\rm raw}\le Z+G_0,\qquad \beta\sum_{i\in Y}e_i\le.80 .
\] Here $p_i$ is the raw load, $e_i=\deg_G(i)-(r+Z-1)$ and $D=r-|C|$ is the clique deficit in the construction below. For $D=1$ take $\beta=0$ and $1000G_0$ from the table.
\[ \begin{array}{c|rrr} Z\backslash r&33&34&35\\\hline 1&850&850&850\\ 2&835&840&840\\ 3&805&810&810\\ 4&770&780&780 \end{array}
\] For $D\ge2$ take $G_0=.85$ and use $\beta=0$ at $Z\le2$ and $\beta=2.50/r^2$ at $Z\ge3$, except for $(r,Z,a)=(33,4,7)$. In that case take $\beta=3.35/r^2$, or take $\beta=2.50/r^2$ if reducing the gain at $D=6$ to $.83$.
\end{thm}

\subsection{Fixing a clique of order $r-1$}

Whenever $Y$ contains a clique $C$ of order $B=r-1$, take the coordinate vector of the semidefinite construction to be exactly $\mathbf1_C$. This clique must include the centre since $Y$ contains no $r$-clique. The primal packet rules and dual bound of \hyperref[sec:SDP]{\S\ref*{sec:SDP}} apply for this fixed vector. Indeed the three mass parameters for the denominator in raw units are $r-1,|C|,Z+1$, so the denominator is $B$. One can use a positive perturbation of this denominator and pass to the limit, exactly as for the fixed-point construction. The load bound uses only that the coordinates belong to $[0,1]$ with clique support and that the denominator bounds the mass outside the support.

We use $\beta=0$ in this case. No threshold conclusion on the individual vectors is required. To see this, suppose $Q\le Z+G_0$. The covariance argument of \hyperref[sec:First100]{\S\ref*{sec:First100}.3} only needs that the norm $x_i$ of the mean on each missed set of size $m_i$ is at most one. The sum of the vectors on $C$ is zero, and $m_i\ge9$ by the $r$-set hypothesis. Hence
\[ x_i^2\le Q(1/m_i-1/B) \le (Z+.85)/9<1 .
\] All the estimates of that argument therefore apply. As in \hyperref[sec:First36]{\S\ref*{sec:First36}}, tighten the Cauchy--Schwarz bound by taking
\[ J=\frac{n_1}{B+n_1} +\frac{Zp_Z}{ZB+p_Z},\qquad n_1=B-m_1,\quad p_Z=m_1+\binom{Z+1}2 .
\] For $Z\le3$ this proves the stated table at any chosen centre.

For $Z=4$, suppose that at every minimum centre there is a clique of order $B$ giving a failed certificate. Apply the counting argument of \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}} with the following parameters. Here $k$ is the contact threshold, $h$ the number of required contacts and $T$ the packing upper bound of that section.
\[ \begin{array}{c|rrr} r&k&h&T\\\hline 33&7&3&70\\ 34&8&2&48\\ 35&8&3&49 \end{array}
\] The covariance test under the negation of the contact requirement passes in each row. Yet $ar+1-E(a)>a\lfloor T/h\rfloor$ while at most $a$ such cliques can be chosen, a contradiction. The centres in that argument need only lie in the chosen cliques, as guaranteed here. Thus some minimum centre either admits the desired fixed-clique estimate or has no clique of order $B$.

\subsection{All smaller cliques}

In the absence of a clique of order $B$ in $Y$, use the usual fixed-point construction of \hyperref[sec:First36]{\S\ref*{sec:First36}} with the costs $\lambda_i=\beta e_i$ in the theorem. Again the centre coordinate is one, $\eta=.4999$, and $(Z+.85)/\eta^2<r-1$. Write $D$ for the deficit of the strict clique, and $t$ for the number of threshold ties. The union of these points is a clique, so $D\ge2$ and $0\le t\le D-2$. The diagonal terms suffice for $D\ge3Z+4$.

Use the entire minimizing recurrence of \hyperref[sec:First36]{\S\ref*{sec:First36}.2} for each remaining $(r,Z,D,t,a)$. At $Z=4$ begin with the improved lower bound $H$ of this section on the number of missing pairs, before taking the palette improvements in \hyperref[sec:First42]{\S\ref*{sec:First42}.1}. All sequences are included in the minimizing recurrence here, even those with $m_{D-t}\le2$ at $D=Z=4$. The tests give the stated gains, and the claim on the total cost follows by checking $\beta E(a)\le.80$. As before the upper bound on the raw weight can be imposed by thinning. In either construction the primal test on the outside of the clique support still gives $3j_{\rm raw}\ge4q_{\rm raw}-(Z+D)$ for the flexible mass meeting the support.

\subsection{Verification}

 Use rational arithmetic for the $268$ contact cases and the packing estimates. The integer method of \hyperref[sec:First36]{\S\ref*{sec:First36}} verifies $4584$ parameter tuples including the alternative costs. Of $10\,599$ minimum tests, $9901$ use the full recurrence. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{First neighbourhoods for 36 to 41 colours}\label{sec:First36}
We continue \hyperref[sec:First42]{\S\ref*{sec:First42}} at $36\le r\le41$, with the same hypothesis of at least nine missing pairs on each $r$-set in the minimum closed neighbourhood $Y$. Use the same starting graph of order $ar+1$ and minimum degree $r+Z-1$. Thus $Z(Z+3)<r$ and $Z\le5$. The normalization is unchanged since $(Z+.85)/.4999^2<r-1$.

\subsection{The extra cost}

Put $e_i=\deg_G(i)-(r+Z-1)$, and take
\[ \beta=\begin{cases}2.50/r^2 & Z=4,\\ 0&\text{otherwise},\end{cases} \qquad \lambda_i=\beta e_i .
\] In the semidefinite construction use these costs, rather than costs proportional to the excess lengths. The construction only needs nonnegativity, and the centre cost is zero. In raw vertex units the objective, after adding the constant $\sum_Y\lambda_i$, is
\[ q_{\rm raw}+\beta\sum_{i\in Y}(1-p_i)e_i ,
\] where $p_i\in[0,1]$ are raw endpoint loads. Use $Q$ for the corresponding dual cost. Thus $\|g_i+g_j\|^2+\lambda_i+\lambda_j\ge1$ on each missing pair, $\Phi_i=\|g_i\|^2+\lambda_i$ is the diagonal cost, and the threshold is $2\eta^2$ on $2\|g_i\|^2+\lambda_i$, with $\eta=.4999$. Write $C$ for the clique of strict points including the centre, $D=r-|C|$ and $t$ for the number of ties. Put $q=.2499$ as before.

\begin{thm} For an appropriate minimum centre we have $Q>Z+G_0$. Use $G_0=.85$ for $D\ge2$, except that $.84$ is used for $(r,Z,D)=(41,5,2)$. For $D=1$ take $1000G_0$ from the table.
\[
\begin{array}{c|rrrrrr} Z\backslash r &36&37&38&39&40&41\\\hline 1&850&850&850&850&850&850\\ 2&845&845&850&850&850&850\\ 3&815&820&820&825&825&830\\ 4&775&775&785&785&795&795\\ 5&-&-&-&-&-&780
\end{array}
\] The estimate holds at any centre satisfying the hypothesis except that the choice of centre in \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}} is used for $(r,Z)=(36,4),(41,5)$. There the hypothesis holds automatically.
\end{thm}

We have $\sum_Y\lambda_i\le\beta E(a)\le.55$, with the total excess bound $E(a)$ of \hyperref[sec:First42]{\S\ref*{sec:First42}.2}. Hence one can thin the replacements to $q_{\rm raw}\le Z+G_0$ while retaining the objective bound, and $q_{\rm raw}\ge Z+G_0-.55$. In the energy calculation the extra drop from the initial degrees is $2\sum(1-p_i)e_i/r^2$, since the external degree at $i$ exceeds the number of its misses in $Y$ by $e_i$.

\subsection{Sharing and a correction for the excess}

Use $K=D+Z$, $M=r-D-1$, $n=K-t$, and the ordered miss counts $0\le m_1\le\cdots\le m_n\le M$ after excluding ties. Diagonal terms suffice for $D\ge3Z+4$, so $B_0=r-K>0$ in what follows. As in \hyperref[sec:First42]{\S\ref*{sec:First42}}, for $u\ge0$ set
\[ B=r-1+ut,\quad \sigma=\frac t{4(1+u)},\quad A=\sum_{i\in C}\Phi_i+\frac{\|\sum_Cg_i\|^2}{B-|C|}.
\] Then $Q\ge tq-\sigma+A+\sum_{i=1}^n\Phi_i$. Indeed each tie has $\Phi_i\ge q$ and $\|g_i\|^2\le1/4$, so the same allowance for the rank term suffices. Each point outside $C$ has $\Phi_i\ge q+\lambda_i/2$.

For $x=m_i>0$, $d=1/x-1/B$ and any $p\ge1/B$, the sharing bound is
\[ \Phi_i+pA\ge\frac p{p+d}+\frac d{p+d}\lambda_i.
\] Indeed for the missed set of size $x$, of mean vector $v$ and sum of squared deviations $U$, we have $A-\sum_C\lambda_j\ge U+\|v\|^2/d$. Averaging missing constraints gives
\[ 1-\lambda_i-\sum_C\lambda_j/x \le\|g_i+v\|^2+U/x \le(1+d/p)\bigl(\|g_i\|^2+p(A-\sum_C\lambda_j)\bigr),
\] since $p+d\ge1/x$. The claimed bound follows.

For every point of $Y\setminus C$, including ties with zero misses, write $e'_i=\min(e_i,(B_0-m_i)_+)$ and $\Phi'_i=\Phi_i-\beta e'_i/2$. Then
\begin{equation}\label{First36:corrected} \Phi'_i\ge q,\qquad \Phi'_i+pA\ge H-\bigl(H-\tfrac12\bigr)_+\,\beta(B_0-x)_+,\quad H=\frac{p}{p+1/x-1/B}\quad(x>0).
\end{equation} For ties one may still use $tq-\sigma$ after this subtraction.

Use all the prefix bounds of \hyperref[sec:First42]{\S\ref*{sec:First42}.2}, with the actual $a$ in place of $a_*$ and without minimizing over $a$ in the last bound. Write $s=\sum m_i$, $R_0=Z(r-1)-\binom K2$, and $P=M\max(1,a/(2Z+1))$. In that section the weights $(B_0-m_i-e_i)_+$ are unchanged if $e_i$ is replaced by $e'_i$. Consequently
\[ \sum_{Y\setminus C}e'_i\ge X(s):=\max\left(0,\max_{1\le j\le K} \left\lceil KB_0-s-\frac{B_0(s-R_0)}j-\frac{(j+1)P}2 \right\rceil\right).
\] Thus the minimum tests of Subsection~4 there apply to $\Phi'_i$ with an extra $\beta X(s)/2$ in the lower bound. For the uniform share, interpolation when $d\ge1/n$ still uses $p=d$ and $H=1/2$.

In detail, let $W_i$ denote the prefix lower bounds and $F_i$ the same minimizing recurrence. Instead of evaluating only $F_n(M,0)$, test
\[ F_n(M,s)+\beta X(s)/2
\] for every $s$ from $W_n$ to $nM$. One may stop at the first $s\ge W_n$ with $X(s)=0$, since the recurrence bounds sequences of sum at least $s$. In particular a sequence of larger sum is covered in that test. Shortcuts may drop the correction. For $D=Z=4$ and $t\in\{1,2\}$, require $m_{D-t}\ge3$ in the recurrence. The excluded sequences are checked in Subsection~4 below.

\subsection{The ordinary covariance tests}

Use \hyperref[sec:First42]{\S\ref*{sec:First42}.3} for $D=1+t$, $t=0,1$, incorporating the extra costs as in \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}}. For the concavity bound on the sum of $n_i/(B+n_i)$ keep the leading term separate, taking
\[ J=\frac{n_1}{B+n_1}+\frac{Zp_Z}{ZB+p_Z}.
\] Use the stated table apart from $D=1$ and $(r,Z)=(36,4),(41,5)$, where we take $.760$ and $.745$. Use \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}} for the indicated improvement.

\subsection{Retaining the variance of one point}

It remains to check $D=Z=4$, $t\in\{1,2\}$ and $m=m_{D-t}\le2$. The prefix bound at $D-t$ shows that $m\ge1$ and that $m=2$ if $t=2$. Put $u=4$, and regard $C$ as augmented to $B$ points of vector sum zero, as in \hyperref[sec:First42]{\S\ref*{sec:First42}}. Use zero extra costs on the additional points. Index the point with $m$ misses by $0$ and its $Z$ successors by $1,\dots,Z$. Write $W_i$ here for their missed sets and $n_i=B-|W_i|$ for their contact counts. These counts are nonincreasing and
\[ n_0=B-m,\quad n_i\ge l=D+ut,\quad \sum_{j=1}^i n_j\le p_i=(D-t)m+iut+\binom{i+D}2-\binom t2 .
\] Indeed the sum of the first $D-t$ miss counts is at most $(D-t)m$. Write $v_0=\min(n_0,p_1)$.

As in the covariance calculation, let $h_i$ be the centred averaged indicator of $W_i$, $x_i$ the norm of its mean vector, and $U_i$ the sum of squared deviations plus the extra costs on $W_i$. Then
\[ 1-\Phi_i\le 2x_i-x_i^2+U_i/|W_i|,\quad U_i\le A-x_i^2/\|h_i\|^2 .
\] Use weight $w=m/2$ on point zero and weight one on its successors. The unused fraction of the point and all omitted points outside $C$ contribute at least $q$ per unit, less the tie allowance $\sigma$. Put
\[ X=w x_0+\sum_{i=1}^Z x_i,\quad T_0=\sum_{i=1}^Z\frac1{|W_i|}, \quad T_*=\frac Z{B-v_0},\quad J=w+\frac{Zp_Z}{ZB+p_Z}, \quad\rho=\frac{w}{m(1-T_*)}.
\] In every check $T_0\le T_*<1$ and $0<\rho<1$. Applying the second bound on $U_i$ only to $i\ge1$ gives
\[ \begin{split} Z+w+(D-w)q-\sigma-Q &\le 2X-(1-T_0)A+\tfrac wm U_0 -w x_0^2-\sum_{i=1}^Z(1+B/n_i)x_i^2\\ &\le 2X-(1-T_0)(A-\rho U_0)-X^2/J . \end{split}
\] The last line uses Cauchy--Schwarz and concavity on the tail.

Let $\Pi$ denote orthogonal projection onto the sum-zero vectors supported on $W_0$. Apply Cauchy--Schwarz in the indicator argument of \hyperref[sec:First100]{\S\ref*{sec:First100}} using the positive definite matrix $I-\rho\Pi$ on the clique vectors. Their squared norm in this metric is at most $A-\rho U_0$, since the costs left after subtraction are nonnegative. On the indicators the inverse is $I+\rho\Pi/(1-\rho)$. We have $\Pi h_0=0$ and $\|\Pi h_i\|^2\le m/(4|W_i|^2)$ since the variance of a zero-one variable is at most $1/4$. Thus, writing $w_0=w$ and $w_i=1$ for $i>0$,
\[ X^2\le(A-\rho U_0)R,\quad R=\sum_{i,j=0}^Z w_iw_j|\langle h_i,h_j\rangle| +\mathbf1_{m>1}\frac{\rho}{1-\rho}\,\frac m4 T_*^2.
\] For $m=1$ the projection vanishes. Maximizing over $X$ reduces the claim to
\[ (1-L/J)R+L T_0<L,\qquad L=w+(D-w)q-\sigma-.85.
\] Use the same maximizing recurrence as in \hyperref[sec:First42]{\S\ref*{sec:First42}}, with contact bounds $p_i,l$ above. Multiply the leading squared norm by $w^2$ and the cross bound with that indicator by $w$. Include the extra constant of $R$ and omit the leading term from $T_0$. This verifies the remaining cases.

\subsection{Verification}

 For Subsection~2 we check $13\,349$ tuples $(r,Z,D,t,a)$ by the same integer method as \hyperref[sec:First42]{\S\ref*{sec:First42}}. The correction in \eqref{First36:corrected} is rounded upward before subtraction and $X$ uses exact integer ceilings. A forbidden entry can use the same sentinel as an empty range. Among $30\,290$ minimum tests, $27\,323$ use the full recurrence. For Subsections~3 and 4 we check in rational arithmetic $709$ cases for each ordinary covariance test and $18$ cases for Subsection~4. Together with \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}} this proves the theorem. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Counting contacts with a degree correction}\label{sec:Palette29}
We use the minimizing graph $G$ of \hyperref[sec:First100]{\S\ref*{sec:First100}} at $29\le r\le41$, with minimum degree $r+Z-1$ and $Z=4$. By \hyperref[sec:Private2]{\S\ref*{sec:Private2}} each $r$-set misses at least $H$ pairs, with $H$ as in the table. Write $B=r-1$ and $e_i=\deg_G(i)-(r+3)$.

\begin{thm} Suppose a clique $C$ of order $B$ contains a minimum-degree point. For $\gamma=3.35$ or $2.50$, set $\beta=\gamma/r^2$. Some minimum centre in $C$ admits a packet step on its closed neighbourhood with fixed clique $C$ and
\[ q_{\rm raw}+\beta\sum_{i\in C:e_i>0}(1-p_i)\ge4+G_0, \qquad q_{\rm raw}\le4+G_0,\quad \beta|\{i\in C:e_i>0\}|\le.112 .
\] The two gain columns give $1000G_0$ at the indicated $\gamma$.
\[
\begin{array}{c|r|rr@{\qquad}c|r|rr} r&H&3.35&2.50&r&H&3.35&2.50\\\hline 29&14&750&740&36&14&815&800\\ 30&14&765&750&37&13&825&815\\ 31&15&770&755&38&12&830&825\\ 32&16&785&775&39&12&835&830\\ 33&16&800&785&40&12&840&830\\ 34&16&805&790&41&13&845&835\\ 35&15&810&800&&&&
\end{array}
\]
\end{thm}

Use raw units for the packet mass $q_{\rm raw}$ and endpoint loads $p_i\le1$. Since $e_i$ is an integer, the actual energy drop includes at least $2\sum_{i\in C:e_i>0}(1-p_i)/r^2$ from these degrees. The clique support has deficit one. In particular $3j_{\rm raw}\ge4q_{\rm raw}-5$ for the flexible mass meeting $C$.

\subsection{Retaining the extra cost on the clique}

Let $s$ be the number of minimum points in $C$. At each such centre use the fixed coordinate vector $\mathbf1_C$ of \hyperref[sec:First33]{\S\ref*{sec:First33}.1}. Use costs $\lambda_i=\beta$ on the $B-s$ nonminimum points of $C$ and zero elsewhere, as allowed by the construction in \hyperref[sec:First36]{\S\ref*{sec:First36}}. Suppose all these steps fail the desired gain. Then for each centre the dual cost $Q$ is at most $4+G_0$. As usual the clique vectors have sum zero.

For the five exterior neighbours of the centre, let $n_1\ge\cdots\ge n_5$ be their numbers of contacts in $C$ and $m_i=B-n_i$ their respective misses. By the $r$-set bound, $m_i\ge H$. Write
\[ T_0=\sum_i1/m_i,\qquad J=\sum_i n_i/(B+n_i),\qquad A_0=\sum_C\|g_j\|^2,\qquad E_C=\beta(B-s).
\] We use the covariance calculation of \hyperref[sec:First100]{\S\ref*{sec:First100}.3}. The norms $x_i$ of means on missed sets are at most one since $x_i^2\le A_0/m_i\le4.85/H$. Include extra costs on missed sets in the variance terms as in \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}}. Writing $X=\sum_i x_i$ gives
\[ 5-Q\le 2X-(1-T_0)(A_0+E_C)-X^2/J .
\] Here $T_0\le5/H<1$. The estimate using the centred averaged indicators $h_i$ of the missed sets still gives $X^2\le A_0\sum_{i,j}|\langle h_i,h_j\rangle|$ with no extra costs. Put $d_i=n_i/(Bm_i)$. The indicators have squared norms $d_i$. For $i<j$, their inner product is at most $d_j$, and is at least $(m_j-n_i+1)_+/(m_i m_j)-1/B$, since neither set contains the centre. Thus with
\[ R=\sum_i d_i+2\sum_{i<j}\max\left\{d_j,\ \frac1B-\frac{(m_j-n_i+1)_+}{m_i m_j}\right\}
\] we have $X^2\le A_0 R$. Maximizing the quadratic in $X$ gives the necessary condition
\begin{equation}\label{Palette29:cost} 1-\frac{R}{1-T_0+R/J} +(1-T_0)\beta(B-s)\le G_0 .
\end{equation} In particular a smaller number of minimum points requires a stronger pattern of contacts.

\subsection{Restrictions at all $s$ centres}

For each $1\le s\le B$, start with all nonincreasing positive integer lists $(n_1,\ldots,n_5)$ satisfying \eqref{Palette29:cost} and
\[ n_1\le B-H,\qquad \sum_{j=1}^i n_j\le B+\binom i2\quad(1\le i\le5).
\] The second condition follows by applying the missing-pair bound $(r-1)(|U|-r)$ to $C$ and the first $i$ neighbours.

For any exterior point $x$, put $p_C(x)=|N(x)\cap C|$. The sets of other colours absent from $x$ into $C$ have size at least $p_C(x)$, and two such sets meet in at most one colour, as in \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}.2}. Therefore on every $j$ distinct exterior points,
\[ \sum p_C(x)\le B+\binom j2 .
\] If any lists remain, let $P$ be the minimum of their sums. For $j=1,\ldots,5$ let $M$ be the largest first entry of a remaining list, updating $M$ after each test. Whenever $jM<s$, the first $j$ exterior points of any centre together see fewer than $s$ points of $C$. Another minimum centre avoids them, and its own five exterior neighbours are disjoint from these $j$ points. Thus discard lists violating
\[ n_1+\dots+n_j+P\le B+\binom{5+j}2 .
\] The original value of $P$ remains a lower bound throughout.

If there are still lists, apply the packing test of \hyperref[sec:Centres2]{\S\ref*{sec:Centres2}} for $1\le k\le B$ with $k^2>B$. Let $h$ be the minimum number of entries at least $k$ among the surviving lists. Then at least $sh$ incidences involve exterior points with at least $k$ contacts in $C$. If $v$ is their number and $L$ their total contacts, that test gives
\[ v\le\frac{B(k-1)}{k^2-B},\qquad L\ge\max(kv,sh),\qquad \tau(L,B)\le\binom v2 ,
\] where $\tau(L,B)$ is the sum of $\binom{x}2$ for $B$ balanced parts of sum $L$. For every remaining case some $k$ gives incompatible conditions.

\subsection{Verification}

 Generate the lists once for each row and cost, first retaining those satisfying \eqref{Palette29:cost} with $s=B$. It then tests the actual $s$, applies the disjointness tests, and enumerates $v,L$ for each $k$ as needed. All calculations are rational. The contradiction proves the lower bound before thinning, and thinning gives the claimed range of packet masses. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The induction for 24 to 32 colours}\label{sec:Extension32}
Use the notation of \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}} and \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}}. The purpose of this extension is to change how we pay for replacements. A bound on the amount of excess length that actually needs payment lets us combine two inequalities that were used separately in the preceding induction. 

\subsection{Weighted statement}

Use both tests of \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}}. Require all lengths to be positive integers. This holds initially and is preserved by addition and restriction. As usual, $D=r(\sum w_i-b)$, $\delta=1/r$, $\sigma=1-\delta$. Use coefficients $p,w_0,n,g,t,y,m_0,j,K$ of the polynomial
\[ \Phi(A,T)=pA+w_0 A^2+n A^3+ (g+tA+yA^2)T+(m_0+jA)T^2+KT^3 .
\] In the order displayed, the rows of coefficients times $10^5$ are {\small
\[
\begin{array}{c|rrrrrrrrr} 24\text{--}25&144300&7656&49865&216206&45580&172767&88339&168744&11037\\ 26\text{--}28&144300&4857&49280&214923&24046&193095&91221&204077&6445\\ 29\text{--}32&144800&5377&43509&213168&13660&209433&91007&195095&7527
\end{array}
\]}
\begin{thm} For $24\le r\le32$ and $b\le15$, suppose $D\le2.07$, $A\le A_*$ and $A+\kappa T\le U$, where
\[
\begin{array}{c|rrr} r&A_*&\kappa&U\\\hline 24\text{--}25&.830&1.51&.957\\ 26\text{--}28&.850&1.51&.984\\ 29\text{--}32&.866&1.54&.984
\end{array}
\] Then $D\le\Phi(A,T)<2.07$.
\end{thm}

The strict upper bound follows by subdividing the range of $A$ in thousandths and using the corresponding upper bounds for both variables. We also have $\Phi(0,T)\ge(2+T)T/\sigma$, by checking the quadratic after removing a factor of $T$. Take a failure of least cap. As in \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}}, $b\ge2$ and the minimum closed neighbourhood $Y$ has mass $1+z$ with $z>0$. We have
\[ z\le\min\left\{\frac{A+2.07\delta}{b+2.07\delta}, \delta(b-1+2.07\delta+2T+T^2/b)\right\}.
\] In particular $z<.19$ as checked in Subsection~4. Write $H_i=(B_{\rm g}w)_i-1-z\ge0$.

\subsection{Neighbourhood unions}

For every independent set $I$ of size $s\ge1$ we have
\begin{equation}\label{Extension32:bonus} w(N[I])> s(1+\epsilon), \qquad\epsilon=\frac{1.44z}{r+1.44}.
\end{equation} To see this, put $X=w|_{N[I]}$, extended by zero, and $W=\sum X_i$. For $s<b$ delete $N[I]$, lowering the cap by $s$. This gives
\begin{align*} A-A'&=s+2zW+2\sum X_iH_i-X^\top B_{\rm g}X\\ &\ge s-W+zW+\sum X_i H_i,
\end{align*} since $X^\top B_{\rm g}X\le X^\top B_{\rm g}w$. If $W\le s(1+\epsilon)$, the decrease in $A$ is at least $s(z-\epsilon)$, so the decrease in $\Phi$ is at least $1.44s(z-\epsilon)=rs\epsilon\ge D-D'$. This contradicts minimality, scaling down if necessary as in \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}}. For $s=b$, the neighbourhood is everything, and $A\ge bz-(1-z)\delta D$ together with $D>1.44 A$ gives the result.

\subsection{Local bounds and thinning}

Use the program and ordered packets of \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}} with
\begin{align*} \gamma&=(2+T)/\sigma+\max(.24A,.8A-.15)+1.47 A^2 -\min(.12,2.84\delta)T(1-3A)_+,\\ \lambda_i^*&=\delta(\gamma(\ell_i-1)+2.74 H_i).
\end{align*} Here and below $x_+=\max(x,0)$. Use $\Delta,W_H,R$ of \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}}. Suppose first that the unthinned step has $R>0$. For $a=w(Y\setminus C)/z$ we have $0\le a\le4$ and the local calculations give $R\le\delta z L(z)$, where
\[ L(Z)=C_0 r Z^2+1.1Z+.019+M_0(1.045+T/2)T,\quad M_*=\max(.72,1.16-1.9A).
\] Use one applicable row of the table.
\[
\begin{array}{c|rrrr} a & \eta_0&C_0&M_0&\omega\\\hline {[0,1.08]}&2.053&.328&M_*&1.265\\ {[1.08,1.28]}&2.175&.250&M_*&1.12\\ {[1.28,1.45]}&2.267&.191&.8&1.02\\ {[1.45,1.65]}&2.364&.126&.8&.87\\ {[1.65,4]}&2.667&0&.6&2
\end{array}
\] For an initial $R=0$ take the last row regardless of $a$. Choose a bound $Z\ge z$ as in Subsection~4 and write $L=L(Z)$. Thin to mass $z(1-\delta L)$ if the returned mass exceeds this. After thinning (or leaving the step unchanged) the mass $q$ and the recalculated discarded quantities satisfy
\begin{equation}\label{Extension32:loss} q\le z(1-\delta L),\qquad z(1-\delta L)\le q+\delta\gamma\Delta+2.74\delta W_H .
\end{equation}

Let $\eta\ge\eta_0-\omega\delta L$ be the upper estimate of Subsection~4. The packet calculation of \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}} gives
\begin{equation}\label{Extension32:save} A-A'\ge(2-\eta q)q+2W_H .
\end{equation} Indeed in the first four rows the derivative in $z$ of the minimized saving in Subsections~2--3 of \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}}, including $z^2$, is at least $2z-2a_+^*q/3$, with $a_+^*$ the right endpoint of the row. In the last row we simply use the unconditional saving $q^2/3$ in addition to $z^2$. Thus in all rows we gain at least $\omega q(z-q)\ge\omega\delta L q^2$ in comparison with substitution of $z=q$. This proves \eqref{Extension32:save}.

\subsection{Combined payment}

We give the numerical test. In a box $[x,X]\times[l,v]$ for $(A,T)$, take $Z$ by maximizing the bound of Subsection~1 over $2\le b\le15$ at the upper endpoints. With $L_-$ the value of $L$ at $(X,l)$ use
\[ \eta=\eta_0-\omega\delta L_-,\qquad Q=Z(1-\delta L_-).
\] Decrease $Q$ six times to $\min(Q,X/(2-\eta Q))$ using \eqref{Extension32:save}. This leaves $q\le Q$. Throughout we check $2-\eta Q\ge\kappa$, so $A'+\kappa T'\le A+\kappa T$.

Write $h=2-\eta q$, $a'=A-hq\ge A'+2W_H$, $F=L/(1-\delta L)$, and
\[ B_*=\min(v,rZ/\gamma(x,l)),\qquad B_0=(l-rZ/\gamma(x,l))_+ .
\] It suffices to pay for $\Delta_*=\min(\Delta,rZ/\gamma(A,T))$ in \eqref{Extension32:loss}. The inequality still holds with that replacement. Since $\gamma$ increases in both variables, $\Delta_*\le B_*$ and $T-\Delta_*\ge B_0$. Set
\begin{align*} S&=p+w_0(A+a')+n(A^2+Aa'+a'^2)+T(t+y(A+a'))+jT^2,\\ H&=hS-g-ta'-ya'^2-(m_0+ja')(2T+q)-K(3T^2+3Tq+q^2),\\ W&=g+ta'+ya'^2+(m_0+ja')(T+2q+B_0)\\ &\hspace{60pt}+K(T^2+3Tq+3q^2+B_0(T+3q+B_0)).
\end{align*} Then $qH=\Phi(A,T)-\Phi(a',T+q)$. Also $W$ bounds below the average slope at $a'$ between $T+q-\Delta_*$ and $T+q$, by expanding the difference and using $T-\Delta_*\ge B_0$. Thus
\[ \Phi(A,T)-\Phi(A',T+q-\Delta) \ge qH+W\Delta_*+2pW_H .
\] Our numerical checks are
\begin{align*} 2p(1-\delta L)&\ge2.74,\qquad H\ge F,\\ q(H-F)+B_*\left(W-\frac{\gamma(A,T)}{1-\delta L}\right)&\ge0 .
\end{align*} By linearity we may replace $B_*$ in the last line by $\Delta_*$. Consequently the potential decreases by at least $r(z-q)=D-D'$ by \eqref{Extension32:loss}. Induction gives the desired contradiction.

\paragraph{Exact verification.} Start with $0\le A\le A_*$, $0\le T\le.68$ and subdivide the longer side by bisection, ignoring boxes whose lower corner violates $A+\kappa T\le U$. Compute $Z,\eta,Q,B_*$ upwards and $L_-,B_0$ downwards on a grid of $10^{-8}$. The maximum for $Z$ can stop early once its decreasing first bound cannot improve the maximum. Use the increasing upper bound $\gamma(X,v)$ for the numerator in the correction $\gamma(A,T)\delta F$ to $\gamma(A,T)$. When the box straddles $A=1/3$ replace $(1-3A)_+$ in the subtracted term of the uncorrected $\gamma$ by $1-3A$. Then these right sides are separately convex, as are $L,F$. At the corners round $L,\gamma$ upwards. For fixed $q$, the coefficients of $A^2,T^2$ in $H$ and $W$ are respectively $3hn-y,hj-3K$ and $y,K$, all at most eight. Thus it suffices to deduct $2((X-x)^2+(v-l)^2)$ from each of $H,W$ at the four corners and check the inequalities there.

After clearing denominators, take Bernstein coefficients of degree six in $q/Q$, using the same formula as in \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}}. In the integer comparison $R=(10^8)^3$ and $P=10^5$. The arrays for $H-F$ and $W-\gamma/(1-\delta L)$ after the stated changes are scaled respectively by $PR^3(10^8)(r-L)$ and $PR^2(10^8)^2(r-L)$. The factor $60$ clears the binomial denominators. The terminal box counts in row order are
\[
\begin{array}{r|rrrrr} 24&298&245&380&472&154\\ 25&179&166&141&135&87\\ 26&311&269&404&377&143\\ 27&203&187&149&146&88\\ 28&160&150&115&107&68\\ 29&510&486&155&147&77\\ 30&389&387&121&117&67\\ 31&323&324&104&103&61\\ 32&261&271&91&91&56
\end{array}
\]

\subsection{The first replacement}

Take the minimizing graph as in \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}} with $ar+1$ points, independence cap $a<r/2$ and minimum degree $r+Z-1$. Here $Z+3\le a$ and $aZ<r$. Start with weights $1/r$, lengths one and energy at most $A_0=1-\delta+\delta^2$. After the first step the cap is $a-1\le15$.

For $Z=1,2$ use the construction of Subsections~1--4 of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}}. The lower bounds of $3,4$ on the numbers of missing pairs in an $r$-set follow from \hyperref[sec:Half13]{\S\ref*{sec:Half13}} and \hyperref[sec:Private2]{\S\ref*{sec:Private2}}, extending the latter's check at $Z=2$ to $30\le r\le32$. Extend the enumeration as follows. In the clique branch at $Z=1$ and least miss count $3,4,5$, substitute the improved bounds of \hyperref[sec:Disjoint19]{\S\ref*{sec:Disjoint19}}. These arguments can change the minimum centre. Only the calculations giving the individual bounds on $A',T',D'$ in these arguments are needed here.

By \hyperref[sec:Rows19]{\S\ref*{sec:Rows19}}, the only other parameters are $Z=3$ at $26\le r\le32$ (with $a=7$ for $26\le r\le28$), and $Z=4$ at $r=30$. At $Z=4$ each $r$-set misses at least 18 pairs by \hyperref[sec:Private2]{\S\ref*{sec:Private2}}. If some minimum closed neighbourhood has an $r$-set missing at most eight pairs, use \hyperref[sec:Leaf24]{\S\ref*{sec:Leaf24}}. This gives either the $Z=3$ profiles of \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}} or all crossing packets of vertex mass $Z+.85$ (case III below).

Otherwise use the minimum centre prescribed in \hyperref[sec:Pack19]{\S\ref*{sec:Pack19}}, which is also a valid choice for the larger-deficit estimates. Let $q$ denote packet mass after division by $r$ and write $rq=Z+G-h$. Use these cases.
\begin{enumerate}
\item[I.] If the chosen neighbourhood contains a clique of size $r-1$, use the crossing construction of \hyperref[sec:Pack19]{\S\ref*{sec:Pack19}}. At $Z=3$ the respective values of $1000G$ for $r=26,\ldots,32$ are $820,825,835,835,835,835,835$. At $Z=4$ take $G=.820$. In vertex units put
\[ U_1=\sum_i(1-p_i)e_i,\qquad W=\sum_{ij\ {\rm missing}}(1-p_i)(1-p_j),
\] where $p_i$ is endpoint load, $e_i$ is excess over minimum degree and pairs are unordered within the neighbourhood. Then $0\le h\le 3.35(U_1+W)/r^2$, and $h\le .240$ for $r\le28$, $h\le .150$ otherwise. Set $s=3.35$.
\item[II.] In the remaining case use \hyperref[sec:Gain26]{\S\ref*{sec:Gain26}} with \hyperref[sec:First24]{\S\ref*{sec:First24}} up to $r=28$, and \hyperref[sec:First29]{\S\ref*{sec:First29}} thereafter. Set $G=.85$. We have $h\le s U_1/r^2$ with $s=3.35$ and $0\le h\le.83$ up to $r=28$, $s=2.50$ and $0\le h\le.75$ thereafter, with $h=0$ at $Z=4$. Here one may thin until packet mass plus the unused endpoint prices in vertex units equals $Z+G$, since at zero mass their sum is smaller than this target.
\item[III.] In the exceptional case of \hyperref[sec:Leaf24]{\S\ref*{sec:Leaf24}}, take $G=.85,h=0,s=2.50$.
\end{enumerate}

\subsection{Checking the initial bounds} For these cases we obtain
\[ D'=1+G-h,\quad T'=q,\quad A'\le A_0-2q+\eta q^2-(Z/r)^2-2h/s,
\] with $\eta=3$ in I and III and $11/3$ in II. Indeed in I and III the saving $j^2$ in \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}.2} equals $q^2$ and no internal packets use the nonedge term $2W/r^2$. In II apply the unconditional saving of $q^2/3$.

Finally compare all these bounds against Subsection~1, subdividing $h$ in steps of $.002$, using lower endpoints in subtracted terms and upper endpoints in added terms for the energy bound. Negative energy bounds can be discarded. We get $A'\le A_*$ and $A'+\kappa T'\le U$. The numbers checked and the floors of $10^6$ times the lower bounds on $\min(D',2.07)-\Phi(A',T')$ are
\[
\begin{array}{c|rrrrrrrrr} r&24&25&26&27&28&29&30&31&32\\\hline N&664&730&1480&1559&1644&1649&1823&1850&1962\\ &14919&7737&16018&15652&8384&27057&13396&15382&9998
\end{array}
\] This contradicts Subsection~1 after scaling down to $D'=2.07$ if necessary, conditional on the local bounds of Subsection~3. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The contribution of unused pairs}\label{sec:Credit32}
The two modifications below apply to the weighted argument in \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}. We give the details for $24\le r\le32$, then specify in the sections for $19\le r\le23$ how to use the same argument there. 

\subsection{A price that depends on the fixed point}

Write $M$ for the matrix of missing pairs inside the minimum neighbourhood $Y$, and $p_i$ for packet loads. For the fixed point variable $t$ in \hyperref[sec:SDP]{\S\ref*{sec:SDP}.3} define
\[ F_i^\circ=\left(\sum_{j\in Y}M_{ij}w_jt_j-z\right)_+, \qquad W_f=\sum_{Y}(w_i-p_i)F_i^\circ .
\] Use prices
\[ \lambda_i^*=\delta(\gamma'(\ell_i-1)+h_*H_i+2.74F_i^\circ)
\] where $\gamma'\ge\gamma$ and $h_*\ge2.74$ are specified below. Use the corresponding prices in the definition of the shortfall $R$ and use the following version of the thinning inequality of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}.
\begin{equation}\label{Credit32:short} q\le z(1-\delta L)\le q+\delta(\gamma'\Delta+h_*W_H+2.74W_f).
\end{equation} Here $L=L(Z)$ is chosen as in \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} and $q$ denotes the final mass after thinning. Before thinning use the right hand inequality only. We justify the stronger prices without requiring any change to the underlying graph tests.

In the fixed point proof the prices are now nonnegative continuous functions on the cube. For a fixed positive regularization parameter the minimizing Gram matrix still varies continuously. Indeed, feasibility is closed, and any feasible matrix at the limit plus $\epsilon I$ is feasible for nearby parameters for each $\epsilon>0$. Use the same uniform boundedness and uniqueness as in the original argument. The comparison to the unregularized optimum and the passage to the limit are unchanged. In particular $C=\{i:t_i>0\}$ is a clique and $F_i^\circ=0$ on $C$.

Put $L_1=Y\setminus C$ and use $f_x$ for the mass in $C$ missed by $x\in L_1$. After thinning, the missed mass remaining unused in $C$ is at least $(f_x-q)_+\ge F_x^\circ$, since at most one endpoint of any packet lies in $C$. Therefore
\[ (w-p)^\top M(w-p)\ \ge\ (w-p)_{L_1}^\top M_{L_1,L_1}(w-p)_{L_1}+2W_f.
\] Only the first term was used in \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}.2}. This proves that one can add $2W_f$ to the energy saving in \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}. It is paid for by $2p(1-\delta L)\ge2.74$ with $p$ the linear coefficient of $\Phi$.

\subsection{Increasing the length price}

For $24\le r\le32$ take $\gamma'=\gamma+.10$ when $b=5$ and $z\ge.135$. Use $\gamma'=\gamma$ otherwise. In the increased range $A\ge5\cdot.135-2.07/24>.58$. Check precisely that range using $b=5$ in the upper bound $Z$, ignoring boxes with $Z<.135$. The next calculation specifies every change to the Bernstein check in \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}.4}.

Suppose $z\ge z_m=.135$. In addition to $\eta$ of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}, put
\[ Z_0=z_m(1-\delta L_{\max}),\qquad Q_0=Z(1-\delta L_-),\qquad L_{\max}=L(x,v).
\] We can use $Z_0$ rounded down and $Q_0$ rounded up. We have the strengthened energy inequality
\[ a'=A-(2-\eta q)q\ \ge\ A'+2W_H+2W_f+S(q),\qquad S(q)=\min(1,\omega)z_m(Z_0-q)_+.
\] Indeed the derivative estimate in \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} gives the extra saving $(z-q)^2+\omega q(z-q)$ over the result at $z=q$. The part used to change $\eta_0$ to $\eta$ is at most $\omega\delta L q^2$. The remaining part is at least $\min(1,\omega)z(z(1-\delta L)-q)$, proving the claim.

In the payment argument use $\gamma'$ in place of $\gamma$, including in $B_*,B_0$. Truncate the chargeable amount to
\[ \Delta_*=\min(\Delta,r(z(1-\delta L)-q)/\gamma').
\] Equation \eqref{Credit32:short} survives and
\[ 0\le\Delta_*\le D_q=\min\{B_*,r(Q_0-q)/\gamma'(x,l)\}.
\] Thus, in addition to $H\ge F$, it suffices to check
\[ q(H-F)+pS(q)+D_q\left(W-\frac{\gamma'}{1-\delta L}\right)\ge0 .
\] Here $pS(q)$ comes from the linear term in the energy variable. By linearity the same bound then holds with $\Delta_*$. The same proof works for an actual price between the original one and the tested $\gamma'$ by using the larger price throughout the payment proof.

In the integer verification use $Q_0$ before decreasing $Q$. Use the corner bounds of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} at fixed $q$, including the same corrections. Both $D_q$ and $S(q)$ are common to the corners. It suffices at each corner to verify any of four polynomials, replacing $D_q$ by either of its upper bounds and $S(q)$ by zero or $\min(1,\omega)z_m(Z_0-q)$. Indeed if the factor of $D_q$ is nonnegative the inequality follows at once, and otherwise both choices give lower bounds. The actual corner estimates with the common $D_q,S(q)$ therefore suffice for interpolation. The four polynomials have degree at most six. To allow different choices on different parts of the interval, bisect up to five times by the Bernstein midpoint rule. Specifically take adjacent averages repeatedly in the list of coefficients. The first and last entries at each stage, including the initial list, give the coefficients on the two halves, reversing order on the right. This follows by expanding in the Bernstein basis on each half. Clear powers of two and the positive denominator in the second choice of $D_q$. The numbers of terminal boxes in the order of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} are
\[
\begin{array}{r|rrrrr} 24&62&33&26&21&59\\ 25&34&23&20&16&19\\ 26&136&47&45&38&64\\ 27&44&31&28&23&27\\ 28&28&22&20&18&17\\ 29&87&37&31&24&16\\ 30&29&21&19&15&12\\ 31&15&13&10&10&8\\ 32&10&8&8&8&6
\end{array}
\]

\subsection{A higher rate for excess degree}

For $b=5,z\ge.135$ we also use a higher $h_*$. In the other cases take $h_*=2.74$. Here $A\ge.58$, so $T\le(.984-.58)/1.51<.268$. As $Z<.19$,
\[ L\le.328\cdot32\cdot.19^2+1.1\cdot.19+.019+ .8(1.045+.268/2)\cdot.268<.94, \qquad \eta\ge1.97.
\] Write $\mathcal H=\sum_iw_iH_i$ and for $0\le u\le z$ define
\[ x_1=(A-2u+1.97u^2)_+,\quad x_2=(x_1-2\mathcal H)_+,
\]
\[ p_3(u)=p+w_0(x_1+x_2)+n(x_1^2+x_1x_2+x_2^2) +u(t+y(x_1+x_2))+ju^2 .
\] Use
\[ h_*=\max\{2.74,\,2(1-.94\delta)\min_{0\le u\le z}p_3(u)\}.
\] In the potential drop from $a'$ to $A'$ at length $T+q-\Delta\ge q$, reserve the last interval $[a'-2W_H,a']$ for $W_H$. At $u=q$ its endpoints are at least $x_2,x_1$ respectively. Expand the polynomial to see its average slope is at least $p_3(q)$. The rest has slope at least $p$, sufficient for $2W_f+S(q)$. This proves payment for all terms in \eqref{Credit32:short}.

\subsection{Use in local tests}

The old calculations still apply with the old auxiliary prices. In particular the amount $E$ defining $p$ in \hyperref[sec:High32]{\S\ref*{sec:High32}} uses the full prices and the variables used for subdivision are fixed. In \hyperref[sec:Low24]{\S\ref*{sec:Low24}} use the original length prices in its own $E$. An additional full price on $C$ may be included with the excess degree price, then discarded by its nonnegative rate in the estimate for $W_1$. In the continuation past price one use $r_x\le1-\lambda_x^*$. The same monotonicity holds on $L_1$.

For the increased prices, add $.10$ to $\Gamma$ on boxes wholly in the increased range. When $r$ is fixed, one can increase the lower bound for $\delta h_*$ using $A_-\ge.58$ and $\widehat H$ of \hyperref[sec:High32]{\S\ref*{sec:High32}} in place of $\mathcal H$. Divide $[0,z_+]$ into 32 equal parts and use $x_1\ge(A_--2u_++1.97u_-^2)_+$ on each, using $u_-$ also in the positive terms of $p_3$. Here $\widehat H=(g_{*,+}-(b+d_*)z_-)_+$ bounds the full $\mathcal H$.

For the price on $F_x^\circ$, let $\omega_1$ be the upper bound on the weight where $t_i<1$ in $C$, divided by $k$, as in \hyperref[sec:High32]{\S\ref*{sec:High32}}. Then $F_x^\circ\ge(f-\omega_1 k-z)_+$. In the support inequality of \hyperref[sec:High42]{\S\ref*{sec:High42}} include this price in $\lambda_x$, with the corresponding definition of $T_x$. In the length term let $\bar b_x\le1$ be the upper bound used for $b_x$. For $\lambda=\lambda^0+e_x$, $e_x\ge0$, we have
\[ \bar b_x\lambda^0-D_1\lambda-(1-D_1)(\lambda-1)_+ \le(\bar b_x-D_1)_+-\max(\bar b_x,D_1)e_x .
\] This follows by maximizing in $\lambda^0\ge0$. We may therefore subtract from the scalar upper bound
\[ k\cdot 2.74\delta_-(f_--\omega_1 k_+-z_+)_+ \max(0,\bar b_x,D_{1,-})
\] and keep the usual rate on $H_x$. All factors after $k$ are constant on the interval of $f$ and the box. This leaves the corner proof unchanged.

In the overlap estimate at $\mu=1$, take $F_+$ in place of $F_-$ in both quadratic expressions $Q$ in \hyperref[sec:High32]{\S\ref*{sec:High32}.3}, requiring $1-k_+-z_++2\epsilon\ge F_+$. Put $a_0=1-k_-+\epsilon-F_-$. Add to the scalar upper bound
\[ (F_+-F_-)\big[2Bu(\xi_0+u a_0)+Ju_2(\xi_2+u_2a_0)-k_- m_x\big]_+ .
\] Indeed one could use the true $F$ throughout $Q,M_f$. Replacing it by $F_+$ in $Q$ can decrease $BQ+JQ_2$ by at most $(F_+-F)$ times the sum of the first two terms in brackets, by differentiation. In $M_f$ this substitution increases the scalar upper bound by $k m_x(F_+-F)$. The formula also covers the option of taking zero instead of the independent-set term, when $m_x=0$. The correction is constant on the box for each interval of $f$ with its chosen $h$.

\section{Tilting the clique in the scalar comparison}\label{sec:Low24}
This section continues \hyperref[sec:Low33]{\S\ref*{sec:Low33}}, and uses its notation, including the lines of \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.5}. 

\subsection{Statement} Use the hypotheses of \hyperref[sec:Low33]{\S\ref*{sec:Low33}} with the following changes. Take integral lengths $\ell_i\ge1$, $24\le r\le32$, $2\le b\le15$, $1.4 A+2T\le D\le2.07$, $0\le A\le.875$, $A+s_T T\le.984$ where $s_T=1.51$ for $r\le28$ and $1.54$ otherwise. Use
\[ bz\le A+2.07\delta(1-z),\qquad rz\le b-1+2.07\delta+2T+T^2/2,\qquad z>0.
\] The first bound follows by retaining $(b+D\delta)z\le A+D\delta$ from the minimum degree estimate. Let $H_i$ be the excess closed degree over $1+z$ and $H_C=\sum_C w_i H_i$. Assume the union of the closed neighbourhoods at any nonadjacent pair has weight at least two. When $b=2$ this union is the whole graph, of weight $2+D\delta$. Set
\[ \eta=2.74\delta,\quad \gamma=\frac{2+T}{\sigma}+\max(.24A,.8A-.15)+1.47 A^2 -2.84\delta T(1-3A)_+,\qquad \lambda_i^*=\gamma\delta(\ell_i-1)+\eta H_i.
\] We prove $R\le zD_0$ where $W=1.045+T/2$ and
\[ D_0=C_0 z^2+\delta\big(1.1z+.019+M(A)WT\big)
\] for each applicable row.
\[
\begin{array}{c|c|rr} a& z\text{ at most}& C_0&M(A)\\\hline {}[0,1.08]&.22&.328&\max(.72,1.16-1.9A)\\ {}[1.08,1.16]&.22&.25&\max(.72,1.16-1.9A)\\ {}[1.16,1.28]&.155&.25&\max(.72,1.16-1.9A)\\ {}[1.28,1.35]&.12&.191&.8\\ {}[1.28,1.45]&.105&.191&.8\\ {}[1.45,1.65]&.065&.126&.8\\ {}[1.65,4]&.055&0&.6
\end{array}
\] Assume for contradiction $R>zD_0$. Thus $p_m=1-a/4$ in \hyperref[sec:Low33]{\S\ref*{sec:Low33}} can throughout be replaced by $1-a/4-D_0$. In particular $p\le p_m$ and $X_L\le2(p_m-p)$. If $k=0$, then by the ordinary clique test
\[ R/z\le1-e\le 1-\frac{c\gamma\sigma}{2c+T} \le \frac{2.84\delta\sigma T(1-3A)_+}{2+T}.
\] This contradicts the claim of failure since $M(A)\ge1.16(1-3A)_+$ in the first row and $(2+T)(1.16 WT+.019)\ge2.84 T$ by expanding the left side and using $.038+2.37T^2\ge.6T$. Hence $k>0$.

\subsection{A quadratic test for integral lengths} As in \hyperref[sec:Low33]{\S\ref*{sec:Low33}} put $v_i=\ell_i-1$ and for $x\in L_1$ write $\lambda=\gamma\delta v_x$. Let $E_x$ denote the sum of $w_i\gamma\delta v_i$ over points missed by $x$ in $C$, and set $e_x=E_x/z$. Use $J_i={\bf1}_{v_i>0}$ and put
\[ Y=\sum_C w_iJ_i,\qquad T_C=\sum_C w_i v_i=E/(\gamma\delta).
\] In particular $Y\le T_C$ by integrality. For a fixed $0\le\theta\le.043$ use the test weights
\[ X_i=w_i\big(1-\theta J_i+\theta Y/c\big) \quad(i\in C).
\] They retain the sum $c$ and their squared norm $\sum_C X_i^2/w_i$ is $c+\theta^2Y(1-Y/c)$. Their total excess length is $(1-\theta(1-Y/c))T_C$. Use $w_x h_x/K$ on $L_1$ and zero elsewhere, with $K=\sigma+\delta(k+T)$ as in \hyperref[sec:Low33]{\S\ref*{sec:Low33}}.

Choose $g\le\theta(1-Y/c)$ with $0\le g\le\theta$. For example use $g=\theta(1-T_C/c)_+$. The new contact mass of $x$ with $C$ is at least
\[ cu-\theta(1-u)(E-E_x)/(\gamma\delta).
\] Indeed if the positive-length excess indicators on its contacts sum to $Y'$ in weight, the decrease is $\theta(Y'-uY)$, at most $\theta(1-u)Y'$, and $Y'\le(E-E_x)/(\gamma\delta)$. Retain the other notation of \hyperref[sec:Low33]{\S\ref*{sec:Low33}}, setting
\[ n=c(u-\delta)+sz,\qquad \tau=\frac{(1-g)(2c+T)/\sigma+\theta g/\delta}{\gamma}.
\] Its equation (1) now reads
\begin{align} \sum_{L_1}w_x\phi_x&\le dc+\tau E+b(sz)^2/\sigma,\label{Low24:tilt}\\ \phi_x&=\max_{0\le h\le K}\frac{h}{\sigma K} \left(2n-h-\frac{2z}{\gamma}\left[(1-g)e+ \frac{\theta(1-u)}{\delta}(e-e_x)\right] -\frac{2c+(k+T)h/K}{\gamma}\lambda\right).\notag
\end{align} To verify the expression for $\tau$, the additional diagonal cost after division by $\sigma$ is at most $\theta^2(1-Y/c)E/(\gamma\delta)$. Combining this with the term in $2c+T$ gives the stated formula with $\theta(1-Y/c)$ for $g$. It only increases when lowering $g$ since $(2c+T)/\sigma>\theta/\delta$ in our ranges. The other terms follow from the derivation of \hyperref[sec:Low33]{\S\ref*{sec:Low33}} equation (1) since the excess length on $C$ was multiplied by a factor at most $1-g$. Setting $s=0$ yields $(1-a)c\le\tau e$. In all of this we may use different lower bounds for $\theta(1-Y/c)$ in different boxes, by first proving \eqref{Low24:tilt} at equality $g=\theta(1-Y/c)$.

\subsection{Retaining the prices of the missed points} For $f>0$ we have the inequality
\[ H_x+H_C/f\ge U_x,\qquad U_x=(cu-2z+{\bf1}_{b=2}\delta D)_+.
\] Indeed when $x$ misses $i\in C$ their closed neighbourhoods intersect in mass at least $cu$. Apply the union hypothesis, then average over the missed $i$.

On each of the lines in \hyperref[sec:Low33]{\S\ref*{sec:Low33}}, with parameters $(i,j,w_p,w_e,i_0)$, retain the following stronger upper bound, for $0\le\lambda\le1$,
\begin{equation}\label{Low24:line} a r_x-p\le a(i-j\lambda)+w_p p+w_e e+i_0 -M_1(e-e_x)-\eta\big(ajH_x+W_1 H_C/z\big).
\end{equation} Here $W_1=-w_e$, $M_1=0$ for the three elementary lines, and for the mean line with parameters $w',l,\rho,R_1$ use
\[ M_1=\max(R_1,lw'/2),\qquad W_1=w'-M_1.
\] Indeed in the centred estimate the price credits only use the missed points. Thus instead of charging $M_1 E^*$ as in \hyperref[sec:Extension42]{\S\ref*{sec:Extension42}.5}, it suffices to charge $M_1(E_x+\eta H_C)$. The same holds on the uncentred line by averaging only over the missed points. The elementary lines retain the full prices directly. The bounds at $\lambda+\eta H_x=1$ are nonnegative on $r_x$. Above one use $r_x\le1-\lambda-\eta H_x$ and $j\le1$. For $\lambda>1$ the continuation argument of \hyperref[sec:Low33]{\S\ref*{sec:Low33}} is unchanged since $s\le.231$, $n\le1.22+.231\cdot.22$, and $B\le.951$. All lines can be mixed. When performing outward bounds on the lines before mixing, use an upper bound for each $M_1$ in $M_1 e_x$, then round down the coefficient of $e_x-e$ in mixtures. One may also use $\max(0,-w_e)$ for $W_1$ since the exact rate is nonnegative.

For $w_p<0$ the coefficient $W_1$ in \eqref{Low24:line} can be increased by $-w_p/2$ when maximizing in $p$. Indeed $p-\eta H_C/(2z)$ still satisfies the ordinary lower bounds $\max(e,m_1/4+e/2)$, by using full prices. One can instead increase it by $-w_p$ if using just $p\ge e+\eta H_C/z$. In either case if $\widetilde W$ is the resulting rate, the penalty to subtract by the union inequality is at least
\[ \eta\min(aj,(f/z)\widetilde W)\,U_x.
\] At $f=0$ take zero.

\subsection{Two bounds for a range of missed tie masses} Use the simultaneous bound of \hyperref[sec:Low33]{\S\ref*{sec:Low33}.4}. For clarity write $R_0'=\max(R_1(0),l/2)$ there. For $M_1$ use $R_0'$, since the positive change is already charged using $e_+$ in the constant term. For $W_1$ take $(1-R_0'-m_{1,+}d_R)_+$ to cover the possible increase of the rate multiplying the missed excess-degree price.

A second bound comes from pairing two affine estimates. With $w'=1$ and the notation of that section assume $f>Y$ in its local notation. At $l<1$ require
\[ H f+(H+1)k\le C',\qquad H=l/(1-l).
\] Then both $\rho(y),R_1(y)$ are convex in $y$. Indeed $D(y)$ is nonincreasing and concave, whereas their numerators are nonnegative increasing affine functions. Thus each is a product of nonnegative nondecreasing convex functions. At $l=1$ take $\rho=R_1=k/(f-y+k)$, also convex. It suffices to check a line separately at the two endpoints $m_{1,-},m_{1,+}$. The charge $-lm_1/4$ is affine, $1-\lambda-\eta H_x\ge0$ when the full price is at most one, and the coefficient $\max(l/2,R_1(y))$ multiplies only a nonnegative quantity. Thus the upper bound at an interior point is at most the interpolated bound. When the full price exceeds one use the bound at one and the continuation above. The same enclosing ranges of $p,e,f$ are used in both endpoint checks. The auxiliary tangent $h$ may be different at the two endpoints because \eqref{Low24:tilt} uses the maximum over $h$.

\subsection{Scalar verification} Use equation (2) of \hyperref[sec:Low33]{\S\ref*{sec:Low33}} with $\tau$ and $\phi_x$ from \eqref{Low24:tilt}, and with the improved $p_m$. Use its notation $\mu=(\pi M(A)W+\alpha-\beta T)z/\gamma$ and $G$ for the corresponding budget. The proof by averaging is identical. The rate $\pi$ is either constant as in \hyperref[sec:Low33]{\S\ref*{sec:Low33}} or $1-\nu e$ with $\nu=.25$ or $.4$. The latter choice is made only for $a\le1$ and $A\le51/512$, with $\alpha=\beta=0$, and the extra term $\nu e\delta M(A)WT$ of $G$ is subtracted in the coefficient of $e$. The rate $\pi$ is common to all $x$ since $e$ is global. The choices of $B,\xi,s,\alpha,\beta$ and of the formula for $\pi$ depend only on the starting region, the starting price and the branch at $e_d+(1-e_d)(1-a)_+$. Splitting a branch further at $e=(1-a)_++1/32$ only refines bounds.

The starting boxes have the same $a$ cut points and indices as in \hyperref[sec:Low33]{\S\ref*{sec:Low33}}. Use the $z$ limits of Subsection~1, taking $.105$ on interval 6 and $.12$ on interval 13. The $A,T$ cuts are as in \hyperref[sec:Low33]{\S\ref*{sec:Low33}} with $448/512$ replacing $469/512$. Check each $r$ separately. In the formulas of \hyperref[sec:Low33]{\S\ref*{sec:Low33}} for $b_-,T_0$ replace $2.03$ by $2.07$, and use $b_-z_-\le A+2.07\delta_+(1-z_-)$ in refining $T$ and in lower bounds on $A$. The same inequality using the upper bound on $A$ gives $b_+\le15$ after rounding down and taking the minimum with 15. For $z_-<.01$ use 15 directly. Thus
\[ T\ge T_*=\max(T_l,.42(z_-/\delta_++1-2.07\delta_+-b_+)).
\] Use $T_*$ and $A_h$ for a lower bound on $D_0$ to refine $p_m$. If $b_+=2$ use $D\ge1.4 A_m+2T_*$ in $U_x$.

Bound $\gamma$ below as a function of $A,T$ by using $\sigma_+$ and $\delta_+$ in the first and last terms, respectively. Call this function $\Gamma(A,T)$, and use reversed endpoints for the upper bound. For $X$ use the upper bound at $T=t$ with $A=\min(A_h,(.984-s_T T)_+)$. Again the envelope for $\gamma T$ is increasing. To see this on a sloping portion with $A\ge1/3$, the cost of differentiating through $A$ is at most $(.984-A)(.8+2.94A)<1.2$. With $A<1/3$ the corresponding cost is at most $.984(.8+.98+8.52\cdot .652/24)<2$, and the derivative at fixed $A$ already exceeds two.

For $T_C$ use $T_C\le\min(t,e_+ z_+/(\delta_-\Gamma(A_m,T_l)))$. Given such a bound $u_0$, also use the tangent at $u_0$ to the quadratic $y\mapsto\delta_-y\Gamma(A_m,y)$, which at $T_C$ is at most $e_+z_+$. Denote the refined upper bound by $t_c$. Take $\theta$ to be $\delta_-$ snapped to the nearest multiple of $2^{-25}$. In \eqref{Low24:tilt} use $g=\theta(1-t_c/c_-)_+$ rounded down. The ordinary estimate on $e$ from \hyperref[sec:Low33]{\S\ref*{sec:Low33}} and its analogue with $\tau$ in place of $\tau_C$ are both used.

For each line choose a tangent $h$ just as in \hyperref[sec:Low33]{\S\ref*{sec:Low33}}. Put $w=h(B/(\sigma K))_+$. In bounding the coefficient of $e$, the change from $B\tau_C$ to $B\tau$ replaces the numerator $B(2c+T)/\sigma$ by
\[ N=B\big((1-g)(2c+T)/\sigma+\theta g/\delta\big).
\] The additional numerator before division by $\gamma$ for the cross term is now bounded above by
\[ 2a_+z_+w(1-g)+ \left(2a_+z_+w\theta(1-u_-)/\delta_- -M_1\Gamma(A_m,T_l)\right)_+ .
\] This follows by combining \eqref{Low24:line} and \eqref{Low24:tilt} and using $0\le e-e_x\le e$. The two available union penalties are handled as in Subsection~3. For the larger penalty use only $p\ge e$ in the remaining linear comparison.

We give the remaining details for the time endpoints $(T_l,A_1),(T_0,A_m),(t,A_m)$ of \hyperref[sec:Low33]{\S\ref*{sec:Low33}}, denoted generically $(v,A_*)$. On the region where $M(A)=1.16-1.9A$ one has $A\le .44/1.9<.15/.56$, so the linear term of $\Gamma$ there is $.24A$. Use the tangent to the resulting quadratic in $A$ as in \hyperref[sec:Low33]{\S\ref*{sec:Low33}}, with slope $.24+2.94A+8.52\delta_+v$ for $\Gamma$. Above the bend of $M$, or on intervals where $M$ is constant, one uses monotonicity. The denominator tangent can take the weaker slope $.24+2.94A_*+8.52\delta_+ T_l$ up to the bend in $M$. This keeps the shift in the second denominator independent of $T$, as required by the time endpoint argument of \hyperref[sec:Low33]{\S\ref*{sec:Low33}}.

For $\pi=1-\nu e$, bound $\pi$ below by $1-\nu e_+$. In the coefficient of $e$ the cost subtracted from $N$ before division by $\gamma$ is now
\[ M(A)\big[(1-\nu e_+)Wz+\nu\delta WT\gamma\big].
\] Bound $WT\gamma$ below using $\Gamma(A_*,T)=g_0+g_1T$ locally. For $v_0=\max(T_l,.05)$ use
\[ WT\gamma\ge1.045g_0 T+(.5g_0+1.045g_1)(2v_0T-v_0^2).
\] This follows by dropping the nonnegative cubic term and taking a tangent to the quadratic term. One may first lower its coefficient before applying the tangent. The resulting bound is affine in $T$. All remaining comparisons in $p,e$ and the rounding rules are as in \hyperref[sec:Low33]{\S\ref*{sec:Low33}}. The extra ratios $f/z$ for the union estimate are capped below by using $\min(16,f_-/z_+)$ as a lower bound. The magnitudes and operation counts for outward rounding satisfy the same estimates as in \hyperref[sec:Low33]{\S\ref*{sec:Low33}.5}.

\subsection{Verification totals} Each $r$ has 42 checks on intervals 0 through 5 and 16 on intervals 6 through 13, counting one check per $A,T$ part. The corresponding numbers of accepted leaves are
\[
\begin{array}{r|rr} r & \text{intervals }0\text{--}5 &\text{intervals }6\text{--}13\\\hline 24&846156&178051\\ 25&755567&150783\\ 26&705415&130386\\ 27&653893&115560\\ 28&651263&104635\\ 29&631204&89456\\ 30&580498&81226\\ 31&563864&72683\\ 32&562617&68117
\end{array}
\]

\section{Using the distribution of the missed mass}\label{sec:High32}
Use the notation and proofs of \hyperref[sec:High42]{\S\ref*{sec:High42}} and \hyperref[sec:High33]{\S\ref*{sec:High33}}. This section gives the large-neighbourhood calculation for \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}. We give it for the smaller parameters as well, to share the numerical method.

\subsection{Statement}

Use the hypotheses of a minimal failure, with $\delta=1/r$, $\sigma=1-\delta$ and positive integer lengths. For $24\le r\le32$ use the parameters of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}. For $19\le r\le23$ take $b\le10$, $D\le1.92$, $A+1.455T\le.932$, and $A\le.782,.799,.815$ at $r=19$, $20$--$21$, $22$--$23$ respectively. In both ranges we use $z<.19$ and
\[ D\ge1.44A+.3A^3+2.11T+1.35 A^2T+.75T^2,\qquad w(N[I])\ge(1+\epsilon)|I|,\quad\epsilon=\frac{1.44z}{r+1.44}
\] for every independent set $I$. These follow from the potential coefficients and \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}.2}. Use $\gamma$ from that section and
\[ \eta_H=\delta(2.74+\xi(A-.15)_+),\qquad \xi=\begin{cases} 1.32&19\le r\le21,\\ .8&22\le r\le23,\\ 0&24\le r\le32. \end{cases}
\] The prices are $\lambda_i^*=\gamma\delta(\ell_i-1)+\eta_H H_i$.

We show $R\le zD_0$ with
\[ D_0=C_0 z^2+\delta(.019+1.1z+M(1.045+v/2)v),
\] where $v$ is the excess length on the minimum neighbourhood. The bands are given below. Index 7 has lower limit $.135$ when $r\le23$ and $.155$ otherwise.
\[
\begin{array}{c|c|ccc} \text{index}&a=k/z&z\text{ at least}&C_0&M\\\hline 7&[1.16,1.28]&\text{as above}&.250&.72\\ 0&[1.28,1.35]&.120&.191&.8\\ 0&[1.35,1.45]&.105&.191&.8\\ 1&[1.45,1.65]&.065&.126&.8\\ 2\text{--}6&[1.65,4]&.055&0&.6
\end{array}
\] The last row has cuts at $1.8,2.15,2.6,3$. Assume $R>zD_0$. Keep the notation of \hyperref[sec:High33]{\S\ref*{sec:High33}}. Lowering $\eta_H$ in the auxiliary prices is allowed, just as for the length coefficient. As in \hyperref[sec:High42]{\S\ref*{sec:High42}} we use the full prices in $E$ and therefore in $p,F,\theta_i,\chi,t_0$, independently of the choice of auxiliary prices.

In particular $F=4kp\le4z-k<c$ and $B_*\le\bar B=\max(\sigma,c)$, as $4z<\sigma$ bounds the mass where $t_i<1$. In the centred and third lines of \hyperref[sec:High42]{\S\ref*{sec:High42}.2} one may use $k/\bar B$ in place of $k$ in the expressions for $\rho,R_1,t_*$. Indeed the parameter $\xi$ in the square completion there has denominator $\bar B$, and the centred line uses the same denominator as in the original centred estimate. Retain $w'\sigma\ge k$ for the centred line.

\subsection{Splitting the clique at mass $F$}

Use $\theta_i\ge 2s_i$ as in \hyperref[sec:High33]{\S\ref*{sec:High33}}. More specifically, add the same fraction of $1-2s_i$ at every point so that the sum becomes $F$. Sort in decreasing order on $[0,c]$ as in \hyperref[sec:High33]{\S\ref*{sec:High33}}. Let $\chi$ be the average on $[0,F]$ and $t_0$ the left limit at $F$, both zero if $F=0$. Split intervals fractionally when needed. We have $0\le t_0\le\chi\le1$. For $f>0$ one missed point has $\theta_i$ at most
\begin{equation}\label{High32:quantile} \Theta= \begin{cases} \min(1,t_0+(\chi-t_0)F/f)& f\le F,\\ \min(t_0,F/f,(1-\chi)F/(f-F))& f>F. \end{cases}
\end{equation} Indeed the first $F$ units have only $(\chi-t_0)F$ excess above $t_0$, and the rest have total $(1-\chi)F$. For the centred and third lines we need cover only the mass of points with $t_i<1$, all having $\theta_i=1$. We can thus take $\omega=4p\min(\chi,(\chi-t_0)/(1-t_0))$ or any upper bound, omitting the ratio when $t_0=1$.

Here is a second estimate, which uses cancellation among the points after the first $F$ units. Write $L_0$ for the rank term in $P$ of \hyperref[sec:High42]{\S\ref*{sec:High42}} and $a_i=\|g_i\|^2+\lambda_i^*/2$ on the clique. For $0<d_0<1$ put
\[ D_1'=1-(1-d_0)F/c,\qquad Q'=1-(1-d_0)\chi,\quad B'=\bar B+(1/d_0-1)F+(1/D_1'-1)(\bar B-c).
\] Write $C_1',C_2'$ for the two parts of lengths $F,c-F$. Then
\begin{equation}\label{High32:disc} \sum_{C_2'} w_i a_i +d_0\sum_{C_1'}w_i a_i+D_1'L_0\le Q'kp .
\end{equation} Indeed $kp=\sum_C w_i a_i+L_0$. The extra mass needed to fill $2s_i$ to $\theta_i$ is $4L_0$, of which at most the fraction $F/c$ is added in the first part since its gaps are smallest. Hence
\[ \chi kp\le\sum_{C_1'} w_i a_i+(F/c)L_0.
\] Subtract $(1-d_0)$ times this lower bound on the available discount to get \eqref{High32:disc}.

If $f>F$, take a set $U$ of missed points of mass $m'=f-F$ in the second part. There $t_i=1$. Write $G'$ for the left side of \eqref{High32:disc} with all price terms removed. Then
\[ \left\|\sum_U w_i g_i\right\|^2\le m'(1-m'/B') G'.
\] To verify this, use the squared norm with weights $w_i$ on the second part and $d_0w_i$ on the first part, plus the rank term $D_1'L_0$. Inverting the rank-one update gives the Cauchy--Schwarz constant $m'-m'^2/B''$, where
\[ B''=\frac{B_*-\sum_C w_i t_i^2}{D_1'}+ c-F+\frac1{d_0}\sum_{C_1'} w_i t_i^2\le B'.
\] Here we used $d_0\le D_1'$ and $\sum_{C_1'}w_i t_i^2\le F$. The zero-denominator case follows by increasing the rank denominator and taking a limit.

For $0<\rho\le1/2$ and $M'\ge\max(2\rho,1-(1-\rho)m'/B')$ this gives
\begin{equation}\label{High32:tail} r_x\le\rho(1-\lambda_x)+ \frac{1-\rho}{4\rho}\frac{M'Q'F}{m'} .
\end{equation} Indeed average the missing-pair inequalities on $U$. Complete the cross term by
\[ 2\left\langle g_x,\frac1{m'}\sum_Uw_i g_i\right\rangle \le\frac{\rho}{1-\rho}\|g_x\|^2+ \frac{1-\rho}{\rho}(1-m'/B')G'/m'.
\] The average squared norm on $U$ is at most $G'/m'$. Thus the coefficient after multiplication by $1-\rho$ is $(1-\rho)(1-(1-\rho)m'/B')/\rho$ on $G'/m'$. The remaining price sum on $U$ is covered by $M'\ge2\rho$ and \eqref{High32:disc}. The right side can use $\lambda_x$ in place of $\lambda_x^*$ by monotonicity.

\subsection{Using overlap inside the independent-set test}

We recall that $T_x=(4r_x+2\lambda_x-2)_+\le\theta_i$ whenever $x\in L$ misses $i\in C$. We may use a smaller nonnegative $\epsilon$ in the union bound. Thus the right side of the pair inequality of \hyperref[sec:High33]{\S\ref*{sec:High33}} is now $G=(c-2z+2\epsilon-f)_+$.

Choose $\mu=0$ or $1$. On every independent set $I\subseteq L$, writing $f_x=f$, we have
\begin{equation}\label{High32:extra} \sum_{x\in I}\big(1-k+\epsilon-f-H_x-\mu(F-f T_x)\big)_+ \le c-\mu F .
\end{equation} Indeed restrict to the positive summands and write $s$ for their number. Off $C$ the neighbourhood of each has mass $k+f+H_x$. On $C$ the union has mass at most $c$ and at most $c-F+\sum_I(F-fT_x)$, since the $\theta$-mass in each one's contacts is at most $F-fT_x$. Apply the union bound to this restricted set.

Use bounds $F_-\le F\le F_+$ common to the box. Choose a nonnegative cut $e_0$, zero if $\mu=1$, with
\[ A_0=1-k+\epsilon-\mu F_- -e_0\ge(c-\mu F_-)/2.
\] Cap the summands in \eqref{High32:extra} at $A_0$. They are then bounded below by
\[ M_f-H_x+\mu fT_x,\qquad M_f=1-k+\epsilon-\mu F_+-\max(e_0,f).
\] For $\mu=1$ this uses $T_x\le1$. Since $A_0\le c-\mu F_-$, we can use the independent-set argument of \hyperref[sec:High42]{\S\ref*{sec:High42}} with
\[ Q(u,\xi_0)=b\xi_0^2+2u\xi_0(c-\mu F_-)+ u^2\big(A_0^2+(c-\mu F_--A_0)^2\big).
\] In the two tests use this $M_f$ and $Q$ in $n,n_2,Q_1,Q_2$. The extra coefficient of $T_x$ in the combined left sides is $f m_x$ where $m_x=\mu(2Buh+Ju_2)$. An option on any interval of $f$ is to use zero as the lower bound on the capped summand. Then put $M_f=m_x=0$ there and add $2Buh+Ju_2$ to $d_x$.

\subsection{The two length charges}

Use the tests and parameters of \hyperref[sec:High33]{\S\ref*{sec:High33}}. Set
\[ E_\theta=\sum_Cw_i\lambda_i^0\theta_i,\qquad E_\theta\ge\max(2\beta E_0,E_0-(1-\chi^2)F/2).
\] The first bound uses integrality, since on vertices of positive excess length $\theta_i\ge2\beta$. For the second, $\lambda_i^0\le\theta_i/2$ and the first $F$ units contribute at least $F\chi^2$ to the integral of $\theta^2$.

In the quadratic test let
\[ V_C=(E_0-lE_\theta)/\beta,\quad V_X=V_C+\sum_Lw_x h_x(\ell_x-1), \qquad S_X=c-lF+\sum_Lw_x h_x.
\] The length terms from the test and shift total at most $\delta(2 S_X V_X+V_X^2+2s(m_*+t)V_X)$. Cauchy--Schwarz gives $V_X^2\le v(V_C+\sum_L w_xh_x^2(\ell_x-1))$. Retain $S_X$ in the term with $V_C$, using $S_X\le1+z-lF_-$ for the rest. With $\tau$ as in \hyperref[sec:High33]{\S\ref*{sec:High33}}, define
\[ t_C(h)=B(\tau-2\delta(1-h)k/\beta),\qquad b_x=\alpha+B h(\tau-\delta(1-h)v/\beta).
\] By averaging over $x$ with weights $w_x/k$ we may therefore use $b_x$ in place of the old length coefficient, and $t_C(h)(E_0-lE_\theta)+\alpha E_0$ as the clique charge. Hence in the scalar test the term $(b_C-C_1)_+E_*$ can be replaced by either of
\begin{align*} &(\alpha+t_C(h)(1-2\beta l)-C_1)_+ E_*,\\ &(\alpha+t_C(h)(1-l)-C_1)_+ E_*+ 2kp_+t_C(h)l(1-\chi_-^2).
\end{align*} Use $E_*=\beta v$ or $2kp_+$.

\subsection{The scalar inequality}

Use $B,J\ge0,\alpha\le .5$ and choose $\nu$ of either sign with $D_H=2B(u-s)+Ju_2+\nu\ge0$. The shift $s$ can be any nonnegative number. As in \hyperref[sec:High33]{\S\ref*{sec:High33}} put
\begin{align*} d_C&=D_H+2Bs(1-l)+Bs^2,\qquad d_x=\nu+2B(u-s)(1-h)+Bs^2,\\ Z&=1-4B\sigma((\chi_+-F_-)l^2+2l(hk-d)),\qquad g_0=f(2Blh+m_x).
\end{align*} Use the optional adjustment to $d_x$ from Subsection~3 if applicable. Check $0\le h\le1$, $Z>0$, $b_x\le1$ and $L_1=d_x+\eta_H D_1\ge0$, $L_2=d_C+\eta_H C_1\ge0$. Only these sign requirements are used in the averaging proof of \hyperref[sec:High42]{\S\ref*{sec:High42}} and \hyperref[sec:High33]{\S\ref*{sec:High33}}. In particular the aggregated term involving $H_x$ is controlled after adding its contribution from the price, which allows $s>u$ or $\nu<0$.

For $f>0$ use the gain in \hyperref[sec:High33]{\S\ref*{sec:High33}.4}, with $G$ of Subsection~3 here and $\widehat H\ge H_C$. Thus with $E'$ either clique term from Subsection~4 the test is
\begin{align*} 0\ge{}&z(1-D_0)-k+B Q_1+JQ_2+D_HH-\alpha\beta v+E'\\ &+k\big[I+(b_x-D_1)_+-Bh(2n-Kh)-Jn_2\big]\\ &-\min(kL_1,fL_2)G-k(L_1-yL_2)_+(G-\widehat H/f)_+ .
\end{align*} Set the last line to zero at $f=0$. Select $I,D_1,C_1$ as in \hyperref[sec:High42]{\S\ref*{sec:High42}.4} or \hyperref[sec:High33]{\S\ref*{sec:High33}.4} with the new $g_0$. In the latter use \eqref{High32:quantile} or \eqref{High32:tail} in the role of the individual upper line. In the cap test replace $Z+8Blhk$ by $P_0=Z+8Blhk+4km_x$. A further option when $C_1=D_1=1/2$ is
\[ I=\tfrac12+\tfrac14\max\{0,\chi_+(1-yP_0), 1-y(P_0+Z(1-\chi_+))\}.
\] Indeed if $T_x\le\chi_+$, use $4p\ge yT_x$. Otherwise $f\le F$ and $yT_x\le4p\chi_+$, so for $\chi_+>0$ use $1/\chi_+\ge 1+(1-\chi_+)$. For $\chi_+=0$ with $T_x>0$ we must have $f=0$. The continuation past $\lambda_x=1$ is valid as in \hyperref[sec:High42]{\S\ref*{sec:High42}}. The resulting contradiction to $R>zD_0$ follows by the same averaging with weights $w_x/k$.

\subsection{Verifying boxes}

 In several bands a simplified comparison suffices. It uses neither the split at $t_0$ nor the estimate \eqref{High32:tail} nor the extra cap option of Subsection~5. The corner proof is the same in either case. Subdivide the variables $a,z,v,p,g_*,\chi$ as in \hyperref[sec:High33]{\S\ref*{sec:High33}}, possibly including $t_0$ and a range of consecutive integers $r$. Start with the bands of Subsection~1 and upper bounds $.19,.68,.625,1,1,1$ for $z,v,p,g_*,\chi,t_0$. Here $g_*=A+\delta D<1$. Use subscripts $-,+$ for the bounds in a box. For varying $r$ use $\delta_-=1/r_+,\delta_+=1/r_-$. With $D_{\max}$ as appropriate, put
\[ d_m=\delta_+D_{\max},\quad m_*=b+d_m,\quad Y_*=\max U+d_m,\quad \kappa_*= \begin{cases}1.455&r\le23,\\1.51&r\ge24.\end{cases}
\] Here $U$ is the cap on $A+\kappa T$ and the two integer ranges are treated separately. The quantities in \hyperref[sec:High33]{\S\ref*{sec:High33}.3} are now bounded using $\delta_+,m_*,Y_*,\kappa_*$ in place of $\delta,m_*,Y_*,1.56$ in all the upper bounds, including the mixed bound on $g_*$. Use
\[ A_-=(g_{*,-}-d_m)_+,\quad t=\min(.68,(Y_*-g_{*,-})/\kappa_*),
\]
\[ d_*=\delta_-(1.44 A_-+.3A_-^3+2.11v_-+1.35A_-^2v_-+.75v_-^2).
\] Refine by the same tests as \hyperref[sec:High33]{\S\ref*{sec:High33}}, using $d_*\le \delta D$ and $g_*\le\max A_*+d_m$. The values used for $H_2,\pi,H,\widehat H$ are those of \hyperref[sec:High33]{\S\ref*{sec:High33}} with these changed constants.

For auxiliary prices use a lower bound on $\eta_H$ obtained from $\delta_-,A_-$ and the least $\xi$. Set $\beta=\delta\Gamma(v)$, where
\[ \Gamma(v)=\frac{2+v}{1-\delta_-} +\max(.24 A_-,.8 A_--.15)+1.47A_-^2-.12v(1-3A_-)_+ .
\] Round the two endpoint values down and interpolate affinely. This is valid by monotonicity of $\gamma$, since $T\ge v$. In $\tau$ use $\delta/\beta=1/\Gamma(v)$ and maximize the ratio at the two endpoints in $v$ with the upper bound $z_+$ and the lower bound $F_-$. For the subtractions in $b_x,t_C$ use $k_-,v_-$ and $\Gamma(v_+)$. Use constant bounds on $\beta$ in both terms of the form $\beta v$, keeping the factor $v$. The clique term in Subsection~4 is estimated using either option with the upper bounds on the nonnegative coefficients of $E_*$ and $k$. In particular use $\beta_-$ inside $1-2\beta l$.

Take $\epsilon$ at $z_-,r_+$. Use $F_-=4k_-p_-$ and $F_+=4k_+p_+$. The cutoff in Subsection~3 satisfies $2e_0\le 1-k_+-z_+$ and $\mu F_-\le 1-k_+-z_++2\epsilon$. The checks in \hyperref[sec:High33]{\S\ref*{sec:High33}} on the parameter $Z$, on the two rates $L_1,L_2$ and on the penalty apply unchanged, adding $2\epsilon$ inside $G$ and using the modified $d_x,d_C$. In $P_0$ use the lower bound for $Z+8Blhk$ of \hyperref[sec:High33]{\S\ref*{sec:High33}} and add $4k_-m_x$. Use constant lower bounds on both $P_0$ and $Z(1-\chi_+)$ in the new cap option. This preserves convexity after multiplication by $k$.

For the centred and third lines use $\max(1-\delta_-,1-(a_--1)z_-)$ in place of $\bar B$ and evaluate the upper bound on $\omega$ at $p_+,\chi_+,t_{0,-}$. For \eqref{High32:quantile} write $\omega_0=4p_+$. If $y_-\le\omega_0$ use $\min(1,t_{0,-}+(\chi_+-t_{0,-})\omega_0/y_-)$ when $y_->0$. This is at least $\chi_+$, hence also valid for $f>F$. If $y_->\omega_0$ use $\min(t_{0,+},\omega_0/y_-,(1-\chi_-)\omega_0/(y_--\omega_0))$. For \eqref{High32:tail} use $y_->\omega_0$ and $F_+<c_-$. Upper bound $B'$ by $F_+,c_-$ and the stated bound on $\bar B$. With this bound $B'_+$ take
\[ M'\ge 1-(1-\rho)k_-(y_--\omega_0)/B'_+,\qquad 2\rho\le M',\qquad \frac{M'Q'F}{m'}\le M'\frac{(1-(1-d_0)\chi_-)\omega_0}{y_--\omega_0}.
\] Only use this option if the final fraction before multiplication by $M'$ is below one. 

The corner check of \hyperref[sec:High33]{\S\ref*{sec:High33}} now uses $1.11,.11$ in place of $1.07,.07$, since $2\delta<.11$. In the second cap formula $I=.75-g_0-Zp_-$ combine $-kg_0$ with the terms involving $n,n_2$. If $\mu=1$ this cancels the terms in $-f$ within $M_f$ since $e_0=0$. Thus in all cases the upper slope bounds used in \hyperref[sec:High42]{\S\ref*{sec:High42}} remain valid. The altered squares in $Q$ are convex, and the new support and length constants add only affine terms. All products in $H_2,Q_1,Q_2$ involving $\delta,\sigma$ can use upper endpoints, with the lower endpoint of $\sigma$ in $n,n_2$. Use $D_0$ with $\delta_-$ and $v_-$ in the $v/2$ factor.

The grid and guard from \hyperref[sec:High42]{\S\ref*{sec:High42}} still apply. In particular $z\le.191$, $k\le.761$, $y\le14$, the ratios $k/\bar B$ are below one, $w'\le32$, and $b\le15$. The new ratios in \eqref{High32:quantile} and \eqref{High32:tail} with potentially small denominators are capped at one, using exact grid differences and nonnegative products. The other new expressions have fewer than 30 arithmetic operations between outward roundings, with the same $10^4$ bound on summed absolute terms as \hyperref[sec:High42]{\S\ref*{sec:High42}}. All testing of candidate multipliers uses the outward operations, independently of the floating-point search.

\subsection{Coverage of the large neighbourhoods} For each $24\le r\le32$ we test all $2\le b\le15$. On bands 0 through 6 the ranges $2\le b\le4$ and $6\le b\le15$ use the first estimate. For $b=5$ the split is at band 3, as in \hyperref[sec:Extra32]{\S\ref*{sec:Extra32}}. On band 7 all values of $b$ use the refined estimate of \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}}. These $1008$ cases close by subdivision. The numbers of terminal boxes and total boxes visited are $1\,890\,531$ and $3\,819\,100$, respectively.

\section{Two refinements of the large neighbourhood estimate}\label{sec:Extra32}
We continue \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}} and \hyperref[sec:High32]{\S\ref*{sec:High32}}. The following refinements are used for $24\le r\le32$ and in some of the calculations for $19\le r\le23$.

\subsection{Bounds from deleting a pair}

In the notation of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}.2}, take $s=2$ and put
\begin{align*} R_2&=\min\{2.5,1.44+w A+.3A^2+(t_1+1.35A)T+1.35T^2\},\\ h_2&=(4z-2.31\delta)_+R_2/(r+R_2)
\end{align*} with $(w,t_1)=(0,.13)$ for $r\ge24$ and $(.19,.26)$ otherwise. Then $W\ge 2+h_2$. To see this, we already have $W>2$. Suppose $W<2+h_2$. Then $h_2<.1$ and $h_2<2z$. Delete the union, writing $T_U$ for its excess length. If $b=2$ use the empty graph with $D'=A'=T'=0$. We have $A-A'\ge 2-W+zW>0$. Also the quadratic test on the union gives
\begin{align*} A-A'&\ge 2-W+2zW-\delta((W+T_U)^2-W)\\ &>4z-h_2-2.31\delta-\delta(4.2+T)T_U .
\end{align*} The average $A$-slope of $\Phi$ from $A'$ to $A$ at $T$ is at least $R_2$, by the tables of coefficients. The $T$-slope at $A'$ is at least $2.11>2.5\delta(4.2+T)$. Thus the potential decreases by more than $rh_2>D-D'$, a contradiction as in the original union estimate.

Hence for $G$ alone use $\max(2\epsilon,h_2)$ in place of $2\epsilon$, with $A_-,v_-,z_-,\delta_+,r_+$ in the lower bound on $h_2$. With $r$ fixed, in the lower bound $d_*$ for $\delta D$ one can also take the maximum with
\[ \delta\Phi\left(A_-,\max\left(v_-,\frac{rz_-+1-m_*}{2+t/b}\right)\right)
\] by the bound on $z$ of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}.1}. In $H_2$ replace $bz$ by $(b+d_*)z$, since the slack of the quadratic test on $w$ is $\delta(m(m-1+2T)+T^2)-mz-\mathcal H$.

\subsection{Averaging with the fixed point coordinates}

We now average the inequality before applying the pointwise comparison. Use $\omega$ of \hyperref[sec:High32]{\S\ref*{sec:High32}}, any upper bound for the weight of the points in $C$ with $t_i<1$, divided by $k$. Take $y=f/k>\omega$, $w'\sigma\ge k$, and a box upper bound $\bar B_+$ for $\max(\sigma,c)$. Define
\[ B'=\bar B_++k_+\omega/4,\quad h'=k/B',\quad \rho_h(u)=\frac{1-hu}{1+(w'-h)u},\qquad R_h(u)=\frac{w'}{1+(w'-h)u}.
\] On the set $D'$ of points missed by $x$ in $C$, put
\[ kd'=\sum_{D'}w_i(1-t_i),\qquad u=y-d',\qquad m'=ku=\sum_{D'} w_it_i .
\] Thus $0\le d'\le\omega$ and $m'>0$. With $p,e$ as in \hyperref[sec:High32]{\S\ref*{sec:High32}} and $\lambda=\lambda_x$, we claim for $\lambda\le1$
\begin{equation}\label{Extra32:new} r_x\le\rho_{h'}(u)(1-\lambda)+w'p+ \big(\max(w'/2,R_{h'}(u))-w'/2\big)e-w'd'/4 .
\end{equation}

Let $b'$ be the mean of $g_i$ on $D'$ with weights $w_it_i$, and $V=\sum_{D'}w_it_i\|g_i-b'\|^2$. Set $E_d=\sum_{D'}w_i(1-t_i)\lambda_i^*$. The diagonal cost on the unused fractions in $D'$ equals $kd'/4-E_d/2$, by the tie $2\|g_i\|^2+\lambda_i^*=1/2$ when $t_i<1$ on $C$. The rank term and the diagonal costs off $D'$ control the square of $\sum_{D'}w_it_i g_i$ with denominator
\[ B_*-\sum_{D'}w_i t_i^2 \ \le\ \bar B_+-m'+k_+\omega/4=B'-m' .
\] Indeed the vector sum over $D'$ is the difference of the total and the sum off $D'$. Use weighted Cauchy--Schwarz with denominators $B_*-\sum_C w_i t_i^2$ and $\sum_{C\setminus D'}w_i t_i^2$. Consequently
\[ V+\frac{m'}{1-m'/B'}\|b'\|^2\le k(p-e/2)-kd'/4+E_d/2 .
\] Zero denominators have the usual limiting interpretation.

Average the missing-pair inequalities on $D'$ with the same weights. The resulting upper bound for $1-\lambda_x^*$ is
\[ \|g_x+b'\|^2+V/m'+(ke-E_d)/m'.
\] Multiply by $1-\rho_{h'}(u)=u R_{h'}(u)$. By completing the square the first two terms then cost at most
\[ \|g_x\|^2+\frac{w'}k \left(V+\frac{m'}{1-m'/B'}\|b'\|^2\right)
\] since $R_{h'}(u)\le w'$. Using $0\le E_d\le ke$ and lowering the price at $x$ proves \eqref{Extra32:new}. The non-length part on the right of \eqref{Extra32:new} is nonnegative by the same cost bound, since $kp\ge kd'/4$. Thus the line extends with the usual correction $-(1-\rho_{h'}(u))(\lambda-1)_+$ for $\lambda>1$.

In \hyperref[sec:High32]{\S\ref*{sec:High32}} take $g=0$ in this option. For $y\in[y_-,y_+]$ with $y_->\omega$ put $h_-=k_-/B'$ and $h_+=k_+/\bar B_+$. Use the lower bounds
\[ C_1=\min(1/2,(1+w')/2-R_{h_+}(y_--\omega)),\quad D_{1,-}=\max(0,\rho_{h_-}(y_+)).
\] Require $C_1\ge0$. Here $\rho$ decreases with both arguments $h,u$, and its actual value is nonnegative. Use $D_{1,-}$ in the charges on $H_x,F_x^\circ$. In place of $I+(\bar b_x-D_1)_+$ use
\[ \max\{0,\bar b_x,\rho_{h_-}(y),\rho_{h_-}(y-\omega)-w'\omega/4\} +\max_{p_-\le p'\le p_+}(w'-Z)p'.
\] Indeed apply the length estimate of \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}} before maximizing over $d'$. The maximum of $\bar b_x$ and $\rho_{h_-}(y-d')$, less $w'd'/4$, is convex in $d'$ since $w'\ge h_+$. The two endpoints suffice, and multiplication by $k$ again gives the perspective of a convex function of $y$. For interval arithmetic, $k_-$ in $h_-$ can be rounded down, $k_+$ in $h_+$ up. A possibly negative numerator of $\rho$ can be replaced by zero in taking the displayed maximum.

\subsection{Extended price range for 24 through 32}

In \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}}, Subsections~2--4, extend the conditions $b=5,z\ge.135$ to $b=5,z\ge.120$. In the new range $A\ge5\cdot.120-2.07/24>.51$ and $T<.314$. The displayed estimate on $L$ still gives $L<.94$ using $.314$ in both places, so $\eta\ge1.97$ as before. Use $z_m=.120$ and start at $A=.51$. Use the resulting full prices in all the steps of the argument in this range. The previously used auxiliary prices are still valid. Use the weaker numbers $1.96,1.04$ instead of $1.97,.94$ in computing lower bounds on the price on $H_i$. For $b=5$, use the preceding refinement on bands 3 through 6 and retain the original bound on bands 0 through 2.

\section{Minimum leaves in almost complete sets}\label{sec:Leaf24}
Use the starting graph in \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}} with $24\le r\le64$. The following observation allows a choice between the very first steps even when some minimum neighbourhoods contain almost complete $r$-sets and others do not.

\begin{lem} Suppose some minimum closed neighbourhood contains an $r$-set $V$ with at most eight missing pairs. The proof of \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}} applies directly, except possibly when the missing pairs form a star with $5\le H\le8$ edges and at least one leaf has minimum degree in $G$. In that case there is a fixed-clique step of deficit one with all packets flexible and raw mass $Z+g$, where
\[ g=\begin{cases} .94 & Z=1,\\ .90 & Z=2,\\ .845 & Z=3,\ r=24,\\ .85 & Z=3,\ r\ge25 . \end{cases}
\]
\end{lem}
\begin{proof} In \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}}, only the first paragraph of Subsection~4 uses the hypothesis on \emph{every} minimum neighbourhood to exclude a minimum leaf. The bound $Z\le3$ follows from the private-contact test on $V$ alone. Suppose we have such a minimum leaf $y$. Removing the hub of the star from $V$ gives a clique $C$ of $B=r-1$ points contained in $N[y]$. The hub is absent from $N[y]$, so the $K=Z+1$ remaining points all lie outside $V$. Their numbers $n_1\ge\cdots\ge n_K$ of contacts into $C$ satisfy
\[ 1\le n_i\le9,\qquad \sum_{i=1}^j n_i\le H+\binom{j+1}2\quad(1\le j\le K).
\] Indeed apply the lower bound $(r-1)j$ for missing pairs to $V$ together with the first $j$ points.

Use \hyperref[sec:First33]{\S\ref*{sec:First33}.1} with fixed clique $C$ and zero prices. Take only packets on missing pairs between $C$ and its exterior in $N[y]$, declaring the endpoint in $C$ a flexible secondary. The covariance argument of \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}} only uses those constraints. With $m_i=B-n_i$ put
\[ T_0=\sum_i\frac1{m_i},\qquad J=\sum_i\frac{n_i}{B+n_i},\qquad R=\sum_{i=1}^K (2i-1)\frac{n_i}{Bm_i}.
\] Here $T_0\le4/14$, and the absolute inner product of the $i$th and $j$th centred indicators for $i<j$ is at most $n_j/(Bm_j)$, since $n_i\le B/2$. If the dual optimum were at most $Z+g$, that argument would give $1-R/(1-T_0+R/J)\le g$. Enumerate the $8815$ lists across the stated ranges, using $H=8$ in the prefix test. Exact fractions give the strict reverse inequality for each. Thus we can thin to the asserted mass.
\end{proof}

\section{Private rows at three and four units}\label{sec:Rows19}
Use the minimizing graph $G$ and degree excesses of \hyperref[sec:Private2]{\S\ref*{sec:Private2}}. Put $n=ar+1$, $c=Z-1$, $P=2Z-1$. Recall the bounds
\[ \begin{gathered} e_x=\deg_G x-r-c\ge0,\qquad Z+3\le a<r/Z,\\ \sum_x e_x\le E=\min(r^2+1-Zn,\,n(a-Z)-(r-1)(3a-1)).\end{gathered}
\] We use four facts. The independence number is $a$, attained outside every $r$-set. Missing pairs $x,y$ have at most $P+e_x+e_y$ common neighbours, by the joint closed neighbourhood bound $2r+1$. A $v$-set has at least $(v-r)(r-1)$ missing pairs by the palette bound. Finally an $r$-set has at least $H$ missing pairs with $H$ as in the table of \hyperref[sec:Private2]{\S\ref*{sec:Private2}}.

\begin{thm} The following parameters are impossible in $G$.
\begin{itemize}
\item $Z=3$, $19\le r\le28$, except $a=7$ with $26\le r\le28$.
\item $Z=4$, $r=29,31,32$.
\end{itemize}
\end{thm}

\subsection{Assignment to private cliques}

Put $t=\lfloor E/(r+1)\rfloor$. Discard the $r$ largest excesses to see there is an independent $a$-set with all excesses at most $t$. Among such independent sets choose roots $1,\ldots,a$ minimizing $Q=\sum q_i$ where $q_i$ is the excess of root $i$. The labels of a point are the roots in its closed neighbourhood, always a nonempty set. The points whose only label is $i$ form a clique $C_i$, including root $i$, since otherwise two could replace one root. All have excess at least $q_i$ by optimality. Write
\[ \ell_i=|C_i|=r-1-b_i,\quad 0\le b_i\le r-2,\quad D_i=\sum_{x\in C_i}(e_x-q_i),\quad B=\sum b_i .
\] The $M=a+1+B$ exterior points $y$, outside the cliques, have label sets $J_y$ of sizes $j_y\ge2$. Counting labels and excesses gives
\[ L_i=Z+1+b_i+q_i=\#\{y:i\in J_y\}\le M,\quad U=\sum_y(j_y-2)=ca-2+Q-B,
\]
\[ \sum_i D_i+\sum_y e_y\le A=E-\sum_i\ell_i q_i .
\] Fix $y$ and let $F_i$ be the points missed by $y$ in each labelled clique, $f_i=|F_i|\le\ell_i-1$. If $b_i=0$ then $f_i\ge H$. Assign $y$ to a label $i$ minimizing $f=f_i$. The palette bound on $C_u\cup C_v$ and on $C_u\cup C_v\cup\{y\}$ gives
\[ e_G(C_u,C_v)\le b_u b_v+\min(r-1,f_u+f_v)\quad(u,v\in J_y,\ u\ne v).
\] No independent transversal of the $F_u$ exists, since together with $y$ it would replace $j_y$ roots by $j_y+1$ independent points. If $f>0$, a uniform random transversal therefore has at least one expected edge. Bounding the contribution of each pair by the last display divided by $f_u f_v$ yields, also trivially at $f=0$,
\begin{equation} f^2\le \sum_{\{u,v\}\subset J_y} b_u b_v+ \binom{j_y}{2}\min(r-1,2f). \tag{1}
\end{equation} For use at fixed $i,j_y$ we may take the largest $j_y-1$ values of $b$ outside $i$.

For a double ($j_y=2$) the two missed lists are completely joined. If the opposite label $v$ has $b_v=0$, then $f_v\ge H\ge7$, so $ff_v\le f+f_v$ forces $f\le1$. Thus a double has at most one label with $b=0$. For a triple with vanishing $b$-product sum in (1), in fact $f\le5$. Indeed $f=6$ requires equality in the expectation bound, so all lists have size six, each pair of lists spans exactly twelve cross edges and each transversal has just one edge. In each list the two subsets meeting the other two lists are disjoint, so their sizes have product at most nine. The product of all three cross edge counts would be at most $9^3<12^3$. In particular a triple has at most two labels with $b=0$. Since $j\le2(j-2)$ for $j\ge4$, the number $K=\sum_{b_i=0}L_i$ is at most $M+2U$. Moreover at least $R=\max(0,K-2U)$ doubles have an opposite label with $b=0$.

\subsection{Prices within one clique}

For a point $y$ assigned to $i$, a cheapest missed vertex of $C_i$ has excess at most $q_i+\lfloor D_i/f\rfloor$ if $f>0$. All $\ell_i-f$ contacts are common neighbours, giving
\[ e_y\ge z(f)=\max(0,\ell_i-P-q_i-f-\lfloor D_i/f\rfloor) \quad(f>0),\qquad z(0)=0 .
\] Take any $k$ points assigned to $i$ with miss counts of sum $S$ and maximum $F$. Applying the two missing pair bounds to their union with $C_i$ forces at least
\[ m=\max\bigl( H{\bf1}_{k=b_i+1},\ (r-1)(k-b_i-1)\bigr)-S
\] missing pairs among the $k$ points. Thus $m\le\binom k2-\tau(k,a)$ where $\tau(k,a)$ counts the edges of $a$ balanced disjoint cliques on $k$ points, by Tur\'an's theorem. If $m>0$, let
\[ V=\min_{\substack{x,h\in\mathbb Z_{\ge0}\\ x+h\le k}} \left\{2x+h:\ \binom k2-\binom{k-x}2+\binom h2\ge m\right\}.
\] Any nonnegative weights with sum at least one on each missing pair have total at least $V/2$. Indeed truncate at one, then choose a uniform threshold $s\in(0,1/2)$ and round weights below $s$ to zero, above $1-s$ to one and the rest to $1/2$. This preserves the pair constraints and preserves total weight in expectation. With $x$ ones and $h$ halves, the displayed edge bound is necessary. A missing pair of assigned points $y,y'$ has $e_y+f_y+e_{y'}+f_{y'}\ge\ell_i-P$, by counting common neighbours in $C_i$, where $f_y$ denotes the miss count in that clique. Consequently, using first $e_y+f_y$ and then $e_y$ as weights after scaling whenever the right side is positive,
\[ \sum_y e_y\ge \max\left(0,\left\lceil\frac{(\ell_i-P)V}{2}\right\rceil-S,\, \left\lceil\frac{(\ell_i-P-2F)V}{2}\right\rceil\right). \tag{2}
\]

\subsection{Extra charges on doubles}

For a double with assigned label $i$ and opposite label $v$ put $g=f_v\ge f$. Check the product bound $fg\le b_i b_v+\min(r-1,f+g)$. Also, if $f>0$ and $b_v=0$ then $g\le\ell_v-H$, since any missed point of $C_i$ sees all $g$ points in the opposite list. Use the symmetric condition too. The following inequalities are necessary.
\begin{align*} e_y&\ge\max(z(f),\ell_i-f+\ell_v-g-r-c),\\ D_i&\ge f\max(g-L_i,\,\min(q_v-e_y,t+1-q_i)),\\ D_v&\ge d=g\max(0,\, f-L_v,\,\ell_v-g-P-q_v-e_y,\, \min(q_i-e_y,t+1-q_v)).
\end{align*} The degree bounds count contacts with the two cliques for $y$, and the complete cross join for the missed points. The third term for $D_v$ uses common neighbours in $C_v$. For each missed point in $C_i$, exchanging roots $i,v$ for that point and $y$ cannot improve $Q$ if both new excesses are at most $t$. When $e_y>t$ the minimum term is nonpositive, and for a missed point above $t$ its excess surplus is at least $t+1-q_i$. This proves the minimum terms for both cliques.

To use the information simultaneously, scale the budget $A$ by $120$ and choose $\sigma\in\{0,60,120\}$. If $k$ points are assigned to $i$ charge
\[ 120D_i-\left\lfloor\frac{\sigma D_i(L_i-k)}{L_i}\right\rfloor
\] for that row. Charge $120e_y$ for every exterior point and an extra $\lfloor\sigma d/L_v\rfloor$ for doubles. These extra charges for a given $v$ total at most the subtracted amount, since each uses one unassigned occurrence of label $v$. Optionally charge $\mu$ per label with $b\ge b_*$, counting both labels of doubles but only the assigned label of other points. Add $\mu\sum_{b_i\ge b_*} L_i$ to the budget. All charges are nonnegative.

\subsection{Finite verification}

 Enumerate sorted pairs $(q_i,b_i)$, pruning only by $A,U\ge0$, $L_i\le M$ and the bound on $K$. For each surviving profile it uses the following tests.
\begin{enumerate}
\item In the basic test, choose $0\le D_i\le E-\ell_i q_i$ and form row options for one assignment. Try every permissible $f$ using the least $j\ge2$ allowed by (1) with the extra double and triple rules of Subsection~1. Record $(f,u,h,z)$ with $u=j-2$, $h={\bf1}_{f\le1}$, $z=z(f)$. The row itself costs $D_i$. For caching, the row limit on $\sum u$ can use the upper bound
\[ ca-2+\min(at,\lfloor E/\min_i\ell_i\rfloor)-B
\] rounded up to a multiple of three in place of $U$.
\item On remaining profiles use Subsection~3, taking $0\le D_i\le A$. For non-doubles take the least permissible $j\ge3$ and $h=0$. For doubles try each $v\ne i$, every permissible $g$, and $e_y$ as in Subsection~3 with $D_i+e_y+d\le A$. Set $h={\bf1}_{b_v=0}$. Use the Subsection~3 point charge for $z$, minimizing over options. For fixed $v,g$ one may stop at the first feasible $e_y$ with $d=0$. Use all three $\sigma$ with $\mu=0$, then $\sigma=120$ with $\mu=360,720$ and $b_*=1,2,3,4$.
\item At fixed $D_i$ discard an option if another has at least its $f,h$ and at most its $u,z$. This is safe even with (2), since increasing the recorded misses weakens the bounds on every subset, which may be reordered afterwards. Enumerate multisets of at most $L_i$ options, sorted by $f$. At each prefix reject excessive $m$, and raise the running point charge, after adding the new $z$, to at least (2) in the current scale. This is valid because all additional charges are nonnegative. Add the row charge once. For each triple $(k,\sum u,\sum h)$ keep the minimum cost over $D_i$ and multisets, allowing dominance by smaller $\sum u$ and larger $\sum h$ at fixed $k$.
\item Convolve the row tables by addition, keeping minimum costs, discarding states above budget, above $M$ assignments or above $U$ extra labels, and capping the $h$ total at $R$. Every actual graph requires a final state with $M$ assignments and capped $h$ total $R$ in every test, by Subsection~1. No profile survives.
\end{enumerate} Table indices are dimension checked. Costs are nonnegative integers well below $10^7$ and floor divisions have denominators below $64$, so the arithmetic is exact.

\section{Initial pivots at small minimum degree}\label{sec:Initial17}
This section extends the single-neighbourhood step of \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}}. It treats all minimum neighbourhoods in the stated parameter range. Use the graph and parameters of its Subsection~1, in vertex units, and the packet replacement and tests of its Subsection~2. Write $B=r-1$.

\begin{thm} Suppose $Z=1$ and $12\le r\le23$, or $Z=2$ and $17\le r\le23$. There is a single replacement by length-two packets reducing the independence cap by one and preserving both tests. Its parameters satisfy
\[ 1<D\le2,\qquad T\le .18,\qquad A+1.56T\le.99,\qquad D>\Phi(A,T)+.030 ,
\] where the trial polynomial is
\[ \Phi(A,T)=1.443A+.4651A^3+ (2.102+.5081A+1.7088A^2+(1.0384+1.621A)T+.0824T^2)T.
\] The bounds on individual profiles are independent of this polynomial.
\end{thm}

\subsection{Setup}

Let $Y$ be a minimum closed neighbourhood of order $r+Z$. Its missing pairs number at least $BZ$ by the palette bound. By \hyperref[sec:Half13]{\S\ref*{sec:Half13}} and \hyperref[sec:Private2]{\S\ref*{sec:Private2}}, every $r$-set has at least $Z+2$ missing pairs in these ranges. For a missing pair $ij$ in $Y$, let $M_i,M_j$ denote the respective sets of points missed inside $Y$. The excesses $e_i=\deg_G(i)-(r+Z-1)$ satisfy
\begin{equation}\label{Initial17:pair} e_i+e_j\ge r+1-Z-|M_i\cup M_j| .
\end{equation} Indeed both points see all of $Y$ except for their missed sets. The closed neighbourhoods therefore overlap in at least $r+Z-|M_i\cup M_j|$ points. Their union has size at least $2r+1$.

Provide weights $u_{ij}$ on missing pairs and let $l_i=\sum_j u_{ij}$ be the loads, all at most one. Write $q=\sum_{ij}u_{ij}$ over unordered pairs. For packet tests $x_{ij}\ge0$ with endpoint totals $P_i$ and secondary totals $h_i$, the required transfer is
\begin{equation}\label{Initial17:transfer} \sum_i P_i^2-h^\top B_Yh/B\le\sum_{ij}x_{ij}^2/u_{ij},
\end{equation} where $B_Y$ is the closed adjacency matrix, and the sum on the right runs over the positive weights. With $I$ the internal closed form on the packets put
\[ L_0=I+2\sum_{ij\text{ missing}}(l_i+l_j-1),\qquad U_0=\sum_{i\in Y}(1-l_i)e_i .
\]

The energy calculation of \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}} gives
\begin{equation}\label{Initial17:cost} D=1+q-Z,\qquad T=q/r,\qquad A\le1-\frac{1+2q}r+\frac{1-Z^2+L-2U}{r^2}
\end{equation} for any $L-2U\ge L_0-2U_0$. In particular $I\le q^2$. Also $L_0\le4q^2$: on a missing pair $l_i+l_j-1\le l_il_j$, and any conflict requires at least one of the four endpoint comparisons to be an equality or adjacency.

\subsection{A clique of order $r-1$}

Suppose a minimum neighbourhood contains a clique $C$ of order $B$. We may take the centre in $C$, since otherwise it enlarges the clique to order $r$. Every minimum-degree vertex in $C$ can serve as centre. Given one such choice, let $F=Y\setminus C$, $k=|F|=Z+1$. For $i\in F$ let $S_i\subset C$ be the missed set, $f_i=|S_i|$ and $n_i=B-f_i$. Put the $f_i$ in nondecreasing order. Applying the palette bound to $C$ and the first $t$ positions gives
\[ Z+2\le f_1\le\cdots\le f_k<B,\qquad \sum_{i\le t} f_i+\binom t2\ge (t-1)B .
\]

\paragraph{Choosing the centre.} Write $\chi(n)=\binom{n-1}2/n$ for $n\ge1$. Choose a centre minimizing $\kappa=\sum_{i=2}^k \chi(n_i)$. Then the total excess on $C$ is at least
\[ E_*=\begin{cases} 0,&\kappa=0,\\ \max(0,B-\lfloor\binom{f_1}2/\kappa\rfloor),&\kappa>0. \end{cases}
\] To see this fix a point $z$ outside $C$ seeing as many points of $C$ as possible. Then $V=C\cup\{z\}$ has at most $f_1$ misses, all incident to $z$. Every exterior point with $n$ contacts to $C$ sends no edge to $V$ in at least $n-1$ of the other colours. Each such colour must occur on $V$, and the exterior points missing that colour into $V$ form a clique in the colour by adjoining any two to $C$. Two of these cliques intersect in at most one point. Thus the sum of $\binom{n-1}2$ over exterior points with $n\ge1$ is at most $\binom{f_1}2$.

For each minimum-degree centre in $C$ sum $\chi(n)$ over its exterior neighbours outside $V$. This costs at least $\kappa$, since at most the largest summand is dropped. Each exterior point participates at most $n$ times. Thus the number of these centres times $\kappa$ is at most $\binom{f_1}2$, giving the claim.

\subsection{The packet weights on the clique}

Use all pairs from $i\in F$ to $S_i$, with uniform weights $w_i/f_i$ and the clique endpoint flexible. Two weight choices are available. First one may take
\[ w_i=(1+k(1/f_i-1/B))^{-1}
\] by \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}.3}. For the second put $\gamma=(1-\sum_i1/f_i)^{-1}$, positive since $f_i\ge Z+2$. For each $i,j$ put $b=\max(f_i,f_j)$ and $d=1/b-1/B$. For each $t$ outside $\{i,j\}$ with $g=f_t$ put
\[ V_{ijt}=\min\left(\frac{B-b-1}{bg},\frac{g}{4f_if_j}\right).
\] If $i=j$ take the minimum also with $d$, and with $1/b-1/g$ when $g\ge2b$. Set
\[ M_{ij}=d+\gamma\sum_{t\notin\{i,j\}}V_{ijt}/f_t,\qquad w_i=(1+\sum_j M_{ij})^{-1}.
\]

\paragraph{Proof of the second choice.} As in \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}.5}, extend the test vector $x_i$ at $i$ by zero to all of $C$. Let
\[ a_i=\mathbf1_{S_i}/f_i-\mathbf1/B,\qquad z_i=x_i-P_i\mathbf1_{S_i}/f_i,\qquad L_*=\sum_i P_i a_i,
\] and let $\Pi_i$ project onto the zero-sum vectors supported on $S_i$. After removing $\sum_i P_i^2$ from the left side of \eqref{Initial17:transfer}, the remaining term is $\|L_*+\sum_i z_i\|^2$. Subtract $\sum_i f_i\|z_i\|^2/w_i$ from this term. Using $\|x\|^2=\sup_y(2\langle x,y\rangle-\|y\|^2)$ and optimizing each $z_i=\Pi_i z_i$, the difference is at most
\[ L_*^\top(I-R)^{-1}L_* \le\|L_*\|^2+\gamma\sum_t \|\Pi_t L_*\|^2/f_t,\qquad R=\sum_i w_i\Pi_i/f_i .
\] Indeed $0\preceq R\preceq(1-1/\gamma)I$.

The inner products $\langle a_i,a_j\rangle$ are at most $d$, and $\Pi_t a_t=0$. The other projected inner products are bounded by $V_{ijt}$. To check this take $f_i=b$ and put $x=|S_i\cap S_t|$, $y=|S_j\cap S_t|$. The inner product times $f_if_j$ is at most $\min(x,y)-xy/g$, which is at most both $y(g-x)/g$ and $g/4$. Since the centre belongs to neither set, $g-x\le B-b-1$. For $i=j$ the squared norm is at most $d$ by projection. If also $g\ge2b$, the bound $x(1-x/g)$ increases up to $b$, giving the final alternative. This proves the estimates.

Consequently the last quadratic expression is at most $\sum_{ij} M_{ij}P_iP_j\le\sum_i(1/w_i-1)P_i^2$. Since $f_i\|x_i\|^2=P_i^2+f_i\|z_i\|^2$, this proves \eqref{Initial17:transfer} for the second choice as well.

\paragraph{Energy.} Take the choice with larger $q=\sum w_i$, preferring the second in a tie. Define
\[ \theta=1-\sum_i w_i/f_i,\qquad \mu=\sum_i(1-w_i)/f_i.
\] Then $\theta-\mu=1-\sum_i1/f_i>0$ and the clique loads are at most $1-\theta$. For $j\in S_i$ inequality \eqref{Initial17:pair} gives $e_i+e_j\ge r-2Z-f_i$ since $M_i\cup M_j\subseteq F\cup S_i$. Average over $j\in S_i$ and charge this bound with coefficient $1-w_i$. Each clique point pays at most $\mu$ in total. For \eqref{Initial17:cost} we may therefore use
\begin{align*} L&=3q^2,\\ U&=\sum_i(1-w_i)(r-2Z-f_i)_++(\theta-\mu)E_* +\theta\sum_i f_i(1-w_i).
\end{align*} The last summand retains the energy saving from $1-l_i$ and $1-l_j$ on each missing cross pair, exactly as in \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}.5}. Both secondary positions in a comparison lie in a clique, so one of the four comparisons is omitted.

\subsection{Rigid weights when there is no such clique}

Choose any minimum closed neighbourhood $Y$. On its missing pairs maximize $2\sum u_{ij}-\sum_i l_i^2$ over nonnegative weights. A maximum exists by coercivity. Differentiation gives $l_i+l_j\ge1$ on each missing pair, with equality on every positive packet. In particular the loads are at most one, $q=\sum_i l_i^2$, and \eqref{Initial17:transfer} follows by Cauchy--Schwarz, since
\[ \sum_i P_i^2\le \sum_{ij}(l_i+l_j)x_{ij}^2/u_{ij}.
\] If $q\ge Z+1$, scale down uniformly to $q=Z+1$ and use $L=4q^2$, $U=0$.

Otherwise the top positions $l_i\ge1/2$ consist of $k$ half loads and groups of equal higher loads $v_1<\dots<v_p$. In group $i$ let $h_i$ denote the number of high positions and $b_i$ the number at complementary load $1-v_i$. Positive packets meet only complementary loads. Thus $b_i>h_i$, $v_i=b_i/(h_i+b_i)$ and $q=k/4+\sum_i h_i v_i$. There cannot be just one half load. All other positive loads have been counted. The remaining positions include the centre and have load zero.

Write $t=k+\sum_i h_i$ and $B_i=b_1+\cdots+b_i$. The positions below half form a clique, so $t\ge Z+2$ by the case assumption. A half position misses only top positions, and a high position in group $i$ can additionally miss only the $B_i$ low positions in groups up to $i$. Thus the missing-pair count is at most
\[ m_*=\binom t2+\sum_i h_i B_i .
\] This must reach $BZ$. Successively remove the $Z$ largest loads. The upper bound decreases at the $j$th step by $t-j$ plus the $j$th largest element in the list of $h_i$ copies of $B_i$ and $k$ zeroes. At every step the new upper bound must be at least $B(Z-j)$ and at the last step at least $Z+2$.

For a positive packet on two half positions, \eqref{Initial17:pair} gives $e_x+e_y\ge r+1-Z-t$. For a positive packet between corresponding positions in group $i$, the same bound holds with $t+B_i$ in place of $t$. Weight the first bounds by $u_{xy}$, and the latter by $u_{xy}(1-v_i)/v_i$. Each position pays at most $1-l_x$. Therefore for \eqref{Initial17:cost} use
\[ U=\frac k4(r+1-Z-t)_+ +\sum_i h_i(1-v_i)(r+1-Z-t-B_i)_+ .
\] An upper bound $C_*$ on $\sum_{xy\text{ missing}}(l_x+l_y-1)$ comes from including all allowed missing pairs in the preceding description. Thus take
\begin{align*} C_*&=\sum_i\left[\binom{h_i}2(2v_i-1)+h_i k(v_i-1/2)\right]\\ &\quad+\sum_{j<i}h_i\big[h_j(v_i+v_j-1)+b_j(v_i-v_j)\big], \qquad L=q^2+2C_* .
\end{align*}

\subsection{Nine half positions}

There is one exception to the last cost estimate. When $k=9$ is the entire positive support, we have $Z=2$ and $17\le r\le19$ by $q<Z+1$ and $m_*\ge2B$. Write $W$ for the nine positions. All misses lie in $W$, so $G[W]$ has at most $36-2B$ edges.

For an independent set $J$ of size $j\le5$ in $G$ we have $|N[J]|\ge jr+1$. This is the argument of \hyperref[sec:First42]{\S\ref*{sec:First42}.2}. For $j=a$ use maximality. Otherwise, if it failed we could delete $jr$ points covering $N[J]$, lowering the cap by $j$. Every other colour needs at least $r\binom j2$ edges there by Tur\'an's theorem. Thus the deletion costs at least $jr(r+1)-jr(r+j-2)/2\ge j\binom r2$ edges, contradicting the minimality of the starting graph.

Partition $W$ into $g$ independent sets of size at most five. When $r\ge18$ take $g=2$: a random split of sizes four and five contains at most $2(6+10)/36<1$ internal edges in expectation. When $r=17$ take $g=3$. A random split into triples has at most $4\cdot9/36=1$ internal edge in expectation. In the equality case, two given edges can be made internal at once, by using one triple if they meet or two triples otherwise. Thus a split with zero internal edges exists also in this case.

For a class of size $j$ all closed neighbourhoods contain $Y\setminus W$, a set of size $r+2-9$. Thus their union has at most $r+2-9+\sum_{i\in J}(9+e_i)$ points. The preceding lower bound on the union gives
\[ \sum_{i\in W} e_i\ge E_*'=(9-g)(r-9)-g.
\]

Choose weights giving the nine half loads with minimum support. Their incidence columns are linearly independent, since a dependence would permit perturbation until one column vanishes. A degree-one position in this support must be paired with another such position. Every remaining component is a cycle, by minimum degree two and the rank bound, and this cycle must be odd by independence. Hence all positive weights are $1/2$ or $1/4$.

Declare one arbitrary secondary on each packet. In \eqref{Initial17:transfer} this saves at least $\sum_{ij} x_{ij}^2/B\ge\sum_{ij} x_{ij}^2/(4B u_{ij})$. Thus we can scale the weights up by $s=(1-1/(4B))^{-1}$, giving
\[ q=9s/4,\qquad L=q^2+72(s-1),\qquad U=(1-s/2)E_*'.
\] Indeed the new loads are $s/2$ on $W$ and there are at most $36$ missing pairs.

\subsection{Exact check}

 Enumerate the allowed clique lists and the ordered rigid groups above, stopping each branch at $q\ge Z+1$. For a given $k$ the recursive loop takes all $h_i,b_i$ with increasing ratios $b_i/h_i$, leaving room for the centre. Check the count bounds after the removals at each candidate group list. The threshold case is included separately. After rounding $D$ down and $A,T$ up at six decimal places, the resulting bounds are
\[
\begin{array}{c|r|c|c} \text{case}&\text{profiles}& A+1.56T\ \text{at most}&D-\Phi\ \text{at least}\\\hline C\ \text{clique}&2941&.94290&.05494\\ T\ \text{threshold}&19&.97772&.17425\\ N\ \text{nine halves}&3&.74044&.03232\\ R\ \text{other rigid}&881&.89665&.04361
\end{array}
\] The polynomial is increasing on the nonnegative quadrant, and $A\ge0$ by the independent-support bound and the independence cap. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{First neighbourhoods for 24 to 28 colours}\label{sec:First24}
Use the minimizing graph $G$ and notation of \hyperref[sec:First33]{\S\ref*{sec:First33}} with $24\le r\le28$. Thus $|G|=ar+1$, $Z+3\le a\le a_*$, $Z(Z+3)<r$ and $1\le Z\le3$. Suppose that every $r$-set in every minimum closed neighbourhood misses at least nine pairs.

\begin{thm} At a suitable minimum centre there is a first packet step with clique deficit $D$ and
\[ q_{\rm raw}+\sum_i(1-p_i)\lambda_i\ge Z+G_0,\qquad q_{\rm raw}\le Z+G_0 .
\] At $D=1$ take $\lambda_i=3.35/r^2$ on nonminimum points of the chosen clique and zero elsewhere. Their total is at most $.130$. Use the following values of $1000G_0$.
\[
\begin{array}{c|rrrrr} Z\backslash r&24&25&26&27&28\\\hline 1&850&850&850&850&850\\ 2&840&845&850&850&850\\ 3&780&790&795&800&805
\end{array}
\] At $D\ge2$ take $\beta=\gamma/r^2$, $\lambda_i=\beta e_i$, where $e_i=\deg_G(i)-(r+Z-1)$. For $Z=1,2,3$ use $\gamma=0,2.50,3.35$ respectively. The corresponding total costs are at most $0,1.25,.83$. Use $G_0=.85$, except that $G_0=.80$ when $Z=3$ and $D\ge3$, or when $Z=2$, $r=24$ and $D\ge5$.
\end{thm}

All costs are on the closed neighbourhood $Y$ being deleted. The usual primal bound $3j_{\rm raw}\ge4q_{\rm raw}-(Z+D)$ applies to the flexible mass meeting the clique support.

\subsection{The large clique case}

If some clique $C$ of order $r-1$ contains a minimum point, use the fixed-clique step of \hyperref[sec:First33]{\S\ref*{sec:First33}.1}. Use the proof of \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}} with $Z+1$ exterior neighbours at each centre in place of five and $H=9$ throughout. In particular $x_i^2\le(Z+.85)/H<1$ and $T_0\le(Z+1)/H<1$. The lists have length $Z+1$, and the disjointness condition becomes
\[ n_1+\cdots+n_j+P\le r-1+\binom{Z+1+j}2 .
\] The rational tests below give the $D=1$ table.

Otherwise no minimum closed neighbourhood contains such a clique, as it would include the centre by the hypothesis on $r$-sets. Henceforth $D\ge2$ in the fixed-point construction, and $0\le t\le D-2$. We have $(Z+.85)/.4999^2<r-1$ for normalization and the diagonal terms suffice for $D\ge3Z+4$.

\subsection{Choosing a minimum centre}

Let $N=ar+1$, $d=r+Z-1$, and use $E=E(a)$ from \hyperref[sec:First42]{\S\ref*{sec:First42}} as an upper bound on $\sum e_i$. Let $\epsilon=1$ for $Z=3$, $a=7$, $r\ge25$, and $0$ otherwise. Put
\[ H_0=r-8,\qquad f_i=\begin{cases} e_i & \epsilon=0,\\ (\min(e_i,H_0)-1)_+ & \epsilon=1 . \end{cases}
\] Choose a minimum centre minimizing $\sum_Y f_i$. For $\epsilon=0$ the argument of \hyperref[sec:First29]{\S\ref*{sec:First29}.2} gives
\[ \sum_Y f_i\le J=\begin{cases} \min(E,\lfloor(d+1)E/(N-E)\rfloor)&E<N,\\ E&E\ge N . \end{cases}
\] For $\epsilon=1$ we have $0<E<N$. If exactly $v$ vertices have positive excess, then
\[ (N-v)\sum_Y f_i\le\sum_i f_i(d+e_i) \le \min\bigl((d+H_0)(E-v),(H_0-1)(vd+E)\bigr).
\] The first upper bound uses $f_i(d+e_i)\le(d+H_0)(e_i-1)_+$. The second uses $f_i\le H_0-1$ on the $v$ contributing vertices. In this case use the bound
\[ J=\max_{1\le v\le E}\left\lfloor \frac{\min((d+H_0)(E-v),(H_0-1)(vd+E))}{N-v}\right\rfloor .
\] This covers $v=0$ as well.

\subsection{Conditioning on the clique}

Use $K=D+Z$, $M=r-D-1$, $n=K-t$, $B_0=r-K$ and $b=r-D-2Z+1$. Use the ordered miss counts $m_1,\dots,m_n$ of \hyperref[sec:First36]{\S\ref*{sec:First36}.2}, and assign zero misses to ties. Put $e'_i=\min(e_i,(B_0-m_i)_+)$ on $Y\setminus C$. Suppose $\ell\le\sum_C f_i\le h$, where $0\le\ell\le h\le J$. Then
\[ \sum_{Y\setminus C} e'_i\le E_* = \begin{cases} J-\ell & \epsilon=0,\\ \min(E,J+K)-\ell & \epsilon=1,\ K\ge8,\\ E-\ell & \epsilon=1,\ K<8 . \end{cases}
\] Indeed every $e'_i\le1+f_i$ if $B_0\le H_0$ in the clipped case.

Let $L_0=0$, $L_x=(b-x-\epsilon-\lfloor h/x\rfloor)_+$ for $x>0$. If point $i$ misses $x>0$ points in $C$, then for each missed $j$ we have $e_i+e_j\ge b-x$ by \hyperref[sec:First29]{\S\ref*{sec:First29}.3}. At $\epsilon=0$ some such $e_j\le\lfloor h/x\rfloor$. At $\epsilon=1$ we have $b-x\le H_0$, so truncating both excesses at $H_0$ keeps the inequality valid, and some truncated $e_j$ is at most $1+\lfloor h/x\rfloor$. In particular
\[ L_{m_i}\le\min(e_i,f_i+\epsilon),\qquad \sum_{Y\setminus C} L_{m_i}\le J+\epsilon K-\ell .
\] At $\epsilon=0$ also exclude positive $x<b-J$ and use the optional multiplier of \hyperref[sec:First29]{\S\ref*{sec:First29}.3} with $J$ as the total excess bound in $Y$.

\subsection{Sharing the clique cost}

Apply \hyperref[sec:First36]{\S\ref*{sec:First36}.2} with its notation $B,\sigma,A,\Phi_i,\Phi'_i,q$. In particular $A\ge\beta\ell$. For $x=m_i>0$ and $p\ge1/B$ put
\[ d_x=1/x-1/B,\quad H=\frac{p}{p+d_x},\qquad R=(p-H/x)\beta\ell .
\] Retaining all clique costs in the averaging calculation gives
\[ \Phi_i+pA\ge H+(1-H)\lambda_i+(p-H/x)\sum_C\lambda_j \ge H+(1-H)\lambda_i+R ,
\] since $p-H/x\ge0$. We use two variants of the minimum test.

\paragraph{Variant I.} As in \hyperref[sec:First36]{\S\ref*{sec:First36}}, subtract $\beta e'_i/2$ from the diagonal cost on the exterior, including ties. Then $\Phi'_i\ge q$ and for $x>0$,
\[ \Phi'_i+pA\ge H-(H-\tfrac12)_+\beta(B_0-x)_+ + R .
\] Restore at least $\beta X(s)/2$ for $s=\sum_i m_i$ at the end, using $X(s)$ of that section.

\paragraph{Variant II.} Keep the full diagonal cost. Use
\[ \Phi_i\ge q+\beta L_x/2,\qquad \Phi_i+pA\ge H+(1-H)\beta L_x+R \quad(x>0).
\] Omit the final correction. One may add $\mu L_x$ to each price and $\mu(J+\epsilon K-\ell)$ to the budget for any $\mu\ge0$.

\paragraph{Finite comparison.} Apply the minimum recurrence of \hyperref[sec:First36]{\S\ref*{sec:First36}} with the same prefix bounds and the actual $a$, using $E_*$ in the final prefix test of the independent-set inequality. For a uniform share use $p=1/n$ if $d_x\le1/n$, and otherwise interpolate between the diagonal and $p=d_x$ with weight $1/(nd_x)$ on the latter. For the affine test restrict to $A\ge\beta\ell$ and use both endpoint checks as before. All choices use $x=0$ only through its diagonal cost.

At $(r,Z,D,t)=(25,3,4,2)$ require $m_{D-t}\ge3$ in the recurrence. The prefix bound gives $m_{D-t}\ge2$ there. For equality at two use the projected covariance test of \hyperref[sec:First36]{\S\ref*{sec:First36}.4}, taking $Z=3$, $u=3$ and replacing $.85$ by $.80$. This handles the omitted lists.

\subsection{Verification}

 Use exact fractions for the contact lists and projected covariance estimates. The minimum recurrence checks $4191$ tuples $(r,Z,D,t,a)$, starting with $[\ell,h]=[0,J]$. For $Z\le2$ use Variant I and the optional multiplier of \hyperref[sec:First29]{\S\ref*{sec:First29}}. At $Z=3$ try Variant I and then Variant II with $10^6\mu=0,2000,6000,15000$. If needed bisect the integer interval $[\ell,h]$ and check both subintervals. This requires $192\,647$ minimum tests including $192\,131$ full recurrences.

The rounding convention is that of \hyperref[sec:First42]{\S\ref*{sec:First42}}. In particular, for the affine tests and uniform tests with $p=1/n$ one may bound $H$ below by $v/10^6$ for $v=\lfloor10^6 H\rfloor$, and above by $(v+1)/10^6$ in subtractions. For $R$ use the integer numerator $\lfloor10^6p\rfloor-\lceil(v+1)/x\rceil$ as a lower bound on $10^6(p-H/x)$. The multipliers and budgets use integer millionths. All divisions with proof significance use integer comparisons. This verifies the lower bounds before thinning, and thinning gives the claimed range of packet masses. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{First neighbourhoods for 29 to 32 colours}\label{sec:First29}
Use the minimizing graph $G$ and notation of \hyperref[sec:First33]{\S\ref*{sec:First33}} with $29\le r\le32$. Thus $|G|=ar+1$, $Z+3\le a\le a_*$, $Z(Z+3)<r$ and $1\le Z\le4$. Suppose that every $r$-set in every minimum closed neighbourhood has at least nine missing pairs. At $Z=4$ this follows from \hyperref[sec:Private2]{\S\ref*{sec:Private2}}, which gives at least $14,14,15,16$ respectively for all $r$-sets.

\begin{thm} At a suitable minimum centre there is a first packet step with clique deficit $D$ and
\[ q_{\rm raw}+\sum_i(1-p_i)\lambda_i\ge Z+G_0,\qquad q_{\rm raw}\le Z+G_0 .
\] At $D=1$ use the following gains in thousandths, taking $\lambda_i=0$ except at $Z=4$.
\[
\begin{array}{c|rrrr} Z\backslash r&29&30&31&32\\\hline 1&845&845&850&850\\ 2&825&825&830&835\\ 3&770&775&780&795\\ 4&750&765&770&785
\end{array}
\] At $D=1$, $Z=4$ take costs $3.35/r^2$ on the nonminimum points of the chosen clique and zero elsewhere. Their total is at most $.112$. The alternative costs and gains of \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}} are also available.

At $D\ge2$ the gain is $.85$. Use zero costs except at $Z=3$, when $\lambda_i=2.50 e_i/r^2$ and $\sum_i\lambda_i\le.75$, where $e_i=\deg_G(i)-(r+Z-1)$.
\end{thm}

Throughout the proof, all costs are on the closed neighbourhood $Y$ being deleted. As in \hyperref[sec:First33]{\S\ref*{sec:First33}}, the primal test gives $3j_{\rm raw}\ge4q_{\rm raw}-(Z+D)$ on the flexible mass meeting the clique support.

\subsection{The case of a large clique}

If some clique $C$ of order $r-1$ contains a minimum point, use the fixed-clique step of \hyperref[sec:First33]{\S\ref*{sec:First33}.1}. For $Z=4$ this is precisely \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}}. For $Z\le3$ use a minimum centre in $C$ and the covariance bound with the leading term of $J$ kept separate as in \hyperref[sec:First33]{\S\ref*{sec:First33}}. The computation below gives the first three rows.

Otherwise no minimum closed neighbourhood contains such a clique, as it would include the centre. Henceforth $D\ge2$ in the usual fixed-point construction, and $0\le t\le D-2$. We have $(Z+.85)/.4999^2<r-1$ as required for the normalization, and $D\le3Z+3$ suffices by the diagonal terms.

\subsection{Choosing the centre}

Put $N=ar+1$, $d=r+Z-1$, $E=\sum e_i$, and let $m$ be the number of minimum points. The bound $E\le E(a)$ of \hyperref[sec:First42]{\S\ref*{sec:First42}} still applies.

\paragraph{Four units of degree excess above $r-1$.} When $Z=4$ we have $a=7$. Choose a minimum centre minimizing $s=\sum_{i\in Y} e_i$. Each minimum point sees total excess at least $s$, even after capping each term at $s$. Summing yields
\[ sm\le\sum_{e_i>0}\min(e_i,s)(d+e_i) \le(d+1)E+s(E-N+m).
\] Since $E(a)<N$, this gives
\[ s\le\left\lfloor\frac{(d+1)E(a)}{N-E(a)}\right\rfloor \le s_*, \qquad (s_{29},s_{30},s_{31},s_{32})=(4,11,11,11),
\] where $s_*=s_r$.

\paragraph{Three units.} When $Z=3$, put $H_0=r-10$ and $f_i=(\min(e_i,H_0)-1)_+$. Choose a minimum centre minimizing $\sum_{i\in Y} f_i$. Each point contributing a positive term has at most $\min(m,d+e_i)$ minimum neighbours. If $e_i>H_0$, the latter bound need not be as small as $d+H_0$. For this reason we use the following estimate, charging the extra neighbours to the degree excess beyond the cutoff:
\[ f_i\min(m,d+e_i)\le(e_i-1)_+\min(m,d+H_0).
\] Indeed $\min(m,d+x)/(x-1)$ is nonincreasing for $x>1$. The choice of centre thus gives
\[ \sum_{i\in Y} f_i\le(E-N+m)\min(1,(d+H_0)/m) \le (E-N)_++d+H_0 .
\] For $K=D+Z\ge10$, the truncated excesses $e'_i=\min(e_i,(r-K-m_i)_+)$ of \hyperref[sec:First36]{\S\ref*{sec:First36}.2} satisfy
\[ \sum_{Y\setminus C}e'_i \le K+(E(a)-N)_++2r+Z-11 .
\] This holds because $e'_i\le1+f_i$. For $K<10$ we use just $E(a)$. At $Z=1,2$ take any minimum centre.

\subsection{A further test for four units}

At $Z=4$ write $M=r-D-1$ and $b=r-D-2Z+1$. For a point $i$ outside $C$, suppose it misses $x=m_i>0$ points in $C$. If $j$ is one of them, $|N[i]\cup N[j]|\ge2r+1$ by minimality as in \hyperref[sec:First42]{\S\ref*{sec:First42}.2}. Their closed neighbourhoods have at least $r-D-x$ common points in $C$. It follows that
\[ (b-x)_+\le e_i+e_j .
\] Thus no positive $x<b-s_*$ is allowed. Also, multiplying by $\min(x,K)$, averaging over the $x$ choices of $j$ and summing over $i$ gives
\[ \sum_i \min(m_i,K)(b-m_i)_+\le K\sum_Y e_i\le K s_* .
\] In fact each $e_i$ outside $C$ has coefficient at most $K$, and each $e_j$ in $C$ can contribute at most one per exterior point.

\subsection{The checks for $D\ge2$}

Use the minimizing recurrence in \hyperref[sec:First36]{\S\ref*{sec:First36}.2}, with the following changes.
\begin{itemize}
\item At $Z=4$ start the palette bound at the stated improved value. When bounding the final prefix by the independent-set calculation, replace the global bound $E(a)$ by $s_*$. Exclude the forbidden positive entries of Subsection~3. We may add $\mu\min(x,K)(b-x)_+$ to each price and $\mu K s_*$ to the budget for any $\mu\ge0$. This is valid by the last displayed inequality. Try $10^6\mu=0,500,1500,3000$.
\item At $Z=3$, $K\ge10$, the same final prefix calculation uses the smaller of $E(a)$ and the new truncated excess bound of Subsection~2. This is valid since that calculation only needs a bound on the truncated excess sum.
\item When $Z=3$, $r\le30$, $D=4$ and $t=1,2$, require $m_{D-t}\ge3$ in the minimizing recurrence. For smaller values use \hyperref[sec:First36]{\S\ref*{sec:First36}.4} with $Z=3$ in place of four. Indeed the prefix bound still leaves only $(t,m_{D-t})=(1,1)$, $(1,2)$ or $(2,2)$. All the projection formulas apply unchanged.
\end{itemize} This gives the desired gains before thinning, hence the claim.

\paragraph{Verification.} We check contact and projected covariance conditions first and then the minimum recurrences. The first comparison covers $246$ ordinary contact cases and six projected covariance cases. The minimum recurrences cover $4770$ tuples $(r,Z,D,t,a)$ using $18\,954$ minimum tests, including $18\,200$ full recurrences. The multiplier charges are integer multiples of $10^{-6}$ and the products stay within the safe integer range as in \hyperref[sec:First42]{\S\ref*{sec:First42}}. Together with \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}} this verifies the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Prefix bounds and two threshold ties}\label{sec:Gain26}
Use \hyperref[sec:First24]{\S\ref*{sec:First24}} with $26\le r\le28$, $Z=3$ and $a=7$. Thus every $r$-set in a minimum closed neighbourhood has at least nine missing pairs. We treat its $D\ge2$ branch, so each such neighbourhood has clique number at most $r-2$.

\begin{thm} In this branch take $G_0=.860$ in the first-step conclusion of \hyperref[sec:First24]{\S\ref*{sec:First24}}, keeping $\beta=3.35/r^2$ and $\lambda_i=\beta e_i$. All its other bounds hold.
\end{thm}

As there, choose the centre minimizing the sum of $f_i=(\min(e_i,r-8)-1)_+$ in its closed neighbourhood $Y$, so this sum is at most $J$ of Subsection~2 there. We have $\sum_Y\lambda_i\le.83$, and $(3+.860)/.4999^2<r-1$. Write $q=.2499$, $K=D+3$ and $M=r-D-1$. Diagonal costs suffice when $D\ge13$. Consider $2\le D\le12$ with $0\le t\le D-2$ ties. The strict clique is $C$ of size $r-D$. Use the same $m_1,\dots,m_n$ as in that section, ordering the $n=K-t$ remaining positions by the numbers missed in $C$. Each tie has zero misses there.

\subsection{Pressure on every prefix}

Use the minimum tests of Subsections~3--4 of \hyperref[sec:First24]{\S\ref*{sec:First24}} with the following additional prefix bounds. Suppose $\ell\le\sum_C f_i\le h_0$. Take the $t$ ties and first $i$ other positions in the order above. Put
\[ h=t+i,\quad s_i=\sum_{\nu=1}^i m_\nu,\quad B_1=\min(r-K,r-8),\qquad R_i=\max\{9{\bf1}_{h=D},(r-1)(h-D)\}-\binom h2.
\] Among these $h$ positions there are at most $s_i-R_i$ edges, by applying the two missing-pair bounds to their union with $C$. Use weights $(B_1-m_x-e_x)_+$ on these positions. The sum of the weights is at least $hB_1-s_i-(J-\ell+h)$, by truncating excesses at $r-8$. As in \hyperref[sec:First42]{\S\ref*{sec:First42}.2}, any independent subset has total weight at most $M$, since $a=2Z+1=7$. Applying the same random-order bound within this prefix gives
\[ s_i\ge \left\lceil\frac{j(hB_1-J+\ell-h)+B_1R_i-\binom{j+1}2M}{j+B_1} \right\rceil\qquad(1\le j\le h).
\] Add these bounds throughout the recurrence. When $D=4,t=2$ impose $m_2\ge3$ there. The original prefix condition is $m_1+m_2\ge9-\binom42+\binom22=4$, so only $m_1=m_2=2$ needs separate treatment.

\subsection{Using the tied vectors}

Now $D=4,t=2$ and $m_1=m_2=2$. With $B=r-1$, write $x=m_3,y=m_4,z=m_5$. We have
\[ 2\le x\le y\le z\le M,\qquad 4+x\ge B-9,\qquad 4+x+y\ge2B-14,\qquad s=4+x+y+z\ge3B-20.
\] The two ties are adjacent. This accounts for the only edge among the first two positions and the ties, by equality in the prefix bound. Hence each tie forms an independent triple with the first two positions. Their closed neighbourhoods cover at least $3r+1$ points, but at most $|C|+3K+4+\sum e_i$ over that triple. Thus for either tie $v$
\begin{equation} e_1+e_2+e_v\ge2r-20.
\end{equation} There are at most $s-3B+21$ edges outside $C$ in $Y$. Consequently, if $a_i$ counts ties adjacent to position $i$, $\sum_{i=1}^5 a_i\le\min(6,s-3B+20)$.

Use the dual vectors $g_i$ and costs $\Phi_i=\|g_i\|^2+\lambda_i$ of \hyperref[sec:First36]{\S\ref*{sec:First36}}. For the ties $v$ let $\alpha_v\in[0,1]$ be their rank coefficients. Write
\[ \zeta=\sum_v\alpha_v g_v,\qquad A=\sum_{j\in C}\Phi_j+ \frac{\|\sum_{j\in C}g_j+\zeta\|^2}{B-|C|}.
\] The actual denominator subtracts also $\sum_v\alpha_v^2$, so $Q\ge A+\sum_v\Phi_v+\sum_{i=1}^5\Phi_i$. The tie threshold gives $\|g_v\|\le1/2$ and $\Phi_v\le1/4+\lambda_v/2$. Also $\Phi_i\ge q+\lambda_i/2$ at every position outside $C$.

Fix such a position $i$ other than the ties with $m=m_i$ misses. Let $b$ be the mean vector on its missed subset and $V$ the sum of squared deviations there. Then for $d=1/m-1/B$,
\[ A-\sum_C\lambda_j \ \ge\ V+\|b+\zeta/B\|^2/d+\|\zeta\|^2/B.
\] Indeed augment the clique to $B$ vectors with sum $-\zeta$ by adding equal vectors. Centre all $B$ vectors, then apply Cauchy--Schwarz separately on the $m$ and $B-m$ points. Average the missing constraints as in \hyperref[sec:First36]{\S\ref*{sec:First36}.2}, splitting $g_i+b$ into $g_i-\zeta/B$ and $b+\zeta/B$. For $p\ge1/B$, $H=p/(p+d)$, this gives
\[ \Phi_i+pA\ \ge\ H+(1-H)\lambda_i+ 2\langle g_i,\zeta\rangle/B .
\] The dropped terms $(p-H/m)\sum_C\lambda_j$ and $(p-1/B)\|\zeta\|^2/B$ are nonnegative.

Put $g=\max(q,H-pA)$ and define
\[ L(g)=g-\tfrac2B(g-3/4)_+,\qquad w=(1-2/B)\min(1/2,1-H).
\] We claim
\begin{equation} \Phi_i\ge L(g)+w\lambda_i- \frac{a_i}{B}-\frac{\sum_v\lambda_v}{2B}.
\end{equation} For $\Phi_i\ge1$ this follows since $\lambda_i\le1$ and $g+\min(1/2,1-H)\lambda_i\le1$. Otherwise each adjacent tie has $2\alpha_v\langle g_i,g_v\rangle\ge-1$. For a missed tie the missing constraint gives $2\alpha_v\langle g_i,g_v\rangle\ge-(\Phi_i-3/4)_+-\lambda_v/2$. Combining these bounds with the diagonal estimate yields
\[ \Phi_i+\tfrac2B(\Phi_i-3/4)_+ \ge g+\min(1/2,1-H)\lambda_i-a_i/B-\sum_v\lambda_v/(2B).
\] The inverse function on the left is at least $L$, whose slopes are between $1-2/B$ and $1$. This proves (2).

Use the same $p$ and $w=w_2$ on both positions with two misses, and any permitted shares on the tail. Summing (2), the ties retain at least $2q+(\tfrac12-\tfrac5{2B})\sum_v\lambda_v$. This coefficient on the sum suffices to pay $w_2\min_v\lambda_v$ because $w_2\le1/2$. By (1),
\[ Q\ \ge\ A+2q+\sum_{i=1}^5 L(g^{(i)}) +w_2\beta(2r-20)-\frac{\min(6,s-3B+20)}{B}. \tag{3}
\]

\subsection{Arithmetic}

 Subsection~1 uses the same tests, multipliers and integer rounding as \hyperref[sec:First24]{\S\ref*{sec:First24}}. It covers $198$ parameter tuples with $74\,533$ minimum tests, including $74\,464$ full recurrences. Direct substitution checks (3). It suffices to take $A\in[0,3]$ by the seven diagonal terms. Divide this interval into pieces of width $1/1024$. For each $m$ select $p$ a multiple of $1/4096$ by rounding $\sqrt{d/A_{\rm mid}}-d$, raised to at least $1/B$. Use the right endpoint in $H-pA$ and the left endpoint for the additive $A$. Round $H$ below and $1-H$ below separately, using integer millionths, and round all contributions outwards. For each $r$ the $254\,976$ checks of (3) give the lower bounds $3.876911,3.903581,3.928121$ respectively. These dual bounds and the usual thinning prove the theorem. \unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The induction for 19 to 23 colours}\label{sec:Extension23}
Use \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}, with the changes below. In particular $r$ is the number of colours, $b$ an independence cap and $A,T$ the energy and excess length in the weighted argument. 

\subsection{Weighted assertion}

The rows give $10^5(p,w_0,n,g,t,y,m_0,j,K)$ for the potential $\Phi$ of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}. {\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{c|rrrrrrrrr} 19&150245&26281&30200&216687&43423&189940&102270&143230&0\\ 20\text{--}21&150358&23520&30200&216498&26696&195118&100425&175420&0\\ 22\text{--}23&145200&19876&38377&214851&61234&150852&99346&139948&0
\end{array}
\]}
\begin{thm} For $19\le r\le23$ and $b\le10$, under the two tests of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} with positive integer lengths, suppose
\[ D\le1.92,\qquad A\le A_*,\qquad A+1.455T\le .932,
\] where $A_*=.782,.799,.815$ for the three rows respectively. Then $D\le\Phi(A,T)<1.92$.
\end{thm}

Follow \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} with $1.92$ replacing $2.07$, and the new $A_*,\kappa=1.455,U=.932$. In particular $z<.19$ and the union estimate of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} applies without change. Use $\gamma$ as in \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}, so that $\min(.12,2.84\delta)=.12$. Replace $2.74$ in the price on $H_i$ by
\[ h_0=2.74+\xi(A-.15)_+,\qquad \xi=1.32\quad(19\le r\le21),\qquad \xi=.8\quad(22\le r\le23).
\] We will permit a further increase before making the step.

\subsection{Paying for discarded excess}

In the proof of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}.4} use $a'=A-(2-\eta q)q\ge A'+2W_H$ as there. The final $2pW_H$ term can be replaced by $2p_2 W_H$, where
\[ p_2=p+w_0a'+na'^2+q(t+ya')+j q^2.
\] Indeed the new excess length $T+q-\Delta$ is at least $q$. The average $A$-slope from $A'$ to $a'$ at that length is bounded below by $p_2$, by expanding the polynomial. Thus check $2p_2(1-\delta L)\ge h_0$. Apply the tests of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} with this one replacement. Split $[0,Q]$ into 16 equal parts. For each part $[q_-,q_+]$ use $a'\ge(x-2q_+)_+$, $q\ge q_-$ and the worst bounds $L(x,v)$ and $h_0(X)$, with the notation for boxes in \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}. The numbers of terminal boxes, with rows as in \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}, are
\[
\begin{array}{r|rrrrr} 19&290&341&167&206&105\\ 20&278&270&174&197&108\\ 21&205&203&123&116&72\\ 22&182&173&144&158&99\\ 23&128&121&93&94&68
\end{array}
\]

If $A\ge.55$ we may use the following refinement. For $0\le u\le z$ put
\[ x_1=(A-2u+1.98u^2)_+,\quad x_2=(x_1-2\mathcal H)_+,\quad \mathcal H=\sum_iw_i H_i ,
\]
\[ p_3(u)=p+w_0(x_1+x_2)+n(x_1^2+x_1x_2+x_2^2) +u(t+y(x_1+x_2))+ju^2 .
\] Use the price $\delta h_* H_i$ where
\[ h_*=\max\{h_0,\,2(1-.8\delta)\min_{0\le u\le z}p_3(u)\}
\] in this range and $h_*=h_0$ otherwise. This depends only on the input graph and its chosen neighbourhood. To justify it, $T\le .382/1.455$, so in all five rows of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}
\[ L\le .328\cdot23\cdot.19^2+1.1\cdot.19+.019+ .8(1.045+.263/2)\cdot.263<.8
\] if $Z\le.19$. Use $Z$ at most $.19$ when evaluating this bound. With the rounded bounds of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}, $\eta\ge1.98$. Thus at $u=q$ one has $a'\ge x_1$ and $a'-2W_H\ge x_2$. Instead of using the average slope from $A'$ to $a'$, use just the last $2W_H$ of that interval. Its average slope is at least $p_3(q)$, so the new price is also covered. All uses of $2.74$ in the loss and payment inequalities of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}} now use $h_*$.

\subsection{Optional local allowances}

Apply \hyperref[sec:Low19]{\S\ref*{sec:Low19}} and \hyperref[sec:High32]{\S\ref*{sec:High32}} for the loss estimate of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}. The dual prices there may always use a lower rate for the $H_i$ terms after the full-price cost has been taken. If $R>0$ there has been no thinning, so the same certificates apply.

For certain ranges of $a$ an additional constant choice of $L$ is useful. The following table lists $\eta_0,\omega$ for these choices in the notation of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}}.
\[
\begin{array}{c|rr} a&\eta_0&\omega\\\hline {[1.16,1.28]}&2.175&1.12\\ {[1.28,1.45]}&2.267&1.02\\ {[1.45,1.65]}&2.364&.87\\ {[1.65,1.8]}&2.427&.8\\ {[1.8,2.15]}&2.547&.565\\ {[2.15,2.6]}&2.640&.265\\ {[2.6,4]}&2.667&2
\end{array}
\] These estimates follow from \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}}. For right endpoint $a_+$ up to $2.6$, take $j_0=(4-a_+)/3$ and round $3-j_0^2-(1-j_0)^2/2$ up for $\eta_0$ and $2-2a_+/3$ down for $\omega$. The last row uses the unconditional saving. Use the larger of any available allowances with its own row of coefficients.

 To specify the auxiliary bounds without listing repeated entries, use the following finite rule.
For each row take $(u,v)$ among
\[
\begin{gathered}
 (400,120),(500,150),(550,0),(600,80),(600,140),\\
 (640,170),(680,50),(680,100),(720,0),(720,80).
\end{gathered}
\]
Omit pairs with $u+1.455v>932$.
Within a row an entry $[u,v,(L_i)_i]$ allows $L=L_i/1000$ when $L_i>0$, $1000A\ge u$, $1000T\ge v$ and $1000z$ is at most the corresponding value in
\[ 125,\ 135,\ 142,\ 148,\ 153,\ 158,\ 163,\ 168,\ 173,\ 180,\ 190 .
\] Indeed apply the very same box proof of Subsection~2 on the smaller range with $Z$ also capped at the stated upper limit on $z$, and use constant $L$ throughout, including at the lower endpoints. At the first cutoff try $L_i=790,770,\ldots,310$ in decreasing order.
At each successive cutoff start with the last successful value. For each trial take the rectangle with lower corner $(u,v)/1000$, upper bounds $A_*$ and $(.932-u/1000)/1.455$ for $A,T$, and the invariant restriction $A+1.455T\le.932$. Use mesh $10^{-8}$ with outward rounding. Where a test is inconclusive, bisect a longest side, taking the first coordinate in a tie and rounding a midpoint down on the grid. Retain the first value for which every box closes within fourteen levels. If none succeeds, use zero here and at subsequent cutoffs. A zero gives no additional allowance. All are at most $.79$ and $\eta\ge1.98$. This completes the induction once the local estimates below are established.

\subsection{Further bounds for large neighbourhoods}

To exploit this bound make the following additions to \hyperref[sec:High32]{\S\ref*{sec:High32}}. Test the conditions for the supplementary table against $A_-,v_-,z_+$. For a range of $r$ use the least among the available maxima. Either prove the original bound or use this constant $L$ with $D_0=\delta L$. Equivalently one can assume failure with every permissible allowance, making the choice separately on each box. In the constant case the $C_0$ term in the curvature correction is unnecessary.

To bound $\delta h_*$ from below, when $r$ is fixed and $A_-\ge .55$, compute a lower bound on the minimum of $p_3$ using $\widehat H=(g_{*,+}-(b+d_*)z_-)_+$ as an upper bound on $\mathcal H$. Split $[0,z_+]$ into 32 equal parts, use $x_1\ge(A_--2u_++1.98 u_-^2)_+$ and $x_2\ge (x_1-2\widehat H)_+$ and the lower bound on $u$ in the positive terms. Use the larger of this lower price bound and the earlier one. A lower price than either may still be used.

Finally, in the overlap estimate at $\mu=1$, take $F_+$ in place of $F_-$ in both quadratic expressions $Q$ in \hyperref[sec:High32]{\S\ref*{sec:High32}.3}, requiring $1-k_+-z_++2\epsilon\ge F_+$. Put $a_0=1-k_-+\epsilon-F_-$. Add to the scalar upper bound
\[ (F_+-F_-)\big[2Bu(\xi_0+u a_0)+Ju_2(\xi_2+u_2a_0)-k_- m_x\big]_+ .
\] Indeed one could use the true $F$ throughout $Q,M_f$. Replacing it by $F_+$ in $Q$ can decrease $BQ+JQ_2$ by at most $(F_+-F)$ times the sum of the first two terms in brackets, by differentiation. In $M_f$ this substitution increases the scalar upper bound by $k m_x(F_+-F)$. The formula also covers the option of taking zero instead of the independent-set term, when $m_x=0$. The correction is constant on the box for each interval of $f$ with its chosen $h$.

\subsection{Starting from a colouring}

Take the minimizing graph of \hyperref[sec:Extension32]{\S\ref*{sec:Extension32}.5}. Its parameter $a<r/2$ gives $a-1\le10$. Since $Z(Z+3)<r$ we need only $Z=1,2,3$. The last of these is impossible by \hyperref[sec:Rows19]{\S\ref*{sec:Rows19}}. Use the profile calculation of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}} with the changes below. We use only the individual bounds on $A,T,D$, independent of any trial polynomial.

When there is a clique of order $r-1$ in a minimum neighbourhood, use the centre selection of that section. The smallest miss count $f_1$ into the clique is at least four, by \hyperref[sec:Cap19]{\S\ref*{sec:Cap19}} and \hyperref[sec:Cap21]{\S\ref*{sec:Cap21}} at $Z=1$, and by \hyperref[sec:Private2]{\S\ref*{sec:Private2}} at $Z=2$. For $Z=1$ with $f_1=4,5$ use \hyperref[sec:Disjoint19]{\S\ref*{sec:Disjoint19}}. For $Z=2$ with $f_1=4,5$ use \hyperref[sec:Schur19]{\S\ref*{sec:Schur19}}. At $Z=2$ and $r\le21$ use \hyperref[sec:Fisher19]{\S\ref*{sec:Fisher19}} for the remaining clique lists. The centre changes there cover the case where a different minimum point has smallest miss count four or five. Use the original clique rows in all other cases.

For the rigid profiles the exceptional nine half positions could occur here only at $r=19$ with $Z=2$. The palette bound requires all 36 pairs among those positions missing, impossible since $a\le7$ by \hyperref[sec:Cap19]{\S\ref*{sec:Cap19}}. In the threshold case, where mass is reduced to $Z+1$, improve $4q^2$ to $3q^2$ in the vertex units of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}}. Indeed every positive packet has endpoint loads summing to one before scaling, by optimality, and therefore has an endpoint with load at most one half both before and after scaling. Designate such an endpoint as flexible. The transfer bound for rigid weights still suffices and the internal cost inequality of \hyperref[sec:Initial24]{\S\ref*{sec:Initial24}.2} applies.

We test all these profiles, rounding the improvement in the threshold case down to millionths. The hypotheses on $A,T$ hold. We obtain the following counts and lower bounds, rounded down, on $10^6(\min(D,1.92)-\Phi(A,T))$.
\[
\begin{array}{c|rrrrr} r&19&20&21&22&23\\\hline N&621&642&673&708&753\\ &3092&24857&14887&19985&22887
\end{array}
\] After scaling if necessary this contradicts Subsection~1, by the local estimates proved below.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Splitting ties at the fixed point}\label{sec:Credit23}
We give the final prices and the large neighbourhood checks for \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}}. Use \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}} and \hyperref[sec:Extra32]{\S\ref*{sec:Extra32}} as specified here, and keep the notation of \hyperref[sec:High32]{\S\ref*{sec:High32}}. The prices are chosen before computing the fixed point. In particular their choice does not depend on $a$ or on the allowance eventually used.

\subsection{A continuous construction with two coordinates}

We want to count \emph{all} the mass of the missed part of $C$, even where the fixed point coordinate is very small. In the proof of \hyperref[sec:SDP]{\S\ref*{sec:SDP}.3} take the variable of the Brouwer map to be $u\in[0,1]^Y$, and put
\[ t_i=(2u_i-1)_+,\qquad d_i=\min(1,2u_i).
\] Use $t$ in the matrix and $B_*$ throughout, but use $d$ in the prices
\[ F_i^\circ=\left(\sum_{j\in Y} M_{ij}w_jd_j-z\right)_+,\qquad \lambda_i^*=\delta\left(\gamma'(\ell_i-1)+h_*H_i+2.74F_i^\circ\right).
\] Here $\gamma'$ is given in Subsection~2 and $h_*$ is from \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}}. Use the same continuous regularized dual selection as in \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}}. Return the vector defined by the original interpolating rule on $s_i=2\|g_i\|^2+\lambda_i^*$ at threshold $1/2$. At each fixed point the support of $u$ is a clique, hence so is the support of $t$. All primal bounds follow as before. Take the limit as in the original proof. Then $d_i>0$ implies $s_i\le1/2$, and $t_i<1$ implies $s_i\ge1/2$. The support of $d$ remains a clique.

At each vertex with $0<d_i<1$ divide it into two adjacent copies with identical closed neighbourhoods and lengths, giving them the fractions $d_i,1-d_i$ of its weight. Both have $t_i=0$ and $s_i=1/2$. Put the first copy in $C$, the other off $C$. Include all points with $d_i=1$ in $C$ and no others. The minimum neighbourhood $Y$ is understood with the same divisions. Thus $C$ is a clique containing the support of $t$, with $s_i\le1/2$ there and $s_i\ge1/2$ off it in $Y$. The tie condition on $C$ where $t_i<1$ still holds. Most importantly,
\[ F_i^\circ=0\quad(i\in C),\qquad F_x^\circ=(f_x-z)_+ \quad(x\in Y\setminus C).
\]

Here are the details that permit the division. Both graph tests hold by projecting independent sets and adding test weights on the copies, using Cauchy--Schwarz in the diagonal term. All input parameters and the excess degree at each copy are unchanged. Use identical dual vectors on copies. Split each primal packet independently at each divided endpoint in the same fractions. The dual cost, total mass and payments are unchanged, and each load is divided proportionately.

For the primal matrix check one may do these divisions, with the fixed limiting fractions, along the converging subsequence. Duplicate the current $t_i$ on the copies. In testing the primal matrix with a real vector, replace its values at the copies by their weighted mean at the original vertex. The left side before this replacement exceeds the resulting original left side by $\sum_i p_i V_i$, where $p_i$ is the current load and $V_i$ the variance of the values at the copies of $i$. The right side exceeds the original one by $\sum_i w_i V_i$, since the rank term is unchanged. Thus the matrix inequality holds, and passage to the limit gives the transfer inequality using $C$ for the secondary endpoints. In detail the limiting inverse test in packet coordinates uses $K=W^{-1}-tt^\top/B_*$, which is continuous. The rank correction on $Y\setminus C$ in the direct test vanishes as in \hyperref[sec:Extension33]{\S\ref*{sec:Extension33}.2}. Thus the packet bounds of that section hold with this same $C$. These facts are all that is used about the support in the local estimates. The definition of $a$ uses the divided graph.

\subsection{Paying for the prices}

Set $\gamma'=\gamma$ of \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} except when $z\ge.135$ and $b=3,4,5$. In this range add the following amounts to $\gamma$.
\[
\begin{array}{c|c|c} b&\text{condition}&\text{addition}\\\hline 3&\text{all}&.24\\ 4,5&T<.14&.04\\ 4,5&T\ge.14,\ r=19&.12\\ 4,5&T\ge.14,\ r\ge20&.08
\end{array}
\] Use the shortfall and thinning inequality of \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}} with these full prices. The saving $2W_f$ follows exactly as there since at most $q\le z$ weight is used up in $C$. When $h_*=h_0$ the $p_2$ argument of \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} covers both $2W_H$ and $2W_f$, since $h_0\ge2.74$. It also covers $S(q)$ of \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}} at slope at least $p$. When $h_*>h_0$ reserve the top interval for $2W_H$ as in \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}} and use $2p(1-.8\delta)\ge2.74$ for $2W_f$. Here $A\ge.55$ and $L\le.8$ as in \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}}.

For the increased prices apply the integer checks in \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}.2} with $z_m=.135$ and the $p_2$ check from \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}}. For $b=3$ one has $A\ge.405-1.92/19>.28$, and $T>.21$ since $19\cdot.135>2+1.92/19+2\cdot.21+.21^2/3$. For $b=4,5$ take $A\ge.54-1.92/19>.43$ and allow an addition of $.12$ on the entire range. This also covers the smaller additions. In both cases use the five regular rows, maximizing $Z$ over just the indicated $b$. For the optional allowances in \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} take $b=4,5$, rows 0, 5 and 6 numbered from zero in its seven-row table. Check the addition $.04$ throughout and $.12$ or $.08$ from $T=.14$ on. No optional allowance is used at $b=3$.

For $b=4$, $z\ge.135$ we use two finer tables of constant allowances. Each table is indexed by the seven rows of \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} with one new row inserted before $[2.15,2.6]$. This extra row uses $[2.15,2.38]$, $\eta_0=2.603$ and $\omega=.413$, valid by the same formula with $j_0=.54$. For each row and upper bound on $1000z$ the table lists triples $(u,v_0,L_0)$ permitting $L=L_0/1000$ when $1000A\ge u$ and $1000T\ge v_0$. Only positive entries at most $790$ are used. The increased price is tested with addition $.12$ and $.08$ respectively, since $v_0\ge140$. In the maximization for $Z$ take $b=4,5$ at $r=19$ and $b=4$ otherwise. In each case repeat the constant payment comparison with the indicated upper bound on $z$. Retain a triple only when the comparison holds throughout the relevant rectangle cut by $A+1.455T\le.932$. For completeness, the finer comparisons can be reconstructed as follows. Take the upper bound $w$ on $1000z$ from
\[
 144,147,150,153,156,159,162,165,167,169,171,173,175,178,182,190 .
\]
Use $u\in\{520,550,575,600,625,650,675\}$ and $v_0\in\{140,155,170,180,190,200,215,230\}$.
Omit $u+1.455v_0>932$ and omit $v_0\ge200$ when $w>165$. Number the eight rows from zero, using only rows 4 through 7 at $r\ge20$.
For the respective rows take $e=180,150,106,80,39,14,0,10$ and put
\[
 M=565+e+\left\lfloor\frac{9(u-600)}{10}\right\rfloor
 +\left\lfloor\frac{13(v_0-180)}{10}\right\rfloor+6(148-w).
\]
Try $L_0=10j$ with $j$ decreasing from $\min(79,\lfloor M/10\rfloor)$ to 23. Retain the first admissible triple with the preceding bounds, using the same subdivision as in \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} with depth twenty. If no value works there is no entry. The starting value only limits the number of trials.

All these integer checks apply to the actual price because a smaller price can be raised in the thinning inequality while retaining the same packets.

\subsection{Coverage of the large neighbourhood checks}

Use \hyperref[sec:High32]{\S\ref*{sec:High32}} and \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}.4}, with the following options. Every comparison uses the full prices in the fixed point cost. In particular the parameters $p,\chi,t_0$ of \hyperref[sec:High32]{\S\ref*{sec:High32}} are fixed independently of the choice of auxiliary prices.
\begin{itemize}
\item The basic bounds use the original auxiliary prices. The refinement at $b=5$ on bands 4 through 6 also allows the \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} table and the higher excess degree price.
\item Use the $.24$ increase on band 7 at $b=3$. Use the increases of Subsection~2 for $b=4,5$ when their conditions follow from the lower bounds on $z,v$ and the range of $r$. We use the pair improvement and the averaging estimate of \hyperref[sec:Extra32]{\S\ref*{sec:Extra32}}. In both cases one can take the lower bound $(f_--k_+\omega-z_+)_+$ for $F_x^\circ$ in \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}}.
\item The remaining estimates can further use the lower bound $(f_--z_+)_+$, and the improved $d_*,H_2$ of \hyperref[sec:Extra32]{\S\ref*{sec:Extra32}}. We allow the optional table of \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} on bands 4 through 7. The finer allowances are chosen separately at $r=19$ and $20\le r\le23$. Test the conditions with $A_-,v_-,z_+$, taking the minimum over $r$ of the available maxima as in \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}}. If a box crosses a cutoff it can use a weaker allowance or just the regular test.
\end{itemize}

The subdivisions may differ, but the scalar inequality is the same. For the finer subdivision at $r=19$, $b=4$ and for band 7 at $20\le r\le23$, $b=4$, the test on a single interval of $f$ may itself bisect the current interval for $\chi$. Both halves must succeed, with $t_0\le\chi$ enforced. This is valid because the parameters common to the entire distribution are kept fixed, and $h$ and the scalar upper line may be chosen separately for each $f$ and each actual $\chi,t_0$.

For each $19\le r\le23$, take $2\le b\le10$ and all eight bands. The following table lists the divisions of the regular region. Each entry in the last column is an inclusive band interval, with a single index denoting a singleton.
\[
\begin{array}{ccl} r & b & \text{bands}\\ \hline 19\text{--}23&2,3&0\text{--}6,\ 7\\ 19\text{--}23&6\text{--}10&0\text{--}7\\ 19\text{--}23&5&0\text{--}3,\ 4\text{--}6,\ 7\\ 20\text{--}23&4&0\text{--}3,\ 4\text{--}5,\ 6,\ 7\\ 19&4&0\text{--}3,\ 4,\ 5\text{--}6,\ 7
\end{array}
\] There are two further tests, for $r=19$, $b=4,5$, on $1.08\le a\le1.16$, $z\ge41/256$. The first optional row of \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} applies here since the upper endpoint $1.28$ suffices. Use $p\le.68$ since $1/1.08-1/4<.68$. The $362$ cases require $2\,444\,285$ terminal boxes among $4\,908\,220$ boxes in all. Together with \hyperref[sec:Low19]{\S\ref*{sec:Low19}} this proves the required allowance, using either the regular inequality or a valid constant bound on each box.

\section{Small neighbourhoods for 19 to 23 colours}\label{sec:Low19}
This section uses \hyperref[sec:Low24]{\S\ref*{sec:Low24}} with the following changes. In the weighted theorem of \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}} use the full prices of \hyperref[sec:Credit23]{\S\ref*{sec:Credit23}} and the auxiliary prices $\gamma\delta(\ell_i-1)+\eta H_i$ with
\[ \gamma=(2+T)/\sigma+\max(.24A,.8A-.15)+1.47A^2-.12T(1-3A)_+, \qquad \eta=\delta(2.74+\xi_0(A-.15)_+)
\] where $\xi_0=1.32$ for $r\le21$, and $.8$ otherwise. We use $19\le r\le23$, $2\le b\le10$, $D\le1.92$, $A\le.815$, $A+1.455T\le.932$ and $0<z<.19$.

\subsection{Statement and ranges} We prove $R\le zD_0$ with the same $D_0$ as in \hyperref[sec:Low24]{\S\ref*{sec:Low24}}, using these intervals for $a=k/z$.
\[
\begin{array}{c|c|c} \text{index}&a&z\text{ at most}\\\hline 0,1,2,3&[0,.5],[.5,.88],[.88,1],[1,1.08]&.19\\ 4&[1.08,1.16]&.19\\ 5&[1.16,1.28]&.135\\ 6&[1.28,1.45]&.105\\ 7&[1.45,1.65]&.065\\ 8,9,10,11,12&[1.65,1.8],[1.8,2.1],[2.1,2.5],[2.5,3],[3,4]&.055\\ 13&[1.28,1.35]&.12
\end{array}
\] In the $k=0$ argument of \hyperref[sec:Low24]{\S\ref*{sec:Low24}}, $.12\le2.84\delta$ gives the same upper bound. In its Subsection~2 take $\theta\le.053$. Since $c\ge1-3z$ in general, for the comparison $(2c+T)/\sigma>\theta/\delta$ use the sharper information that $c\ge1-.65\cdot.19$ for $a\le1.65$ and $c\ge1-3\cdot.055$ in all remaining checks. The continuation in its Subsection~3 still applies since $.951(1.19+.231\cdot.19)^2<2(18/19)^2$. The $E$ used for $e$ in this calculation is the auxiliary length cost on the clique. Extra full prices can be dropped just as in \hyperref[sec:Credit32]{\S\ref*{sec:Credit32}.4}. On $L_1$ only lower bounds for the prices are needed.

\subsection{Checking the inequalities} Use the subdivisions of \hyperref[sec:Low24]{\S\ref*{sec:Low24}} with $A$ cut at $0,51/512,112/512,418/512$ on indices $0$ through $5$. On the first two intervals use $T$ cut at $0,92/512,204/512,334/512$. On the third take the entire $T$ range. These are parts 0 through 6 in lexicographic order. For the remaining indices use only $0,112/512,418/512$ and the entire $T$ range. As before, split $z$ in steps of $1/256$, clipping the last interval at the upper limit.

In \hyperref[sec:Low24]{\S\ref*{sec:Low24}.5} use $1.92$ in place of $2.07$, $.932$ in place of $.984$, $s_T=1.455$ and the caps on $A,b$ above. The factor $.42$ in the lower bound for $T$ is valid since $.42(2+T/b)<1$. Use $\xi_0=1.32$ when $\delta_->.046$ since $r$ is fixed. In the lower and upper bounds for $\gamma$ use $.12$ in the subtracted term, giving $.36$ in place of $8.52\delta_+$ in the tangent slopes. On the sloping portion below $A=1/3$ the derivative cost in the envelope argument is at most $.932(.8+.98+.36\cdot.652)<2$. Above $1/3$ the argument of \hyperref[sec:Low24]{\S\ref*{sec:Low24}} applies directly.

For each starting box the branch threshold for $e$ is fixed as in \hyperref[sec:Low24]{\S\ref*{sec:Low24}}. If an initial attempt does not close a region, return to the entire starting box and check each branch separately. It can split the global $e$ or $T$ interval further. The bounds on $e$ are intersected with that interval, retaining the same branch threshold. Each successful choice of $B,\xi$ and the other global parameters applies to the whole such region, including all $u$ and $m_1$. The other splits and rounding rules are as in \hyperref[sec:Low24]{\S\ref*{sec:Low24}}. This covers 289 of the 290 triples of colour count, index and part. The exceptional triple is $r=19$, index 4, part 6, up to $z=41/256$. It uses $1/(2+t/b_-)$ in place of $.42$ and allows $\max(h_2,2\epsilon)$ in place of zero in the union excess of \hyperref[sec:Low24]{\S\ref*{sec:Low24}.3} by \hyperref[sec:Extra32]{\S\ref*{sec:Extra32}}, retaining the earlier option when $b=2$.

\subsection{Completing the split} For $r=19$, $z\ge41/256$, one has $b\le5$ since $6z>.782+1.92/19$. Also $b=2$ is impossible by $19z\le b-1+1.92/19+2T+T^2/b$ and $T<.641$. For $b=3$ we have $T\le(.932-3z+1.92/19)/1.455<.381$, again impossible by this bound. Thus use the extra band of \hyperref[sec:Credit23]{\S\ref*{sec:Credit23}} with $b=4,5$ and $1.08\le a\le1.16$. It gives the desired estimate with the coefficient $.72$ in place of $M(A)\ge.72$, or a permissible alternative constant allowance as in \hyperref[sec:Extension23]{\S\ref*{sec:Extension23}}. In the latter case the alternative is used throughout the payment for that step.

\section{First neighbourhoods for 19 to 23 colours}\label{sec:First19}
Use the minimizing graph $G$ and notation of \hyperref[sec:First33]{\S\ref*{sec:First33}} with $19\le r\le23$. Thus $|G|=ar+1$, $Z+3\le a\le a_*$, $Z(Z+3)<r$ and $1\le Z\le3$. Suppose that every $r$-set in every minimum closed neighbourhood misses at least nine pairs. At $Z=3$ we use the respective lower bounds $10,9,10,11,11$ for all $r$-sets, proved in \hyperref[sec:Private2]{\S\ref*{sec:Private2}}.

\begin{thm} At a suitable minimum centre there is a first packet step with clique deficit $D$, degree excesses $e_i=\deg_G(i)-(r+Z-1)$ and raw endpoint loads $p_i\le1$. Put
\[ U=\sum_{i\in Y}(1-p_i)e_i,\qquad W=\sum_{\{i,j\}\text{ missing in }Y}(1-p_i)(1-p_j).
\] For $\beta=\gamma/r^2$ one has
\[ q_{\rm raw}+\beta(U+W)\ge Z+G_0,\qquad q_{\rm raw}\le Z+G_0,\qquad 3j_{\rm raw}\ge4q_{\rm raw}-(Z+D).
\] At $D=1$ use $\gamma=3.35$ and the following $1000G_0$.
\[
\begin{array}{c|rrrrr} Z\backslash r&19&20&21&22&23\\\hline 1&850&850&850&850&850\\ 2&805&815&830&835&845\\ 3&705&725&750&770&775
\end{array}
\] Here $q_{\rm raw}\ge Z+G_0-.240$. At $D\ge2$ use $\gamma=1.90,3.35,0$ for $Z=1,2,3$ respectively. Use $G_0=.85$ except at $Z=2$, where the gains are $.75,.75,.78,.78,.80$ in order. In these cases $U$ alone suffices in place of $U+W$ except when $Z=2$, $r\le22$ and $D=8$, when $U+3$ suffices as well.
\end{thm}

The deficit in the statement may be increased by the matching reduction below. This preserves the bound on $j_{\rm raw}$. Both $U$ and $W$ occur in the energy drop with coefficient $2/r^2$.

\subsection{Pricing the residual missing pairs at deficit one}

If some clique $C$ of order $B=r-1$ contains a minimum point, use the fixed-clique step of \hyperref[sec:First33]{\S\ref*{sec:First33}.1}. Proceed as in \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}} and \hyperref[sec:First24]{\S\ref*{sec:First24}.1}. Write $s$ for the number of minimum points of $C$, $K=Z+1$, and $n_i$ and $m_i=B-n_i$ for the contacts and misses of the $K$ exterior neighbours of the centre. Use the clique prices $\beta$ on nonminimum points and zero on minimum points. In addition put
\[ \lambda_i=\beta(m_i-Z-G_0)
\] on each exterior point. These are in $[0,.15]$, and $\beta(B-s)\le.159$. After thinning if necessary to $q_{\rm raw}\le Z+G_0$, the total residual load on the clique points missed by $i$ is at least $m_i-q_{\rm raw}$, since no packet has both endpoints in $C$. Hence the exterior prices in the objective charge at most $\beta W$. Also the exterior residual load is at most $K-q_{\rm raw}$. Thus if the priced objective is at least $Z+G_0$, then
\[ Z+G_0\le q_{\rm raw}+.159+.15(K-q_{\rm raw}),
\] giving the stated lower bound on $q_{\rm raw}$.

Suppose every minimum centre in $C$ fails the objective bound. Repeat the covariance calculation in \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}}. In the notation of that section use $d_i=n_i/(Bm_i)$, $T_0=\sum_i1/m_i$ and $E_C=\beta(B-s)$, but let
\[ X=\sum_i\sqrt{1-\lambda_i}\,x_i,\qquad J=\sum_i(1-\lambda_i)n_i/(B+n_i).
\] Indeed for $x_i$ the norm of the mean vector on the missed set and $U_i$ its sum of squared deviations plus the prices there, we have
\[ 1-\Phi_i\le 2\sqrt{1-\lambda_i}\,x_i-x_i^2+U_i/m_i.
\] This follows by averaging the missing constraints and using $x_i\le\sqrt{(Z+.85)/m_i}<\sqrt{1-\lambda_i}$. If $\sqrt{1-\lambda_i-U_i/m_i}\ge x_i$ use the triangle inequality and square. Otherwise $1-\Phi_i\le1-\lambda_i$ already suffices, including when the radicand is negative.

To bound $X^2$ the cross terms now carry factors $\sqrt{(1-\lambda_i)(1-\lambda_j)} \le 1-(\lambda_i+\lambda_j)/2$. Thus put
\[ R=\sum_i(1-\lambda_i)d_i+ \sum_{i<j}(2-\lambda_i-\lambda_j) \max\left\{d_j,\frac1B-\frac{(m_j-n_i+1)_+}{m_i m_j}\right\}
\] with the $n_i$ in decreasing order. The same necessary condition holds,
\[ 1-\frac{R}{1-T_0+R/J}+(1-T_0)E_C\le G_0 .
\] The packing and disjointness tests of \hyperref[sec:Palette29]{\S\ref*{sec:Palette29}} with $K$ in place of five exclude this possibility at all centres.

\subsection{A matching reduction for the remaining neighbourhoods}

Assume now that no minimum point is on an $(r-1)$-clique. No minimum closed neighbourhood $Y$ contains such a clique, since adjoining the centre would otherwise give an $r$-clique. Choose a minimum centre minimizing $\sum_Y e_i$. The bound $f$ on that sum from \hyperref[sec:First24]{\S\ref*{sec:First24}.2} with $\epsilon=0$ is used below, taking the maximum over $a$. Use the vector certificate of \hyperref[sec:First36]{\S\ref*{sec:First36}}, with prices $\lambda_i=\beta e_i$, $\eta=.4999$, and $q=.2499<\eta^2$. We have $(Z+.85)/\eta^2<r-1$. Thus under the contrary assumption the usual rank normalization applies. The total prices are at most $1.40,1.34,0$ respectively by $\beta E(a)$.

Write $C_0$ for the strict clique including the centre, and $L_0=Y\setminus C_0$. The threshold ties are in $L_0$ and together with $C_0$ form a clique. In the bipartite graph of missing pairs between $C_0,L_0$ take a minimum vertex cover, breaking ties by minimizing its size on $L_0$. Write it as $V\cup I$ with $V\subseteq C_0$, $I\subseteq L_0$, $w=|I|$. Put
\[ C=C_0\setminus V,\quad L=L_0\cup V,\quad D=r-|C|,\quad K=D+Z.
\] The centre remains in $C$. Let $t$ count the original ties and $V$ together, so $0\le t\le D-2$. These $t$ points have no misses in $C$. In fact the points with positive miss count are precisely $I$, and each of them misses at least two points of $C$. Otherwise remove the point from the cover and add its at most one uncovered neighbour, contradicting the choice.

By the bipartite matching theorem a matching of size $|V|+w$ exists. Each of its edges meets the cover at exactly one endpoint. For a missing pair $ij$ we have
\[ \Phi_i+\Phi_j\ge\tfrac12+\tfrac12(\lambda_i+\lambda_j), \qquad \Phi_i=\|g_i\|^2+\lambda_i .
\] Every point of $L_0$ has $\Phi_i\ge q+\lambda_i/2$. Use the matching to pair every point of $V$ with a distinct point of $L_0\setminus I$. All the resulting $K-w$ points in $L\setminus I$ therefore contribute at least $(K-w)q$ plus half their prices. The other $w$ matching edges pair $I$ with points of $C$. In particular the total dual cost satisfies
\[ Q\ge (K+w)q+\tfrac12\sum_L\lambda_i .
\] Thus $D\le3Z+3$ and $w\le\lfloor(Z+G_0)/q\rfloor-K$ suffice. The original flexible-mass bound with $|L_0|$ still implies $3j_{\rm raw}\ge4q_{\rm raw}-K$.

\subsection{Counting degree excesses}

Let $M=r-D-1$, $B_0=r-K$, $v=2Z+1$, $b=r-D-2Z+1$. List the $w$ positive miss counts in increasing order $2\le m_1\le\cdots\le m_w\le M$, and use zero on $L\setminus I$. Write $s=\sum m_i$ and
\[ e=s-Z(r-1)+\binom K2,\qquad e'_i=\min(e_i,(B_0-m_i)_+).
\] By the palette bound the number of edges on $L$ is at most $e$. Hence $e\ge\tau(K,a_*)$ with $\tau$ as in \hyperref[sec:First42]{\S\ref*{sec:First42}}. Use the prefix inequalities of that section with the $K-w$ zero counts first. In detail put $h=K-w+i$. Then
\[ \sum_{j=1}^i m_j\ge \max\left(0,(r-1)(h-D)-\binom h2+\binom t2,\, \mathbf1_{h=D}\left(H-\binom h2+\binom t2\right)\right)
\] for $0\le i\le w$. Here $H$ uses the stated lower bounds, raised as in \hyperref[sec:First42]{\S\ref*{sec:First42}.1}.

For any nonedge $ij$ on $L$, counting common points in $C$ gives $m_i+m_j+e_i+e_j\ge b$. It still holds with $e'$ because $B_0\ge b$. On summing we obtain
\[ \sum_L e'_i\ge \left\lceil b(Z(r-1)-s)/(K-1)\right\rceil-s .
\] For a second bound colour $G[L]$ properly with $d$ colours, each class of size at most $v$. One can use $d$ equal to the maximum over $1\le u\le K$ of
\[ \begin{cases} d_u+1&u\le v,\\ \max(d_u+1,2)&u=v+1,\\ \min(u,d_u+1+\lfloor(u-1)/v\rfloor)&u>v+1, \end{cases} \qquad d_u=\min(u-1,\lfloor 2e/u\rfloor).
\] Indeed delete a minimum-degree point until $v+1$ points remain, and properly colour those by the same minimum-degree argument without size constraints. Split a single class if needed. On reinserting points, at most $\lfloor(u-1)/v\rfloor$ classes are already full, and at most $d_u$ are blocked by neighbours. By \hyperref[sec:First42]{\S\ref*{sec:First42}.2}, each independent class has total weight at most $M$ for weights $(B_0-m_i-e_i)_+$. Consequently
\[ \sum_L e'_i\ge KB_0-s-dM .
\] Let $X$ be the maximum of both lower bounds and zero. We must have $X\le f$. The case $r=19,Z=2,D=7,w=0$ has $K=9,e=0$, forcing $a=9$. Here $X>18=E(9)$, a contradiction.

At $Z=3$ condition on $h=\sum_C e_i$ with $0\le h\le f$. Each point of positive miss count $x$ has $e_i\ge (b-x-\lfloor h/x\rfloor)_+$ by \hyperref[sec:First24]{\S\ref*{sec:First24}.3}. If $w\le Z+1$, the missing graph on $L\setminus I$ has vertex cover number at least $Z+2-w$, since its independent sets have size at most $D-2$. Every missing edge there has endpoint excess sum at least $b$. Thus the total excess on those $K-w$ points is at least $b(Z+3-w)/2$. Indeed the points of excess at least $b/2$ form a cover. If there are exactly $Z+2-w$ of them, a point of least excess $x$ among them has a neighbour in the missing graph outside the cover. Their two excesses sum to at least $b$. It follows that
\[ h+\max\left(X,\mathbf1_{w\le Z+1}\, b(Z+3-w)/2+ \sum_{i\in I}(b-m_i-\lfloor h/m_i\rfloor)_+\right) \le f.
\]

\subsection{The residual term for ten exterior points}

Only at $Z=2,D=8,w=0,r\le22$ use a residual term. All packets are internal to $L$ since there are no misses into $C$. We may assume $q_{\rm raw}\le Z+G_0\le2.8$, since otherwise thinning to the target suffices. Write $p=(p_i)_{i\in L}$. The primal matrix bound and Cauchy--Schwarz imply $p^\top K_{\rm mat}p\le q_{\rm raw}$ for the raw primal matrix $K_{\rm mat}$. Indeed $p$ is the sum of the packet indicators with coefficients their masses. Testing against any direction after application of $K_{\rm mat}^{1/2}$ proves the claim. The correction to the identity has denominator at least $r-1$ and is supported on at most $t$ points of $L$ with coordinates at most one. Here $\binom t2\le e\le9$, so $t\le4$ and
\[ \sum_L p_i^2\le q_{\rm raw}+16/18,\qquad V_2=\sum_L(1-p_i)^2\le10-3q_{\rm raw}+16/18 .
\] The edges on $L$ contribute at most $\sqrt{9\cdot.45}\,V_2$ to the sum of residual products over unordered pairs, by Cauchy--Schwarz and $\sum_{i<j}(1-p_i)^2(1-p_j)^2\le.45V_2^2$. Thus
\[ 2W\ge(10-2q_{\rm raw})^2-5.025(10-3q_{\rm raw}+16/18)>6,
\] since the right side decreases through $q_{\rm raw}=2.8$. In these cases add $3\beta$ to the matching lower bound.

\subsection{Sharing and verification}

Use the sharing argument of \hyperref[sec:First36]{\S\ref*{sec:First36}.2}, with the reduced clique $C$. The discarded $t$ points from the rank term have squared norms at most $1/4$, so the same allowance $\sigma=t/(4(1+u))$ works with $B=r-1+ut$. Keep the matched diagonal bounds of Subsection~2. With $A=\sum_C\Phi_i+\|\sum_C g_i\|^2/(B-|C|)$, $\Phi'_i=\Phi_i-\beta e'_i/2$, we obtain
\[ Q\ge (K-w)q-\sigma+A+\sum_{i\in I}\Phi'_i+\beta X/2 .
\] For $x=m_i>0$ and $p\ge1/B$ use
\[ \Phi'_i\ge q,\qquad \Phi'_i+pA\ge H_p-(H_p-\tfrac12)_+\beta(B_0-x)_+, \qquad H_p=\frac p{p+1/x-1/B}.
\] Try a uniform share $1/w$, interpolating with the diagonal when $1/x-1/B\ge1/w$, then the affine endpoint tests as in \hyperref[sec:First24]{\S\ref*{sec:First24}}. Since the miss lists are now short, they are enumerated directly. The affine tests use the same line at both endpoints for each entry. Floating point square roots only suggest integer numerators for slopes with denominator $4096$. All lower bounds are rounded down to integer millionths, using integer comparisons for divisions. The range of $A$ begins at zero and ends as soon as its contribution with the diagonal terms and $\beta X/2$ suffices.

 In the second comparison we test $4\,256\,290$ lists and $572\,478$ affine intervals. The lower bounds prove the claim before any necessary thinning, and thinning to $Z+G_0$ suffices whenever the raw packet mass exceeds that target.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Counting all exterior incidences}\label{sec:Pack19}
We strengthen the deficit-one case in \hyperref[sec:First19]{\S\ref*{sec:First19}} and extend the improvement to some larger ranges. We use its notation $G,Z,e_i,p_i,U,W$. The term $W$ is the sum over unordered missing pairs of $(1-p_i)(1-p_j)$, counted once. Work with $r,Z$ in the tables. Use $H$ from the relevant row as the minimum number of missing pairs required on each $r$-set in every minimum closed neighbourhood. For $Z=3$ and $r\le23$, and for $Z=4$, \hyperref[sec:Private2]{\S\ref*{sec:Private2}} provides these bounds on all $r$-sets.

\begin{thm} Let $Y_*$ be the minimum closed neighbourhood selected below. If it contains a clique $C$ of order $B=r-1$, a fixed-clique step exists at some minimum centre of $C$, with all packets flexible, $D=1$, $\beta=3.35/r^2$, and
\[ q_{\rm raw}+\beta(U+W)\ge Z+G_0,\qquad Z+G_0-.240\le q_{\rm raw}\le Z+G_0.
\] For $r\ge29$ one can replace $.240$ by $.150$. The entries in the gain rows are $1000G_0$.
\[
\begin{array}{@{}c|rrrrrrr@{}} r&19&20&21&22&23&24&25\\\hline H&10&9&10&11&11&9&9\\ Z=3&760&780&790&810&815&815&810\\[5pt] r&26&27&28&29&30&31&32\\\hline H&9&9&9&9&9&9&9\\ Z=3&820&825&835&835&835&835&835
\end{array} \qquad
\begin{array}{@{}c|rrrrrrr@{}} r&29&30&31&32&33&34&35\\\hline H&18&18&19&20&20&20&18\\ Z=4&815&820&830&845&845&845&850\\[5pt] r&36&37&38&39&40&41\\\hline H&16&14&12&12&12&13\\ Z=4&830&835&835&835&835&835
\end{array}
\]
\end{thm}

\subsection{Choosing the first neighbourhood}

For $Z=4$, or for $Z=3$ and $r\le24$, choose a minimum centre minimizing the sum of $e_i$ on its closed neighbourhood $Y_*$. Otherwise use the choice of centre in the appropriate section for deficit at least two. In these respective ranges the earlier arguments of \hyperref[sec:First19]{\S\ref*{sec:First19}}, \hyperref[sec:First24]{\S\ref*{sec:First24}}, \hyperref[sec:First29]{\S\ref*{sec:First29}}, \hyperref[sec:First33]{\S\ref*{sec:First33}} and \hyperref[sec:First36]{\S\ref*{sec:First36}} for larger deficits can still be used if $Y_*$ contains no clique of order $B$. Each only needs the exclusion of this clique locally in the neighbourhood being used.

Put $a_*=\lfloor(r-1)/Z\rfloor$. Let $f$ be the maximum over $Z+3\le a\le a_*$ of $E(a)$ from \hyperref[sec:First42]{\S\ref*{sec:First42}.2}, using the following modification on the values inside the maximum. If minimizing the local excess above and $E(a)<ar+1$, lower that value to
\[ \min\left(E(a),\left\lfloor \frac{(r+Z)E(a)}{ar+1-E(a)}\right\rfloor\right).
\] Then $\sum_{Y_*}e_i\le f$ by \hyperref[sec:First24]{\S\ref*{sec:First24}.2}. Now assume $Y_*$ contains $C$ as in the theorem. The original centre belongs to $C$ since no $r$-set is complete in $Y_*$. There are $s$ minimum points on $C$ for some $1\le s\le B$ with $B-s\le f$. These points each have $K=Z+1$ exterior neighbours. Only the original centre is assumed to satisfy the local excess bound.

\subsection{Necessary contact lists}

Suppose all $s$ minimum centres fail. Use the price calculation of \hyperref[sec:First19]{\S\ref*{sec:First19}.1}. Only crossing packets are used, so $j_{\rm raw}=q_{\rm raw}$. The covariance argument applies unchanged since $K/H<1$ and $(Z+.85)/H<1-.15$. When $r\ge29$, the total clique price and the maximum exterior price are at most $.108$ and $.095$, respectively. Hence the proof of the raw lower bound there now gives a loss at most $(.108+.095(1-.815))/.905<.150$. For each $s$ start with all contact lists surviving that covariance test. As before they are nonincreasing positive lists of length $K$ with $n_1\le B-H$ and $\sum_{i\le j}n_i\le B+\binom j2$.

For each point $x$ outside $C$ in $G$ write $n(x)$ for its contacts with $C$. Choose $n(x)$ other colours absent on its edges to $C$. Two such sets of colours intersect in at most one member and are disjoint when their points are adjacent. Indeed a common colour is forced onto the pair by the $r+1$ points consisting of $C$ and the pair. Consequently every set of $j$ exterior points having total contacts $P$ satisfies
\begin{equation}\label{Pack19:ext} \tau(P,B)+\tau(j,a_*)\le\binom j2,\qquad \sum_x\binom{n(x)}2\le\binom B2 .
\end{equation} For the first inequality count pairs sharing a colour by balancing the $P$ incidences among $B$ colours. The graph on the $j$ points has at least $\tau(j,a_*)$ edges. For the second inequality count pairs of colours.

Apply two tests before counting the multiplicities.
\begin{itemize}
\item Let $P_*$ be the smallest sum on a remaining list. Whenever $\sum_{i=1}^j n_i-j+1<s$, some minimum centre sees none of the first $j$ exterior points of that list, since their contact sets share the centre of the list. The $K$ exterior neighbours of this new centre are disjoint from the $j$ points. By \eqref{Pack19:ext} discard any such list violating
\[ \sum_{i=1}^j n_i+P_*\le B+\binom{K+j}2-\tau(K+j,a_*).
\] Here $\tau(P,B)\ge P-B$. Repeat until stable.
\item At least one surviving list must be possible at the original centre. In particular require some list satisfying
\[ \sum_i\left(n_i-2Z+1- \mathbf1_{n_i\ge s}\left\lfloor f/(B-n_i)\right\rfloor \right)_+\le f-B+s .
\] Indeed an exterior neighbour and any point of $C$ it misses have at least $n_i$ common neighbours. The sum of their excesses is at least $n_i-2Z+1$. If $n_i<s$ one can use a missed minimum point, and in all cases the least excess on the missed points is at most $\lfloor f/(B-n_i)\rfloor$.
\end{itemize}

\subsection{Simultaneous use of exterior points}

Use only exterior points adjacent to at least one minimum point of $C$. For each $k$ let $b_k$ count the used points with exactly $k$ contacts in $C$. If the maximum first entry on a remaining list is $M$, only $k\le M$ occur. Each such point contributes between $l_k=\max(1,k-B+s)$ and $u_k=\min(k,s)$ incidences with the $s$ minimum points. Thus
\[ \sum k b_k\le BK+f,\qquad \sum l_k b_k\le sK .
\] The first inequality holds because the total exterior degrees of the points of $C$ sum to $BK+\sum_C e_i$.

Enumerate $b_k$ in descending order of $k$. At each stage test \eqref{Pack19:ext} on all prefixes of the nonincreasing sequence containing $b_j$ copies of each $j\ge k$. Remove lists having more than $b_j$ occurrences of an assigned $j$. With $v_j$ the number of occurrences of $j$ in a list, test
\[ s\min v_k\le k b_k,\qquad s\min\sum_{j\ge k}v_j\le\sum_{j\ge k}j b_j,\qquad s\max\sum_{j\ge k}v_j\ge\sum_{j\ge k}l_j b_j,
\] and, for $p=1,2$,
\[ s\min\sum_{j\ge k}j^p v_j\le\sum_{j\ge k}j^p u_j b_j,\qquad s\max\sum_{j\ge k}j^p v_j\ge\sum_{j\ge k}j^p l_j b_j .
\] The extrema range over the current lists. These tests count the same incidences at the minimum centres and at the exterior points, using either unit weights or the indicated powers. No assignment survives. Check all entries in rational arithmetic. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Disjoint supports at two exterior points}\label{sec:Disjoint19}
Use the notation and energy bound of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}}. At $19\le r\le23$, $Z=1$, take a minimum centre from its Subsection~2, in a clique $C$ of size $B=r-1$. The two exterior neighbours of the centre miss sets $S_1,S_2$ in $C$ of sizes $f_1\le f_2$. Assume $3\le f_1\le5$. Thus $B-1-f_1\le f_2\le B-1$. We obtain alternative bounds for the corresponding profiles of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}}.

If a minimum point lies in $S_1$, take it as centre instead. Neither of its two exterior neighbours belongs to $V=C\cup\{x_1\}$ with $x_1$ the first exterior point above. Each sees at most $1+f_1\le6$ points in $V$, by the palette bound. The first weight choice of Subsection~3 there therefore allows mass
\[ q=2/(1+2(1/(B-6)-1/B)),\qquad U=0,\quad L=3q^2.
\] Use this branch only with its stated new centre.

Otherwise all $f_1$ points of $S_1$ are nonminimum. At least $N=\max(f_1,E_*)$ points of $C$ are nonminimum, where $E_*$ is the integer from Subsection~2 there. Indeed its proof bounds the number of minimum points in $C$. Take disjoint supports $G_1=S_1$, $G_2\subseteq S_2\setminus S_1$ of sizes $g_1=f_1$ and $g_2=f_2-f_1\ge g_1$, respectively. Use all packets on these supports at weights $w_i/g_i$, with the clique endpoints flexible, where
\[ w_i=(1+1/g_i-1/B)^{-1},\qquad q=w_1+w_2 .
\] The transfer test follows by disjointness. For each $i$ the sum of squared tests on its packets is at least $P_i^2/g_i$ where $P_i$ is their sum. In the subtracted term use $(P_1+P_2)^2/B\ge(P_1^2+P_2^2)/B$. All loads are at most one.

For the energy inequality in that section take
\begin{align*} U&=\sum_i(1-w_i)(r-2-f_i) +(1-1/g_1)g_1+(1-1/g_2)(N-g_1),\\ L&=q^2+2\left(2q-1+w_1-\sum_i f_i(1-w_i)\right).
\end{align*} Indeed average the missing-pair excess inequality $e_i+e_j\ge r-2-f_i$ over $j\in G_i$, charging with weight $1-w_i$. Each clique point in $G_i$ still has coefficient $1-1/g_i$ available on its excess, and other clique points have one. For $L$, use $I\le q^2$. The sum of clique loads over $S_1,S_2$ with multiplicities is at most $q+w_1$. A possible miss between the exterior points contributes at most $q-1$ inside the parentheses.

Thus $D=q$, $T=q/r$ and $A\le1-(1+2q)/r+(L-2U)/r^2$. Evaluate the rational bounds with outward rounding to millionths.

\section{Schur weights at three exterior points}\label{sec:Schur19}
Use Subsections~1--3 of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}}, with $Z=2$ and $19\le r\le23$. In the clique case take the minimum-degree centre selected there, in a clique $C$ of order $B=r-1$. Denote the exterior neighbours by $x_1,x_2,x_3$ with missed sets $S_i\subset C$ of sizes $f_1\le f_2\le f_3$. Suppose $F=f_1$ is four or five. We improve the corresponding bounds of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}}. As there, our targets are
\[ D=q-1,\qquad T=q/r,\qquad A\le1-\frac{1+2q}r+\frac{-3+3q^2-2U}{r^2}.
\] The packet on $x_i,s$ with $s\in S_i$ has flexible endpoint $s$.

\subsection{A minimum leaf}

If some point of $S_1$ has minimum degree, take that point as the new centre in $C$. All three new exterior neighbours lie outside $V=C\cup\{x_1\}$, with the original $x_1$ used in $V$. If they see $n_i$ points each in $C$, then
\[ 1\le n_i\le F+1,\qquad \sum_i\binom{n_i-1}{2}\le\binom F2
\] by the missing-colour argument of Subsection~2 there applied to $V$. Thus use $U=0$ and take $q$ equal to the minimum over such lists of
\[ \sum_i\left(1+3\left(\frac{1}{B-n_i}-\frac{1}{B}\right)\right)^{-1}.
\] Indeed the first weight choice of Subsection~3 there gives the actual sum, and we may scale the weights down to the minimum.

\subsection{A sufficient transfer criterion}

Now assume all $F$ points of $S_1$ are nonminimum. Keep the original centre. Start with trial weights $u_{is}>0$ on the packets and zero elsewhere, row totals $w_i=\sum_s u_{is}\le1$ and column totals $l_s=\sum_i u_{is}<1$. Let $u_s$ denote the column vector, $J$ the three by three all-ones matrix, and put
\[ K=I+\frac{J}{B-3},\qquad P=K^{-1}=I-\frac{J}{B},\qquad H=\operatorname{diag}(w_i)+\sum_s\frac{u_s u_s^\top}{1-l_s}.
\] For these weights the transfer condition follows if $P-PHP$ is copositive, meaning nonnegative on nonnegative vectors. Indeed, let $y_{is}\ge0$ be packet tests and $p_i=\sum_s y_{is}$. On the positive entries of column $s$ the inverse of $\operatorname{diag}(1/u_{is})-{\bf1}{\bf1}^\top$ is $\operatorname{diag}(u_s)+u_su_s^\top/(1-l_s)$. This matrix is positive definite. Completing squares and summing over columns gives for every vector $v$,
\[ \sum_{i,s}\frac{y_{is}^2}{u_{is}}-\sum_s\Big(\sum_i y_{is}\Big)^2 \ \ge\ 2v^\top p-v^\top H v .
\] The sum omits absent packets. Take $v=Pp$ to bound the right side below by $p^\top Pp$, as required since the secondaries form a clique.

Write $G=P(K-H)P$. Let $d\ge0$ satisfy
\[ d\ge-G_{ii}-\sum_{j\ne i}\min(0,G_{ij})\quad(1\le i\le3).
\] Then $G+dI$ is copositive by $2p_ip_j\le p_i^2+p_j^2$. Put $\eta=1-3/B$ and $\lambda=\eta/(\eta+d)$. Scaling all trial weights by $\lambda$ gives a new matrix $H'\preceq\lambda H$ in positive semidefinite order. Since $P\succeq\eta I$, we have
\[ P-PH'P\succeq\lambda G+(1-\lambda)P\succeq\lambda(G+dI).
\] Thus the scaled weights satisfy transfer.

\subsection{Trial weights}

For $i=2,3$ put $t_i=|S_i\cap S_1|$, $k_i=f_i-t_i$. The palette bound gives $f_2\ge B-1-F$ and $\sum f_i\ge2B-3$, so $k_i>0$. Set
\[ d_0=\frac{1}{B-3},\quad a_0=\frac{1}{B},\quad x=\frac{(1-2a_0)(1+3d_0)}{F+1+3d_0},
\]
\[ C_i=1+2d_0-\frac{t_i a_0(1-x)}{1-x-2a_0},\quad b_i=\frac{C_i/k_i}{1+C_2/k_2+C_3/k_3}.
\] Use trial weight $x$ on row one. On rows two and three use $a_0$ in $S_1$ and $b_i$ elsewhere in the row's missed set. The choices balance the first diagonal and cross terms of $H$ against $K$ when $S_1\subset S_2\cap S_3$. For $r=21$, $(f_1,f_2,f_3)=(4,17,18)$, improve the numerical bound by adding to $(x,a_0,b_2,b_3)$ the vector $10^{-5}(40,-18,-11,24)$ at $(t_2,t_3)=(3,4)$ and $10^{-5}(-3,-6,0,26)$ at $(4,4)$. For the scaling of Subsection~2 take the smallest $d$ working for every possible intersection pattern at the given $t_2,t_3$. The only further counts needed are
\[ h=|S_1\cap S_2\cap S_3|,\qquad o=|(S_2\cap S_3)\setminus S_1|.
\] The $h$ range is from $\max(0,t_2+t_3-F)$ to $\min(t_2,t_3)$. The $o$ range is from $\max(0,k_2+k_3-(B-F-1))$ to $\min(k_2,k_3)$, since the centre belongs to none of the missed sets. Check positivity and load bounds directly.

\subsection{Energy}

In this section $w_i,a_0,b_i,l_s$ denote the \emph{scaled} values, and $q=\sum w_i$. Let $E_*$ be the integer of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}.2}, a lower bound on the number of nonminimum points in $C$. Write
\[ N=\max(F,E_*),\qquad S=\sum_{s\in S_1}(1-l_s)=F-w_1-(t_2+t_3)a_0,\qquad z_i=w_1(1-t_i/F)\quad(i=2,3).
\] Use
\begin{align*} U={}&(1-w_1)(r-5-F)+S+(N-F)(1-b_2-b_3)\\ &+(1-w_1)S+\sum_{i=2,3} \big[(1-w_i)(f_i-q+z_i)+z_i(w_i-t_i a_0)\big].
\end{align*} For the first line apply $e_{x_1}+e_s\ge r-4-F$ for $s\in S_1$ with coefficient $(1-w_1)/F$ each, leaving nonnegative coefficients on all clique points. Use $e_s\ge1$ on $S_1$ and on at least $N-F$ further clique points. This proves the first line is at most the residual degree-excess term $\sum(1-l_i)e_i$ over all positions.

For the second line, the estimate $L=3q^2$ in \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}} first bounds $l_i+l_j-1$ by $l_il_j$ on missing pairs. The difference $(1-l_i)(1-l_j)$ on the pairs from $x_i$ to $S_i$ gives the terms with factors $1-w_i$, since for $i=2,3$ at most $q-z_i$ clique load lies in $S_i$. After that bound, the packet comparison counts the three possible misses other than secondary against secondary and adds one for a conflict. Their sum is at most three. It is at most two if \emph{both} primary-to-secondary comparisons are adjacencies. For rows $1,i$ this occurs with ordered mass $z_i(w_i-t_i a_0)$ in each direction, since the first secondary must lie outside $S_i$ and the other outside $S_1$. Counting this saving in $2U$ gives the remaining terms.

Use rational arithmetic with outward rounding to millionths. The reported lower bound for $q$ gives a lower bound for $D=q-1$.

\section{A weighted Fisher bound for choosing the centre}\label{sec:Fisher19}
Use Subsections~1--3 of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}} with $19\le r\le21$, $Z=2$ and a clique $C$ of order $B=r-1$ containing a point of minimum degree. For each exterior point $y$ let $n_y$ be its number of contacts in $C$. Each minimum point in $C$ has three exterior neighbours. For this centre write their contact counts in decreasing order as $v=(n_1,n_2,n_3)$ and put $f_i=B-n_i$.

If \emph{some} minimum centre has $f_1\le5$, the alternatives in \hyperref[sec:Schur19]{\S\ref*{sec:Schur19}} apply. Indeed consider a neighbour $x_1$ of that centre missing just $f_1$ points in $C$. If any is a minimum point use the leaf argument there. Otherwise \emph{every} minimum centre in $C$ sees $x_1$, so the centre minimizing $\kappa$ in \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}} also has $f_1\le5$. We have $f_1\ge4$ by \hyperref[sec:Private2]{\S\ref*{sec:Private2}}.

\begin{thm} If all minimum centres in $C$ have $f_1\ge6$, one of them satisfies the first-step bounds of Subsection~2 below with $q-1>\Phi(A,T)+.021$. In particular, $D=q-1$, $T=q/r$ and $D>\Phi(A,T)+.021$ with
\[ \Phi(A,T)=1.46A+.32A^2+.30A^3+ (2.168+.49A+1.65A^2)T+(.99+1.53A)T^2+.05T^3 .
\]
\end{thm}

\subsection{Choosing by the omitted colours}

Take all exterior points $y$ with $n_y\ge2$. Each misses at least $n_y$ foreign colours in its edges to $C$, since $B$ is the number of foreign colours. Choose a set $P_y$ of exactly $n_y$ such colours. For $y\ne z$ any shared colour must occur on $yz$ by adjoining $y,z$ to $C$. Hence $|P_y\cap P_z|\le1$.

For some $\tau\ge1$ we have
\[ \tau^2+\sum_{y:n_y\ge2}\frac{(n_y-\tau)_+^2}{n_y-1}\le B. \tag{1}
\] If the index set is empty take $\tau=1$. Otherwise choose $\tau$ with $\sum_y b_y=\tau$ for $b_y=(n_y-\tau)_+/(n_y-1)$. This is possible by continuity, starting at one. With $R=\sum_y n_y b_y$ we have
\[ \frac{R^2}{B}\le \left\|\sum_y b_y{\bf1}_{P_y}\right\|^2 \le\sum_y(n_y-1)b_y^2+\tau^2=R .
\] This proves (1). Let $N$ be the number of nonminimum points in $C$ and $s=B-N$. Summing over the $s$ minimum centres, an exterior point participates at most $n_y$ times. Thus at least one of their contact triples $v$ must satisfy
\[ \min_{\tau\ge1}\left( \tau^2+s\sum_{i:n_i\ge2} \frac{(n_i-\tau)_+^2}{n_i(n_i-1)}\right)\le B. \tag{2}
\]

There is also a condition coupling the contact triples. Suppose that every minimum centre has triple in a nonempty set $\mathcal V$ and let $p=\min_{v\in\mathcal V}\sum n_i$. A realized triple has, for $0\le j\le3$,
\[ \sum_{i\le j}n_i<s\quad\Longrightarrow\quad \sum_{i\le j} n_i+p\le B+\binom{3+j}2 . \tag{3}
\] In fact the first $j$ exterior points miss a common minimum centre, giving three further exterior points disjoint from those $j$. Apply the palette bound to $C$ and these $3+j$ points. Iteratively discard triples violating (3), updating $p$ each time.

\subsection{Allowable triples}

For a fixed triple use the weights $w_i$ of \hyperref[sec:Initial17]{\S\ref*{sec:Initial17}.3}, taking the choice with larger $q=\sum w_i$. Define $\theta,\mu$ as there. At least $N$ units of excess occur in $C$. With
\begin{align*} U={}&\sum_i(1-w_i)(r-4-f_i)_++(\theta-\mu)N\\ &+\sum_i(1-w_i)\left(f_i-\sum_j w_j\min(1,f_i/f_j)\right)
\end{align*} we have $A\le1-(1+2q)/r+(-3+3q^2-2U)/r^2$. The first line is the same averaging argument as there, using the actual number $N$. For the second line, at most $w_j\min(1,f_i/f_j)$ of row $j$'s secondary load lies on the set missed by row $i$. Thus the second line retains the product of residual loads on the missing cross pairs.

 For each increasing list $6\le f_1\le f_2\le f_3<B$ impose $f_1+f_2\ge B-1$ and $\sum_i f_i\ge2B-3$, by the palette bound. Take the first $N\in[0,B-1]$ giving $q-1>\Phi(A,T)+.021$ after rounding $q$ down and the upper bounds for $A,T$ up in millionths. The bounds of this row remain valid for any larger $N$. For each actual $N$ try to place every minimum centre among the triples for which no recorded bound yet applies. Iterating (3) and testing (2) rules this out. The minimum in (2) uses the vertex of the corresponding quadratic clamped to each interval between successive distinct values in $\{1,n_1,n_2,n_3\}$, and the last endpoint for the unbounded interval. All tests use rational arithmetic. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{The starting cap for 19 and 20 colours}\label{sec:Cap19}
Use \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}, including its equation numbers, and the minimizing graph $G$ from \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}} and \hyperref[sec:Half13]{\S\ref*{sec:Half13}}. Write $P(F)=2e(F)-r|F|$. An induced graph of cap $s$ has $\alpha(F)\le s$. Use $H=3$ throughout.

\begin{thm} In a hypothetical balanced colouring at $r=19,20$ the starting graph $G$ has $a\le r-12$, where $|G|=ar+1$. No $r$-set of $G$ consists of a clique of order $r-1$ and an additional point missing at most three members.
\end{thm}

Here are the lower bounds for $P(F)$ we will prove, with $|F|=sr+d$. A dash denotes an entry we do not use.
\[
\begin{array}{c|rrrr} s\backslash d&-1&0&1&2\\\hline 4&r+27&4r+23&-&-\\ 5&2r+25&5r+19&-&-\\ 6&3r+21&6r+11&9r+7&12r-14\\ 7&4r+6&7r+9&10r-12&-\\ 8&-&8r-10&-&-
\end{array}
\] All private-row tests in the proof use \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}.3}. We write $(s,d,P,c,t,g)$ and omit the fixed $r,H$. Apply the criterion of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}} at both values of $r$ in every test below. No profile survives. 

\subsection{Minimum-neighbourhood prices}

If $D$ bounds the joint closed neighbourhood size below for every missing pair, use $g=2r+2-D$. For minimum degree $d_0$, deleting a minimum closed neighbourhood $Y$ lowers the cap by one and removes price $P(F)-P(F-Y)$. From (6)--(8) it is at least
\[ \begin{cases} 4r-12+4j& d_0=r,\ D=2r+j,\ -1\le j\le1,\\ r-2+2j &d_0=r-1,\ D=2r+j,\\ (d_0+1)(d_0-r)&\text{always}. \end{cases}
\] Indeed (8) applies for $17\le R'\le20$ as well, since $\lfloor(4R'-10)/\lceil R'/2\rceil\rfloor\le7$ and for $h=7$ the matching bound already suffices with no matched pairs.

We need one more price when $d_0=r+1$ and $D=2r+2$. We claim this price is at least $7r-32$, so by (6) it suffices to show $B'\ge3r-17$. Repeat the matching proof of (8), now with $R'=r$ and $p=10$. If $B'\le3r-18$, the clique $L$ of points with $p_x<10$ in $Y$ has complement of size $3\le h\le8$ there, by $10h\le2B'$ and $|L|\le r-1$. A matching of size $j$ in missing pairs across the cut gives
\[ B'\ge j(r-h)+10(h-j)-\binom h2.
\] For $6\le h\le8$ use $j=0$. For $h=5$ take $j=1$ since $\mu(Y)\ge2(r-1)$. For $h=4$ take $j=2$ since otherwise the cross misses share an endpoint, giving at most $r-2+\binom42$ misses. For $h=3$ the clique has order $r-1$, so each outside point misses at least three of its members by (2) and we can use $j=3$. These bounds prove the claim.

We also use a general deletion rule. For a fixed cap $s$, lower bounds at order $sr+d$, $d\ge0$, increase by at least $r$ per additional point. Indeed above order $sr$ each successive maximum degree is at least $r$ by greedy colouring. Thus if $d_0=r-2-j$ for $j\ge0$ and $F$ has order $sr+d$ with $d\ge-1$, we get at least the lower bound at cap $s-1$ and offset $d+1$, plus
\[ rj-(r-1-j)(2+j)\ge-2r+2 .
\]

\subsection{Through cap five}

Use $N_1\le r-1$, $N_2\le2r-2$. At order $3r$ under cap three, $\epsilon=\deg_F-r\ge1$ and $P(F)\le3r$ imply regularity. Apply $(3,0,3r,1,1,1)$, obtaining $N_3\le3r-1$. At order $4r+1$ under cap four, $\epsilon\ge1$ contradicts $P(F)\le r+14$ from (4), giving $N_4\le4r$.

For cap four at order $4r-1$ we have $\epsilon\ge-1$, $g=1$, so points with $\epsilon=-1$ form a clique. If $P(F)\le r+26$ then at most $(2r+25)/4<r$ have $\epsilon>3$. Use $(4,-1,r+26,-1,3,1)$. At order $4r$, $\epsilon\ge0$, $g=0$, and if $P(F)\le4r+22$ at most $(4r+22)/6<r$ have $\epsilon>5$. Use $(4,0,4r+22,0,5,0)$.

At order $5r-1$ with cap five, $d_0\ge r-2$ and $D=2r$ works. For $d_0=r-2,r-1$ get at least $(4r+23)-2r+2$ or $(r+27)+r-2$. Otherwise if $P(F)\le2r+24$ at most $(2r+24)/4<r-1$ points have $\epsilon>3$. Use $(5,-1,2r+24,0,3,2)$. At order $5r$ we have $d_0\ge r-1$ and $D=2r+1$ works. For $d_0=r-1,r$ get at least $(4r+23)+r$ or $(r+27)+4r-8$. Otherwise if $P(F)\le5r+18$ at most eighteen have $\epsilon>1$. Use $(5,0,5r+18,1,1,1)$.

At order $5r+1$ we have $P(F)\le6r+18$ from (4), $d_0\ge r$ and $D=2r+2$ works. For $d_0=r$ get at least $(4r+23)+4r-8$ using $D=2r+1$. Otherwise at most $(r+17)/2\le r$ points have $\epsilon>2$. Use $(5,1,6r+18,1,2,0)$, proving $N_5\le5r$.

\subsection{Cap six}

For $d=-1,0,1,2$ we have $d_0\ge r+d-1$ and $D=2r+d$ works. The prices at minimum degrees up to $r$ give the following lower bounds from the preceding cap.
\[
\begin{array}{c|ccc} d& d_0=r-2&d_0=r-1&d_0=r\\\hline -1& (5r+19)-2r+2&(2r+25)+r-4&\text{test}\\ 0 & - &(5r+19)+r-2 &(2r+25)+4r-12\\ 1 & - &- &(5r+19)+4r-8
\end{array}
\] All numerical entries suffice. For the remaining cases with $d=-1,0,1$ use respectively
\[ (6,-1,3r+20,0,4,3),\quad (6,0,6r+10,1,1,2),\quad (6,1,9r+6,1,4,1).
\] Under the indicated bounds on $P(F)$ the numbers of points with $\epsilon>t$ are at most $(3r+20)/5$, $10$ and $(3r+5)/4$, respectively, leaving more than $5r$ points each time.

At offset two the minimum degree is at least $r+1$. For $d_0=r+1$ the extra price from Subsection~1 gives at least $(5r+19)+7r-32$. Otherwise $P(F)\ge2(6r+2)$.

\subsection{Cap seven and eight}

At cap seven with $d=-1,0,1$, use $D=2r+d$. The prices of Subsection~1 give these lower bounds.
\[
\begin{array}{c|ccc} d& d_0\le r-2&d_0=r-1&d_0=r\\\hline -1& (6r+11)-2r+2 &(3r+21)+r-4 & \text{test}\\ 0 & (9r+7)-2r+2 &(6r+11)+r-2 &(3r+21)+4r-12\\ 1 & (12r-14)-2r+2 &(9r+7)+r &(6r+11)+4r-8
\end{array}
\] All numerical entries suffice. For the remaining cases use
\[ (7,-1,4r+5,0,5,3),\quad (7,0,7r+8,1,1,2),\quad (7,1,10r-13,1,3,1).
\] In these tests the numbers $h$ of points with $\epsilon>t$ are at most $(4r+5)/6$, $8$ and $(3r-14)/3$ respectively. To check the roots, delete those points. By (5) the remainder has price at most the test bound $P$. Under cap six it would have price at least $6r+11+r(r+d-h)$ by the general deletion rule, exceeding $P$ in each case.

At cap eight and order $8r$ we need $P(F)\ge8r-10$. For $d_0\le r-2$ we have $(10r-12)-2r+2$ as required. For $d_0\ge r+1$ the result is immediate. Suppose $d_0=r-1$ or $r$. We may take $D=2r-1$. Indeed if two nonadjacent points have their closed neighbourhoods contained in $W$ of size $2r-2$, the remaining graph has cap six at order $6r+2$. By (2),
\begin{align*} P(F)-P(F-W) &\ge (r-2)(2r-2)-2\binom{2r-2}2+2(r-1)(r-2)\\ &=-2r+2,
\end{align*} so $P(F)\ge12r-14-2r+2$, which already suffices. Using $D=2r-1$ in the two remaining cases gives at least $(7r+9)+r-4$ or $(4r+6)+4r-16$, respectively.

\subsection{Applying the bounds}

In $G$ we have $a\le9$, $d_0\ge r$, $D=2r+1$ and $P(G)\le r(r-a)$. Consider $(r,a)=(19,8),(19,9),(20,9)$. For $d_0=r$ the respective lower bounds are
\[ 7r+9+4r-8,\qquad 8r-10+4r-8,\qquad 8r-10+4r-8 ,
\] which exceed the budgets $209,190,220$.

Thus $d_0\ge r+1$. Use the tests
\[ (a,1,r(r-a),1,t,1),\qquad t=3,1,2
\] in that order. The numbers $h$ of points with $\epsilon>t$ are at most $18,18,19$ respectively. Delete those points. Under cap $a-1$ we would have by Subsection~1 and (5)
\[ P_*+r(r+1-h)\le r(r-a)-(r+2t+3-h)h ,
\] where $P_*$ is the bound for $(a-1)r$ from the first table. This fails in each case. Indeed the difference of the right and left sides is convex in $h$, and negative at zero and at the indicated upper bound. Thus the required roots exist, excluding all three cases.

Finally let $V$ consist of a clique $C$ of order $r-1$ and one more point missing at most three members. Let $I$ be an independent $a$-set outside $V$, as in \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}. For each other colour $d$ appearing on $V$, the exterior points with no $d$-edge into $V$ form a clique of colour $d$, by taking two of them with $C$. Any two such cliques intersect in at most one point. A member of $I$ with $p$ neighbours in $V$ lies in at least $(p-1)_+$ of these cliques. Counting pairs of these at most three cliques gives
\[ r\le\sum_{i\in I}p_i \le 2a+\sum_{i\in I}\binom{(p_i-1)_+}2 \le 2a+3.
\] But $a\le r-12$ and $r=19,20$ make $2a+3<r$. This proves the theorem.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Three missing edges at 21 to 23 colours}\label{sec:Cap21}
Use the minimizing graph $G$ of \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}} and \hyperref[sec:Half13]{\S\ref*{sec:Half13}} and the private-row test of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}. The deletion estimates here extend those of \hyperref[sec:Cap19]{\S\ref*{sec:Cap19}}. As there, a graph of cap $s$ has independence number at most $s$ and $P(F)=2e(F)-r|F|$. All induced graphs considered are in $G$. 

\begin{thm} For $21\le r\le23$, if $G$ has minimum degree $r$, then $r-2a\ge3$ and no $r$-set consists of a clique of order $r-1$ and another point missing at most three of its members.
\end{thm}

\subsection{Prices}

We first prove the following lower bounds $X_{s,d}$, meaning
\[ |F|=sr+d,\quad \alpha(F)\le s \quad\Longrightarrow\quad P(F)\ge(s+3d)r+X_{s,d}.
\] Entries in parentheses are needed only at $r=23$ and are proved only there.
\[
\begin{array}{c|rrrrrr} s\backslash d &-1&0&1&2&3&4\\\hline 4&31&26&-&-&-&-\\ 5&25&22&-&-&-&-\\ 6&21&11&7&-10&-16&(12)\\ 7&6&9&-8&-14&(-43)&-\\ 8&2&-6&-12&(-41)&-&-\\ 9&(-25)&-10&(-39)&-&-&-\\ 10&-&(-37)&-&-&-&-
\end{array}
\] For use in verifying the table let $D$ be a lower bound for the joint closed neighbourhood size on a missing pair. At minimum degree $d_0=r+k$, removing a minimum closed neighbourhood lowers the cap by one and the offset becomes $d-k-1$. We record some consequent lower bounds on $P(F)-(s+3d)r$, using $D=2r+j$.
\[
\begin{array}{c|l} k&\text{lower bound}\\\hline \le -2 & X_{s-1,d+1}+2\\ -1 & X_{s-1,d}-2+2j\\ 0 & X_{s-1,d-1}-12+4j\\ 1 & X_{s-1,d-2}-34+6j\\ 2 & X_{s-1,d-3}-38\quad(j=3)
\end{array}
\] Use only the entries where the needed preceding bound exists.

These rules for $k\le0$ follow from \hyperref[sec:Cap19]{\S\ref*{sec:Cap19}.1}. For $k=0$ we use $20\le R'=D-r-1\le25$, for which the matching proof of (8) in \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}} applies as before, since $\lfloor(4R'-10)/\lceil R'/2\rceil\rfloor\le7$.

For $k=1,2$ use the same notation with $R=D-(r+k+1)$ and $p=\lceil R/2\rceil$. If $Y$ is the minimum closed neighbourhood and $B'$ the extra edge count of (6) in \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}, the points in $Y$ having fewer than $p$ neighbours outside form a clique $L$. For $h=|Y\setminus L|$ we have $hp\le2B'$. A matching of $m$ missing pairs across this cut gives
\[ B'\ge m(R-h)+(h-m)p-\binom h2 .
\] We have $R\ge21$ in all uses of these two rules.

For $k=1$ we claim $B'\ge3R-12$. Otherwise $3\le h\le9$ by the clique bound and $hp\le6R-26$, since $R\le24$. For $h=3,4$ use $m=3$. At $h=3$ every member of the smaller part misses at least three points in $L$, a clique of order $r-1$. At $h=4$ the absence of such a matching gives a vertex cover of size at most two by K\H onig's theorem. A cover entirely outside $L$ leaves two points complete to $L$, giving an $r$-set with at most one miss. Otherwise the number of missing pairs inside $Y$ is at most $r-2+4+\binom42<2(r-1)$, impossible. At $h=5$ use $m=2$, since a single vertex cannot cover all the cross misses. At $h=6$ use $m=1$, and at $h\ge7$ use $m=0$. These give the claim and hence the displayed rule by (6).

For $k=2$ we have $R=r$. We claim $B'\ge4r-22$. Otherwise $4\le h\le11$ by $hp\le8r-46$. For $h=4,5$ take $m=4$. At $h=4$ each member of the smaller part misses at least three members of $L$, and any two together miss at least $r-2$ counted with multiplicity by the palette bound (2). Hall's condition follows. At $h=5$ a cover of size three entirely outside $L$ is impossible as above. Otherwise there are at most $2(r-2)+5+\binom52<3(r-1)$ misses. At $h=6,7$ take $m=3$, at $h=8,9$ take $m=2$, at $h=10$ take $m=1$ and at $h=11$ take $m=0$. Indeed for the positive choices, $(m-1)|L|+\binom h2<3(r-1)$ excludes a smaller matching. The numerical matching bounds give $B'\ge4r-22$ in each case, as required.

\subsection{Verifying the first four caps}

The test notation $(s,d,P,c,t,g)$ is as in \hyperref[sec:Cap19]{\S\ref*{sec:Cap19}}, with $H=3$ throughout. The following tests all return no profiles. First, as there, $N_1\le r-1$, $N_2\le2r-2$ and the regular test $(3,0,3r,1,1,1)$ gives $N_3\le3r-1$. At order $4r+1$ the minimum degree under cap four then contradicts (4) of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}, so $N_4\le4r$.

For each entry at $(s,d)$ use the rules of Subsection~1 for the stated values of $k$. The other cases are excluded with $P=(s+3d)r+X_{s,d}-1$ by the indicated test, or by the degree sum alone where indicated by a dash. The column $k_{\min}$ follows from the preceding order bound and the column $j$ from $D=|F|-N_{s-2}$, weakening it if needed. We write $h$ for the number of points with $\epsilon=\deg_F-r>t$. The final column bounds $h$ when a test is used.
\[
\begin{array}{cc|rr|c|ccc|c} s&d&k_{\min}&j&k\text{ for rules}&c&t&g& h\le\\\hline 4&-1&-1&1&\varnothing&-1&3&1&(2r+29)/4\\ 4&0&0&2&\varnothing&0&5&0&(4r+25)/6\\ 5&-1&-2&0&-2,-1&0&3&2&(2r+24)/4\\ 5&0&-1&1&-1,0&1&2&1&21/2\\ 6&-1&-2&-1&-2,-1&0&4&3&(3r+20)/5\\ 6&0&-1&0&-1,0&1&1&2&10\\ 6&1&0&1&0&1&4&1&(3r+5)/4\\ 6&2&1&2&1&-&-&-&-\\ 6&3&2&3&2&-&-&-&-\\ 6&4&3&4&\varnothing&-&-&-&-
\end{array}
\] In the first line the points with $\epsilon=-1$ form a clique by the calculationgree bound $g+\epsilon_x+\epsilon_y$ on missing pairs. Thus at most $r-1$ negative units can occur. The remaining lines with tests use $h\le(P-c|F|)/(t+1-c)$. In all cases more than $N_{s-1}$ points remain after deleting them, supplying the roots.

Here $N_5\le5r$ is checked after the two entries for $s=5$. Indeed at order $5r+1$ and cap five we have $P(F)\le6r+18$ from (4) in \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}. We have minimum degree at least $r$, and at equality the price from deleting its closed neighbourhood is at least $4r-8$ using $D=2r+1$. Together with the entry at $(4,0)$ this is too much. Otherwise $h$ for $t=2$ is at most $(r+17)/2\le r$. Apply $(5,1,6r+18,1,2,0)$.

\paragraph{Cap seven.} Here $D=2r+d$ works by $N_5\le5r$. Use the same rules and test conventions.
\[
\begin{array}{r|c|ccc|c} d&k\text{ for rules}&c&t&g& h\le\\\hline -1&k\le-1&0&5&3&(4r+5)/6\\ 0&k\le0&1&1&2&8\\ 1&k\le0&1&3&1&(3r-10)/3\\ 2&k\le1&-&-&-&-\\ 3&k\le2&-&-&-&-
\end{array}
\] For example at $d=2$ the four rules give respectively $-16+2,-10+2,7-4,11-22$ as bounds on $P(F)-13r$. For the tests, deleting the $h$ points leaves price at most $P$ by (5) of \hyperref[sec:SmallRows]{\S\ref*{sec:SmallRows}}. Under cap six the price would be at least $6r+11+r(r+d-h)>P$ by deleting points of successive maximum degree as in \hyperref[sec:Cap19]{\S\ref*{sec:Cap19}}. Thus the roots exist.

\subsection{Verifying caps eight to ten}

For these entries we can use $D=2r-1$ at $k=-1$, and $D=2r$ at $k\ge0$. Indeed, if two nonadjacent points have their closed neighbourhoods in a set $W$ of size $2r-2$ in the former case, or $2r-1$ in the latter case, the remaining cap is $s-2$. Write $w=|W|$. By the palette bound
\[ P(F)-P(F-W)\ge (2d_0-r)w-2\binom w2+2(r-1)(w-r).
\] For $k=-1$ this gives $-2r+2$, and for $k\ge0$ at least $r$. Adding the preceding bound at $(s-2,d+2)$ or $(s-2,d+1)$ respectively gives
\[ P(F)-(s+3d)r \ge \begin{cases} 2r+2+X_{s-2,d+2},& k=-1,\\ 2r+X_{s-2,d+1},& k\ge0 . \end{cases}
\] Each suffices for the table. In particular these reductions also allow the use of $g=2$ in the private-row tests.

Use the following ranges for the rules in Subsection~1 and the same test convention as before.
\[
\begin{array}{cc|c|ccc|c} s&d& k\text{ for rules}&c&t&g& h\le\\\hline 8&-1& k\le-1 &0&5&2&(5r+1)/6\\ 8&0& k\le0 &-&-&-&-\\ 8&1& k\le0 &1&3&2&(3r-14)/3\\ 8&2& k\le1 &-&-&-&-\\ 9&-1&k\le-1 &0&5&2&(6r-26)/6\\ 9&0&k\le0 &-&-&-&-\\ 9&1&k\le0&1&2&2&(3r-41)/2\\ 10&0&k\le0&-&-&-&-
\end{array}
\] For example at $(9,0)$ the three rules give $-12+2,-6-4,2-12$, all equal to $-10$. At $(8,2)$ the rule with $k=1$ has $R=21$, since only $r=23$ is needed. As before the roots exist in every test since
\[ (s-1)r+X_{s-1,0}+r(r+d-h)>P .
\] The entries where only degree sum remains after the rules follow from $P(F)\ge k(sr+d)$. This proves the entire table.

\subsection{Applying the bounds to the starting graph}

Return to $G$ of order $ar+1$, minimum degree $r$, and $P(G)\le r(r-a)$. We have $a<r/2$, so if $r-2a\le2$, the pairs $(r,a)$ are $(21,10),(22,10),(23,11)$. Deleting a minimum closed neighbourhood costs at least $4r-8$ because $D=2r+1$ works in $G$. Hence
\[ P(G)\ge4r-8+(a-1)r+X_{a-1,0}.
\] This is strictly larger than $r(r-a)$ in all three cases.

Now let $V=C\cup\{x\}$ where $C$ is an $(r-1)$-clique and $x$ misses at most three of its members, hence exactly three by \hyperref[sec:Half13]{\S\ref*{sec:Half13}}. Every independent $a$-set $I$ outside $V$ covers it by contacts. As in the last paragraph of \hyperref[sec:Cap19]{\S\ref*{sec:Cap19}}, writing $p_i$ for contacts into $V$ gives
\[ r\le\sum_{i\in I}p_i\le 2a+3 .
\] Thus $r=2a+3$, and $(r,a)=(21,9)$ or $(23,10)$. All inequalities in that argument are equalities. Precisely three members of $I$ have $p_i=3$ and the others have $p_i=2$. Indeed only $p_i=2,3$ attain $p_i=2+\binom{(p_i-1)_+}2$. All three pairwise intersections of the foreign cliques are already used by those three members.

\subsection{Mandatory and replaceable roots}

Let $M$ be the points in every independent $a$-set outside $V$, and put $m=|M|$. Such sets exist by \hyperref[sec:Mandatory]{\S\ref*{sec:Mandatory}}. The three triple contacts are mandatory by the preceding paragraph, so $m\ge3$. Write $e_i=\deg_G(i)-r$, $E_A=\sum_{i\in A}e_i$. A missing pair consisting of $x$ and a member of $C$ has at least $r-4$ common neighbours within $V$, so the two excesses sum to at least $r-5$. Also, a minimum point of $C$ adjacent to $x$ has just one exterior neighbour, necessarily mandatory since every $I$ covers $V$. There are at most $2m+3$ such points. Thus
\[ E_V\ge r-5+w,\qquad w=(r-7-2m)_+ .
\]

Every $I$ as above satisfies
\[ E_I-r\ge L:=2(a-1)(r-1)-ar-2(a-m) .
\] Indeed the $(a-1)(r-1)$ points outside $I\cup V$ must see $I$. A private point seeing only one root can replace it, so that root is not mandatory. The private points of each replaceable root, together with it, form a clique since two nonadjacent private points would enlarge $I$. Each belongs to one of the three foreign cliques, since it occurs in a maximum set outside $V$ and has at least two contacts. Thus there are at most two private points per replaceable root. Counting the degrees of $I$ proves the bound.

For $i\in M$ delete $V\cup\{i\}$. The remaining graph has cap $a-1$ at order $(a-1)r$, so the table gives
\[ (a-1)r+X_{a-1,0} \le P(G)-2r-6-2E_V-2(e_i-p_i).
\] Consequently $e_i-p_i\le t-w$, with $t=5,7$ for $r=21,23$ respectively. Here and below the deletion cost for $V$ alone is $r+6+2E_V$, by counting its internal edges.

Fix $I$ and let $B=I\setminus M$, $b=|B|=a-m$. We claim some independent $a$-set $J$ outside $V$ avoids $B$. This is immediate at $b=0$. Otherwise if the claim fails, deletion of $V\cup B$ leaves cap $a-1$ and order $(a-1)r+1-b$. Now the no-line bound of \hyperref[sec:Half]{\S\ref*{sec:Half}} and \hyperref[sec:Half13]{\S\ref*{sec:Half13}} gives
\[ P(G)-(b+1)r-6-2E_V-2\sum_{i\in B}(e_i-p_i) \ge (r-5)(a-1)+(3r-7)(1-b).
\]

We obtain
\[ L-m(t-w)\ \le\ \sum_{i\in B}(e_i-p_i) \ \le\ T-w+(r-7/2)(a-m-1),
\] where the constants are
\[
\begin{array}{cc|ccc} r&a&L&t&T\\\hline 21&9&113+2m&5&22\\ 23&10&146+2m&7&49/2
\end{array}
\] At $m=3$ substitute $w=8,10$ respectively to contradict the inequality. For $m\ge4$ it already fails on weakening to $w=0$. Indeed at $m=4$ the left sides are $101,126$, exceeding the right sides $92,122$. The right sides decrease faster thereafter.

Thus we can choose $J$ with $I\cap J=M$. The bound on $E_I$ applies also to $E_J$. By nonnegativity of excesses
\[ \begin{aligned} r(r-a)\ \ge\ P(G) &\ge E_V+E_I+E_J-E_M\\ &\ge r-5+2(L+r)-m(t+2)-3 . \end{aligned}
\] The final lower bound exceeds $r(r-a)$ by $29-3m$ or $54-5m$ respectively. Both are positive. This contradiction finishes the proof.\unskip\nobreak\hfill\penalty50\hskip1em\hbox{$\square$}

\section{Conclusion of the proof}
\begin{proof}[Proof of Theorem 1]
Suppose that a counterexample exists. The counting argument of \art{Counting} gives $r\ge11$. The packing and private-neighbour estimates give the contradictions in \art{Eleven} and \art{Fixed12} at eleven and twelve colours, and in \art{SmallRows} for thirteen through sixteen colours. The four-root estimates and final counts of \art{Seventeen} and \art{Eighteen} exclude the next two integers.

For $r\ge19$ take a sparsest colour and the minimal induced graph of \art{SDP}. If $r\ge1000$, the first move of \art{Early} and the iteration in \art{SDP} give a complete graph violating the quadratic inequality. For $180\le r\le999$, \art{Guide180} contradicts the potential bound in \art{PotentialB}. The same contradiction, with the corresponding invariant and first move, is obtained in \art{Extension100}, \art{Extension65}, \art{Extension42}, \art{Extension33}, \art{Extension32} and \art{Extension23} for the successive ranges down to $r=19$. In particular the cap estimates in \art{Cap19} and \art{Cap21} supply the final restrictions used in \art{Extension23}. These alternatives exhaust $r\ge3$.
\end{proof}

\paragraph{Acknowledgement.}
The authors used OpenAI Codex extensively in developing the mathematical arguments, carrying out the finite calculations, checking the estimates and preparing the manuscript.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small
\newcommand{\contact}[2]{\textsc{#1}\par\noindent\href{mailto:#2}{\texttt{#2}}\par}
\begin{minipage}[t]{.5\linewidth}
\contact{Will Howe}{howew@purdue.edu}\medskip
\contact{Jensen Kohlmeyer}{jenwin@purdue.edu}
\end{minipage}%
\begin{minipage}[t]{.5\linewidth}
\contact{Grant Huffman}{huffma97@purdue.edu}\medskip
\contact{Liam Kruer}{kruerl@purdue.edu}
\end{minipage}
\end{minipage}
\end{document}